%% file: main.tex
\documentclass[12pt,a4paper]{article}
\usepackage[english]{babel}
\usepackage{amsfonts}
\usepackage{curvatureflows}
\usepackage{mathtools,booktabs,caption,enumitem,tabularx,needspace,titlesec,bookmark}
\input{glyphtounicode}\pdfgentounicode=1
\usetikzlibrary{patterns,positioning,decorations.pathreplacing,intersections}
\CFmeta{4}{Powers of mean curvature}{All powers above one}
\hypersetup{pdftitle={Round-point convergence for flows by powers of mean curvature in \unichar{"211D}\unichar{"00B3}},
pdfsubject={Every power above one without an initial pinching bound},
pdfkeywords={mean curvature flow, convex surfaces, round points, ancient solutions, curvature entropy, 53E10, 35K55},
pdfauthor={Martin Franzen},bookmarksnumbered=true,bookmarksdepth=3,bookmarksopenlevel=1,
pdflang={en},pdfpagelayout=TwoPageRight,linktoc=all}
\titleformat{\section}{\raggedright\color{Navy}\bfseries\fontsize{17.4}{20.4}\selectfont}{\thesection}{.68em}{}
\titleformat{\subsection}{\color{Navy}\sffamily\bfseries\fontsize{13.5}{16.4}\selectfont}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\color{Navy}\sffamily\bfseries\fontsize{11.7}{14.2}\selectfont}{\thesubsubsection}{.7em}{}
\titlespacing*{\section}{0pt}{4pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\titlespacing*{\subsubsection}{0pt}{7pt}{3pt}
\setlist{topsep=3pt,partopsep=0pt,itemsep=3pt,parsep=0pt,leftmargin=1.6em}
\newcommand{\go}[2]{\hyperref[#1]{#2\enspace p.\,\pageref*{#1}}}
\newcommand{\trail}[1]{\par\addvspace{7pt}{\sml\color{Navy}\bfseries #1\par}}
\newcommand{\back}[2]{\trail{\go{#1}{Return to #2}}}
\newcommand{\route}[2]{\par\addvspace{6pt}{\sffamily\bfseries\color{Navy}#1\quad}#2\par}
\newcommand{\scopebox}[2]{\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1pt]\textbf{#1.} #2\end{tcolorbox}}
\newcommand{\normaltext}{\CFnormal\setlength{\parskip}{5pt}}
\newcommand{\mathtext}{\CFnormal\setlength{\parskip}{4pt}}
\newcommand{\compacttext}{\CFcompact\setlength{\parskip}{3.75pt}}
\newcommand{\resumeat}[1]{\par{\small\itshape\color{Navy}#1\par}}
\newcommand{\proofpath}[1]{\trail{#1}}
\newcommand{\flag}[2]{\clearpage\gdef\running{#1\enspace / \enspace #2}\mathtext}
\allowdisplaybreaks[1]
\newcommand{\rr}{\mathfrak r}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\LL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\av}{\mathbb E}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\sharpd}{\delta_{\mathrm{opt}}}
\newcommand{\sharpQ}{Q_{\mathrm{opt}}}
\newcommand{\lo}{t_-}
\newcommand{\hi}{t_+}
\newcommand{\Aff}{\mathcal A}
\newcommand{\Bff}{\mathcal B}
\newcommand{\Cff}{\mathcal C}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\good}{\mathcal G}
\newcommand{\pin}{\mathcal Q}
\newcommand{\jump}{\mathcal V}
\newcommand{\eps}{\varepsilon}
\newcommand{\normscale}{\mathcal R}

\newcommand{\zwi}[1]{\par\addvspace{5pt}\needspace{3\baselineskip}{\color{Navy}\bfseries #1}\enspace\ignorespaces}
\newcommand{\variante}[2]{\subsection{#2}\label{var:#1}}
\newcommand{\info}[1]{\par\medskip\noindent #1\par}

\newcommand{\startsection}[3]{\flag{#1}{#2}\section{#3}\label{sec#1}}
\newcommand{\location}[1]{\phantomsection\label{#1}}
\newcommand{\ret}[1]{\trail{\go{th:#1}{Return to Theorem #1}}}
\newcommand{\stage}[2]{\flag{\thesection}{#1}\resumeat{#2}}

\providecommand{\Subset}{\mathrel{\subset\!\subset}}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\begin{document}
\anchorpage{entry}{Results at a glance}{Roundness for every power above one}
\tagline{PAPER 4 OF 4 \quad / \quad CURVATURE FLOWS \quad / \quad REVISED MANUSCRIPT}
{\fontsize{20.5}{22.7}\selectfont\color{Navy}\bfseries
Round-point convergence for flows by\\
powers of mean curvature in \(\mathbb R^3\)\par}
\CFsubtitle{Every power above one without an initial pinching bound}
{\sffamily\bfseries Martin Franzen\quad\mdseries Aalen University\hfill{\sml\href{mailto:martin.franzen@hs-aalen.de}{martin.franzen@hs-aalen.de}}\par}
{\fontsize{11.05}{13.6}\selectfont
\textbf{Abstract.} For every real \(\sigma>1\), we give a computer-assisted proof of round-point convergence for smooth, closed, connected, strictly convex surfaces in \(\mathbb R^3\) moving inward at speed \(H^\sigma\), where \(H\) is the sum of the principal curvatures. No initial pinching bound is required. After centering at the extinction point and rescaling, the surfaces converge smoothly to the unit sphere up to reparametrization. At \(\sigma=6\), curvature entropy yields roundness even though no global maximum-principle function exists in the class considered here. For \(6.3\le\sigma\le8.75\), Appendix K closes the gap in the first version by combining a corrected volume with sharper support estimates. We supply reproducible certificates for the finite inequalities.\par}
\begin{mainresult}{Roundness without a pinching bound\hfill\go{th:A}{Theorem A}}
For a smooth closed connected strictly convex surface in \(\mathbb R^3\) moving inward by the power \(H^\sigma\) of the curvature sum, let \(z\) and \(T\) be its extinction point and time. Then, up to reparametrization,
\[
 \boxed{\quad \sigma>1 \quad\Longrightarrow\quad
 \frac{\widehat M_t-z}{[2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}}\ \longrightarrow\
 \mathbb S^2\quad\text{in }C^\infty\quad(t\uparrow T).\quad}
\]
The values \(6.3\) and \(8.75\) mark changes of proof. Appendix~\ref{inter} covers the entire closed interval between them.
\end{mainresult}
\noindent At six the surface still becomes round after the global curvature test has failed.
\begin{center}
\CFfigurealt{Smooth round convergence holds on the entire open half-line above one. The second row shows the overlap between the earlier results and Appendix K at 6.3 and 8.75. The last row shows sufficient MPF bounds, with the obstruction starting at 5.5.}%
\begin{tikzpicture}[x=1cm,y=1.18cm,font=\sml,text=Navy]
\foreach \x/\lab in {0/1,2.52/5,3.98/5.5,5.48/6,6.54/6.3,8.85/8.75}{
\draw[Navy!35] (\x,1.96)--(\x,-.26);
\node[above] at (\x,1.98){\(\lab\)};}
\node[right] at (10.02,2.19){\(\sigma\)};
\foreach \y/\name in {1.56/{Convex surfaces},.78/{Proof ranges},0/{MPF in §26.1}}{
\node[anchor=east] at (-.17,\y){\name};
\draw[Navy!65,thin] (0,\y)--(10.49,\y);}
\foreach \y/\x in {1.56/10.44,.78/10.44,0/2.52}{
\fill[Blue] (0,\y-.12) rectangle (\x,\y+.12);
\draw[fill=white,draw=Navy,line width=.85pt] (0,\y) circle (2.55pt);}
\foreach \y in {.78,1.56}\fill[Blue] (10.4,\y-.2)--(10.75,\y)--(10.4,\y+.2)--cycle;
\filldraw[fill=Gold,draw=Navy] (6.54,.60) rectangle (8.85,.96);
\node at (7.695,.78){\bfseries App.~K};
\fill[Note] (3.98,-.12) rectangle (10.4,.12);
\fill[pattern=north east lines,pattern color=Navy] (3.98,-.12) rectangle (10.4,.12);
\draw[Navy] (3.98,-.12) rectangle (10.4,.12);
\fill[Navy] (10.4,-.18)--(10.74,0)--(10.4,.18)--cycle;
\foreach \x/\y in {2.52/0,3.98/0,6.54/.78,8.85/.78}\fill[Navy] (\x,\y) circle(2.5pt);
\draw[Navy,line width=2.9pt] (5.48,-.29)--(5.48,1.91);
\draw[Gold,line width=1.8pt] (5.48,-.29)--(5.48,1.91);
\filldraw[fill=Gold,draw=Navy] (5.48,1.56) circle (3.35pt);
\draw[Navy,line width=1.5pt] (5.36,-.12)--(5.6,.12) (5.36,.12)--(5.6,-.12);
\foreach \x/\lab in {-2.3/Proved,1.2/Excluded,5.12/Outside the displayed MPF bounds}
\node[anchor=west] at (\x,-.65) {\lab};
\fill[Blue] (-2.95,-.75) rectangle (-2.41,-.55);
\filldraw[pattern=north east lines,pattern color=Navy,draw=Navy] (.55,-.75) rectangle (1.09,-.55);
\draw[Navy!70] (4.44,-.65)--(5,-.65);
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Geometry and the global test.} Horizontal spacing is schematic. The gold band is the intermediate argument. The unfilled segment refers only to the MPF bounds in §26. For the sharper threshold see Paper~2~\cite{CF2}.}\label{fig:entry}
\end{center}
\vfill
\trail{\go{feature}{Ranges}\quad\go{th:C}{Six}\quad\go{th:F}{Rotations}\quad\go{th:J}{MPFs}\quad\go{proof:A}{Proof of A}}
\CFstatus{credits}
\clearpage
\anchorpage{feature}{Main results\enspace / \enspace Powers of mean curvature}{Proofs for all powers above one}
\phantomsection\label{feature}
\heading{When does \(H^\sigma\) give a round point?}
Let a smooth closed connected strictly convex surface \(\widehat M_t\) in \(\mathbb R^3\) move inward with speed \(H^\sigma\), where \(H\) is the sum of its principal curvatures. No initial bound on their ratio is required.
\begin{mainresult}{Round convergence\hfill\go{th:A}{Theorem A}}
For each of the following powers the flow shrinks to a point \(z\) in finite time \(T\).
{\large\[
 \color{Navy}\displaystyle\boxed{\quad 1<\sigma<\infty\quad}
\]}
After centering at \(z\) and dividing by the shrinking sphere radius, the limit is round in every derivative, up to reparametrization.
\[
 \frac{\widehat M_t-z}{[2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}}
     \ \longrightarrow\ \mathbb S^2\quad\text{in } C^\infty\quad(t\uparrow T).
\]
\end{mainresult}
\subhead{Which argument applies to a given power?}
\begin{center}\small\renewcommand{\arraystretch}{1.42}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Power}&\textbf{Reason for roundness}&\textbf{Proof}\\\midrule
\(1<\sigma\le5\)&Schulze and Schnürer's curvature test&\go{th:H}{Theorem H}\\
\(5\le\sigma\le6.02\)&Weighted curvature entropy&\go{proof:H}{§23}\\
\(5.45\le\sigma\le6.3\)&Entropy with adapted profiles&\go{en}{Appendix I}\\
\(\mathbf{6.3\le\sigma\le8.75}\)&\textbf{Middle plane and support variance}&\go{inter}{Appendix K}\\
\(8.75\le\sigma\le12\)&Barrier scaled by the same slice&\go{nw}{Appendix J}\\
\(12\le\sigma\le15\)&Support and Gauss curvature&\go{bridge}{Appendix H}\\
\(15\le\sigma\le20\)&Area and total mean curvature&\go{ext}{Appendix G}\\
\(20\le\sigma\)&Mean width and variance&\go{proof:I}{§§24--25}\\
\bottomrule
\end{tabular*}
\end{center}
\route{At power seven}{Start with the late curvature bounds in \go{th:D}{Theorem D}. Appendix~\ref{inter} selects a barrier from the row beginning at \(7.00\), then tests the shape using area, width or a variance. The proof uses all three cases.}
\scopebox{How the pieces meet}{The bounds at \(6.3\) and \(8.75\) are included on both sides. The \go{nw:map}{proof map} gives the overlaps. Theorem~\ref{th:F} supplies a separate argument for rotational symmetry. The sublinear case \(0<\sigma<1\) is outside the theorem.}
\route{At the sixth power}{The ordinary differential equation for a sphere is \(r'=-(2/r)^6\). Thus \((r^7)'=-448\) and \(r(t)=[448(T-t)]^{1/7}\). Theorem~\ref{th:C} gives this same normalization for arbitrary initial surfaces even though the MPF test fails.}
\vfill\trail{\go{overview}{Overview}\hfill\go{th:E}{Rigidity criterion}\hfill\go{proof:A}{Proof of A}}
\clearpage
\normaltext\anchorpage{toc}{Contents}{Reading the paper}
\phantomsection\label{toc}
\begingroup\makeatletter
\setlength{\@tempdima}{1.95em}\renewcommand{\numberline}[1]{\hbox to 1.95em{#1\hfil}}
\renewcommand{\l@section}[2]{\par\addvspace{.35pt}{\color{Navy}\noindent #1\hfill #2\par}}
\makeatother
\setlength{\parskip}{0pt}\fontsize{11.35}{13.5}\selectfont\CFcontents
\par\trail{\go{overview}{Opening essay}\qquad\go{routes}{Theorems A--J}\qquad\go{detail}{Endpoint arguments}}
\endgroup
\clearpage
\fontsize{12.55}{16.85}\selectfont\anchorpage{essayL}{Overview\enspace / \enspace 1 of 2}{The question and what was known}
\phantomsection\label{overview}
\CFessay\tagline{OVERVIEW \quad 1 / 2}
\heading{What changes at the sixth power?}
Start with a smooth, strictly convex ellipsoid. Move each point inward at a speed equal to the sixth power of the sum of its two principal curvatures. Where that sum is twice as large, the surface moves sixty-four times as fast. It is tempting to picture the sharper ends smoothing out first. This comparison gives an instantaneous velocity. Roundness requires control of the ratio of the two curvatures over time.

\subhead{A sphere gives the scale}
Schulze~\cite{Sz1,Sz2} proved that the whole surface shrinks to one point in finite time. This still allows very different shapes on the way to extinction. To compare shapes, take a sphere that vanishes at the same time \(T\). Its radius \(r\) satisfies \(r'=-(2/r)^6\), so
\[
  (r^7)'=7r^6r'=-7\cdot 2^6=-448,\qquad r(t)^7=448(T-t).
\]
Move the extinction point to the origin and use \(r(t)\) as the unit of length. Roundness means that on this scale the entire surface approaches the unit sphere, with convergence of all derivatives.

\subhead{What a pointwise test can tell us}
For powers from one to five, Schulze and Schnürer~\cite[Appendix]{Sz2} controlled a curvature expression at the point where it is largest. The expression vanishes when the two curvatures agree. Dividing by the appropriate power of their sum leaves a function of their ratio alone. For powers above one, its positive degree means that a fixed upper bound becomes increasingly restrictive as the surface shrinks.

In Chapter~15 of my dissertation~\cite[p.~81]{Diss} I asked how far roundness could persist beyond the reach of this method. The sixth power separates the two issues. Theorem~\ref{th:J} excludes the entire class of maximum-principle functions defined in §\ref{mpf:class}, even after dropping an earlier boundary condition. Theorem~\ref{th:C} still gives roundness for every smooth closed connected strictly convex initial surface. Paper~2~\cite[Corollary~10.3 and Appendix~E]{CF2} gives an MPF on a restricted range of curvature ratios at six. Using such a test would require control of the ratios along the flow. Here we instead ask which shapes can persist all the way to extinction.
\vfill\trail{\go{th:C}{The sixth power}\qquad\go{mpf:class}{The precise test}}
\clearpage
\anchorpage{essayR}{Overview\enspace / \enspace 2 of 2}{What changes and why it works}
\CFessay\tagline{OVERVIEW \quad 2 / 2}
\heading{Using the whole past of a limit}
Return to the shrinking ellipsoid. Take snapshots ever closer to extinction, each at the scale of its comparison sphere. Now include the evolution on either side of each snapshot. In logarithmic radius time these windows can grow without bound. Curvature and support estimates allow us to pass to a smooth limit defined for all time. It suffices to show that every such limit is the stationary unit sphere.

\subhead{Where the integral gains information}
At power six we measure the mismatch between the curvatures by a nonnegative density and integrate it over the surface. The weight gives greater influence to regions of high curvature. Integration by parts moves derivatives between terms. Bounds from plane sections control the remaining terms, and the resulting entropy \(E\) satisfies
\[
             0\le E(\tau)\le e^{-5(\tau-\tau_0)/24}E(\tau_0)
             \qquad(\tau_0<\tau).
\]
Fix \(\tau\) and put \(\tau_0=\tau-L\). The uniform bound \(E\le C\) throughout the past gives \(E(\tau)\le C e^{-5L/24}\) for every \(L>0\). Letting \(L\to\infty\) forces \(E(\tau)=0\) at the chosen time. The curvatures therefore agree everywhere. The scale and center fix the sphere.

\subhead{From six to all powers above one}
Varying the weights and curvature bounds extends the entropy proof through \(6.3\). For larger powers we use volume minus half the area and add a correction that depends on the size of the surface. Both extrema of this functional on the family of limits must have the same value as on the unit sphere. Every slice is then extremal, so the equality case identifies the whole flow.

The difficult interval in this comparison is \([6.3,8.75]\). Imagine a long body with an inscribed ball near one end. Its center may be too far from the other end to control the support. Appendix~\ref{inter} chooses the ball center in the plane halfway between the endpoints of a diameter. This choice costs one component of the balance of contact forces. An even weight on the sections cancels precisely that component. A separate variance estimate treats shapes close to the sphere. At six the ellipsoid also shows how fast the first deformation disappears, as §\ref{sec20} explains.
\vfill\trail{\go{routes}{Proof routes A--J}\qquad\go{proof:B}{Entropy}\qquad\go{proof:I}{Mean width}\qquad\go{p:rate}{Rate}}
\clearpage
\clearpage\CFnormal\setlength{\parskip}{4.2pt plus .6pt minus .4pt}

\anchorpage{paths}{Reading guide\enspace / \enspace A--J}{The ten theorems and their proofs}
\phantomsection\label{routes}
\heading{The ten theorems and their proofs}
\noindent \textbf{Read the sixth power on its own.} Start with B and C. Follow §1.10 and §§2--15 to prove B. Then specialize §§16--17 to \(\sigma=6\) for compactness (D). Apply B to each limit supplied by D to conclude C. The MPF obstruction in §26 is independent. For all powers above one combine H and I with Appendices G--K.
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Statement}&\textbf{Conclusion}&\textbf{Proof route}\\\midrule
\go{th:A}{A}&All powers above one, including \go{inter}{App.~K}&\go{proof:A}{§25.5}\\
\go{th:B}{B}&Sixth-power rigidity&\go{proof:B}{§1.10, §§2--15}\\
\go{th:C}{C}&Roundness at six&\go{proof:C}{§17}\\
\go{th:D}{D}&Uniform late-time bounds&\go{proof:D}{§§16--17}\\
\go{th:E}{E}&Openness and equivalences&\go{proof:E}{§18}\\
\go{th:F}{F}&Rotations and finite symmetry&\go{proof:F}{§19}\\
\go{th:G}{G}&A dichotomy at the limit exponent&\go{proof:G}{§§21--22}\\
\go{th:H}{H}&Entropy through \(301/50\)&\go{proof:H}{§23}\\
\go{th:I}{I}&Mean width from \(20\)&\go{proof:I}{§§24--25}\\
\go{th:J}{J}&No MPF from \(11/2\)&\go{proof:J}{§§26.2--26.4}\\\bottomrule
\end{tabular*}
\end{center}
\subhead{How the geometric arguments fit together}
\begin{center}
\CFfigurealt{At six, rigidity B and compactness D give C. The two lower paths combine entropy, volume and the estimates in Appendices G through K to yield A.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,
box/.style={draw=Navy,fill=Result,align=center,inner sep=5pt,text width=3.55cm,minimum height=10mm},
arr/.style={-{Stealth[length=2.2mm]},draw=Navy,line width=.9pt}]
\node[box] (b) at (0,3.8) {\textbf{B}\enspace Rigidity at six};
\node[box] (d) at (0,1.9) {\textbf{D}\enspace Compactness};
\node[box,fill=Note] (c) at (5,3.8) {\textbf{C}\enspace Roundness at six};
\node[box] (e) at (5,1.9) {\textbf{E}\enspace Rigidity criterion\\and openness};
\node[box] (h) at (2.5,0) {\textbf{H and App.~I}\enspace Entropy\\plus \(\sigma\le5\) from \cite{Sz2}};
\node[box] (i) at (7.5,0) {\textbf{I and Apps.~G--H, J--K}\\Width and area};
\node[box,fill=Note] (a) at (10.1,1.9) {\textbf{A}\enspace Roundness\\for all \(\sigma>1\)};
\draw[arr] (b)--(c);
\draw[arr] (d.north)--(0,2.85)-|(c.south);
\draw[arr] (d)--(e);
\draw[arr] (e.south)--(5,.97)-|(h.north);
\draw[arr] (5,.97)-|(i.north);
\draw[arr] (e)--node[above]{criterion}(a);
\draw[arr] (i.east)-|(a.south);
\draw[arr] (h.south)--(2.5,-1) -| ([xshift=9mm]a.south);
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{From limits to the original surface.} The upper path fixes the exponent at six. The lower paths use rigidity of limiting flows. Theorem E gives openness independently of the full cover. Appendices G, H, J and K also prove convergence directly using Theorem D.}\label{fig:paths}
\end{center}
\trail{\go{p:rate}{First correction}\quad\go{secondterm}{Second correction}\quad\go{width}{Mean width}}
\vfill
{\sml\textbf{MSC 2020}\enspace 53E10, 35K55.\quad\textbf{Keywords}\enspace Mean curvature flow, convex surfaces, round points, curvature entropy, ancient solutions.\par}
\flag{1.1}{The normalization and the answer}
\normaltext
\section{Roundness at the extinction scale}\label{sec1}
\subsection{The geometric statement}\label{question}
\begin{definitionbox}{Standing assumptions and roundness}
Throughout, surfaces are smooth, closed, connected and strictly convex in \(\R^3\) unless stated otherwise. This includes the time slices of ancient and eternal solutions. Write \(\nu\) for the outer unit normal and \(\widehat H\) for the sum of the principal curvatures of the unnormalized surface \(\widehat M_t\). The flow is
\begin{equation}\label{eqflow}
             \partial_t\widehat X=-\widehat H^\sigma\nu,\qquad\sigma>1.
\end{equation}
By Schulze~\cite{Sz1}, as stated in \cite[Theorem~1.1]{Sz2}, the surfaces shrink to a point \(z\) at a finite time \(T\). We call the extinction point \emph{round} if the rescaled images in \eqref{eqround} converge smoothly, up to reparametrization.
\end{definitionbox}
A sphere of radius \(r\) has \(\widehat H=2/r\). The identity
\(\frac{\mathrm d}{\mathrm dt}r^{\sigma+1}=-(\sigma+1)2^\sigma\) fixes its radius at each time once \(r(T)=0\) is prescribed. We use this radius as our unit of length,
\[
 \normscale_\sigma(t)=\big[(\sigma+1)2^\sigma(T-t)\big]^{1/(\sigma+1)}.
\]

\begin{CFmain}{\hyperref[cf:proof:1]{Round-point convergence for every power above one}}\label{th:A}\label{cf:item:1}
\CFhyp{Let a smooth closed connected strictly convex surface in $\R^3$ contract with inward speed $\widehat H^\sigma$, where $\widehat H$ sums its principal curvatures. Write $\widehat M_t$ for the surface at time $t$, $z,T$ for extinction point and time and $\normscale_\sigma(t)=[(\sigma+1)2^\sigma(T-t)]^{1/(\sigma+1)}$ for the shrinking sphere radius. $\Sph$ is the unit sphere. Let \(\good\) consist of all exponents \(\sigma>1\) for which every initial surface of this class satisfies, up to reparametrization,
\begin{equation}\label{eqround}
           \frac{\widehat M_t-z}{\normscale_\sigma(t)}
                 \longrightarrow \Sph\quad\text{in }C^\infty\quad(t\uparrow T).
\end{equation}}
\CFcon For every real \(\sigma>1\), convergence \eqref{eqround} holds without any additional initial pinching bound. In particular,
\[
             \boxed{\good=(1,\infty).}
\]
\end{CFmain}
\proofpath{\go{proof:A}{Proof}\quad\go{en}{To 6.3}\quad\go{inter}{6.3 to 8.75}\quad\go{nw}{From 8.75}\quad\go{nw:map}{Map}}
\scopebox{Scope of the proof}{Theorem~\ref{th:E} establishes openness independently. The interval in Appendix~\ref{inter} is covered by explicit estimates. The classical case \(\sigma=1\) is due to Huisken~\cite{Hu}.}

\flag{1.2}{The sixth power and the first mode}
\subsection{Why the sixth power?}\label{whysix}
For \(1<\sigma\le5\), Schulze and Schnürer~\cite[Theorem~A.1]{Sz2} control the spatial maximum of a function of the two principal curvatures. At six Theorem~\ref{th:J} rules out the entire MPF class in §\ref{mpf:class}. Theorem~\ref{th:C} nevertheless gives roundness.
In logarithmic radius time \(\tau=-\log\normscale_\sigma(t)\), the normalized support function evolves by \(s_\tau=s-h^\sigma\), where \(h=H/2\) uses the rescaled curvatures. On eternal limits we use a weighted entropy for \(5\le\sigma\le6.3\) and a correction using area and width for \(\sigma\ge6.3\).

\subsection{The first change of shape}\label{firstmode}
Assume \eqref{eqround}. A symmetric trace-free matrix \(\Phi\) determines the first correction to the unit sphere. With \(\lambda_\sigma=2\sigma-1\) and \(q_\Phi(n)=\langle\Phi n,n\rangle\), Proposition~\ref{p:rate} gives
\[
 s(n,\tau)=1+e^{-\lambda_\sigma\tau}q_\Phi(n)+O(e^{-2\lambda_\sigma\tau})
\]
in every \(C^m\) norm. The extinction time and point fix the modes of degrees zero and one. The first decaying mode has degree two.
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{Meridians of the support model approach the dashed unit circle as the amplitude decreases from 0.32 to zero.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]\filldraw[draw=Navy,fill=Result,thick] plot coordinates {(1.15920,0.00000) (1.15729,0.09748) (1.15156,0.19457) (1.14208,0.29089) (1.12892,0.38605) (1.11220,0.47969) (1.09207,0.57145) (1.06870,0.66101) (1.04231,0.74805) (1.01310,0.83229) (0.98134,0.91346) (0.94728,0.99134) (0.91121,1.06573) (0.87341,1.13646) (0.83419,1.20340) (0.79384,1.26645) (0.75267,1.32554) (0.71096,1.38065) (0.66901,1.43178) (0.62710,1.47896) (0.58548,1.52226) (0.54441,1.56177) (0.50409,1.59760) (0.46474,1.62991) (0.42653,1.65885) (0.38960,1.68460) (0.35407,1.70736) (0.32002,1.72732) (0.28752,1.74470) (0.25660,1.75971) (0.22724,1.77256) (0.19942,1.78346) (0.17307,1.79260) (0.14810,1.80018) (0.12440,1.80637) (0.10184,1.81133) (0.08025,1.81518) (0.05947,1.81806) (0.03930,1.82005) (0.01954,1.82122) (0.00000,1.82160) (-0.01954,1.82122) (-0.03930,1.82005) (-0.05947,1.81806) (-0.08025,1.81518) (-0.10184,1.81133) (-0.12440,1.80637) (-0.14810,1.80018) (-0.17307,1.79260) (-0.19942,1.78346) (-0.22724,1.77256) (-0.25660,1.75971) (-0.28752,1.74470) (-0.32002,1.72732) (-0.35407,1.70736) (-0.38960,1.68460) (-0.42653,1.65885) (-0.46474,1.62991) (-0.50409,1.59760) (-0.54441,1.56177) (-0.58548,1.52226) (-0.62710,1.47896) (-0.66901,1.43178) (-0.71096,1.38065) (-0.75267,1.32554) (-0.79384,1.26645) (-0.83419,1.20340) (-0.87341,1.13646) (-0.91121,1.06573) (-0.94728,0.99134) (-0.98134,0.91346) (-1.01310,0.83229) (-1.04231,0.74805) (-1.06870,0.66101) (-1.09207,0.57145) (-1.11220,0.47969) (-1.12892,0.38605) (-1.14208,0.29089) (-1.15156,0.19457) (-1.15729,0.09748) (-1.15920,0.00000) (-1.15729,-0.09748) (-1.15156,-0.19457) (-1.14208,-0.29089) (-1.12892,-0.38605) (-1.11220,-0.47969) (-1.09207,-0.57145) (-1.06870,-0.66101) (-1.04231,-0.74805) (-1.01310,-0.83229) (-0.98134,-0.91346) (-0.94728,-0.99134) (-0.91121,-1.06573) (-0.87341,-1.13646) (-0.83419,-1.20340) (-0.79384,-1.26645) (-0.75267,-1.32554) (-0.71096,-1.38065) (-0.66901,-1.43178) (-0.62710,-1.47896) (-0.58548,-1.52226) (-0.54441,-1.56177) (-0.50409,-1.59760) (-0.46474,-1.62991) (-0.42653,-1.65885) (-0.38960,-1.68460) (-0.35407,-1.70736) (-0.32002,-1.72732) (-0.28752,-1.74470) (-0.25660,-1.75971) (-0.22724,-1.77256) (-0.19942,-1.78346) (-0.17307,-1.79260) (-0.14810,-1.80018) (-0.12440,-1.80637) (-0.10184,-1.81133) (-0.08025,-1.81518) (-0.05947,-1.81806) (-0.03930,-1.82005) (-0.01954,-1.82122) (-0.00000,-1.82160) (0.01954,-1.82122) (0.03930,-1.82005) (0.05947,-1.81806) (0.08025,-1.81518) (0.10184,-1.81133) (0.12440,-1.80637) (0.14810,-1.80018) (0.17307,-1.79260) (0.19942,-1.78346) (0.22724,-1.77256) (0.25660,-1.75971) (0.28752,-1.74470) (0.32002,-1.72732) (0.35407,-1.70736) (0.38960,-1.68460) (0.42653,-1.65885) (0.46474,-1.62991) (0.50409,-1.59760) (0.54441,-1.56177) (0.58548,-1.52226) (0.62710,-1.47896) (0.66901,-1.43178) (0.71096,-1.38065) (0.75267,-1.32554) (0.79384,-1.26645) (0.83419,-1.20340) (0.87341,-1.13646) (0.91121,-1.06573) (0.94728,-0.99134) (0.98134,-0.91346) (1.01310,-0.83229) (1.04231,-0.74805) (1.06870,-0.66101) (1.09207,-0.57145) (1.11220,-0.47969) (1.12892,-0.38605) (1.14208,-0.29089) (1.15156,-0.19457) (1.15729,-0.09748) (1.15920,-0.00000)}--cycle;\draw[Blue,densely dashed,line width=.8pt] (0,0) circle (1.38);\draw[axis,Stealth-Stealth] (0,1.8216)--(0,-1.8216);\draw[axis] (-1.1592,0)--(1.1592,0);\filldraw[goldpoint] (0.00000,1.82160) circle(2.5pt) ;\node at (0,-2.16){\(\varepsilon=0.32\)};\end{scope}
\begin{scope}[shift={(4.45,0)}]\filldraw[draw=Navy,fill=Result,thick] plot coordinates {(1.28340,0.00000) (1.28196,0.07312) (1.27767,0.14603) (1.27053,0.21850) (1.26059,0.29033) (1.24792,0.36130) (1.23258,0.43122) (1.21466,0.49990) (1.19427,0.56715) (1.17150,0.63280) (1.14650,0.69670) (1.11938,0.75870) (1.09030,0.81867) (1.05939,0.87649) (1.02682,0.93208) (0.99273,0.98533) (0.95729,1.03619) (0.92065,1.08461) (0.88296,1.13054) (0.84437,1.17396) (0.80504,1.21488) (0.76510,1.25329) (0.72468,1.28922) (0.68390,1.32269) (0.64287,1.35375) (0.60171,1.38244) (0.56049,1.40883) (0.51930,1.43298) (0.47820,1.45495) (0.43725,1.47482) (0.39648,1.49266) (0.35592,1.50853) (0.31559,1.52252) (0.27550,1.53469) (0.23564,1.54509) (0.19599,1.55379) (0.15654,1.56084) (0.11726,1.56627) (0.07810,1.57013) (0.03903,1.57243) (0.00000,1.57320) (-0.03903,1.57243) (-0.07810,1.57013) (-0.11726,1.56627) (-0.15654,1.56084) (-0.19599,1.55379) (-0.23564,1.54509) (-0.27550,1.53469) (-0.31559,1.52252) (-0.35592,1.50853) (-0.39648,1.49266) (-0.43725,1.47482) (-0.47820,1.45495) (-0.51930,1.43298) (-0.56049,1.40883) (-0.60171,1.38244) (-0.64287,1.35375) (-0.68390,1.32269) (-0.72468,1.28922) (-0.76510,1.25329) (-0.80504,1.21488) (-0.84437,1.17396) (-0.88296,1.13054) (-0.92065,1.08461) (-0.95729,1.03619) (-0.99273,0.98533) (-1.02682,0.93208) (-1.05939,0.87649) (-1.09030,0.81867) (-1.11938,0.75870) (-1.14650,0.69670) (-1.17150,0.63280) (-1.19427,0.56715) (-1.21466,0.49990) (-1.23258,0.43122) (-1.24792,0.36130) (-1.26059,0.29033) (-1.27053,0.21850) (-1.27767,0.14603) (-1.28196,0.07312) (-1.28340,0.00000) (-1.28196,-0.07312) (-1.27767,-0.14603) (-1.27053,-0.21850) (-1.26059,-0.29033) (-1.24792,-0.36130) (-1.23258,-0.43122) (-1.21466,-0.49990) (-1.19427,-0.56715) (-1.17150,-0.63280) (-1.14650,-0.69670) (-1.11938,-0.75870) (-1.09030,-0.81867) (-1.05939,-0.87649) (-1.02682,-0.93208) (-0.99273,-0.98533) (-0.95729,-1.03619) (-0.92065,-1.08461) (-0.88296,-1.13054) (-0.84437,-1.17396) (-0.80504,-1.21488) (-0.76510,-1.25329) (-0.72468,-1.28922) (-0.68390,-1.32269) (-0.64287,-1.35375) (-0.60171,-1.38244) (-0.56049,-1.40883) (-0.51930,-1.43298) (-0.47820,-1.45495) (-0.43725,-1.47482) (-0.39648,-1.49266) (-0.35592,-1.50853) (-0.31559,-1.52252) (-0.27550,-1.53469) (-0.23564,-1.54509) (-0.19599,-1.55379) (-0.15654,-1.56084) (-0.11726,-1.56627) (-0.07810,-1.57013) (-0.03903,-1.57243) (-0.00000,-1.57320) (0.03903,-1.57243) (0.07810,-1.57013) (0.11726,-1.56627) (0.15654,-1.56084) (0.19599,-1.55379) (0.23564,-1.54509) (0.27550,-1.53469) (0.31559,-1.52252) (0.35592,-1.50853) (0.39648,-1.49266) (0.43725,-1.47482) (0.47820,-1.45495) (0.51930,-1.43298) (0.56049,-1.40883) (0.60171,-1.38244) (0.64287,-1.35375) (0.68390,-1.32269) (0.72468,-1.28922) (0.76510,-1.25329) (0.80504,-1.21488) (0.84437,-1.17396) (0.88296,-1.13054) (0.92065,-1.08461) (0.95729,-1.03619) (0.99273,-0.98533) (1.02682,-0.93208) (1.05939,-0.87649) (1.09030,-0.81867) (1.11938,-0.75870) (1.14650,-0.69670) (1.17150,-0.63280) (1.19427,-0.56715) (1.21466,-0.49990) (1.23258,-0.43122) (1.24792,-0.36130) (1.26059,-0.29033) (1.27053,-0.21850) (1.27767,-0.14603) (1.28196,-0.07312) (1.28340,-0.00000)}--cycle;\draw[Blue,densely dashed,line width=.8pt] (0,0) circle (1.38);\draw[axis,Stealth-Stealth] (0,1.5732)--(0,-1.5732);\draw[axis] (-1.2834,0)--(1.2834,0);\filldraw[goldpoint] (0.00000,1.57320) circle(2.5pt) ;\node at (0,-2.16){\(\varepsilon=0.14\)};\end{scope}
\begin{scope}[shift={(8.9,0)}]\filldraw[draw=Navy,fill=Result,thick] plot coordinates {(1.38000,0.00000) (1.37894,0.05418) (1.37575,0.10827) (1.37043,0.16220) (1.36301,0.21588) (1.35348,0.26922) (1.34187,0.32215) (1.32819,0.37459) (1.31246,0.42644) (1.29470,0.47764) (1.27495,0.52810) (1.25324,0.57775) (1.22959,0.62651) (1.20404,0.67430) (1.17664,0.72105) (1.14743,0.76669) (1.11644,0.81114) (1.08374,0.85435) (1.04936,0.89624) (1.01337,0.93675) (0.97581,0.97581) (0.93675,1.01337) (0.89624,1.04936) (0.85435,1.08374) (0.81114,1.11644) (0.76669,1.14743) (0.72105,1.17664) (0.67430,1.20404) (0.62651,1.22959) (0.57775,1.25324) (0.52810,1.27495) (0.47764,1.29470) (0.42644,1.31246) (0.37459,1.32819) (0.32215,1.34187) (0.26922,1.35348) (0.21588,1.36301) (0.16220,1.37043) (0.10827,1.37575) (0.05418,1.37894) (0.00000,1.38000) (-0.05418,1.37894) (-0.10827,1.37575) (-0.16220,1.37043) (-0.21588,1.36301) (-0.26922,1.35348) (-0.32215,1.34187) (-0.37459,1.32819) (-0.42644,1.31246) (-0.47764,1.29470) (-0.52810,1.27495) (-0.57775,1.25324) (-0.62651,1.22959) (-0.67430,1.20404) (-0.72105,1.17664) (-0.76669,1.14743) (-0.81114,1.11644) (-0.85435,1.08374) (-0.89624,1.04936) (-0.93675,1.01337) (-0.97581,0.97581) (-1.01337,0.93675) (-1.04936,0.89624) (-1.08374,0.85435) (-1.11644,0.81114) (-1.14743,0.76669) (-1.17664,0.72105) (-1.20404,0.67430) (-1.22959,0.62651) (-1.25324,0.57775) (-1.27495,0.52810) (-1.29470,0.47764) (-1.31246,0.42644) (-1.32819,0.37459) (-1.34187,0.32215) (-1.35348,0.26922) (-1.36301,0.21588) (-1.37043,0.16220) (-1.37575,0.10827) (-1.37894,0.05418) (-1.38000,0.00000) (-1.37894,-0.05418) (-1.37575,-0.10827) (-1.37043,-0.16220) (-1.36301,-0.21588) (-1.35348,-0.26922) (-1.34187,-0.32215) (-1.32819,-0.37459) (-1.31246,-0.42644) (-1.29470,-0.47764) (-1.27495,-0.52810) (-1.25324,-0.57775) (-1.22959,-0.62651) (-1.20404,-0.67430) (-1.17664,-0.72105) (-1.14743,-0.76669) (-1.11644,-0.81114) (-1.08374,-0.85435) (-1.04936,-0.89624) (-1.01337,-0.93675) (-0.97581,-0.97581) (-0.93675,-1.01337) (-0.89624,-1.04936) (-0.85435,-1.08374) (-0.81114,-1.11644) (-0.76669,-1.14743) (-0.72105,-1.17664) (-0.67430,-1.20404) (-0.62651,-1.22959) (-0.57775,-1.25324) (-0.52810,-1.27495) (-0.47764,-1.29470) (-0.42644,-1.31246) (-0.37459,-1.32819) (-0.32215,-1.34187) (-0.26922,-1.35348) (-0.21588,-1.36301) (-0.16220,-1.37043) (-0.10827,-1.37575) (-0.05418,-1.37894) (-0.00000,-1.38000) (0.05418,-1.37894) (0.10827,-1.37575) (0.16220,-1.37043) (0.21588,-1.36301) (0.26922,-1.35348) (0.32215,-1.34187) (0.37459,-1.32819) (0.42644,-1.31246) (0.47764,-1.29470) (0.52810,-1.27495) (0.57775,-1.25324) (0.62651,-1.22959) (0.67430,-1.20404) (0.72105,-1.17664) (0.76669,-1.14743) (0.81114,-1.11644) (0.85435,-1.08374) (0.89624,-1.04936) (0.93675,-1.01337) (0.97581,-0.97581) (1.01337,-0.93675) (1.04936,-0.89624) (1.08374,-0.85435) (1.11644,-0.81114) (1.14743,-0.76669) (1.17664,-0.72105) (1.20404,-0.67430) (1.22959,-0.62651) (1.25324,-0.57775) (1.27495,-0.52810) (1.29470,-0.47764) (1.31246,-0.42644) (1.32819,-0.37459) (1.34187,-0.32215) (1.35348,-0.26922) (1.36301,-0.21588) (1.37043,-0.16220) (1.37575,-0.10827) (1.37894,-0.05418) (1.38000,-0.00000)}--cycle;\draw[Blue,densely dashed,line width=.8pt] (0,0) circle (1.38);\draw[axis,Stealth-Stealth] (0,1.38)--(0,-1.38);\draw[axis] (-1.38,0)--(1.38,0);\filldraw[goldpoint] (0.00000,1.38000) circle(2.5pt) ;\node at (0,-2.16){\(\varepsilon=0\)};\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The leading deformation.} Meridian sections for \(s=1+\varepsilon(3n_3^2-1)/2\), computed from \(X=sn+\bar\nabla s\). The gold dot has height \(1+\varepsilon\). The dashed unit circle gives the scale. These curves model the degree-two term at three amplitudes.}\label{fig:mode}
\end{center}
\endgroup
Write \([s]=(4\pi)^{-1}\int_{\Sph}s\dd\omega\) for half the mean width. Section~\ref{second} proves
\[
 \lim_{\tau\to\infty}e^{2\lambda_\sigma\tau}([s]-1)
     =\frac{4\sigma(\sigma+4)}{15(5\sigma-1)}\tr(\Phi^2).
\]
Thus even the order of the remainder is sharp when \(\Phi\ne0\).
\vfill\trail{\go{p:rate}{First term}\qquad\go{secondterm}{Second term}}

\flag{1.4}{A fixed surface and varying powers}
\subsection{Two tests at a limit exponent}
Fix one initial surface and take \(\sigma_j\in\good\) with \(\sigma_j\to\sigma_*>1\). Use elapsed normalized time \(\eta\), starting at zero for each exponent. Write \(s_j\) for the corresponding normalized support function. By Theorem~\ref{th:G} and Corollary~\ref{width}, roundness at \(\sigma_*\) for this surface is equivalent to either condition
\[
\begin{aligned}
 \liminf_{L\to\infty}\frac1L\sup_j\int_0^L
        \|\partial_\eta s_j\|_{L^2(\Sph)}^2\dd\eta&=0,\\
 \liminf_{\eta\to\infty}\sup_j\big([s_j(\cdot,\eta)]-1\big)&=0 .
\end{aligned}
\]
The supremum comes first. Theorem~\ref{th:A} yields a uniform bound on the integrals in the first condition for every \(\sigma_*>1\), as shown in §\ref{proof:A}.

\subsection{Conventions for reading the proofs}\label{conventions}
\begin{definitionbox}{Curvature, time and the normal}
Write \(0<a=\lambda_1\le b=\lambda_2\), \(H=a+b\), \(h=H/2\) and \(K=ab\). A subscript on \(K_\tau\) denotes the convex body enclosed by the normalized surface at time \(\tau\).
On the surface, \(g\) is the induced metric and \(A=\mathrm d\nu\) is the Weingarten map, positive on a round sphere. Its covariant form is \(h_{ij}=g_{ik}A^k{}_j\). Indices \(i,j,k\) range over \(1,2\), with summation of contracted indices. A semicolon denotes covariant differentiation. Bars on \(g,\nabla,\Delta\) refer to the round unit sphere.
\end{definitionbox}
The letter \(n\in\Sph\) labels a prescribed normal in Gauss coordinates. The map \(\nu\) takes a point on the moving surface to that normal. We write hats for the original spatial scale. The auxiliary time \(\widetilde t=2^\sigma(t-T)\) changes the speed from \(\widehat H^\sigma\) to \(\widehat h^\sigma\). The rescaled flow uses \(\tau=-\log\normscale_\sigma(t)\). In exponent comparisons, \(\eta=\tau-\tau_i\) is measured from the initial slice.
\vfill\trail{\go{teil1}{Change of variables}\qquad\go{index}{Notation by section}}

\flag{1.6}{Eternal solutions at six}
\subsection{The sixth power}\label{six}
The standing assumptions of §1.1 remain in force. Let \(X\) denote the normalized immersion, \(K_\tau\) its enclosed body and \(s\) the support function. At the sixth power we use
\[
   \partial_\tau X=X-F\nu,\qquad F=h^6,\qquad
   s(n,\tau)=\max_{x\in K_\tau}\langle x,n\rangle . \tag{1.3}\label{eq:1}
\]
Tangential reparametrizations are allowed.

\begin{CFmain}{\hyperref[proof:B]{Rigidity on the entire time axis}}\label{rigidity}\label{th:B}\label{cf:item:2}
\CFhyp{Use closed connected strictly convex surfaces $\partial K_\tau$ in $\R^3$ with outer normal $\nu$, principal curvatures $a\le b$, $h=(a+b)/2$ and support $s$. The normalized equation is $X_\tau=X-h^6\nu$. Let $X$ be a smooth solution of \eqref{eq:1} defined for all $\tau\in\R$ with $a\ge c_*>0$ along the entire orbit. Suppose the flow is centered at its extinction point, i.e., $e^{-\tau}K_\tau$ converges to $\{0\}$ in Hausdorff distance as $\tau\to+\infty$.}
\CFcon The following identity holds.
\[
    \partial K_\tau=\Sph \qquad\text{for all }\tau\in\R.
\]
In particular, $s\equiv1$ and $M:=\sup_{\tau\in\R}\max_{\partial K_\tau}h=1$.
\end{CFmain}
\proofpath{\go{proof:B}{Proof of B}\quad\go{sec15}{Entropy inequality}}

\begin{CFremark}{Arbitrary choice of origin}\label{cf:origin}
\CFhyp{Let the smooth closed connected strictly convex surfaces $\partial K_\tau$ in $\R^3$ solve $X_\tau=X-h^6\nu$ for all $\tau\in\R$ without a centering assumption. Here $\nu$ is the outer normal, $h=(a+b)/2$ for the principal curvatures $b\ge a\ge c_*>0$, and $s$ is the support function.}
\CFcon For some $z\in\R^3$, $e^{-\tau}K_\tau$ tends to $\{z\}$ as $\tau\to+\infty$, and for every unit vector $n$,
\[
   \partial K_\tau=e^\tau z+\Sph,\qquad s(n,\tau)=1+e^\tau\langle z,n\rangle .
\]
\end{CFremark}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:origin}
To identify the role of centering in \CFuse{th:B}{Theorem B}, remove the motion of the extinction point.
The time change in \CFuse{teil1}{the normalization} puts the translated solution in the setting of Theorem~\ref{th:B}.
Point extinction for the unnormalized flow gives $z$. Translation preserves $h$ and $\nu$, and $(X-e^\tau z)_\tau=(X-e^\tau z)-h^6\nu$. The translated bodies are centered and the curvature bound persists. Apply Theorem B and add back the translation. \hfill$\square$

\scopebox{Why centering appears in B}{Every translated unit sphere \(K_\tau=e^\tau z+\mathbb B^3\) has principal curvatures one. Its unnormalized limit is \(z\). Without the centering hypothesis, the curvatures could satisfy the bound while the normalized center moves.}
\flag{1.6}{The consequences of rigidity}
\begin{CFcorollary}{\hyperref[cf:proof:3]{Rigidity from diameter and pinching}}\label{cor:diam-pin}\label{cf:item:3}
\CFhyp{Use the normalized equation $X_\tau=X-h^6\nu$ on smooth closed connected strictly convex surfaces in $\R^3$. Here $a\le b$ are the principal curvatures, $h=(a+b)/2$ and $K_\tau$ is the enclosed body. Let $X$ be a smooth solution of \eqref{eq:1} defined for all $\tau\in\R$ and centered at its extinction point. Suppose $\diam K_\tau\le L<\infty$ and $a\ge\varepsilon b$ along the entire orbit for some fixed $\varepsilon\in(0,1]$.}
\CFcon $\partial K_\tau=\Sph$ for all $\tau$.
\end{CFcorollary}

\begin{CFcorollary}{\hyperref[cf:proof:4]{Ancient pinched solutions at six}}\label{cor:ancient-pin}\label{cf:item:4}
\CFhyp{Let $\widehat a\le\widehat b$ be the principal curvatures, $\widehat H$ their sum and $\Sph$ the unit sphere. Let $\widehat M_t\subset\R^3$, $-\infty<t<0$, be a smooth solution of the $H^6$-flow by closed, connected, strictly convex surfaces shrinking to a point $z$ as $t\uparrow0$.}
\CFcon If $\widehat a\ge\varepsilon\widehat b$ everywhere and at all times for some fixed $\varepsilon\in(0,1]$, then $\widehat M_t=z+(-448t)^{1/7}\Sph$.
\end{CFcorollary}
\proofpath{\go{proof:pin}{Proofs of both corollaries}}

\needspace{9\baselineskip}
\begin{CFmain}{\hyperref[cf:proof:5]{Roundness at the sixth power}}\label{main}\label{th:C}\label{cf:item:5}
\CFhyp{Start with a smooth closed connected strictly convex surface in $\R^3$. Write $\widehat H$ for the sum of principal curvatures, $\nu$ for the outer unit normal and $\Sph$ for the unit sphere. Let $\widehat X$ be a solution of $\partial_t\widehat X=-\widehat H^{\,6}\nu$ with this initial surface.}
\CFcon The surface contracts in finite time $T$ to a point $z$. Up to reparametrization, the image surfaces $\widehat M_t$ satisfy
\[
 \frac{\widehat M_t-z}{[448(T-t)]^{1/7}}
          \longrightarrow \Sph\quad\text{in }C^\infty,\qquad t\uparrow T .\tag{1.4}\label{eq:2}
\]
No quantitative pinching condition is imposed on the initial surface.
\end{CFmain}
\proofpath{\go{proof:C}{Proof of C}\qquad\go{th:J}{Obstruction}}

\zwi{Asymptotics in Theorem~\ref{main}.}
With $e^{-\tau}=[448(T-t)]^{1/7}$, the support function of the surfaces normalized in \eqref{eq:2} satisfies, in every $C^j$ norm,
\[
 s(n,\tau)=1+e^{-11\tau}\langle\Phi n,n\rangle+O(e^{-22\tau}).
\]
The symmetric trace-free matrix $\Phi$ depends on the initial surface and can be nonzero. Section~\ref{teil18} gives the proof and the estimates in the original scale.
\flag{1.7}{Compactness and openness}\subsection{Results for general powers}\label{firstp}
Let $\sigma>1$. Center at extinction and rescale by $\normscale_\sigma(t)^{-1}$. In time $\tau=-\log\normscale_\sigma(t)$, the normalized equation and its support function equation are
\[
           \partial_\tau X=X-h^\sigma\nu,\qquad s_\tau=s-h^\sigma .
\]
An eternal solution is a normalized flow defined on $\R$. We call it centered when $e^{-\tau}K_\tau$ shrinks to the origin as $\tau\to+\infty$.

\begin{CFmain}{\hyperref[proof:D]{Compactness on late time intervals}}\label{compact}\label{th:D}\label{cf:item:6}
\CFhyp{For inward speed $H^\sigma$ ($H$ the curvature sum) on smooth closed connected strictly convex surfaces in $\R^3$, center at extinction and divide lengths by the radius of the sphere with the same extinction time. Use minus the log of this radius as time. Write $a\le b$ and $s$ for the normalized principal curvatures and support function.}
\CFcon For each compact interval $I\subset(1,\infty)$ there are $0<c_I<C_I<\infty$ such that every normalized forward solution with $\sigma\in I$ satisfies
\[
                 c_I\le a\le b\le C_I,\qquad c_I\le s\le C_I
\]
after a time which may depend on the solution. Time translates on which these bounds hold on expanding strips have smoothly convergent subsequences on compact subintervals, after passing to a limit of the exponents.
\end{CFmain}
\proofpath{\go{proof:D}{Proof of D}\qquad\go{sec17}{Uniformity}}

\begin{CFmain}{\hyperref[proof:E]{Openness and two rigidity criteria}}\label{open}\label{th:E}\label{cf:item:7}
\CFhyp{Let $\good$ consist of $\sigma>1$ giving smooth round convergence for every smooth closed connected strictly convex initial surface in $\R^3$ under inward speed $H^\sigma$, where $H=a+b$ is the curvature sum. Normalize about extinction by the shrinking sphere radius. An eternal orbit exists for all normalized times and is centered if the original extinction point is zero.}
\CFcon The set $\good$ is relatively open in $(1,\infty)$. In particular there exists $\eps>0$ with $(6-\eps,6+\eps)\subset\good$. For any $\sigma>1$ the following are equivalent.
\begin{enumerate}
\item $\sigma\in\good$.
\item Every centered eternal solution with bounded diameter is the stationary unit sphere.
\item Every ancient solution contracting to a point and satisfying $a\ge\delta b$ for some $\delta>0$ throughout its history is a family of shrinking spheres.
\end{enumerate}
\end{CFmain}
\proofpath{\go{proof:E}{Proof of E}\qquad\go{openstep}{Openness}}

\flag{1.7}{Symmetry and a limit exponent}
\begin{CFmain}{\hyperref[proof:F]{Rotational and finite symmetry}}\label{axial}\label{th:F}\label{cf:item:8}
\CFhyp{Start a smooth closed connected strictly convex surface in $\R^3$ with inward speed $H^\sigma$, $H$ the sum of principal curvatures. Roundness means smooth convergence to the unit sphere after centering at extinction and dividing by the shrinking sphere radius.}
\CFcon Every such surface of revolution contracts to a round point for every $\sigma>1$. For each compact interval $I\subset(1,\infty)$ there is an integer $m_0(I)$ such that invariance under one rotation of finite order $m\ge m_0(I)$ suffices for the same conclusion for all $\sigma\in I$.
\end{CFmain}
\proofpath{\go{proof:F}{Proof of F}\qquad\go{p:axgap}{Finite symmetry}}

\begin{CFmain}{\hyperref[proof:G]{A dichotomy at the limit exponent}}\label{dicho}\label{th:G}\label{cf:item:9}
\CFhyp{For the inward power of the curvature sum on smooth closed connected strictly convex surfaces in $\R^3$, write $\good$ for exponents yielding smooth round convergence for every initial surface. Center at extinction, divide by the shrinking sphere radius and use minus its logarithm as time. The $L^2$ norm uses round area on the unit sphere. Fix one initial surface and suppose $\sigma_j\in\good$, $\sigma_j\to \sigma_*>1$. Reset normalized time to $\eta=0$ at the initial surface for each $j$. For the corresponding support functions $s_j=s_{\sigma_j}$ put
\[
 B(L)=\sup_j\int_0^L\|\partial_\eta s_j(\cdot,\eta)\|_{L^2(\Sph)}^2\dd\eta .
\]}
\CFcon If this initial surface becomes round at $\sigma_*$, then $\sup_{L\ge0}B(L)<\infty$. Otherwise $B(L)\ge cL$ for all $L>0$ with some $c>0$.
\end{CFmain}
\proofpath{\go{proof:G}{Proof of G}\qquad\go{finish:G}{The dichotomy}\qquad\go{width}{Mean width}}
\route{The order matters}{The supremum is taken over the entire sequence at each fixed horizon. The dichotomy is proved independently of A. Theorem~\ref{th:A} then selects the bounded alternative at every \(\sigma_*>1\).}
\scopebox{Fixed surface versus all surfaces}{Theorem~\ref{th:G} tests a single initial surface along a sequence. Membership in \(\good\) requires the conclusion for every such surface. This distinction is essential in §\ref{sec22}.}
\flag{1.8}{Earlier results}
\subsection{Relation to previous work}\label{start0}
\zwi{From extinction to roundness.}
Huisken~\cite{Hu} proved that convex hypersurfaces moving by mean curvature become round as they shrink. For \(\sigma>1\), Schulze~\cite{Sz1,Sz2} proved contraction to a point and, under a quantitative pinching condition, smooth convergence after rescaling. On surfaces, Andrews~\cite[Theorem~3]{ASurf} gives an entry criterion. It suffices that \(b/a\le(\sigma+1)/(\sigma-1)\) everywhere on one time slice. Above this threshold even a surface of revolution can exhibit an initial increase of \(\max b/a\).

\zwi{A pointwise estimate and its limits.}
Schulze and Schnürer~\cite[Appendix, Theorem~A.1 and Lemma~A.2]{Sz2} proved roundness for \(1\le\sigma\le5\) without additional pinching by controlling the spatial maximum of
\[
 w_\sigma(a,b)=\frac{(a+b)^{2\sigma}(a-b)^2}{4a^2b^2}.
\]
Their discussion of \(\sigma\simeq5.17\) on p.~275 concerns the polynomial test following (A.3). The degree \(2\sigma-2\) is positive for \(\sigma>1\) and vanishes at \(\sigma=1\). Section~\ref{recheck} checks the maximum-principle conditions for \(1<\sigma\le5\). Roundness beyond the range of such tests was discussed in my dissertation~\cite[Ch.~15, p.~81]{Diss}. For the class with a boundary condition at \(a/b=0\), \cite[Theorem~8.3]{Fr} gives nonexistence for \(\sigma\ge7\) and reports a computer-algebra threshold near \(5.98\). Theorem~\ref{th:J} dispenses with the boundary condition and proves nonexistence for \(\sigma\ge11/2\).

\zwi{Stationary and ancient solutions.}
Gao, Li and Ma~\cite[Theorem~1.4]{GLM} classify closed strictly convex shrinkers for powers of \(e_k\), the \(k\)th elementary symmetric function. With \(k=1\) their result identifies every stationary solution here. To apply it to a time-translation limit one must first establish stationarity.
Risa and Sinestrari~\cite[Theorem~8]{RS1} proved ancient rigidity for a class of higher-degree speeds under sufficiently small uniform pinching \(|\mathring A|^2/H^2\le\varepsilon_{\rm pin}\). On surfaces this quotient is \((b-a)^2/(2H^2)\). For every \(\sigma\in\good\), Theorem~\ref{th:E} allows any finite uniform bound on \(b/a\). The ancient examples of \cite[Theorem~2]{RS2} explain why a hypothesis on the past matters.

\flag{1.8--1.9}{Three routes to roundness}
\zwi{Symmetry and rates.}
For surfaces of revolution, Risa and Sinestrari~\cite[Theorem~1]{RS2} assume \(0\le\kappa_{\rm mer}\le\kappa_{\rm rot}\) and \(\kappa_{\rm rot}>0\). Theorem~\ref{th:F} removes the ordering for strictly convex surfaces. Here \(e_k\) denotes the elementary symmetric polynomial of order \(k\) in the principal curvatures. For axial symmetry in dimensions \(n\ge3\) and restricted powers of \(e_k\), see \cite{LW2}. Schulze~\cite[Theorem~3.5]{Sz2} obtained exponential convergence under his hypotheses. At \(\sigma=1\), Šešum~\cite{Se} proved the optimal exponent \(2/n\) in time \(-\tfrac12\log(T-t)\), and Strehlke~\cite{St} analyzed the higher harmonic modes. For \(n=2\) this exponent agrees with the limiting value of \(2\sigma-1\) in §\ref{sec20}.

\zwi{Related speeds.}
Schnürer~\cite{Sn1} treated \(|A|^2\) without additional pinching. For pinched higher-degree flows see \cite{AM,AS}. The volume-preserving equation of Andrews and Wei~\cite{AW} adds a spatially constant term to the normal speed, whereas extinction rescaling adds the support function. Luo, Wei, Zhang and Zhou~\cite[Theorem~1.1]{LWZZ} use entropy and projections for \(e_k\) with \(2\le k<n\). Our speed is a power of \(e_1\) in dimension two.

\subsection{Guide to the proof}\label{proofroute}
The degree-one speeds \(H\) and \(\sqrt K\) also give roundness~\cite{Hu,Ch,ASurf} outside the range of the tests in \cite[Lemma~5.5]{Fr}. At six our integral approach allows us to redistribute gradient terms by integration by parts.
Write \(L=\sup_\tau\diam K_\tau\) and \(M=\sup_\tau\max h\) for the eternal solution in B. Its lower curvature bound first controls the upper curvature. A barrier relating \(a\) to \(h^6\) then controls the speed and planar projections.
In §§\ref{sec4}--\ref{sec8} the assumption \(L\ge400\) leads to a contradiction. Thus \(M^6\le7L<2800\) and \(h<3.76\). Section~\ref{sec9} yields \(h^7G<427/432\). This controls the reaction. For the gradient terms, \eqref{eq:33} with \(\delta=10^{-4}\) suffices. Together they give \(E'\le-5E/24\), and boundedness throughout the past forces \(E=0\).

Sections~\ref{sec16}--\ref{sec17} put all limiting flows at six within the scope of B, proving C. We use Andrews' criterion for openness and count zeros on a meridian for rotations. Section~\ref{sec23} varies the barrier and entropy together. For large powers §\ref{sec24} controls the diameter relative to the inradius. Section~\ref{sec25} combines a mean width correction with a weighted variance estimate. Appendices~\ref{en}, \ref{nw} and \ref{inter} complete the cover and §\ref{nw:map} shows how the estimates fit together.
\route{Reading the computations}{Terminating decimals in exact estimates denote rational numbers. The symbol \(\simeq\) indicates an illustration. See \go{certcode}{finite checks} and \go{teilB}{variation in Gauss coordinates}.}
\flag{1.10}{B · Step 1 / The two time variables}
\subsection{Two time variables and the support function}\label{teil1}\label{proof:B}
\phantomsection\label{cf:guide:th:B}
\CFresume{th:B}{Theorem B\enspace ·\enspace Proof strategy}
A positive lower curvature bound alone does not give a spherical slice by comparison. We use it twice, to control the geometry and to bound an entropy on the entire past.
\CFplan{Read Steps 1 and 2 for the reaction bound or start with Step 3 for the variation. They meet in Step 4.}{%
1 & lower curvature & \CFuse{teil3}{An upper speed barrier} for the smaller curvature.\\
2 & 1 and projections & \CFuse{teil4}{Diameter control} and the \CFuse{teil9}{reaction margin}.\\
3 & normalized flow & \CFuse{teil10}{First variation} and \CFuse{teil13}{weights} with controlled gradients.\\
4 & 2 and 3 & \CFuse{teil15}{Entropy decay} $E^\prime\le-5E/24$.\\
5 & 4 and bounded past & $E=0$ forces umbilicity. The radius equation and centering then fix the sphere.\\
}

\resumeat{Proof of Theorem~\ref{th:B}, first step. We convert the lower curvature bound into a two-sided estimate. The formulas for the support function also fix the scale used in Theorem~\ref{th:C}.}
Set $\widetilde t=-e^{-7\tau}/7$ and $\widehat X(\widetilde t)=e^{-\tau}X(\tau)$. Since $\dd \widetilde t/\dd\tau=e^{-7\tau}$ and $\widehat h=e^\tau h$, equation \eqref{eq:1} gives
\[
 \partial_{\widetilde t}\widehat X=e^{6\tau}(\partial_\tau X-X)
      =-\widehat h^{\,6}\nu .
\]
Writing $t$ for the time variable in Theorem~\ref{main}, we have $\widehat H^6=64\widehat h^{\,6}$ and hence
\[
 \widetilde t=64(t-T),\qquad e^{-\tau}=(-7\widetilde t)^{1/7}=[448(T-t)]^{1/7}.
\]
A translation by $z$ before normalization translates $X$ by $e^\tau z$. Indeed, $X+e^\tau z$ also satisfies \eqref{eq:1}, since translations preserve the curvatures and normals.

\zwi{Gauss map coordinates.}
Strict convexity makes the Gauss map a local diffeomorphism. Its image is open and, by compactness, closed, hence all of $\Sph$. The map is therefore a covering. Since the surface is connected and $\Sph$ is simply connected, the map is globally invertible. Its inverse $X(n,\tau)$ gives the point of contact with the supporting plane of outer normal $n$. The derivative of $s=\langle X,n\rangle$ in a direction $v\in T_n\Sph$ is $\langle X,v\rangle$, since $\dd X(v)\perp n$. With respect to the round metric $\bar g$ we obtain
\[
  X=sn+\bar\nabla s,\qquad
  \dd X(v)=s v+\bar\nabla_v\bar\nabla s.
\]
Since $\dd\nu=A$ is the Weingarten map, $\dd X=A^{-1}$ has eigenvalues $1/b,1/a$. Reparametrizing at fixed $n$ adds a tangential vector to the velocity. When we differentiate $s$, this vector drops out of the inner product with $n$. In particular, for the unnormalized flow we have $\partial_{\widetilde t}\widehat s=-\widehat h^{\,6}<0$. The identity
\[
 \widehat K_{\widetilde t}=e^{-\tau}K_\tau=\bigcap_{n\in\Sph}\{x\in\R^3:\langle x,n\rangle\le\widehat s(n,\widetilde t)\}
\]
shows that the bodies are nested. In fact, each later body lies in the interior of every earlier one, since the support functions are strictly ordered on the compact sphere.

\clearpage\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{A supporting line touches an ellipse. The radius vector splits into a normal part and a tangent part. A unit sphere at right shows the direction whose image is tangent.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]

\node[font=\sml\bfseries] at (0,2.87){On the surface};
\filldraw[draw=Navy,fill=Result,thick] (0,0) ellipse(2.7 and 1.65);
\coordinate (P) at (2.16,.99);
\coordinate (D) at (1.347,1.653);
\draw[axis] (.72,2.16333)--(3.45,-.06111);
\draw[curve,-Stealth] (0,0)--(D) node[midway,left]{\(sn\)};
\draw[axis,very thick,-Stealth] (D)--(P) node[midway,above right]{\(\bar\nabla s\)};
\draw[axis,-Stealth] (P)--++(.69,.847) node[right]{\(n\)};
\draw[curve,-Stealth] (P)--++(1.17,-.9533) node[below right,xshift=-4pt]{\(\mathrm dX(v)\)};
\draw[axis] (0,0)--(P) node[midway,below]{\(X\)};
\fill[Navy] (0,0) circle(1.4pt) node[below]{\(O\)};
\filldraw[goldpoint] (P) circle(2.5pt);
\node at (-1.5,-.4){\(K_\tau\)};
\node[font=\sml\bfseries] at (8,2.87){On the normal sphere};
\draw[curve] (8,0) circle(1.65);
\draw[axis,-Stealth] (8,0)--(9.042,1.28) node[midway,left]{\(n\)};
\draw[curve,-Stealth] (9.042,1.28)--++(.96,-.782) node[right]{\(v\)};
\filldraw[goldpoint] (9.042,1.28) circle(2.5pt);
\draw[axis,-Stealth] (5.97,.2)--(4.14,.2) node[midway,above]{\(X\)};
\node at (7.5,-.65){\(\Sph\)};

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Recovering the point of contact.} In a principal section, \(sn\) ends at the orthogonal projection of the origin on the support plane. The tangential component \(\bar\nabla s\) reaches the contact point. The differential sends \(v\) to the tangent vector \(\mathrm dX(v)\).}\label{fig:support}
\end{center}
\endgroup
\CFturn\CFwhere{\thesection\enspace / \enspace Centering at extinction}\mathtext\resumeat{The support decreases before normalization. We identify the limiting point and use it to remove the translation term.}
\zwi{Extinction point.}
First consider an eternal solution of \eqref{eq:1} with the lower curvature bound of Theorem~\ref{rigidity} and an arbitrary origin. Since $\|\dd X\|\le1/c_*$, joining any two normals by a shortest great-circle arc gives $\diam K_\tau\le\pi/c_*$. Thus $\diam\widehat K_{\widetilde t}\le e^{-\tau}\pi/c_*\to0$ as $\widetilde t\uparrow0$. The nested compact bodies have exactly one common point $z$ and converge to $\{z\}$ in Hausdorff distance. Hence $X-e^\tau z$ is centered as asserted in the remark following Theorem~\ref{rigidity}. For Theorem~\ref{main}, Schulze's contraction theorem \cite{Sz1}, as restated in \cite[Theorem~1.1]{Sz2}, gives strict convexity up to the finite extinction time and contraction to a point. In both cases we henceforth take the extinction point as the origin.

\zwi{Integration forward in time.}
Denote the tensor of radii of curvature by $\rr$ and raise indices with $\bar g$. We now have
\[
 \begin{aligned}
 \rr[s]&=\bar\nabla^2s+s\bar g,\qquad H=\tr(\rr[s]^{-1}),\\
 s_\tau&=s-F,\qquad s(n,\tau)=\int_0^\infty e^{-u}F(n,\tau+u)\dd u .
 \end{aligned}                                                         \tag{1.5}\label{eq:3}
\]
For the last equality, we first integrate the equation for $s$ up to $\tau+\Delta\tau$. This gives
\[
 s(n,\tau)=e^{-\Delta\tau}s(n,\tau+\Delta\tau)+\int_0^{\Delta\tau} e^{-u}F(n,\tau+u)\dd u .
\]
The boundary term is $e^\tau\widehat s(n,\widetilde t(\tau+\Delta\tau))$. It vanishes as $\Delta\tau\to\infty$ by contraction to a point. Thus \eqref{eq:3} requires no upper bound on the normalized forward orbit.

\subsubsection{The Harnack inequality at fixed normal}
This Harnack inequality goes back to Andrews \cite{AHar}. We derive the case of \cite[Corollary 3.2]{BL} needed here directly from the equation for $\widehat s$. We hold the normal $n$ fixed when taking time derivatives. For the positive definite tensor of radii of curvature $R=\rr[\widehat s]$, set
\[
 q(R)=\tfrac12\tr R^{-1},\qquad U(R)=q(R)^6=\widehat h^{\,6},\qquad
 {\mathsf C}=-D_R U=3q^5R^{-2}.
\]
For symmetric $B$, write ${\mathsf C}:B=\tr({\mathsf C}B)$. The identity $D(R^{-1})[B]=-R^{-1}BR^{-1}$ gives, in an orthonormal eigenframe of $R$ with radii $r_i$, the formula $Dq[B]=-\tfrac12\sum_i B_{ii}/r_i^2$. In the second derivative we may discard the nonnegative terms with $i\ne j$. Applying Cauchy--Schwarz to $(B_{ii}r_i^{-3/2})_i$ and $(r_i^{-1/2})_i$ gives
\[
 \begin{aligned}
 D^2q[B,B]&=\tr(R^{-1}BR^{-1}BR^{-1})
   =\sum_{i,j}\frac{B_{ij}^2}{r_i^2r_j}
   \ge\frac{(\sum_i B_{ii}/r_i^2)^2}{\sum_i 1/r_i}
   =\frac{2(Dq[B])^2}{q}.
 \end{aligned}
\]
The chain rule now gives
\[
 D^2U[B,B]=30q^4(Dq[B])^2+6q^5D^2q[B,B]
          \ge\frac{7}{6U}(DU[B])^2 .
\]
\par\medskip\CFwhere{1.10\enspace / \enspace A scalar comparison}\resumeat{The second derivative bound for \(U\) supplies the quadratic term for the quotient \(U_{\widetilde t}/U\).}
\zwi{Evolution.}
Since $R_{\widetilde t}=-\rr[U]$ and $R_{\widetilde t\widetilde t}=-\rr[U_{\widetilde t}]$, we have
\[
 U_{\widetilde t}={\mathsf C}:\rr[U],\qquad
 U_{\widetilde t\widetilde t}={\mathsf C}:\rr[U_{\widetilde t}]+D^2U[R_{\widetilde t},R_{\widetilde t}].
\]
For $w=U_{\widetilde t}/U$, subtract $wU_{\widetilde t}$ from $U_{\widetilde t\widetilde t}$. Since $DU[R_{\widetilde t}]=U_{\widetilde t}$, we obtain
\[
 U w_{\widetilde t}\ge {\mathsf C}:(\rr[wU]-w\rr[U])+\tfrac76 Uw^2.
\]
The terms in parentheses involving no derivatives of $w$ cancel. Applying the product rule and dividing by $U$ gives
\[
 w_{\widetilde t}\ge {\mathsf C}:\bar\nabla^2 w+2{\mathsf C}(\bar\nabla\log U,\bar\nabla w)+\tfrac76 w^2.
\]
\zwi{Comparison.} Starting at a regular time slice $\widetilde t_i$, set $\psi=-6/[7(\widetilde t-\widetilde t_i)]$, so that $\psi'=\tfrac76\psi^2$. At time $\widetilde t_i+\varepsilon$ we have $w\ge\psi$ for all sufficiently small $\varepsilon>0$, since $w$ is bounded at $\widetilde t_i$. On any subsequent compact time strip ending before zero, ${\mathsf C}$ is uniformly positive definite and the zeroth-order coefficient $\tfrac76(w+\psi)$ in the inequality for $w-\psi$ is bounded. The maximum principle gives $w\ge\psi$ up to the end of the strip. Letting $\varepsilon\downarrow0$, we obtain for every $\widetilde t>\widetilde t_i$ before extinction
\[
 \partial_{\widetilde t}\log\big((\widetilde t-\widetilde t_i)^{6/7}U(n,\widetilde t)\big)=w(n,\widetilde t)-\psi(\widetilde t)\ge0 .
\]
For ancient solutions, letting $\widetilde t_i\to-\infty$ even gives $U_{\widetilde t}\ge0$.

\zwi{Integration.}
In the ancient case, $\widehat s(n,\widetilde t)=\int_{\widetilde t}^0 U(n,v)\dd v$ implies
\[
    \widehat s\ge(-\widetilde t)U,\qquad F\le7s.                                  \tag{1.6}\label{eq:4}
\]
Here $(-\widetilde t)U=e^{-\tau}F/7$. For finite $\widetilde t_i$ and $\widetilde t_i/2\le \widetilde t\le v<0$, we have $(\widetilde t-\widetilde t_i)/(v-\widetilde t_i)\ge1/2$. Thus $U(n,v)\ge2^{-6/7}U(n,\widetilde t)$ and hence $F\le7\cdot2^{6/7}s<14s$. In the normalized time of Section~\ref{teil1} this range is precisely $\widetilde t_i/2\le \widetilde t\ \Longleftrightarrow\ \tau\ge\tau_i+(\log 2)/7$.

\stage{Two-sided curvature bounds}{The Harnack estimate now turns the diameter bound into the missing upper curvature bound.}
\subsubsection{The lower curvature bound implies an upper bound}\label{bound:automatic}

The derivation of \eqref{eq:4} only used strict convexity on each compact time interval of the smooth flow. In particular, the passage to the limit $\widetilde t_i\to-\infty$ requires no uniform upper curvature bound.

Under the hypotheses of Theorem~\ref{rigidity}, the origin lies in the interior of every $K_\tau$. The diameter estimate in the centering argument and \eqref{eq:4} give
\[
  0<s\le\diam K_\tau\le\frac{\pi}{c_*},\qquad
  b<2h=2F^{1/6}\le 2\left(\frac{7\pi}{c_*}\right)^{1/6}=:C_* .
\]
Thus both bounds $c_*\le a\le b\le C_*$ are available for the rest of the proof of Theorem~\ref{rigidity}.

\subsubsection{Inradius and distance from the extinction point}
We need two comparisons with balls for the centered flows. The first bounds the size of any inscribed ball. The second gives a ball with a prescribed center contained in the body.

\zwi{Comparison principle.}
Let $u_1,u_2$ be two solutions of $u_{\widetilde t}=-U(\rr[u])$ on the sphere or a hemisphere with positive definite tensors of radii of curvature. By the fundamental theorem of calculus, their difference $w=u_1-u_2$ satisfies
\[
 \begin{aligned}
 w_{\widetilde t}&={\mathsf C}^{ij}_0\bar\nabla_{ij}w+(\tr {\mathsf C}_0)w,\\
 {\mathsf C}_0&=\int_0^1 {\mathsf C}\big((1-\theta)\rr[u_2]+\theta\rr[u_1]\big)\dd\theta .
 \end{aligned}
\]
On any compact interval of regular times the radii along the joining segment stay positive and bounded. For $k>\sup\tr {\mathsf C}_0$ the equation for $e^{-k\widetilde t}w$ has a negative zeroth-order coefficient. Thus $w\le0$ initially and on the spatial boundary, if present, implies $w\le0$ throughout the interval.

\zwi{Inradius.}
A ball of radius $r$ in $K_\tau$ has radius $e^{-\tau}r$ after undoing the scaling. Under the unnormalized flow, $\widehat r'=-\widehat r^{-6}$, so its remaining lifetime is $e^{-7\tau}r^7/7=(-\widetilde t)r^7$. If $r>1$, comparison would keep the ball inside the evolving body up to time zero, with a positive limiting radius. Since $\widehat K_{\widetilde t}$ contracts to a point, we conclude that $r_{\rm in}(K_\tau)\le1$.

\zwi{An example with spheres.}
Contraction to a point is essential. For $c>0$ the spheres centered at the origin with radius ${r}_{\rm sph}=(1+c e^{7\tau})^{1/7}$ solve ${r}_{\rm sph}'={r}_{\rm sph}-{r}_{\rm sph}^{-6}$ on all of $\R$. Their inradius always exceeds one. The unnormalized radii satisfy $\widehat{r}_{\rm sph}^7=c-7\widetilde t$ and remain positive at time zero. As $\tau\to\infty$, the normalized curvatures $1/{r}_{\rm sph}$ tend to zero, so these spheres violate the lower bound in Theorem~\ref{rigidity}.

\stage{Centering and pinching}{The inradius controls the size of an arbitrary inscribed ball. We also need a ball centered at the extinction point.}
\zwi{Reflection.}
If on a single time slice $\tau_0$ we have $b\le B_{\rm curv}$, then on that slice
\[
                              s\ge 1/B_{\rm curv}.                                 \tag{1.7}\label{eq:5}
\]
Let $\widetilde t_0=\widetilde t(\tau_0)$ and $\ell=e^{-\tau_0}/B_{\rm curv}$. For $f=\widehat s(\cdot,\widetilde t_0)-\ell$ we have $\rr[f]\ge0$, since all unnormalized radii are at least $\ell$. The positively homogeneous extension of degree one given by $\widetilde f(rn)=rf(n)$ for $r\ge0$ is convex. Indeed, for $r>0$ the formula $\nabla_{\R^3}\widetilde f(rn)=fn+\bar\nabla f$ gives, as above,
\[
 D^2\widetilde f(rn)[v,v]=r^{-1}\rr[f](v^\top,v^\top)\ge0,\qquad
 v^\top=v-\langle v,n\rangle n.
\]
Convexity on lines through the origin follows by approximation with parallel lines. Homogeneity and convexity imply subadditivity. For $|e|=1$, let $P_e$ denote reflection across $e^\perp$. The decomposition $n=P_en+2(n\cdot e)e$ gives, for $n\cdot e\ge0$,
\[
   \widehat s(n,\widetilde t_0)\le\widehat s(P_en,\widetilde t_0)+2(n\cdot e)\gamma,
   \qquad \gamma=\widehat s(e,\widetilde t_0)-\ell .
\]
Keep $\gamma$ fixed. In the first term on the right, use $\widetilde t$ in place of $\widetilde t_0$. By reflection invariance and $\rr[n\cdot e]=0$, the resulting expression solves the same equation as $\widehat s(n,\widetilde t)$. Equality holds on the equator. Comparison followed by passage to the limit $\widetilde t\uparrow0$ at $n=e$ gives $0\le2\gamma$. Hence $\widehat s(e,\widetilde t_0)\ge\ell$ for every $e$. Rescaling gives \eqref{eq:5}, so the ball of radius $1/B_{\rm curv}$ centered at the origin lies in $K_{\tau_0}$.

\subsubsection{Consequences of rigidity}\label{proof:pin}
\resumeat{The following deductions use Theorem~\ref{th:B}. Its proof does not depend on either deduction.}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:3}
\CFproofhead{cf:item:3}{Corollary~\ref*{cf:item:3}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normalization:146}
Diameter control and uniform pinching allow the rigidity theorem to be applied to the centered orbit.
\begingroup
Centering gives $0<s\le L$. By \eqref{eq:4}, $F\le7L$, so $b\le B_L:=2(7L)^{1/6}$. From \eqref{eq:5} we obtain $B_L^{-1}\le s\le L$. In particular, $2LB_L\ge2$.

Fix $n\in\Sph$ and $\tau_2\in\R$. Choose $\tau_1<\tau_2$ with $e^{\tau_2-\tau_1}=2LB_L$ and put $\widetilde t_j=-e^{-7\tau_j}/7$. Since $U_{\widetilde t}\ge0$ at fixed normal,
\[
 \begin{aligned}
 e^{-\tau_2}L
 &=e^{-\tau_1}/B_L-e^{-\tau_2}L
 \le\widehat s(n,\widetilde t_1)-\widehat s(n,\widetilde t_2)\\
 &=\int_{\widetilde t_1}^{\widetilde t_2}U(n,\widetilde t)\,\dd \widetilde t
 \le(\widetilde t_2-\widetilde t_1)U(n,\widetilde t_2)
 <\frac{(2LB_L)^7}{7}\,e^{-\tau_2}F(n,\tau_2).
 \end{aligned}
\]
In the last step we used $\widetilde t_2-\widetilde t_1<-\widetilde t_1$ and $U(n,\widetilde t_2)=e^{6\tau_2}F(n,\tau_2)$. Hence along the entire orbit
\[
 a\ge\varepsilon b\ge\varepsilon h>
       \varepsilon\left(\frac{7L}{(2LB_L)^7}\right)^{1/6}>0 .
\]
The claim follows from Theorem~\ref{rigidity}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\back{cor:diam-pin}{the first corollary}
\stage{From pinching to diameter}{The previous corollary requires a diameter bound. Here it follows from the inradius and a fixed pinching ratio.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:4}
\CFproofhead{cf:item:4}{Corollary~\ref*{cf:item:4}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normalization:170}
We undo the scaling at the prescribed extinction point to recover the original ancient flow.
\begingroup
In the original $H^6$ time variable $t<0$, center at $z$ and normalize with $e^{-\tau}=(-448t)^{1/7}$. This gives a centered solution of \eqref{eq:1} for $\tau\in\R$ with $a\ge\varepsilon b$ and $r_{\rm in}(K_\tau)\le1$. To apply Corollary~\ref{cor:diam-pin}, it remains to bound the diameter.

The required estimate follows from the radius comparison of Andrews \cite{ACon} used in \cite[p.~269, before Lemma 3.2]{Sz2} and \cite[(3.2)--(3.3)]{RS1}. We give a direct proof for surfaces. Fix a time slice $\Sigma=\partial K_\tau$, write $\ell=\diam K_\tau$ and put $P_\varepsilon=2+\varepsilon+\varepsilon^{-1}$. On this slice let $s_H$ denote the support function relative to the $H$-weighted centroid
\[
 q_H=\frac{\int_\Sigma XH\,\dd\mu}{\int_\Sigma H\,\dd\mu}.
\]
This point is interior since almost every point of the surface lies strictly on the inner side of any given support plane. Choose $e\in\Sph$ with $r=\min s_H=s_H(e)$. Then $r\le r_{\rm in}(K_\tau)$ since the ball of radius $r$ about $q_H$ lies in $K_\tau$. Set $u_e=\langle X-q_H,e\rangle$ and $\xi=\langle n,e\rangle$. Integrating $\Delta_\Sigma u_e=-H\xi$ gives $\int_\Sigma H\xi\,\dd\mu=0$. Since $u_e\le r$, we have $(u_e-r)\xi\le r-u_e$. Using $\int_\Sigma u_e H\,\dd\mu=0$ yields
\[
 \int_\Sigma(1-\xi^2)\,\dd\mu
 =\int_\Sigma|\nabla u_e|^2\,\dd\mu
 =\int_\Sigma(u_e-r)H\xi\,\dd\mu
 \le r\int_\Sigma H\,\dd\mu .
\]
In Gauss map coordinates $H\,\dd\mu=(\bar\Delta+2)s_H\,\dd\omega$ since $H/K=1/a+1/b$. For a unit vector $v$ along a diameter, $\ell|\langle v,n\rangle|\le s_H(n)+s_H(-n)\le\ell$. Hence $\int_\Sigma H\,\dd\mu\le4\pi\ell$. Also $(\bar\Delta+2)(1-\xi^2)=4\xi^2$, so integration by parts gives
\[
 \int_\Sigma H(1-\xi^2)\,\dd\mu
 =4\int_{\Sph} s_H\,\xi^2\,\dd\omega
 \ge 2\ell\int_{\Sph}|\langle v,n\rangle|\xi^2\,\dd\omega
 \ge\pi\ell .
\]
The last spherical integral equals $\tfrac\pi2(1+\langle v,e\rangle^2)$. Indeed, by axial symmetry the tensor $\int_{\Sph}|\langle v,n\rangle|n\otimes n\,\dd\omega$ has eigenvalue $2\pi\int_{-1}^1 |y|^3\,\dd y=\pi$ along $v$ and two equal transverse eigenvalues. Its trace is $2\pi$, so both transverse eigenvalues equal $\pi/2$.

Since $1\le b/a\le1/\varepsilon$, we have $H^2\le P_\varepsilon K$ and hence $\int_\Sigma H^2\,\dd\mu\le4\pi P_\varepsilon$. By Cauchy--Schwarz and $0\le1-\xi^2\le1$,
\[
 (\pi\ell)^2
 \le \int_\Sigma H^2\,\dd\mu\int_\Sigma(1-\xi^2)\,\dd\mu
 \le 16\pi^2P_\varepsilon r\ell .
\]
Thus $\ell\le16P_\varepsilon r_{\rm in}(K_\tau)\le16P_\varepsilon$ on every slice. Corollary~\ref{cor:diam-pin} and rescaling back give the result.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\trail{\go{cor:diam-pin}{Diameter and pinching}\quad\go{cor:ancient-pin}{Ancient solutions}}
\startsection{2}{B · Step 1 / Contact and compactness}{Evolution and contact with a barrier}\label{teil2}
The bound from the fixed-normal Harnack estimate is now available. To improve it, we compare the smaller principal curvature with a function of the sum. The two gradient coefficients at contact will be checked separately.

We differentiate at a fixed parameter point in \eqref{eq:1} and set, on the surface,
\[
 {F_H}=\frac{\dd F}{\dd H}=3h^5,\qquad {F_H}H=6F,\qquad
 \frac{\dd {F_H}}{\dd H}=\frac{5{F_H}}{H},\qquad \LL=\partial_\tau-{F_H}\Delta .
\]
\zwi{Weingarten map.}
From $\langle\nu,\partial_i X\rangle=0$ and $|\nu|=1$ we obtain $\partial_\tau\nu=\nabla F$. Differentiating $\partial_i\nu=A_i{}^j\partial_jX$ in time and taking the tangential component gives
\[
 \nabla_i\nabla^j F=(\partial_\tau A)_i{}^j+A_i{}^j-F(A^2)_i{}^j .
\]
The time derivative acts on the mixed tensor. Lowering the upper index and applying the Codazzi equations twice in a geodesic orthonormal frame gives
\[
 \Delta A_{ij}=\sum_k\nabla_k\nabla_i A_{kj}
             =\nabla_i\nabla_j H+\sum_k[\nabla_k,\nabla_i]A_{kj}.
\]
By the Gauss equation, the commutator acts on vectors by $R_{ki}e_l=A_{il}Ae_k-A_{kl}Ae_i$. The two covariant indices of $A$ thus contribute
\[
 \begin{aligned}
 -\sum_k\langle A R_{ki}e_k,e_j\rangle&=H(A^2)_{ij}-(A^3)_{ij},\\
 -\sum_k\langle Ae_k,R_{ki}e_j\rangle&=(A^3)_{ij}-|A|^2 A_{ij}.
 \end{aligned}
\]
This proves Simons' identity $\Delta A=\nabla^2H+HA^2-|A|^2A$. Substituting $\nabla^2F={F_H}\nabla^2 H+(5{F_H}/H)\nabla H\otimes\nabla H$ into the evolution equation yields
\[
 \LL A=\tfrac{5{F_H}}{H}\nabla H\otimes\nabla H+{F_H}|A|^2A-5FA^2-A .
\]
\zwi{Eigenvalues and support function.}
Let $A_{11}=a<b=A_{22}$ and $H_i=\nabla_i H$. For a unit vector $u$ satisfying $Au=au$, differentiation at a point where $u=e_1$ gives
\[
 \nabla_k a=\langle(\nabla_k A)u,u\rangle,\qquad
 \langle\nabla_k u,e_2\rangle=\frac{(\nabla_k A)_{12}}{a-b}.
\]
Differentiating once more and summing gives $\Delta a=(\Delta A)_{11}-2|\nabla A_{12}|^2/(b-a)$. Similarly, differentiating $Au=au$ in time yields $\partial_\tau a=(\partial_\tau A)_1{}^1$. Taking the trace and including the evolution of $s$, we obtain
\[
\begin{aligned}
 \LL a&=\frac{5{F_H}}{H}H_1^2+{F_H}|A|^2a-5Fa^2-a+
               \frac{2{F_H}}{b-a}|\nabla A_{12}|^2,\\
 \LL H&=\frac{5{F_H}}{H}|\nabla H|^2+F|A|^2-H,\\
 \LL s&=(1+{F_H}|A|^2)s-7F .
\end{aligned}                                                          \tag{2.1}\label{eq:6}
\]
The last two equations also hold when $a=b$. For $s=\langle X,\nu\rangle$ we use $\Delta X=-H\nu$ and the consequence of Codazzi's equations $\Delta\nu=\nabla H-|A|^2\nu$ to obtain
\[
 \partial_\tau s=s-F+\langle X,\nabla F\rangle,\qquad
 \Delta s=H+\langle X,\nabla H\rangle-|A|^2s.
\]
The term involving $\nabla F$ is absent in \eqref{eq:3}, where the normal is fixed.

\stage{At the contact point}{The smaller eigenvalue is smooth at the relevant contacts because \(a<b\). This allows us to evaluate the barrier in a principal frame.}
\subsection{Coefficients at the point of contact}
Let $N\ge\sup h$ be a fixed finite bound on the orbit under consideration or on a compact time interval. For a smooth function $0<x(v)<1/2$ on $0<v\le1$, set
\[
 v=\frac hN=\frac{H}{2N},\qquad
 \varphi(H)=Hx(v),\qquad y=\varphi'(H),\qquad \dot y=H\varphi''(H).
\]
Near $v=1$, we extend $x$ smoothly. Since $N$ is constant in time, $y=x+v x'(v)$ and $\dot y=v\,\dd y/\dd v$.

\zwi{Direction of contact.}
We test the lower bound $a\ge\varphi(H)$. At a point of contact where the difference has a spatial minimum, we have
\[
   a=Hx,\qquad b=H(1-x),\qquad b-a=H(1-2x)>0 .
\]
Thus $a$ is smooth in a neighborhood of the point, and $\nabla a=y\nabla H$ at contact. By $\nabla b=(1-y)\nabla H$ and Codazzi symmetry,
\[
 (\nabla_1 A)_{12}=(\nabla_2 A)_{11}=yH_2,\qquad
 (\nabla_2 A)_{12}=(\nabla_1 A)_{22}=(1-y)H_1 .
\]
Hence $|\nabla A_{12}|^2=(1-y)^2H_1^2+y^2H_2^2$. For the reaction terms we use $|A|^2=H^2D_0(x)$ with $D_0(x)=1-2x+2x^2$. The chain rule gives
\[
 \LL(a-\varphi)=\LL a-y\LL H+{F_H}\varphi''|\nabla H|^2 .
\]
After division by $H$, the terms in \eqref{eq:6} without derivatives sum to
\[
 \begin{aligned}
 y-x+{F_H}|A|^2x-5FHx^2-yF|A|^2/H
 &=y-x+FH\big[(6x-y)D_0(x)-5x^2\big].
 \end{aligned}
\]
Factoring ${F_H}/H^2$ out of the gradient terms leaves
\[
 5H_1^2-5y|\nabla H|^2
   +\frac{2\big((1-y)^2H_1^2+y^2H_2^2\big)}{1-2x}
   +\dot y|\nabla H|^2 .
\]
Since $FH=2h^7$, we obtain
\[
 \begin{aligned}
 \frac{\LL(a-\varphi)}{H}
 &=y-x+2h^7\big[(6x-y)D_0(x)-5x^2\big]\\
 &\quad+\frac {F_H}{H^2}\big(G_1H_1^2+G_0H_2^2\big),\\
 G_i&=\dot y+5(i-y)+\frac{2(i-y)^2}{1-2x},\qquad i=0,1 .
 \end{aligned}                                                          \tag{2.2}\label{eq:7}
\]
\zwi{Finite time interval.}
Suppose that the right-hand side of \eqref{eq:7} is strictly positive at every such contact and that $a>\varphi(H)$ initially. The spatial minimum of the difference is continuous in time by compactness of the surface. At a first zero we would have $\partial_\tau(a-\varphi)\le0$ from the left and $\Delta(a-\varphi)\ge0$, hence $\LL(a-\varphi)\le0$. This contradicts \eqref{eq:7} and also rules out contact at the right endpoint of the time interval. The same signs hold at an interior space-time minimum. For eternal orbits we next show how to realize an infimum on a limiting flow.

\stage{Compactness in Gauss coordinates}{The two-sided curvature bounds control the eigenvalues of the radius tensor. The next step is to obtain estimates uniform over translated time intervals.}
\subsection{Smooth precompactness of centered flows}

Assume $c_*\le a\le b\le C_*$ along the entire orbit under consideration, where $0<c_*\le C_*<\infty$. The centering in Section~\ref{teil1} is essential. The solutions $X=e^\tau z+n$ with $z\ne0$ satisfy $a=b=1$, but their support functions $1+e^\tau\langle z,n\rangle$ are unbounded.

\zwi{Ellipticity.}
After centering we have $0\in K_\tau$ and $|X|\le\diam K_\tau\le\pi/c_*$. This bounds $s$ and $\bar\nabla s$. By $C_*^{-1}I\le R=\rr[s]\le c_*^{-1}I$ and \eqref{eq:3}, both $\bar\nabla^2s$ and $s_\tau$ are bounded as well. The operator $-U$ is concave by Section~\ref{teil1}, and in orthonormal coordinates we have
\[
             3c_*^7I\le D_R(-U)=3h^5R^{-2}\le3C_*^7I.
\]
In a relatively compact chart with spatial coordinate $\xi$, write $s_\tau=\mathcal F(D^2s,Y)$, $Y=(\xi,Ds,s)$. For fixed $Y$, the tensor $R$ depends affinely on ${\mathsf M}=D^2s$, since
\[
  R_{ij}={\mathsf M}_{ij}-\bar\Gamma_{ij}^k(\xi)\partial_k s+s\bar g_{ij}(\xi).
\] The metric and its inverse are uniformly bounded. Thus $\mathcal F$ remains concave in ${\mathsf M}$ and satisfies $\lambda I\le\mathcal F_{\mathsf M}\le\Lambda I$ for fixed $\lambda,\Lambda>0$ on the compact closure $\mathcal K$ of the set of arguments that occur.

\zwi{A convex domain for the interior estimate.}
Write $\zeta=Ds$ and $r=s$. The actual data in this chart satisfy $|{\mathsf M}|,|\zeta|,|r|\le B$ and $R\ge\delta_0 I$ for fixed $B,\delta_0>0$. Matrix inequalities here refer to coordinate matrices. At the center $\xi_0$ of the chart set
\[
 R_0={\mathsf M}-\bar\Gamma(\xi_0)\zeta+r\bar g(\xi_0).
\]
Since $R-R_0$ is independent of ${\mathsf M}$, we can shrink the chart to an open ball $\Omega$ so that $\|R-R_0\|\le\delta_0/4$ for all $|\zeta|,|r|<2B$. The domain
\[
 \{({\mathsf M},\zeta,r,\xi): |{\mathsf M}|,|\zeta|,|r|<2B,\ R_0>(\delta_0/2)I,\ \xi\in\Omega\}
\]
is convex because $R_0$ depends affinely on the first three variables. It contains all solution data over $\Omega$, for which $R_0\ge(3\delta_0/4)I$. Throughout this domain $R>(\delta_0/4)I$, and its definition also gives an upper bound on $R$. The operator
\[
 \mathcal F=r-\big(\tfrac12\tr(R^{-1}\bar g)\big)^6
\]
is smooth on a neighborhood of the compact closure and has bounded first derivatives. Convexity of the domain gives Lipschitz continuity. For $q=\tr(R^{-1}\bar g)/2$ the matrix $\mathcal F_{\mathsf M}=3q^5R^{-1}\bar gR^{-1}$ is uniformly positive definite and bounded. Passing to an orthonormal basis at fixed $\xi$ also gives concavity in ${\mathsf M}$. This verifies the hypotheses of \cite[Theorem 5 and Section 3]{APar} for our smooth solution in two space variables. Concavity also allows the use of Krylov's estimate as stated in \cite[Theorem~4]{APar}.

\stage{Interior regularity}{The curvature range is compact. We extend the equation for the interior estimate and use the smooth equation for differentiation.}
\zwi{Extension of the operator.}
For clarity, the local domain above suffices even if the interior estimate is stated for an operator on the full space of arguments. Let $\mathcal K_0$ be the closure of that convex domain and let $L$ bound the derivative in $Y$. Put $\mathcal P^+(P)=\sup_{\lambda I\le A\le\Lambda I}\tr(AP)$. The function
\[
  \inf_{(N,Z)\in\mathcal K_0}
       \big\{\mathcal F(N,Z)+\mathcal P^+({\mathsf M}-N)+L|Y-Z|\big\}
\]
is globally Lipschitz and uniformly elliptic with the same ellipticity constants. Indeed every term in the infimum has these bounds. Integration along the line segment in $\mathcal K_0$ gives the inequality in one direction on $\mathcal K_0$, and taking $(N,Z)=({\mathsf M},Y)$ gives equality. We use this extension only for the Lipschitz estimate of \cite[Theorem~5]{APar}. All differentiations use the original smooth operator.

\zwi{Interior estimates.}
The cited theorem already gives time regularity. We also derive it from its spatial conclusion. By Andrews \cite[Theorem 5]{APar}, $D^2s$ is uniformly $\alpha$-Hölder continuous in space on smaller charts and interior time strips. The centered second difference with step $\delta$ approximates each second directional derivative up to $O(\delta^\alpha)$. Using the bound on $s_\tau$ and polarizing gives, for small time differences,
\[
 |D^2s(\xi,\tau_1)-D^2s(\xi,\tau_2)|\le C(\delta^\alpha+|\tau_1-\tau_2|/\delta^2).
\]
Choose $\delta=|\tau_1-\tau_2|^{1/(2+\alpha)}$ when $\tau_1\ne\tau_2$. The resulting parabolic Hölder exponent for $D^2s$ is $\beta=2\alpha/(2+\alpha)$. Similarly, first differences show that $Ds$ is $1/2$-Hölder continuous in time. Thus $D^2s,Ds$ and, by \eqref{eq:3}, also $s_\tau$ are parabolically Hölder continuous. The constants are independent of the location of the time strip.

For $w=\partial_i s$, $\zeta=Ds$ and $r=s$, the original smooth equation gives
\[
 w_\tau=\mathcal F_{\mathsf M}:D^2w+\mathcal F_\zeta\cdot Dw+\mathcal F_r w+\mathcal F_{\xi_i}.
\]
Interior Schauder estimates for this equation with Hölder continuous data give the same regularity for $D^2w,w_\tau$. Iteration and \eqref{eq:3} yield interior bounds of all orders.

\zwi{Limiting flows.}
Consider $s_j(n,\tau)=s(n,\tau+\tau_j)$ with arbitrary $\tau_j$ in the eternal case and with $\tau_j\to+\infty$ on a forward orbit. On each $\Sph\times[-k,k]$, a finite family of charts suffices for the estimates when $j$ is large. Arzelà--Ascoli and a diagonal argument give a subsequence converging smoothly on compact sets. The limit is again a support function, since the homogeneous extension remains subadditive. Equation \eqref{eq:3} and the bounds on the radii give an eternal strictly convex limiting solution. Since $|X|\le\pi/c_*$, we have $e^{-\tau}X\to0$ as $\tau\to+\infty$, so the flow remains centered. For an extremizing sequence we also take the corresponding normals to converge. This realizes the extremum of a continuous curvature quantity, or of the diameter using two points, on the limiting time slice $\tau=0$. For forward orbits this applies to asymptotic extrema.

\zwi{Embeddedness of the limit.}
As in the proof of \eqref{eq:5}, the homogeneous extension of $s_\infty-C_*^{-1}$ is convex since $\rr[s_\infty]\ge C_*^{-1}I$. Its gradient at $n$ is $X_\infty(n)-C_*^{-1}n$. Adding the two supporting plane inequalities gives monotonicity of the gradient, hence
\[
 \langle X_\infty(n)-X_\infty(m),n-m\rangle\ge C_*^{-1}|n-m|^2 .
\]
The limiting immersion is injective and therefore an embedding by compactness of $\Sph$.

\startsection{3}{B · Step 1 / The curvature barrier}{Speed and the smaller curvature}\label{teil3}
The contact calculation leaves a scalar choice of profile. We choose it to control both the speed divided by the smaller curvature and the larger curvature itself.

\begin{CFlemma}{\hyperref[cf:proof:10]{A speed bound tied to the smaller curvature}}\label{bar}\label{cf:item:10}
\CFhyp{Let $h=(a+b)/2$ for the ordered curvatures $a\le b$ and $F=h^6$. The normalized velocity is $X-F\nu$. Let \eqref{eq:1} be an eternal solution with the two-sided curvature bounds derived in Section~\ref{bound:automatic}. Let $N\ge\sup h$ and $D=N^5/0.58$.}
\CFcon Everywhere
\[
 \frac Fa\le D\big(0.581+0.419(h/N)^5\big),\qquad b<1.43N.
\]
The same estimates hold on a compact time interval of a smooth, closed, strictly convex solution of \eqref{eq:1} if $N\ge\sup h$ on that interval and $a>Hx_{29/100}(h/N)$ on the initial slice. The function $x_\alpha$ is defined by \eqref{eq:8}.
\end{CFlemma}

\trail{\go{teilA1}{Exact signs}\qquad\go{var:kontakt}{Alternative proof}}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:10}
\CFproofhead{cf:item:10}{Lemma~\ref*{cf:item:10}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:barrier:173}
We keep the positive barrier in the evolution inequality until the smaller curvature has been estimated.
Set $X_0=29/100$ and, for $0\le x\le X_0$,
\[
 P_6(x)=\frac{65+52x-5x^2+220x^3}{10},\qquad
 Y(x)=6x-x^2P_6(x),\qquad g(x)=Y(x)-x .
\]
For $0<\alpha\le X_0$, let $x=x_\alpha$ denote the solution of
\[
      \frac{\dd x}{\dd\log v}=g(x),\qquad x(1)=\alpha,\quad 0<v\le1.  \tag{3.1}\label{eq:8}
\]
Since $P_6'>0$ and $P_6(X_0)<8.51$, we have $5/2\le g(x)/x=5-xP_6(x)\le5$ for $x>0$. As we move backward in $\log v$, the value of $x$ decreases. Integrating $\dd\log x/\dd\log v=g(x)/x$ gives $\alpha v^5\le x(v)\le\alpha v^{5/2}$. The solution therefore stays positive for all positive $v$ and extends to the entire interval and locally beyond $1$. In \eqref{eq:7} we have $y=x+g=Y(x)$ and $\dot y=gY'$. The rational certificate in Section~\ref{teilA1} gives the following four strict inequalities on $[0,X_0]$
\[
 P_6D_0-5>0,\qquad (1-2x)G_0/x^2>0,\qquad (1-2x)G_1>0,\qquad Y'>0
\]
with polynomial extension at zero. The expression in square brackets in \eqref{eq:7} is $x^2(P_6D_0-5)$, and $y-x=g(x)>0$ at contact. Thus the right-hand side of \eqref{eq:7} is strictly positive.

\stage{The first zero}{We now use the signs of the three polynomials at contact. A limiting orbit supplies the contact point even when the infimum is not attained.}
\zwi{Sliding the barrier.}
Fix $N\ge\sup h$ on the eternal orbit. For $\alpha=0$ set $x_0\equiv0$. Smooth dependence of the solution $x_\alpha(v)$ on the initial data implies uniform continuity on $[0,X_0]\times[c_*/N,1]$ in the variables $(\alpha,v)$. Since $H\le2C_*$, the infimum $\inf_{\Sph\times\R}(a-Hx_\alpha(h/N))$ is therefore continuous in $\alpha$ and at least $c_*$ at zero. At a first zero, we realize the infimum on a centered limiting flow as in Section~\ref{teil2}. On this flow $h\le N$ and $a-Hx_\alpha(h/N)\ge0$ hold at all times. At the zero we have $a<b$ and $\LL(a-Hx_\alpha)\le0$, contradicting \eqref{eq:7}. Thus $\alpha=X_0$ is admissible. On a compact time interval with fixed $N\ge\sup h$, Section~\ref{teil2} gives the same comparison for each $\alpha>0$ in \eqref{eq:8}, provided that $a>Hx_\alpha(h/N)$ initially.

\zwi{A sharper estimate.}
Now assume $x(1)=X_0$ and $a\ge Hx(v)$. Set $D=N^5/(2X_0)$. Since $(v^5/x)'=v^4P_6(x)$, $P_6(x)\ge6.5+5x$ and $x(u)\ge X_0u^5$, we have
\[
 \frac{F}{Da}\le\frac{X_0v^5}{x(v)}
 =1-X_0\int_v^1 u^4P_6(x(u))\dd u
 \le 1-1.3X_0(1-v^5)-\tfrac12 X_0^2(1-v^{10}).
\]
Since $1-v^{10}\ge1-v^5$ and $1.3X_0+X_0^2/2=0.41905$, we obtain
\[
 \boxed{\quad F/a\le D\,C(F),\qquad
 C(F)=0.581+0.419(F/N^6)^{5/6}\le1.\quad}                         \tag{3.2}\label{eq:9}
\]
Moreover, $b/(2N)\le f(v)=v(1-x(v))$ and $f'(v)=1-Y(x(v))$. Since $0.99<Y(1/4)<1<Y(X_0)<1.025$, the maximum occurs at $Y=1$. From there to $v=1$ we have $x>1/4$, hence $g>0.70$ and $\dd v/\dd x=v/g<1/0.70$. The interval has length at most $0.04/0.70$. From $f(1)=0.71$ and $f'>-0.025$ we obtain
\[
 b\le 2N(0.71+0.025\cdot0.04/0.70)<1.43N .              \tag{3.3}\label{eq:10}
\]

\stage{A second barrier argument}{The following proof works with almost minimizing times on the given solution. It gives the same barrier comparison.}
\variante{kontakt}{A second proof of the barrier comparison}
We show how to slide the barrier by varying $\alpha$ on the entire time axis without passing to a limiting flow. The second diameter proof on p.\,\pageref{var:diameter} uses the same approach. Together these two variants prove Theorem~\ref{rigidity} without the interior parabolic estimates of Section~\ref{teil2}.

\zwi{A minimum with a small time derivative.}
Fix $N\ge\sup h$ and let $\alpha>0$ be the first parameter for which
\[
 w=a-Hx_\alpha(h/N)\ge0,\qquad \inf_{\Sph\times\R} w=0 .
\]
If the comparison fails, the continuity proved above ensures the existence of such a parameter. Choose $\varepsilon_j\downarrow0$ and, for each index, a point at time $\tau_j$ with $w\le\varepsilon_j$. Over all space-time, minimize
\[
 w+\varepsilon_j\sqrt{1+(\tau-\tau_j)^2}.
\]
This continuous function attains a minimum, since it tends uniformly to infinity as $|\tau|\to\infty$. At the minimum, $w\le2\varepsilon_j$. Set $x=x_\alpha(h/N)$ and $\chi=a/H$. Then at the minimum we have
\[
  x_{\min}:=\alpha(c_*/N)^5\le x\le\chi=x+w/H
                         \le0.29+\varepsilon_j/c_* .
\]
Thus $a<b$ for large $j$. At this point $w$ is smooth and satisfies $\nabla w=0$, $\Delta w\ge0$ and $|\partial_\tau w|\le\varepsilon_j$. Reparametrization does not change the time derivative at this spatial minimum. In particular, $\LL w/H\le\varepsilon_j/(2c_*)$.

\zwi{Control of the gradient terms.}
The equation $\nabla w=0$ still gives $\nabla a=y\nabla H$. Retain $y=Y(x)$ and $\dot y=g(x)Y'(x)$. In the derivation of \eqref{eq:7}, only the occurrences of the geometric ratio $a/H$ must now be replaced by $\chi$. This gives
\[
\begin{aligned}
 \frac{\LL w}{H}
 &=y-\chi+2h^7\big[(6\chi-y)D_0(\chi)-5\chi^2\big]\\
 &\quad+\frac {F_H}{H^2}\sum_{i=0}^1
 \left(\dot y+5(i-y)+\frac{2(i-y)^2}{1-2\chi}\right)H_{2-i}^2 .
\end{aligned} \tag{3.4}\label{eq:7a}
\]
Since $\chi\ge x$, both gradient coefficients are at least as large as in \eqref{eq:7}. For $\chi=x$, the first expression on the right is bounded below by $g(x)\ge5x_{\min}/2$. It is uniformly continuous for $x_{\min}\le x\le0.29$, $x\le\chi\le 0.4$ and $c_*\le h\le N$. Since $\chi-x\le\varepsilon_j/c_*$, we therefore have, for large $j$, the bound $\LL w/H\ge5x_{\min}/4$. This contradicts the upper bound. Thus the barrier holds up to $\alpha=X_0$, and \eqref{eq:9} and \eqref{eq:10} follow as before. \hfill$\square$

\startsection{4}{B · Step 2 / Planar projections}{Consequences of a large diameter}\label{teil4}

\begin{CFlemma}{\hyperref[cf:proof:11]{Diameter and speed on an eternal orbit}}\label{diam}\label{cf:item:11}
\CFhyp{Take a smooth closed connected strictly convex eternal solution of $X_\tau=X-h^6\nu$ in $\R^3$, centered at extinction with $a\ge c_*>0$. Put $h=(a+b)/2$ and $M=\sup_{\tau}\max h$.}
\CFcon Under the hypotheses of Theorem~\ref{rigidity}, we have
\[
 L:=\sup_{\tau\in\R}\diam K_\tau<400,\qquad M^6\le7L<2800 .
\]
\end{CFlemma}
The proof occupies Sections~\ref{teil4}--\ref{teil8}. We use Lemma~\ref{bar} with the full dependence on $F$ in \eqref{eq:9}.

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:11}
\CFproofhead{cf:item:11}{Lemma~\ref*{cf:item:11}}
To control the reaction, a large diameter must be ruled out quantitatively. Assume the supremal diameter is at least 400 and work on a limiting slice attaining it.
\CFplan{The section estimates use the segment and the curvature bound. The two averages meet at the final diameter comparison.}{%
1 & compactness and the contrary diameter bound & \hyperref[cf:step:barrier:252]{Extremal slice}\\
2 & Step 1 and the speed barrier & \hyperref[cf:step:sections:2]{Take transverse sections}\\
3 & Step 2 and concavity & \hyperref[cf:step:sections:48]{Choose weights}\\
4 & Steps 1--3 & \hyperref[cf:step:sections:135]{Bound both averages}\\
5 & Steps 3 and 4 and the scalar estimates & \hyperref[cf:step:sections:215]{Contradiction}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:barrier:252}
\CFstep{1}{Extremal slice}
Compactness lets us realize the extremal length on a limiting slice. We keep the resulting segment fixed in the comparisons below.
For the centered eternal flow in Theorem~\ref{rigidity}, set $L=\sup_\tau\diam K_\tau$. By Section~\ref{teil1}, $L$ is finite. Assume $L\ge400$ and choose times such that $\diam K_{\tau_j}\to L$, translating each to time zero. Section~\ref{teil2} gives a smooth limiting flow. The diameter is the maximum of $s(n)+s(-n)$ over all unit vectors $n$, since each width is at most the diameter and equality holds in the direction of a diameter. Thus the limiting flow has diameter $L$ at time zero and diameter at most $L$ at all times. Since $0\le s\le L$, equation \eqref{eq:3} also holds for the limiting flow. Its unnormalized bodies contract to the origin.

Until we reach a contradiction, $K_\tau$ and $s$ will denote the bodies and the support function of the limiting flow. By \eqref{eq:4}, $F\le7s\le7L$. In \eqref{eq:9} choose the constants $N=(7L)^{1/6}$ and $D=N^5/0.58$. Since $(15/4)^6<2800\le7L$ and $\pi<22/7$, we obtain
\[
  \frac DL=\frac7{0.58N}<3.22,\qquad
  \kappa_D:=\frac{\pi^2D}{L^2}<\frac{(22/7)^2\,3.22}{400}<0.08 . \tag{4.1}\label{eq:11}
\]

The bound on $\pi$ follows, for instance, by polynomial division from
\[
  0<\int_0^1\frac{x^4(1-x)^4}{1+x^2}\dd x=\frac{22}{7}-\pi .
\]

\zwi{Area of an arbitrary planar projection.}
Project orthogonally onto a fixed plane $\Pi$ through the origin. The support function $s_\Pi(\theta,\tau)$ of the projection is the restriction of $s$ to the corresponding great circle parametrized by the unit vector $n(\theta)$. The radius of curvature $r_\Pi=s_\Pi+s_\Pi''$ is the value of $\rr[s]$ on the unit tangent, so $0<r_\Pi\le1/a$. The boundary curve $s_\Pi n+s_\Pi'n'$ has derivative $r_\Pi n'$. The area formula follows from the determinant of the position vector and the tangent vector. When differentiating in time, two integrations by parts give $\int s_\Pi\partial_\tau r_\Pi\dd\theta=\int(s_\Pi+s_\Pi'')\partial_\tau s_\Pi\dd\theta$. We obtain
\[
 \mathcal A_\Pi=\tfrac12\int_0^{2\pi}s_\Pi r_\Pi\dd\theta,\qquad
 \mathcal A_\Pi'=\int_0^{2\pi}r_\Pi \partial_\tau s_\Pi\dd\theta
              =2\mathcal A_\Pi-\int_0^{2\pi}F r_\Pi\dd\theta .
\]
Here $\mathcal A_\Pi'$ denotes the derivative with respect to normalized time. Since $\mathcal A_\Pi\le\pi L^2$, the term $e^{-2z}\mathcal A_\Pi(\tau+z)$ tends to zero as $z\to\infty$. Using the probability measure $2e^{-2z}\dd z\,\dd\theta/(2\pi)$ on $z\ge0$, we obtain from \eqref{eq:9}
\[
 \mathcal A_\Pi(\tau)=\int_0^\infty e^{-2z}\!\int_0^{2\pi}
          (F r_\Pi)(\theta,\tau+z)\dd\theta\dd z
          \le\pi D\,\av[C(F)] .
\]
Since $e^{-2z}\le e^{-z}$, equation \eqref{eq:3} together with $s_\Pi(\theta)+s_\Pi(\theta+\pi)\le L$ gives
\[
 \av[F]\le\frac1\pi\int_0^{2\pi}s_\Pi(\theta,\tau)\dd\theta\le L .
\]
The function $C$ is increasing and concave. Jensen's inequality, $N^6=7L$ and $7^5>5^6$ give, at every time and for every projection,
\[
 \boxed{\quad\mathcal A_\Pi(\tau)\le
   \pi D\big(0.581+0.419\cdot7^{-5/6}\big)<0.665\,\pi D .\quad} \tag{4.2}\label{eq:12}
\]

\startsection{5}{B · Step 2 / Transverse sections}{Sections along a fixed segment}\label{teil5}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:sections:2}
\CFstep{2}{Take transverse sections}
The curvature barrier bounds second derivatives on sections transverse to the fixed segment.
The projection estimate bounds an area. To use it along a diameter we need the support function of each transverse section, where both longitudinal and angular curvature are visible.

Let $P_0$ and $P_0+Le$ be the endpoints of a diameter of $K_0$, with $|e|=1$. We consider the unnormalized bodies in backward time
\[
 \widehat K(\lambda)=\lambda K_{-\log\lambda},\qquad
 \widetilde t=-\lambda^7/7,\qquad \lambda\ge1 .
\]
For a fixed spatial normal $\nu$, equation \eqref{eq:3} gives
\[
 \partial_\lambda\big[\lambda s(\nu,-\log\lambda)\big]
        =F(\nu,-\log\lambda)>0.
\]
For every $\lambda>1$ the difference of the support functions of $\widehat K(\lambda)$ and $K_0$ has a positive minimum on the sphere. Thus $\widehat K(\lambda)$ contains the sum of $K_0$ and a ball of positive radius centered at the origin. In particular, the entire fixed segment lies in the interior.

\zwi{Transversality.}
For $0\le x\le L$ we take the section by the plane $P_0+xe+e^\perp$. When $\lambda>1$, its reference point $P_0+xe$ lies strictly inside the body. When $\lambda=1$, strict convexity gives the same conclusion for $0<x<L$. In these cases the plane meets the boundary transversely, since every tangent plane is a supporting plane. The section curve has positive curvature because its normal curvature in the surface is positive. Applying the implicit function theorem to the intersection and the planar Gauss map gives smooth dependence on $x,\lambda$ and the planar normal $n(\theta)\in e^\perp$.

Let $v(x,\theta,\lambda)$ be the support function of this section relative to $P_0+xe$. Then $v\ge0$. For fixed $\theta,\lambda$, the function $v$ is concave in $x$, since the segment joining any two support points lies in the body. At $\lambda=1$, the two end sections are single points, where we set $v=0$ and need no derivatives.

\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{A transverse cut at x meets the diameter. On that plane the support is measured in the direction of the outer normal.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]

\node[font=\sml\bfseries] at (0,2.72){Cut across the diameter};
\filldraw[fill=Result,draw=Navy,thick] (0,0) ellipse(3.3 and 1.55);
\filldraw[draw=Blue,fill=Pale!55] (.8,0) ellipse(.49 and 1.504);
\draw[axis,thick] (-3.3,0) node[left]{\(P_0\)}--(3.3,0)node[right]{\(P_0+Le\)};
\draw[axis,-Stealth] (-2.45,-.5)--(-1.05,-.5) node[right]{\(e\)};
\draw[guide] (.8,0)--(.8,-1.89) (-3.3,0)--(-3.3,-1.89);
\draw[axis,Stealth-Stealth] (-3.3,-1.84)--(.8,-1.84)node[midway,below]{\(x\)};
\filldraw[goldpoint] (.8,0) circle(2.4pt);
\node[font=\sml\bfseries] at (8,2.72){In the section plane};
\filldraw[draw=Navy,fill=Result,thick] (8,.15) ellipse(1.95 and 1.36);
\draw[axis] (6.6,1.51)--(9.62,1.51);
\draw[curve,-Stealth] (7.48,-.38)--(7.48,1.51) node[midway,left]{\(v\)};
\draw[axis,-Stealth] (8,1.51)--++(0,.55) node[right]{\(n(\theta)\)};
\filldraw[goldpoint] (7.48,-.38) circle(2.4pt) node[below right]{\(P_0+xe\)};
\fill[Navy] (8,1.51) circle(1.6pt);

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{A transverse section.} The gold point fixes the origin in the plane \(P_0+xe+e^\perp\). Its distance to the support line is \(v(x,\theta,\lambda)\). The two schematic views use different scales. The fixed segment stays inside the dilated body for \(\lambda>1\).}\label{fig:section}
\end{center}
\endgroup
\stage{Two curvatures of a section}{We have a smooth family of plane curves. We now compare their curvatures with the principal curvatures of the surface at the same point.}
\zwi{Geometry and speed.}
Set $w=v+v_{\theta\theta}>0$ and ${\Lambda}=\sqrt{1+v_x^2}$. For $Y=P_0+xe+vn+v_\theta n'$ we have $Y_x=e+v_xn+v_{x\theta}n'$ and $Y_\theta=wn'$. With $\nu=(n-v_xe)/{\Lambda}$, the two fundamental forms are
\[
 \begin{pmatrix}{\Lambda}^2+v_{x\theta}^2&w v_{x\theta}\\ w v_{x\theta}&w^2\end{pmatrix},
 \qquad
 \frac1{\Lambda}\begin{pmatrix}-v_{xx}&0\\ 0&w\end{pmatrix}.
\]
The principal curvatures are $a/\lambda,b/\lambda$, where $a,b,h,F$ are evaluated at the corresponding point of the normalized surface. Even for a moving normal, differentiation of $\langle Y,\nu\rangle=\lambda s(\nu,-\log\lambda)$ gives $\langle Y_\lambda,\nu\rangle=F$, since by $Y=\lambda(sn+\bar\nabla s)|_{n=\nu}$ the same term $\langle Y,\nu_\lambda\rangle$ appears on both sides. Using the normal curvatures of the two coordinate curves gives
\[
 -v_{xx}\ge \frac a\lambda {\Lambda}({\Lambda}^2+v_{x\theta}^2),\qquad
 \frac1{{\Lambda}w}\le\frac{2h}{\lambda},\qquad v_\lambda={\Lambda}F .
\]
From $a\ge F/(DC(F))$, $C(F)\le1$ and $F=h^6$ we deduce
\[
 \boxed{\begin{aligned}
 v_\lambda&\le\frac{D\lambda}{{\Lambda}^2}(-v_{xx})\le D\lambda(-v_{xx}),\\
 -v_{xx}&\ge\frac{{\Lambda}^3 F}{\lambda DC(F)}
            \ge\frac{\lambda^5}{64D\,C(F)\,{\Lambda}^3 w^6}.
 \end{aligned}} \tag{5.1}\label{eq:13}
\]
The first line requires only $F\le Da$. For the calculation at $\lambda>1$, any fixed segment in $K_0$ suffices. We use this fact in Section~\ref{teil16}.

To check the powers, consider the normalized unit sphere with section profile $v=\sqrt{\lambda^2-(x-1)^2}$. Then $\Lambda=\lambda/v$, $v_\lambda=\Lambda$ and $-v_{xx}=\Lambda^3/\lambda$.

\startsection{6}{B · Step 2 / Two weighted averages}{Angular and longitudinal weights}\label{teil6}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:sections:48}
\CFstep{3}{Choose weights}
Concavity in the axial variable and positivity of the angular weight will be used separately.
The inradius is at most one. A balanced measure of contact normals turns that fact into an initial estimate for the weighted mean of the sectional radius.

Let $z$ be the center of a largest ball contained in $K_0$. Such a center exists because the continuous function
\[
  z\longmapsto\min_{\nu\in\Sph}\big(s(\nu,0)-\langle z,\nu\rangle\big)
\]
attains its maximum on $K_0$. This maximum is the inradius $r$, so $0<r\le1$ by Section~\ref{teil1}. The normals at which the minimum is attained for $z$ form a compact set $\Gamma$.

\zwi{Balance of the contact normals.}
If the origin lay outside the convex hull of $\Gamma$, strict separation would give a unit vector $q$ and a number $\delta>0$ such that $\langle q,\nu\rangle>\delta$ on an open neighborhood of $\Gamma$. On its complement, the distances of the supporting planes from $z$ exceed $r$ by a uniformly positive amount. For sufficiently small $\varepsilon>0$, the distance from $z-\varepsilon q$ to each supporting plane would therefore exceed $r$. This contradicts maximality. The convex hull is compact here, since by Carathéodory's theorem four points suffice for any representation. Indeed, if more than four weights are positive, the corresponding points are affinely dependent. Varying the weights along this dependence until one first vanishes preserves both the sum and the barycenter.

Thus choose $n_j\in\Gamma$ and $m_j>0$ with $\sum m_j=1$ and $\sum m_j n_j=0$. Write $n_j=c_je+\beta_jn(\theta_j)$ with $\beta_j=\sqrt{1-c_j^2}$. When $\beta_j=0$, the angle is arbitrary. The two endpoints and the contact condition give
\[
 q_j:=s(n_j,0)-\langle P_0,n_j\rangle\ge L(c_j)_+,\qquad
 \sum m_jq_j=\sum m_j(r+\langle z-P_0,n_j\rangle)=r .
\]
From $\sum m_jc_j=0$ we obtain $\sum m_j|c_j|=2\sum m_j(c_j)_+\le2/L$. Since $\beta_j\ge1-|c_j|$, we have
\[
 J:=\sum m_j\beta_j\ge1-2/L,\qquad
 \mathfrak m:=J^{-1}\sum m_j\beta_j\,\delta_{\theta_j},\qquad \int n\dd\mathfrak m=0 .
\]
The probability measure $\mathfrak m$ receives no mass from indices with $\beta_j=0$. We nevertheless sum $xc_j+\beta_jv(x,\theta_j,1)\le q_j$ with weights $m_j$ over \emph{all} indices so that the term in $x$ cancels. Thus for every $x$ we have
\[
                   \int v(x,\theta,1)\dd\mathfrak m(\theta)\le r/J\le1/J. \tag{6.1}\label{eq:14}
\]

\zwi{A nonnegative convolution kernel.}
Define ${\mathsf g}$ on $[0,2\pi]$, extend it periodically, and define its convolution ${\mathsf k}$ by
\[
 {\mathsf g}(t)=\frac{(\pi-t)\sin t}{2\pi},\qquad
 {\mathsf k}(\theta)=\int {\mathsf g}(\theta-\phi)\dd\mathfrak m(\phi) .
\]
Both factors in the numerator change sign at $\pi$, so ${\mathsf g}\ge0$. Integration by parts gives $\int_0^{2\pi}{\mathsf g}\dd t=1$. On the open interval, ${\mathsf g}''+{\mathsf g}=-\cos t/\pi$. The function is continuous and its derivative jumps at zero from $-1/2$ to $1/2$. For any smooth periodic test function $\psi$, integrating twice by parts therefore gives
\[
 \int_0^{2\pi}{\mathsf g}(\psi''+\psi)\dd t
       =\psi(0)-\frac1\pi\int_0^{2\pi}\psi(t)\cos t\dd t .
\]

\stage{Balancing two averages}{The convolution turns the contact measure into an angular density. The longitudinal sine weight will control endpoint terms.}
\subsection{The convolution and the longitudinal weight}
The last identity states that ${\mathsf g}''+{\mathsf g}=\delta_0-\cos(t)/\pi$ on the circle. Since $\int n(\phi)\dd\mathfrak m(\phi)=0$, we have
\[
 \int\cos(\theta-\phi)\dd\mathfrak m(\phi)
 =\Big\langle n(\theta),\int n(\phi)\dd\mathfrak m(\phi)\Big\rangle=0 .
\]
Convolution with $\mathfrak m$ thus gives ${\mathsf k}''+{\mathsf k}=\mathfrak m$. Moreover, ${\mathsf k}$ is continuous and nonnegative with $\int_0^{2\pi}{\mathsf k}\dd\theta=1$. Substituting $\theta=t+\phi$ yields
\[
 \int_0^{2\pi} {\mathsf k}(\theta)n(\theta)\dd\theta
 =\int_0^{2\pi}{\mathsf g}(t)\left(\int n(t+\phi)\dd\mathfrak m(\phi)\right)\dd t=0,
\]
since the inner integral is the rotation of the vanishing first moment of $\mathfrak m$ through the angle $t$. Thus, even when $\mathfrak m$ consists of only two antipodal atoms, every smooth periodic function $v$ satisfies
\[
       \int_0^{2\pi}{\mathsf k}(v+v_{\theta\theta})\dd\theta=\int v\dd\mathfrak m .
\]

\location{averages}\zwi{Longitudinal weight.}
To integrate the first inequality in \eqref{eq:13} with respect to $x$, we choose the positive first Dirichlet eigenfunction on $(0,L)$ normalized to have integral one,
\[
 \zeta(x)=\frac\pi{2L}\sin(\pi x/L),\qquad
 -\zeta''=\frac{\pi^2}{L^2}\zeta,\qquad
 \zeta(0)=\zeta(L)=0 .
\]
From now on, $\av$ denotes the weighted average
\[
 \av[f]=\int_0^L\!\!\int_0^{2\pi}\zeta(x){\mathsf k}(\theta) f(x,\theta,\lambda)
                      \dd\theta\dd x .
\]
For $\lambda\ge1$ set
\[
 {I_v}(\lambda)=\av[v],\qquad
 {I_w}(\lambda)=\av[w]=\int_0^L\zeta(x)\!\int v(x,\theta,\lambda)\dd\mathfrak m(\theta)\dd x .
\]
The second representation of ${I_w}$ follows from the convolution identity at each interior point $x$. After integration it holds even for $\lambda=1$, since $w$ is positive in the interior and the right-hand side is finite by \eqref{eq:14}. In particular,
\[
 {I_w}(1)\le\frac{1}{1-2/L}\le\frac{400}{398}<1.006 .
\]

\zwi{Passage to the final body.}
Both the reference point $P_0+xe$ and the corresponding support point belong to $\widehat K(\lambda)$. Hence
\[
   0\le v(x,\theta,\lambda)\le\diam\widehat K(\lambda)\le\lambda L .
\]
For $1\le\lambda\le2$, the constant $2L$ therefore suffices as a dominating function. For each fixed $0<x<L$, Section~\ref{teil5} gives smooth dependence of $v$ on the variables down to $\lambda=1$. Dominated convergence applied to $v$ with both fixed angular measures ${\mathsf k}\dd\theta$ and $\mathfrak m$ shows that ${I_v}$ and ${I_w}$ are right-continuous at $\lambda=1$. This requires no bound on $w$ near the two tips.

For the antipodal measure $\mathfrak m=(\delta_0+\delta_\pi)/2$ the convolution gives ${\mathsf k}=|\sin\theta|/4$. Between its corners ${\mathsf k}$ satisfies the homogeneous equation and at each corner ${\mathsf k}^\prime$ jumps by $1/2$. This confirms ${\mathsf k}^{\prime\prime}+{\mathsf k}=\mathfrak m$ also in this degenerate case.

\startsection{7}{B · Step 2 / Bounds for the averages}{From projections to earlier sections}\label{teil7}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:sections:135}
\CFstep{4}{Bound both averages}
We now compare each earlier section with its projection to obtain simultaneous bounds on the two averages.
The inradius gave an upper bound on ${I_w}(1)$ via the contact measure. For ${I_v}(1)$ we need an estimate in every direction in $e^\perp$. To this end, consider the averaged support function
\[
             {\bar v}(\theta)=\int_0^L\zeta(x)v(x,\theta,1)\dd x .
\]
This is the support function of a compact convex body $Q$ in $e^\perp$. Indeed, define
\[
 Q=\{y\in e^\perp:\ \langle y,n(\theta)\rangle\le {\bar v}(\theta)
                                  \text{ for all }\theta\}.
\]
Since $0\le {\bar v}\le L$, the set $Q$ contains the origin and is bounded. On the middle third of $[0,L]$, the function $v(x,\theta,1)$ is continuous and positive for all angles, so ${\bar v}$ also has a positive lower bound. Thus $Q$ contains a disk of positive radius centered at the origin. Fix $\theta$ and let $y_\theta(x)$ denote the support point of the section in this direction, measured from $P_0+xe$. Then $y_\theta$ is smooth in the interior and $|y_\theta|\le L$. For every angle $\phi$ we have
\[
 \langle y_\theta(x),n(\phi)\rangle\le v(x,\phi,1)
\]
with equality at $\phi=\theta$. After integration, $\int_0^L\zeta y_\theta\dd x$ lies in $Q$ and attains the support value ${\bar v}(\theta)$ there.

\zwi{Width and projected area.}
Project $K_0$ onto the plane spanned by $e$ and $n(\theta)$. Projection preserves the coordinate $x$ relative to $P_0$. This coordinate ranges precisely from $0$ to $L$, since a point outside this strip would be more than $L$ from one of the endpoints of the diameter. The projected section at $x$ has length $v(x,\theta,1)+v(x,\theta+\pi,1)$. Denoting the projected area by $\mathcal A_\theta$ and using \eqref{eq:12}, we obtain
\[
 {\bar v}(\theta)+{\bar v}(\theta+\pi)
       \le\frac\pi{2L}\mathcal A_\theta
       \le\frac{0.665\,\pi^2D}{2L} .
\]
The right-hand side thus bounds $d_Q=\diam Q$.

\zwi{Smallest enclosing disk.}
The radius $\max_{y\in Q}|y-c_Q|$ is continuous in $c_Q$ and grows without bound as the center recedes to infinity. Choose a minimizing center $c_Q$ and denote the radius by $R$. For $R>0$, the center $c_Q$ lies in the convex hull of the contact points. Otherwise there would be a unit vector $q$ such that $\langle q,y-c_Q\rangle>0$ at every contact point. For small $\varepsilon>0$ the quantity
\[
 |y-c_Q-\varepsilon q|^2=|y-c_Q|^2-2\varepsilon\langle q,y-c_Q\rangle+\varepsilon^2
\]
would be uniformly less than $R^2$ near the contact points. On the compact remainder there is already a positive gap below $R^2$. This would contradict minimality.

By Carathéodory's theorem two or three contact points suffice. In the two-point case they are antipodal, so $2R\le d_Q$. In the triangular case none of the three successive angular gaps exceeds $\pi$, since otherwise all three points would lie in an open semicircle and their convex hull would exclude $c_Q$. At least one gap is $\ge2\pi/3$. Its chord has length at least $\sqrt3 R$. Thus in all cases $R\le d_Q/\sqrt3$.

\stage{Evolution of the averages}{The projection estimate supplies the initial value for \(I_v\). We propagate \go{averages}{both averages} to dilation three.}
\subsection{Evolution of the two averages}
Translating $Q$ by $-c_Q$ replaces ${\bar v}$ by ${\bar v}-\langle c_Q,n\rangle\le R$. Since the first moment of ${\mathsf k}\dd\theta$ vanishes, we obtain
\[
 {I_v}(1)=\int_0^{2\pi}{\mathsf k}\big({\bar v}-\langle c_Q,n\rangle\big)\dd\theta
       \le\frac{0.665\,\pi^2 D}{2\sqrt3 L}<6.13 .             \tag{7.1}\label{eq:15}
\]
In the last step we use \eqref{eq:11}, $\pi<22/7$ and $\sqrt3>1.73$. The fraction in \eqref{eq:15} is therefore less than $0.665\cdot(22/7)^2\cdot3.22/(2\cdot1.73)<6.13$.

\zwi{Boundary terms.}
For $\lambda>1$, Section~\ref{teil5} gives smoothness of $v$ up to both endpoints of the fixed interval. At a fixed angle, two integrations by parts yield
\[
 \begin{aligned}
 \int_0^L\zeta(-v_{xx})\dd x
    &=\big[-\zeta v_x+\zeta'v\big]_0^L-\int_0^L\zeta''v\dd x\\
    &=\frac{\pi^2}{L^2}
       \left(\int_0^L\zeta v\dd x-\frac{v(0)+v(L)}{2}\right)
    \le\frac{\pi^2}{L^2}\int_0^L\zeta v\dd x .
 \end{aligned}                                                    \tag{7.2}\label{eq:16}
\]
Here $\zeta'(0)=-\zeta'(L)=\pi^2/(2L^2)$ and the boundary values of $v$ are nonnegative. The first inequality in \eqref{eq:13} gives
\[
 \frac{\dd}{\dd\lambda}\int_0^L\zeta v\dd x
       \le D\lambda\int_0^L\zeta(-v_{xx})\dd x
       \le \kappa_D\lambda\int_0^L\zeta v\dd x .
\]
On compact subintervals of $\lambda>1$, all derivatives are bounded over the entire domain of integration. We may therefore differentiate under the angular integrals. For ${I_w}$ we use its representation as an average of $v$ from Section~\ref{teil6}. With $\mathfrak m$ we obtain ${I_w}'\le\kappa_D\lambda {I_w}$, and with ${\mathsf k}\dd\theta$ we similarly obtain ${I_v}'\le\kappa_D\lambda {I_v}$. Thus $e^{-\kappa_D\lambda^2/2}{I_w}$ and $e^{-\kappa_D\lambda^2/2}{I_v}$ are nonincreasing. By Section~\ref{teil6}, passing to the right-hand limit extends the comparison to $\lambda=1$.

\zwi{Values at time $\lambda=3$.}
The growth factor from $1$ to $3$ is at most $e^{4\kappa_D}<e^{0.32}<1.38$. Indeed, for $z=0.32$ the ratio of the next term to the current one is at most $z/10$ starting at degree nine, so
\[
 e^z\le\sum_{j=0}^8\frac{z^j}{j!}
                     +\frac{z^9}{9!(1-z/10)}<1.38 .
\]
Section~\ref{teil6} and \eqref{eq:15} give
\[
 {I_w}(3)<1.38\cdot1.006<1.39,\qquad
 {I_v}(3)<1.38\cdot6.13<8.5 .                                  \tag{7.3}\label{eq:17}
\]
At $\lambda=3$, the inequality $F\le v_\lambda$ thus gives $\av[F]\le {I_v}'(3)\le3\kappa_D {I_v}(3)<2.04$. Using $N^6\ge2800$, $2.04/2800<10^{-3}$ and the concavity of $C$, Jensen's inequality yields
\[
 \av[C(F)]\le C(\av[F])
    \le0.581+0.419\left(\frac{2.04}{2800}\right)^{5/6}<0.59 . \tag{7.4}\label{eq:18}
\]

\startsection{8}{B · Step 2 / The diameter contradiction}{A diameter less than four hundred}\label{teil8}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:sections:215}
\CFstep{5}{Contradiction}
Combining the two estimates at one length rules out \(L\ge400\).
At dilation three we have upper bounds for both averages. The lower curvature estimate in \eqref{eq:13} will force an incompatible lower bound.

All averages in this section are taken at $\lambda=3$. We first estimate the slope of the sections. Let $f$ be a continuous nonnegative concave function on $[0,L]$. For every $0<t<1$ the polygonal line through $(0,0)$, $(tL,f(tL))$ and $(L,0)$ lies below the graph of $f$. Integrating the two affine pieces with $y=x/L$ gives
\[
 \begin{aligned}
 \int_0^L\zeta f\dd x
 &\ge\frac{\pi f(tL)}2\left(
  \int_0^t\frac{y}{t}\sin(\pi y)\dd y+
  \int_t^1\frac{1-y}{1-t}\sin(\pi y)\dd y\right)\\
 &= f(tL)\frac{\sin(\pi t)}{2\pi t(1-t)}\ge\frac{f(tL)}2 .
 \end{aligned}
\]
Indeed, for $z=\pi\min(t,1-t)\le\pi/2$ we have $\sin z\ge z-z^3/6\ge z-z^2/\pi=\pi t(1-t)$ since $\pi^2<12$. The first inequality follows by integrating $\cos y=1-2\sin^2(y/2)\ge1-y^2/2$. Continuity extends the bound to the endpoint values of $f$. The total variation is at most $2\sup f$ because $f$ is nondecreasing up to a maximum and nonincreasing thereafter. On compact subintervals of $(0,L)$, the function $f$ is Lipschitz continuous. Integration on these subintervals and monotone convergence give
\[
 \int_0^L\zeta |f'|\dd x\le\frac{\pi}{2L}\,2\sup f
       \le\frac{2\pi}{L}\int_0^L\zeta f\dd x .
\]
For $y\ge0$ we have $2y/(1+y^2)\le1$, so $\log(1+y^2)\le y$. Applying the estimate to $f=v(\cdot,\theta,3)$, integrating against ${\mathsf k}\dd\theta$ and using \eqref{eq:17}, we obtain
\[
 3\av[\log {\Lambda}]\le\tfrac32\av[|v_x|]\le\frac{3\pi {I_v}(3)}L<0.21 . \tag{8.1}\label{eq:19}
\]

\zwi{The second curvature estimate.}
From \eqref{eq:16} and the second line of \eqref{eq:13} we obtain
\[
 \kappa_D {I_v}(3)\ge D\av[-v_{xx}]
        \ge\frac{243}{64}\av\!\left[\frac1{C(F){\Lambda}^3w^6}\right].
\]
All factors in the denominator are continuous and strictly positive on the compact domain of integration. Applying Jensen's inequality first to the exponential and then to the logarithm gives
\[
 \begin{aligned}
 \av\!\left[\frac1{C(F){\Lambda}^3w^6}\right]
 &\ge\exp\big(-\av[\log C(F)]-3\av[\log {\Lambda}]-6\av[\log w]\big)\\
 &\ge\frac{\exp(-3\av[\log {\Lambda}])}{\av[C(F)]\,{I_w}(3)^6}.
 \end{aligned}
\]
Using $e^{-0.21}\ge1-0.21$ together with \eqref{eq:11} and \eqref{eq:17}--\eqref{eq:19} gives the contradiction
\[
 0.68>\kappa_D {I_v}(3)>\frac{243\cdot0.79}{64\cdot0.59\cdot(1.39)^6}
       =\frac{299953125000000}{425540415376499}
       =0.704875763\ldots>0.70 .                                    \tag{8.2}\label{eq:20}
\]
Thus $L<400$. For the original eternal flow, \eqref{eq:4} gives
\[
 \boxed{\quad M^6\le7L<2800<(3.76)^6 .\quad}
\]
With $N=M$ in Section~\ref{teil3}, \eqref{eq:10} and \eqref{eq:5} also yield
$0.185<1/(1.43M)\le s\le L<400$ on every time slice.

\stage{A nearly maximal diameter}{Here the cutoff of \(400\) is obtained directly on the original solution. The argument does not require the supremum of diameter to be attained.}
\back{diam}{Lemma~\ref*{diam}}
\variante{diameter}{A second proof using a nearly maximal diameter}
We can dispense with the limiting flow in Section~\ref{teil4}. We retain the hypotheses of Theorem~\ref{rigidity} and use the barrier argument on p.\,\pageref{var:kontakt}. As in Section~\ref{teil1}, $L=\sup_\tau\diam K_\tau$ is finite. Suppose $L\ge400$. Translate to time zero a time slice of the original flow for which
\[
       l:=\diam K_0>\frac{999}{1000}L>399 .
\]
Two points realize its diameter. We must now keep track of the global bound and the length of the fixed segment separately, unlike in Section~\ref{teil4}.

\zwi{Global estimates.}
We still have $F\le7s\le7L$. Choose $N^6=7L$ and $D=N^5/0.58$. The bounds $\mathcal A_\Pi\le\pi L^2$ and $\av[F]\le L$ remain valid when integrating the projected areas in time. Thus \eqref{eq:12} holds with the same $D$. To pass to the limit at $\lambda=1$, we use $0\le v\le\lambda L\le 2L$ for $1\le\lambda\le2$.

\zwi{Estimates along the chosen segment.}
The cross sections in \eqref{eq:13} now range over $0\le x\le l$. Set $\zeta_l=\pi\sin(\pi x/l)/(2l)$ and form the averages ${I_w},{I_v}$ of Section~\ref{teil6} with this weight. The contact normals satisfy $\sum m_j|c_j|\le 2/l$. Since $D/L<3.22$, we have
\[
 \frac Dl<\frac{3220}{999}<3.224,\qquad
 \kappa_l=\frac{\pi^2D}{l^2}<\frac{(22/7)^2\,3.224}{399}<0.08.
\]
From \eqref{eq:14}, the width estimate and the planar enclosing disk argument we obtain
\[
 {I_w}(1)\le\frac{l}{l-2}<\frac{399}{397}<1.006,\qquad
 {I_v}(1)\le\frac{0.665\pi^2 D}{2\sqrt3\,l}
 <\frac{0.665(22/7)^2\,3.224}{2\cdot1.73}<6.13 .
\]
The boundary term in \eqref{eq:16} is now the nonpositive quantity $-\pi^2(v(0)+v(l))/(2l^2)$. Thus ${I_w}'\le\kappa_l\lambda {I_w}$ and ${I_v}'\le\kappa_l\lambda {I_v}$. The growth factor remains below $1.38$. Hence ${I_w}(3)<1.39$, ${I_v}(3)<8.5$ and $\av[F]\le3\kappa_l {I_v}(3)<2.04$. Since $N^6\ge2800$, we again have $\av[C(F)]<0.59$.

Comparison with the tent function gives $3\av[\log {\Lambda}]\le3\pi {I_v}(3)/l<3(22/7)\,8.5/399<0.21$. The lower bound in \eqref{eq:13} and the same applications of Jensen's inequality as in \eqref{eq:20} now give
\[
 0.68>\kappa_l {I_v}(3)\ge
 \frac{243\,e^{-3\av[\log {\Lambda}]}}{64\av[C(F)] {I_w}(3)^6}
 >\frac{243\cdot0.79}{64\cdot0.59\cdot1.39^6}>0.70 .
\]
Thus $L<400$ and $M^6\le7L<2800$, even when the supremum is not attained on the original orbit. \hfill$\square$

\startsection{9}{B · Step 2 / The reaction bound}{The reaction bound}\label{teil9}
The diameter estimate restricts the speed. Near very unequal curvatures the dependence on the speed in \eqref{eq:9} supplies an additional factor. Together these two estimates control the entropy reaction.

\begin{CFlemma}{\hyperref[cf:proof:12]{The reaction stays below one}}\label{react}\label{cf:item:12}
\CFhyp{Let $\partial K_\tau\subset\R^3$ be smooth, closed, connected and strictly convex for all $\tau\in\R$, satisfying $X_\tau=X-h^6\nu$, $e^{-\tau}K_\tau\to\{0\}$ and $a\ge c_*>0$. Write $a\le b$, $H=a+b$, $h=H/2$. Here $\nu$ is the outer normal and $a,b$ are the principal curvatures. Define the gap and cutoff by
\[
 d=(b-a)/H,\qquad G(d)=\max\{0,\,0.00072/(1-d)-0.015\}.
\]}
\CFcon At every point
\[
 h^{-7}>G(d),\qquad h^7G(d)<427/432 .
\]
\end{CFlemma}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:12}
\CFproofhead{cf:item:12}{Lemma~\ref*{cf:item:12}}
The entropy variation needs a strict margin below one. Combine the speed ceiling with the smaller-curvature barrier, retaining its dependence on the speed.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:sections:312}
Inserting the bounds from Lemmas~\ref{bar} and \ref{diam} removes the remaining geometric parameters.
We work under the hypotheses of Theorem~\ref{rigidity} through the end of Section~\ref{teil15}. Here $K=ab$ denotes the Gauss curvature and $\dd\mu$ the area element. Set
\[
  d=\frac{b-a}{H}\in[0,1),\qquad u=\log\frac{H^2}{4K}=-\log(1-d^2).
\]
The quantity $u$ is a smooth function of the Weingarten map even at umbilics. Write ${\varepsilon}=1-d$ and use the fixed bound $N=M$ in \eqref{eq:9}. For $v_{\rm rel}=h/M$ we obtain
\[
  \frac{{\varepsilon}}{2}=\frac aH\ge\frac{0.29\,v_{\rm rel}^5}{0.581+0.419\,v_{\rm rel}^5},
   \qquad v_{\rm rel}^5\le\frac{581{\varepsilon}}{580-419{\varepsilon}}.                                  \tag{9.1}\label{eq:21}
\]

The denominator is at least $161$. Let $\alpha_G=0.00072$, $\beta_G=0.015$ and
\[
  G(d)=\max\{0,\alpha_G/{\varepsilon}-\beta_G\}.
\]
We claim that
\[
  h^{-7}>
  3.76^{-7}\left(\frac{580-419{\varepsilon}}{581{\varepsilon}}\right)^{7/5}
        \ge G(d),\qquad
  \boxed{\quad h^7G(d)<427/432.\quad}                                     \tag{9.2}\label{eq:22}
\]
The first strict inequality follows from \eqref{eq:21} and $M<3.76$. For ${\varepsilon}\ge0.048$ we have $G=0$. On the remaining interval, $(v_{\rm rel}^7G)^5\le J({\varepsilon})$, where
\[
 J({\varepsilon})=\frac{581^7{\varepsilon}^2(\alpha_G-\beta_G {\varepsilon})^5}{(580-419{\varepsilon})^7}.
\]
\stage{The numerical margin at six}{The cutoff is zero outside \(0<\varepsilon<0.048\). On that interval we still have to control \(J\), the upper bound for \((v_{\rm rel}^7G)^5\).}
The function $J$ vanishes at both endpoints of $[0,0.048]$. In the interior,
\[
 \frac{J'({\varepsilon})}{J({\varepsilon})}
 =\frac{2\alpha_G\cdot580-(7\beta_G\cdot580-5\alpha_G\cdot419){\varepsilon}}
          {{\varepsilon}(\alpha_G-\beta_G {\varepsilon})(580-419{\varepsilon})} .
\]
The positive denominator and the unique zero of the linear numerator give a unique maximum at ${\varepsilon}_*=696/49493$. Substituting this value, clearing denominators and comparing positive integers gives
\[
 (94/25)^{35}J({\varepsilon}_*)<1,\qquad
 2800^{35}J({\varepsilon}_*)^6<(427/432)^{30}.
\]
Taking fifth roots in the first estimate gives the middle inequality in \eqref{eq:22}. For the second estimate we use $M^6<2800$ from Section~\ref{teil8}. Thus
\[
 (h^7G)^{30}\le M^{210}J({\varepsilon}_*)^6<2800^{35}J({\varepsilon}_*)^6<(427/432)^{30}.
\]
This proves \eqref{eq:22}. Section~\ref{teilA3} records the two rational comparisons. In what follows, $P,W,B$ are weight functions. Primes on these functions and on $S$ and $f$ denote differentiation with respect to $u$, even when the functions are expressed in terms of $d$.

\zwi{Dependence of the constants.} The choice of $400$ is tied to \eqref{eq:22}. Indeed, $F\le7s$ gives $M^6\le7L<7\cdot400=2800$. It is this number that enters the comparison involving $J$ with exponent $35$. Changing the diameter cutoff requires checking both \eqref{eq:20} and \eqref{eq:22} again. For the comparison constant, the calculation in Appendix~\ref{teilA3} gives
\[
 (0.98840)^{30}<2800^{35}J(\varepsilon_*)^6
              <(0.98841)^{30}<(427/432)^{30}.
\]
The lower bound concerns only the comparison constant.
\trail{\go{teilA3}{Numerical constants}\quad\go{sec15}{Use in the entropy estimate}}
\startsection{10}{B · Step 3 / First variation}{First variation of the entropy}\label{teil10}
The previous section dealt with terms containing no derivatives of curvature. We now compute the gradient terms of a whole family of weighted integrals before choosing the weight.

\phantomsection\label{def:Lsix}Assume first that $f$ is smooth. In this section and the next, integrals without a specified domain are taken over $\partial K_\tau$. For $m>0$ we consider
\[
      E_m(\tau)=\int_{\partial K_\tau}H^m f(u)\dd\mu,\qquad
      \mathcal L_6=64\partial_\tau-6H^5\Delta .
\]
We take all derivatives in the parametrization \eqref{eq:1}. In an orthonormal frame of principal directions, set, for $j\ne i$,
\[
 \begin{gathered}
 \xi=\xi_i=\lambda_i/H,\qquad {\mathfrak d}_i=2\xi-1,\qquad l_i=\nabla_i\log H,\\
 w_i=\nabla_i A_{ii}/\lambda_i,\quad v_i=\nabla_i A_{jj}/\lambda_j,
 \qquad Z_i=v_i-w_i .\end{gathered}
\]
In every sum over $i$, the symbol $\xi$ in the summand stands for $\xi_i$. In the definitions of $w_i$ and $v_i$ we use the components of the covariant derivative of $A$. There is no summation over $i$. We have ${\mathfrak d}_i=\pm d$ and
\[
 w_i=l_i-(1-\xi)Z_i,\qquad v_i=l_i+\xi Z_i,\qquad
                 \nabla_i u=-{\mathfrak d}_i Z_i .
\]
By the Codazzi equations, $\nabla_j A_{ij}=\nabla_i A_{jj}=\lambda_j v_i$. The two off-diagonal entries together contribute $2(1-\xi)v_i^2/\xi$ to the trace. Hence
\[
 \sum_k\tr(A^{-1}\nabla_k A\,A^{-1}\nabla_k A)
  =\sum_i\left[w_i^2+(2/\xi-1)v_i^2\right]
  =\sum_i\left[2l_i^2/\xi+2l_i Z_i+Z_i^2\right].
\]
For $r=\log H$, equation \eqref{eq:6} and the identity $u=2r-\log\det A-\log4$ give
\[
 \begin{aligned}
  \mathcal L_6 r&=-64+H^5|A|^2+36H^5\sum_i l_i^2,\\
  \mathcal L_6 u&=-5H^7d^2+6H^5\sum_i[(12-7/\xi)l_i^2-2l_iZ_i-Z_i^2],\\
 64\partial_\tau\dd\mu&=(128-H^7)\dd\mu .
 \end{aligned}                                                         \tag{10.1}\label{eq:23}
\]
For the second line we use the matrix equation
\[
 \mathcal L_6 A=-64A-5H^6 A^2+6H^5|A|^2A+30H^4\nabla H\otimes\nabla H.
\]

To compute $\mathcal L_6\log\det A$, we contract this equation with $A^{-1}$ and add $6H^5$ times the sum of traces above. In particular, contraction of the last term gives $30H^5\sum_i l_i^2/\xi$. The first variation of area under \eqref{eq:1} is $(2-FH)\dd\mu$.

\zwi{Variable diffusion coefficient.}
When integrating $\mathcal L_6(H^m f)$, we must account for the Laplacian term. On the closed surface we have
\[
 \int 6H^5\Delta(H^m f)\dd\mu
       =-30\int H^{m+5}\sum_i l_i(m f l_i-{\mathfrak d}_i f' Z_i)\dd\mu .
\]
The factor $5$ from differentiating the diffusion coefficient also enters the mixed term in the next formula.

\startsection{11}{B · Step 3 / Redistributing gradients}{A weighted divergence}\label{teil11}
Integration by parts gives a freedom that is absent in a pointwise test. The next identity moves terms between the reaction and the quadratic forms without changing the derivative of the integral.

The chain rule gives
\[
 \begin{aligned}
 H^{-m}\mathcal L_6(H^m f)={}&mf\,\mathcal L_6 r+ f'\mathcal L_6 u\\
 &-6H^5\sum_i(m^2f l_i^2-2m{\mathfrak d}_i f' l_i Z_i+d^2 f''Z_i^2).
 \end{aligned}
\]
Combining this with \eqref{eq:23} and the integration by parts in Section~\ref{teil10}, we obtain
\[
 \begin{aligned}
 64 E_m'={}&\int H^{m+7}
 \left[\big(\tfrac m2 f-5 f'\big)d^2+
             \big(\tfrac m2-1\big)f(1-h^{-7})\right]\dd\mu\\
 &-6\int H^{m+5}\sum_i
              (G_{0i}l_i^2+G_{1i}l_iZ_i+G_{2i}Z_i^2)\dd\mu ,
 \end{aligned}                                                         \tag{11.1}\label{eq:24}
\]
where the prime on $E_m$ denotes differentiation in time and
\[
 \begin{aligned}
 G_{0i}&=m(m-1)f+(7/\xi-12)f',\\
 G_{1i}&=[2-(2m+5){\mathfrak d}_i]f',\\
 G_{2i}&=f'+d^2f'' .
 \end{aligned}
\]
In the reaction term we used $|A|^2/H^2=(1+d^2)/2$ and $h^{-7}=128/H^7$. The coefficient $m(m-1)$ comes from $m^2-6m+5m$, where $5m$ is due to the variable diffusion coefficient.

\zwi{Modifying the coefficients.}
We can change the coefficients in \eqref{eq:24} by adding the integral of a divergence. We seek a geometric term depending only on $H$ and $d$, with the remaining terms quadratic in the same variables $l_i,Z_i$. In dimension two the vector field
\[
        V=A\nabla H-\tfrac12\nabla|A|^2
\]
meets both requirements. The freedom to choose the multiplier in the ensuing integration by parts is essential to the construction of the entropy weight.

\stage{A divergence with zero integral}{The following identity lets us alter the individual gradient coefficients while leaving the total variation unchanged.}
\subsection{The weighted divergence formula}

\zwi{An integral identity from geometry.}
The Codazzi equations give $\dv A=\nabla H$. By the Simons identity $\Delta A=\nabla^2 H+HA^2-|A|^2A$, we have
\[
 \begin{aligned}
  \dv(A\nabla H)&=|\nabla H|^2+\langle A,\nabla^2 H\rangle,\\
  \tfrac12\Delta |A|^2&=|\nabla A|^2+\langle A,\nabla^2 H\rangle+
                   H\tr(A^3)-|A|^4 .
 \end{aligned}
\]
The last two terms satisfy $(a+b)(a^3+b^3)-(a^2+b^2)^2=K(b-a)^2$. Moreover, $V_i=(\lambda_i-\lambda_j)\nabla_i A_{jj}$. Thus
\[
 \dv V=|\nabla H|^2-|\nabla A|^2-KH^2d^2,\qquad
              V_i/K=({\mathfrak d}_i/\xi)v_i .
\]
The full symmetry of the three-tensor $\nabla A$ gives
\[
 |\nabla A|^2=\sum_i(\lambda_i^2w_i^2+3\lambda_j^2v_i^2).
\]
Since $H_i=\lambda_iw_i+\lambda_jv_i$, subtraction yields
\[
    \frac{|\nabla H|^2-|\nabla A|^2}{K}
   =\sum_i\left(2w_i v_i-\frac{2(1-\xi)}{\xi}v_i^2\right).
\]
For an auxiliary function $B(u)$, the derivative of the weight is
\[
  \nabla_i(H^{m+5} B/K)
   =\frac{H^{m+5}}K[(m+3)B l_i-(B+B'){\mathfrak d}_i Z_i].
\]
The integral of $\dv(H^{m+5} B V/K)$ vanishes. Moving the term containing $d^2$ to the left and factoring out $H^{m+5}$ leaves, for each direction, the expression
\[
 B\left(2w_iv_i-\frac{2(1-\xi)}{\xi}v_i^2\right)
 +[(m+3)Bl_i-(B+B'){\mathfrak d}_i Z_i]\,\frac{{\mathfrak d}_i}{\xi}v_i .
\]
Substituting $w_i=l_i-(1-\xi)Z_i$ and $v_i=l_i+\xi Z_i$ gives
\[
 \int H^{m+7} B d^2\dd\mu
 =\int H^{m+5}\sum_i
          (U_{0i}l_i^2+U_{1i}l_i Z_i+U_{2i}Z_i^2)\dd\mu ,           \tag{11.2}\label{eq:25}
\]
\[
 \begin{aligned}
 U_{0i}&=(m+5)B{\mathfrak d}_i/\xi,\\
 U_{1i}&=((m+7){\mathfrak d}_i-2)B-(B+B')d^2/\xi,\\
 U_{2i}&=-B-d^2B'.
 \end{aligned}
\]
Here we used $4\xi(1-\xi)+d^2=1$.

\startsection{12}{B · Step 3 / Choosing the degree}{Choosing the homogeneity}\label{teil12}
We choose the degree and weight to make the integrated reaction negative and the matrices of gradient coefficients positive. These are separate sign requirements.

We take $m=20$ and write $E=E_{20}$. For $u>0$ we use positive functions $P,S,W$ satisfying
\[
 f=PW,\qquad f'=SW,\qquad B=(S-1)W.
\]
Thus $W=f'-B$. We define the logarithmic derivative and an auxiliary quantity by
\[
   \ell=\frac{W'}{W}=\frac{S-P'}{P},\qquad
   R_f=(1-S)(1+\ell)-S',\qquad B+B'=-R_f W .                             \tag{12.1}\label{eq:26}
\]
To the right-hand side of \eqref{eq:24} we add six times the left-hand side of \eqref{eq:25} and subtract six times its right-hand side. Since $10f-5f'+6B=10f+f'-6W$, we obtain
\[
\boxed{\begin{aligned}
 64\frac{\dd E}{\dd\tau}
   ={}&\int H^{27} W\big[(10P+S-6)d^2+9P(1-h^{-7})\big]\dd\mu\\
     &-6\int H^{25} W\sum_i
        \left(\mathcal A_i l_i^2+\mathcal B_i l_i Z_i+\mathcal C Z_i^2\right)
                                \dd\mu .
\end{aligned}}                                                        \tag{12.2}\label{eq:27}
\]
The three coefficients are
\[
 \begin{aligned}
   \mathcal A_i&=380P+2S+(18S-25){\mathfrak d}_i/\xi,\\
   \mathcal B_i&=2-(27+18S){\mathfrak d}_i+d^2R_f/\xi,\\
   \mathcal C&=1+d^2\ell .
 \end{aligned}                                                        \tag{12.3}\label{eq:28}
\]
For example, the coefficient of $S$ in $\mathcal A_i$ follows from $7/\xi-12+25{\mathfrak d}_i/\xi=2+18{\mathfrak d}_i/\xi$. In the mixed term, $\mathcal B_i$ is the full coefficient of the product $l_i Z_i$.

\zwi{Sufficient inequalities.}
In view of \eqref{eq:22}, for $0<d<1$ it suffices to verify the three conditions
\[
 \begin{aligned}
 (10P+S-6)d^2+9P(1-G)&\le0,\\
 \mathcal A_i>0,\quad\mathcal C&>0,\\
 4\mathcal A_i\mathcal C-\mathcal B_i^2&>0
 \end{aligned}                                                        \tag{12.4}\label{eq:29}
\]
for both signs of ${\mathfrak d}_i$. Since $P>0$ and $h^{-7}>G$, the reaction term in \eqref{eq:27} is then strictly negative wherever $d>0$. In the next sections we construct the functions and establish their regularity at $d=0$ and at the junctions.

\startsection{13}{B · Step 3 / The entropy profiles}{The entropy profiles}\label{teil13}
The preceding conditions involve two one-variable functions. The following profiles make the reaction estimate explicit and give polynomial tests for the gradient terms.

All terminating decimals denote the corresponding rational numbers. With $d=\sqrt{1-e^{-u}}$ we define
\[
 S(d)=
 \begin{cases}
 0.9+2.22d-3.2d^2 &0\le d\le0.7,\\
 1.586-d &0.7\le d\le0.806,\\
 0.78 &0.806\le d\le0.984,\\
 0.78+4(d-0.984)&0.984\le d\le0.989,\\
 1-\dfrac{200}{11}(1-d)&0.989\le d<1 .
 \end{cases}                                                          \tag{13.1}\label{eq:30}
\]
The second profile uses the function $G$ from \eqref{eq:22}. Set
\[
 P(d)=
 \begin{cases}
 \displaystyle\frac{(6-S)d^2}{10d^2+9(1-G)}
                         &0\le d\le0.989,\\[6pt]
 \displaystyle P_*=\frac{139871303}{503995775}&0.989\le d<1.
 \end{cases}                                                          \tag{13.2}\label{eq:31}
\]
Both profiles are continuous. At the last junction, $S=4/5$ and the fraction in the first line equals $P_*$ exactly. In the first range we have $G\le G(0.989)<1$. In particular, $P>0$ for every $d>0$.

\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{The first profile rises, falls to a plateau and finally tends to one. The second profile rises from zero and is frozen at 0.989.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.35){First profile \(S\)};
\draw[axis,-Stealth] (0,2.95)--(0,0)--(5.43,0) node[right]{\(d\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (3.675,0)--++(0,-.045) node[below]{\(0.7\)};
\draw[axis] (5.25,0)--++(0,-.045) node[below]{\(1\)};
\draw[draw=Navy!22] (0,1)--(5.25,1);\node[left] at (0,1){\(0.5\)};
\draw[draw=Navy!22] (0,2)--(5.25,2);\node[left] at (0,2){\(1\)};
\draw[guide] (3.675,0)--(3.675,2.8);\draw[curve] plot coordinates {(0.00000,1.80000) (0.05654,1.84707) (0.11308,1.89266) (0.16962,1.93677) (0.22615,1.97939) (0.28269,2.02052) (0.33923,2.06017) (0.39577,2.09834) (0.45231,2.13502) (0.50885,2.17022) (0.56538,2.20393) (0.62192,2.23616) (0.67846,2.26690) (0.73500,2.29616) (0.79154,2.32393) (0.84808,2.35022) (0.90462,2.37503) (0.96115,2.39835) (1.01769,2.42019) (1.07423,2.44054) (1.13077,2.45941) (1.18731,2.47679) (1.24385,2.49269) (1.30038,2.50710) (1.35692,2.52003) (1.41346,2.53148) (1.47000,2.54144) (1.52654,2.54992) (1.58308,2.55691) (1.63962,2.56242) (1.69615,2.56644) (1.75269,2.56898) (1.80923,2.57003) (1.86577,2.56960) (1.92231,2.56768) (1.97885,2.56428) (2.03538,2.55940) (2.09192,2.55303) (2.14846,2.54518) (2.20500,2.53584) (2.26154,2.52502) (2.31808,2.51271) (2.37462,2.49892) (2.43115,2.48364) (2.48769,2.46688) (2.54423,2.44864) (2.60077,2.42891) (2.65731,2.40770) (2.71385,2.38500) (2.77038,2.36082) (2.82692,2.33515) (2.88346,2.30800) (2.94000,2.27936) (2.99654,2.24924) (3.05308,2.21763) (3.10962,2.18454) (3.16615,2.14997) (3.22269,2.11391) (3.27923,2.07637) (3.33577,2.03734) (3.39231,1.99683) (3.44885,1.95483) (3.50538,1.91135) (3.56192,1.86638) (3.61846,1.81993) (3.67500,1.77200)};\draw[curve] plot coordinates {(3.67500,1.77200) (3.68356,1.76874) (3.69212,1.76548) (3.70068,1.76222) (3.70925,1.75895) (3.71781,1.75569) (3.72637,1.75243) (3.73493,1.74917) (3.74349,1.74591) (3.75205,1.74265) (3.76062,1.73938) (3.76918,1.73612) (3.77774,1.73286) (3.78630,1.72960) (3.79486,1.72634) (3.80342,1.72308) (3.81198,1.71982) (3.82055,1.71655) (3.82911,1.71329) (3.83767,1.71003) (3.84623,1.70677) (3.85479,1.70351) (3.86335,1.70025) (3.87192,1.69698) (3.88048,1.69372) (3.88904,1.69046) (3.89760,1.68720) (3.90616,1.68394) (3.91472,1.68068) (3.92328,1.67742) (3.93185,1.67415) (3.94041,1.67089) (3.94897,1.66763) (3.95753,1.66437) (3.96609,1.66111) (3.97465,1.65785) (3.98322,1.65458) (3.99178,1.65132) (4.00034,1.64806) (4.00890,1.64480) (4.01746,1.64154) (4.02602,1.63828) (4.03458,1.63502) (4.04315,1.63175) (4.05171,1.62849) (4.06027,1.62523) (4.06883,1.62197) (4.07739,1.61871) (4.08595,1.61545) (4.09452,1.61218) (4.10308,1.60892) (4.11164,1.60566) (4.12020,1.60240) (4.12876,1.59914) (4.13732,1.59588) (4.14588,1.59262) (4.15445,1.58935) (4.16301,1.58609) (4.17157,1.58283) (4.18013,1.57957) (4.18869,1.57631) (4.19725,1.57305) (4.20582,1.56978) (4.21438,1.56652) (4.22294,1.56326) (4.23150,1.56000)};\draw[curve] plot coordinates {(4.23150,1.56000) (4.24329,1.56000) (4.25508,1.56000) (4.26688,1.56000) (4.27867,1.56000) (4.29046,1.56000) (4.30225,1.56000) (4.31405,1.56000) (4.32584,1.56000) (4.33763,1.56000) (4.34942,1.56000) (4.36122,1.56000) (4.37301,1.56000) (4.38480,1.56000) (4.39659,1.56000) (4.40838,1.56000) (4.42018,1.56000) (4.43197,1.56000) (4.44376,1.56000) (4.45555,1.56000) (4.46735,1.56000) (4.47914,1.56000) (4.49093,1.56000) (4.50272,1.56000) (4.51452,1.56000) (4.52631,1.56000) (4.53810,1.56000) (4.54989,1.56000) (4.56168,1.56000) (4.57348,1.56000) (4.58527,1.56000) (4.59706,1.56000) (4.60885,1.56000) (4.62065,1.56000) (4.63244,1.56000) (4.64423,1.56000) (4.65602,1.56000) (4.66782,1.56000) (4.67961,1.56000) (4.69140,1.56000) (4.70319,1.56000) (4.71498,1.56000) (4.72678,1.56000) (4.73857,1.56000) (4.75036,1.56000) (4.76215,1.56000) (4.77395,1.56000) (4.78574,1.56000) (4.79753,1.56000) (4.80932,1.56000) (4.82112,1.56000) (4.83291,1.56000) (4.84470,1.56000) (4.85649,1.56000) (4.86828,1.56000) (4.88008,1.56000) (4.89187,1.56000) (4.90366,1.56000) (4.91545,1.56000) (4.92725,1.56000) (4.93904,1.56000) (4.95083,1.56000) (4.96262,1.56000) (4.97442,1.56000) (4.98621,1.56000) (4.99800,1.56000)};\draw[curve] plot coordinates {(4.99800,1.56000) (5.00058,1.56000) (5.00317,1.56000) (5.00575,1.56000) (5.00834,1.56000) (5.01092,1.56000) (5.01351,1.56000) (5.01609,1.56000) (5.01868,1.56000) (5.02126,1.56000) (5.02385,1.56000) (5.02643,1.56000) (5.02902,1.56000) (5.03160,1.56000) (5.03418,1.56000) (5.03677,1.56000) (5.03935,1.56000) (5.04194,1.56000) (5.04452,1.56000) (5.04711,1.56000) (5.04969,1.56000) (5.05228,1.56000) (5.05486,1.56000) (5.05745,1.56000) (5.06003,1.56000) (5.06262,1.56000) (5.06520,1.56000) (5.06778,1.56000) (5.07037,1.56000) (5.07295,1.56000) (5.07554,1.56000) (5.07812,1.56000) (5.08071,1.56000) (5.08329,1.56000) (5.08588,1.56000) (5.08846,1.56000) (5.09105,1.56000) (5.09363,1.56000) (5.09622,1.56000) (5.09880,1.56000) (5.10138,1.56000) (5.10397,1.56000) (5.10655,1.56000) (5.10914,1.56000) (5.11172,1.56000) (5.11431,1.56000) (5.11689,1.56000) (5.11948,1.56000) (5.12206,1.56000) (5.12465,1.56000) (5.12723,1.56000) (5.12982,1.56000) (5.13240,1.56000) (5.13498,1.56000) (5.13757,1.56000) (5.14015,1.56000) (5.14274,1.56000) (5.14532,1.56000) (5.14791,1.56000) (5.15049,1.56000) (5.15308,1.56000) (5.15566,1.56000) (5.15825,1.56000) (5.16083,1.56000) (5.16342,1.56000) (5.16600,1.56000)};\draw[curve] plot coordinates {(5.16600,1.56000) (5.16640,1.56062) (5.16681,1.56123) (5.16721,1.56185) (5.16762,1.56246) (5.16802,1.56308) (5.16842,1.56369) (5.16883,1.56431) (5.16923,1.56492) (5.16963,1.56554) (5.17004,1.56615) (5.17044,1.56677) (5.17085,1.56738) (5.17125,1.56800) (5.17165,1.56862) (5.17206,1.56923) (5.17246,1.56985) (5.17287,1.57046) (5.17327,1.57108) (5.17367,1.57169) (5.17408,1.57231) (5.17448,1.57292) (5.17488,1.57354) (5.17529,1.57415) (5.17569,1.57477) (5.17610,1.57538) (5.17650,1.57600) (5.17690,1.57662) (5.17731,1.57723) (5.17771,1.57785) (5.17812,1.57846) (5.17852,1.57908) (5.17892,1.57969) (5.17933,1.58031) (5.17973,1.58092) (5.18013,1.58154) (5.18054,1.58215) (5.18094,1.58277) (5.18135,1.58338) (5.18175,1.58400) (5.18215,1.58462) (5.18256,1.58523) (5.18296,1.58585) (5.18337,1.58646) (5.18377,1.58708) (5.18417,1.58769) (5.18458,1.58831) (5.18498,1.58892) (5.18538,1.58954) (5.18579,1.59015) (5.18619,1.59077) (5.18660,1.59138) (5.18700,1.59200) (5.18740,1.59262) (5.18781,1.59323) (5.18821,1.59385) (5.18862,1.59446) (5.18902,1.59508) (5.18942,1.59569) (5.18983,1.59631) (5.19023,1.59692) (5.19063,1.59754) (5.19104,1.59815) (5.19144,1.59877) (5.19185,1.59938) (5.19225,1.60000)};\draw[curve] plot coordinates {(5.19225,1.60000) (5.19314,1.60615) (5.19403,1.61231) (5.19492,1.61846) (5.19580,1.62462) (5.19669,1.63077) (5.19758,1.63692) (5.19847,1.64308) (5.19936,1.64923) (5.20025,1.65538) (5.20113,1.66154) (5.20202,1.66769) (5.20291,1.67385) (5.20380,1.68000) (5.20469,1.68615) (5.20558,1.69231) (5.20647,1.69846) (5.20735,1.70462) (5.20824,1.71077) (5.20913,1.71692) (5.21002,1.72308) (5.21091,1.72923) (5.21180,1.73538) (5.21268,1.74154) (5.21357,1.74769) (5.21446,1.75385) (5.21535,1.76000) (5.21624,1.76615) (5.21713,1.77231) (5.21802,1.77846) (5.21890,1.78462) (5.21979,1.79077) (5.22068,1.79692) (5.22157,1.80308) (5.22246,1.80923) (5.22335,1.81538) (5.22423,1.82154) (5.22512,1.82769) (5.22601,1.83385) (5.22690,1.84000) (5.22779,1.84615) (5.22868,1.85231) (5.22957,1.85846) (5.23045,1.86462) (5.23134,1.87077) (5.23223,1.87692) (5.23312,1.88308) (5.23401,1.88923) (5.23490,1.89538) (5.23578,1.90154) (5.23667,1.90769) (5.23756,1.91385) (5.23845,1.92000) (5.23934,1.92615) (5.24023,1.93231) (5.24112,1.93846) (5.24200,1.94462) (5.24289,1.95077) (5.24378,1.95692) (5.24467,1.96308) (5.24556,1.96923) (5.24645,1.97538) (5.24733,1.98154) (5.24822,1.98769) (5.24911,1.99385) (5.25000,2.00000)};\filldraw[goldpoint] (3.67500,1.77200) circle(2.5pt) ;\draw[fill=white,draw=Navy] (5.25,2) circle(2pt);\end{scope}
\begin{scope}[shift={(7,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.35){Second profile \(P\)};
\draw[axis,-Stealth] (0,2.95)--(0,0)--(5.43,0) node[right]{\(d\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (3.675,0)--++(0,-.045) node[below]{\(0.7\)};
\draw[axis] (5.25,0)--++(0,-.045) node[below]{\(1\)};
\draw[draw=Navy!22] (0,0.933333)--(5.25,0.933333);\node[left] at (0,0.933333){\(0.1\)};
\draw[draw=Navy!22] (0,1.86667)--(5.25,1.86667);\node[left] at (0,1.86667){\(0.2\)};
\draw[draw=Navy!22] (0,2.8)--(5.25,2.8);\node[left] at (0,2.8){\(0.3\)};
\draw[guide] (3.675,0)--(3.675,2.8);\draw[curve] plot coordinates {(0.00000,0.00000) (0.05654,0.00061) (0.11308,0.00243) (0.16962,0.00544) (0.22615,0.00962) (0.28269,0.01495) (0.33923,0.02142) (0.39577,0.02899) (0.45231,0.03766) (0.50885,0.04739) (0.56538,0.05816) (0.62192,0.06996) (0.67846,0.08275) (0.73500,0.09652) (0.79154,0.11124) (0.84808,0.12689) (0.90462,0.14344) (0.96115,0.16088) (1.01769,0.17917) (1.07423,0.19830) (1.13077,0.21824) (1.18731,0.23897) (1.24385,0.26047) (1.30038,0.28271) (1.35692,0.30568) (1.41346,0.32935) (1.47000,0.35370) (1.52654,0.37871) (1.58308,0.40436) (1.63962,0.43063) (1.69615,0.45751) (1.75269,0.48497) (1.80923,0.51300) (1.86577,0.54158) (1.92231,0.57069) (1.97885,0.60033) (2.03538,0.63047) (2.09192,0.66110) (2.14846,0.69222) (2.20500,0.72379) (2.26154,0.75582) (2.31808,0.78830) (2.37462,0.82120) (2.43115,0.85453) (2.48769,0.88827) (2.54423,0.92242) (2.60077,0.95696) (2.65731,0.99189) (2.71385,1.02721) (2.77038,1.06290) (2.82692,1.09897) (2.88346,1.13540) (2.94000,1.17220) (2.99654,1.20936) (3.05308,1.24687) (3.10962,1.28474) (3.16615,1.32296) (3.22269,1.36152) (3.27923,1.40044) (3.33577,1.43970) (3.39231,1.47932) (3.44885,1.51927) (3.50538,1.55958) (3.56192,1.60023) (3.61846,1.64124) (3.67500,1.68259)};\draw[curve] plot coordinates {(3.67500,1.68259) (3.68356,1.68820) (3.69212,1.69381) (3.70068,1.69942) (3.70925,1.70503) (3.71781,1.71063) (3.72637,1.71624) (3.73493,1.72184) (3.74349,1.72744) (3.75205,1.73304) (3.76062,1.73863) (3.76918,1.74423) (3.77774,1.74982) (3.78630,1.75541) (3.79486,1.76099) (3.80342,1.76658) (3.81198,1.77216) (3.82055,1.77774) (3.82911,1.78332) (3.83767,1.78890) (3.84623,1.79447) (3.85479,1.80004) (3.86335,1.80561) (3.87192,1.81118) (3.88048,1.81675) (3.88904,1.82231) (3.89760,1.82787) (3.90616,1.83342) (3.91472,1.83898) (3.92328,1.84453) (3.93185,1.85008) (3.94041,1.85563) (3.94897,1.86117) (3.95753,1.86671) (3.96609,1.87225) (3.97465,1.87779) (3.98322,1.88332) (3.99178,1.88885) (4.00034,1.89438) (4.00890,1.89990) (4.01746,1.90542) (4.02602,1.91094) (4.03458,1.91646) (4.04315,1.92197) (4.05171,1.92748) (4.06027,1.93299) (4.06883,1.93849) (4.07739,1.94399) (4.08595,1.94949) (4.09452,1.95498) (4.10308,1.96047) (4.11164,1.96596) (4.12020,1.97144) (4.12876,1.97692) (4.13732,1.98240) (4.14588,1.98788) (4.15445,1.99335) (4.16301,1.99881) (4.17157,2.00428) (4.18013,2.00974) (4.18869,2.01520) (4.19725,2.02065) (4.20582,2.02610) (4.21438,2.03155) (4.22294,2.03699) (4.23150,2.04243)};\draw[curve] plot coordinates {(4.23150,2.04243) (4.24329,2.04904) (4.25508,2.05563) (4.26688,2.06221) (4.27867,2.06878) (4.29046,2.07533) (4.30225,2.08187) (4.31405,2.08840) (4.32584,2.09492) (4.33763,2.10143) (4.34942,2.10792) (4.36122,2.11439) (4.37301,2.12086) (4.38480,2.12731) (4.39659,2.13375) (4.40838,2.14018) (4.42018,2.14659) (4.43197,2.15299) (4.44376,2.15938) (4.45555,2.16576) (4.46735,2.17212) (4.47914,2.17846) (4.49093,2.18480) (4.50272,2.19112) (4.51452,2.19743) (4.52631,2.20373) (4.53810,2.21001) (4.54989,2.21628) (4.56168,2.22253) (4.57348,2.22877) (4.58527,2.23500) (4.59706,2.24122) (4.60885,2.24742) (4.62065,2.25361) (4.63244,2.25978) (4.64423,2.26595) (4.65602,2.27210) (4.66782,2.27823) (4.67961,2.28435) (4.69140,2.29046) (4.70319,2.29655) (4.71498,2.30264) (4.72678,2.30870) (4.73857,2.31476) (4.75036,2.32080) (4.76215,2.32682) (4.77395,2.33284) (4.78574,2.33884) (4.79753,2.34482) (4.80932,2.35080) (4.82112,2.35675) (4.83291,2.36270) (4.84470,2.36863) (4.85649,2.37455) (4.86828,2.38045) (4.88008,2.38634) (4.89187,2.39222) (4.90366,2.39809) (4.91545,2.40394) (4.92725,2.40977) (4.93904,2.41559) (4.95083,2.42140) (4.96262,2.42720) (4.97442,2.43298) (4.98621,2.43875) (4.99800,2.44450)};\draw[curve] plot coordinates {(4.99800,2.44450) (5.00058,2.44595) (5.00317,2.44740) (5.00575,2.44886) (5.00834,2.45032) (5.01092,2.45178) (5.01351,2.45325) (5.01609,2.45472) (5.01868,2.45619) (5.02126,2.45767) (5.02385,2.45916) (5.02643,2.46064) (5.02902,2.46214) (5.03160,2.46364) (5.03418,2.46514) (5.03677,2.46665) (5.03935,2.46816) (5.04194,2.46969) (5.04452,2.47121) (5.04711,2.47275) (5.04969,2.47429) (5.05228,2.47584) (5.05486,2.47739) (5.05745,2.47895) (5.06003,2.48052) (5.06262,2.48210) (5.06520,2.48369) (5.06778,2.48529) (5.07037,2.48690) (5.07295,2.48851) (5.07554,2.49014) (5.07812,2.49178) (5.08071,2.49343) (5.08329,2.49509) (5.08588,2.49677) (5.08846,2.49846) (5.09105,2.50016) (5.09363,2.50188) (5.09622,2.50361) (5.09880,2.50536) (5.10138,2.50713) (5.10397,2.50892) (5.10655,2.51073) (5.10914,2.51255) (5.11172,2.51440) (5.11431,2.51627) (5.11689,2.51817) (5.11948,2.52009) (5.12206,2.52204) (5.12465,2.52402) (5.12723,2.52603) (5.12982,2.52808) (5.13240,2.53016) (5.13498,2.53228) (5.13757,2.53443) (5.14015,2.53664) (5.14274,2.53889) (5.14532,2.54119) (5.14791,2.54355) (5.15049,2.54596) (5.15308,2.54845) (5.15566,2.55100) (5.15825,2.55362) (5.16083,2.55633) (5.16342,2.55913) (5.16600,2.56202)};\draw[curve] plot coordinates {(5.16600,2.56202) (5.16640,2.56234) (5.16681,2.56265) (5.16721,2.56297) (5.16762,2.56329) (5.16802,2.56361) (5.16842,2.56393) (5.16883,2.56426) (5.16923,2.56459) (5.16963,2.56492) (5.17004,2.56526) (5.17044,2.56560) (5.17085,2.56594) (5.17125,2.56629) (5.17165,2.56663) (5.17206,2.56699) (5.17246,2.56734) (5.17287,2.56770) (5.17327,2.56806) (5.17367,2.56843) (5.17408,2.56880) (5.17448,2.56917) (5.17488,2.56954) (5.17529,2.56992) (5.17569,2.57031) (5.17610,2.57069) (5.17650,2.57108) (5.17690,2.57148) (5.17731,2.57188) (5.17771,2.57228) (5.17812,2.57269) (5.17852,2.57310) (5.17892,2.57351) (5.17933,2.57393) (5.17973,2.57436) (5.18013,2.57479) (5.18054,2.57522) (5.18094,2.57566) (5.18135,2.57610) (5.18175,2.57655) (5.18215,2.57700) (5.18256,2.57746) (5.18296,2.57792) (5.18337,2.57839) (5.18377,2.57886) (5.18417,2.57934) (5.18458,2.57983) (5.18498,2.58032) (5.18538,2.58081) (5.18579,2.58131) (5.18619,2.58182) (5.18660,2.58233) (5.18700,2.58285) (5.18740,2.58338) (5.18781,2.58391) (5.18821,2.58445) (5.18862,2.58499) (5.18902,2.58555) (5.18942,2.58611) (5.18983,2.58667) (5.19023,2.58725) (5.19063,2.58783) (5.19104,2.58842) (5.19144,2.58901) (5.19185,2.58962) (5.19225,2.59023)};\draw[curve] plot coordinates {(5.19225,2.59023) (5.19314,2.59023) (5.19403,2.59023) (5.19492,2.59023) (5.19580,2.59023) (5.19669,2.59023) (5.19758,2.59023) (5.19847,2.59023) (5.19936,2.59023) (5.20025,2.59023) (5.20113,2.59023) (5.20202,2.59023) (5.20291,2.59023) (5.20380,2.59023) (5.20469,2.59023) (5.20558,2.59023) (5.20647,2.59023) (5.20735,2.59023) (5.20824,2.59023) (5.20913,2.59023) (5.21002,2.59023) (5.21091,2.59023) (5.21180,2.59023) (5.21268,2.59023) (5.21357,2.59023) (5.21446,2.59023) (5.21535,2.59023) (5.21624,2.59023) (5.21713,2.59023) (5.21802,2.59023) (5.21890,2.59023) (5.21979,2.59023) (5.22068,2.59023) (5.22157,2.59023) (5.22246,2.59023) (5.22335,2.59023) (5.22423,2.59023) (5.22512,2.59023) (5.22601,2.59023) (5.22690,2.59023) (5.22779,2.59023) (5.22868,2.59023) (5.22957,2.59023) (5.23045,2.59023) (5.23134,2.59023) (5.23223,2.59023) (5.23312,2.59023) (5.23401,2.59023) (5.23490,2.59023) (5.23578,2.59023) (5.23667,2.59023) (5.23756,2.59023) (5.23845,2.59023) (5.23934,2.59023) (5.24023,2.59023) (5.24112,2.59023) (5.24200,2.59023) (5.24289,2.59023) (5.24378,2.59023) (5.24467,2.59023) (5.24556,2.59023) (5.24645,2.59023) (5.24733,2.59023) (5.24822,2.59023) (5.24911,2.59023) (5.25000,2.59023)};\filldraw[goldpoint] (3.67500,1.68259) circle(2.5pt) ;\draw[fill=white,draw=Navy] (5.25,2.59023) circle(2pt);\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The profiles at six.} The first junction is marked at \(d=0.7\). The horizontal scales agree. The two vertical scales differ. The final constant piece of \(P\) begins at \(0.989\). The open circles indicate the limit as \(d\uparrow1\).}\label{fig:profiles}
\end{center}
\endgroup
\stage{The two profiles at six}{We have chosen \(S\) and \(P\). The signs follow separately for the reaction and for the derivatives of curvature.}

The five interior breakpoints in $d$ are $0.7$, $0.806$, $0.952$, $0.984$ and $0.989$. In particular, at $1-0.00072/0.015=0.952$ the function $G$ switches from zero to its second branch. By \eqref{eq:31} this produces a corner in $P$.

\zwi{Reaction term.}
For $d\le d_0=0.989$, the first condition in \eqref{eq:29} holds with equality by \eqref{eq:31}. For $d\ge d_0$ set
\[
 B_*(d)=(6-S-10P_*)d^2-9P_*(1-G).
\]
Then $B_*(d_0)=0$. Since $S\le1$, $\dd S/\dd d=200/11$, $\dd G/\dd d=\alpha_G/(1-d)^2$ with $\alpha_G=0.00072$, and $5-10P_*>0$, we have to the right of $d_0$
\[
 \frac{\dd B_*}{\dd d}\ge-\frac{200}{11}+2(5-10P_*)d_0+
      \frac{9P_*\alpha_G}{(1-d_0)^2}
       =\frac{599426029551}{554395352500}>1 .
\]
Hence $B_*\ge0$. Extending the profile by the constant $P_*$ avoids the zero of the denominator in the first line of \eqref{eq:31} near one.

\zwi{Integration.}
For $u>0$ we use the piecewise derivatives in \eqref{eq:26} to define
\[
       W(u)=\exp\left(\int_1^u\ell(v)\dd v\right),\qquad
       f(u)=P(d(u))W(u),\qquad B(u)=(S(d(u))-1)W(u).                    \tag{13.3}\label{eq:32}
\]
Then $W$ is positive and continuous. On each smooth piece, $f'=W(P'+P\ell)=SW$. Since the right-hand side is continuous, the one-sided derivatives of $f$ agree at each junction. At $u=0$ we set $W=f=B=0$.

\zwi{Gradient terms.}
The remaining conditions in \eqref{eq:29} follow from the stronger matrix bound \eqref{eq:33}. The exact checks in Sections~\ref{teilA2}, \ref{teilA3} and \ref{teilA4} include both one-sided values at every interior junction.

\startsection{14}{B · Step 3 / Junctions and umbilics}{Umbilics and junctions}\label{teil14}
The formulas were derived away from equal curvatures and from the knots of the profile. We check that the integral identity survives both kinds of exceptional set.

We derived \eqref{eq:27} for smooth functions. We now justify the identity for the weights \eqref{eq:30}--\eqref{eq:32}.

\zwi{Behavior at the origin.}
Since $d=\sqrt u+O(u^{3/2})$, convergent power series in $\sqrt u$ give
\[
 S=\tfrac9{10}+O(\sqrt u),\qquad
 P=\tfrac{17}{30}u+O(u^{3/2}),\qquad P'=\tfrac{17}{30}+O(\sqrt u).
\]
Thus \eqref{eq:26} yields $\ell=10/(17u)+O(u^{-1/2})$. The remainder is integrable. Substituting into \eqref{eq:32} gives
\[
  W=c\,u^{10/17}(1+O(\sqrt u)),\qquad c>0 .
\]
It follows that $f=O(u^{27/17})$ and $f',B=O(u^{10/17})$. From $W'=\ell W$, $f''=S'W+SW'$ and $B'=f''-W'$ we obtain $f'',B',W'=O(u^{-7/17})$.

Let $A^\circ=A-(H/2)I$ denote the trace-free part. Then $d^2=2|A^\circ|^2/H^2$. On compact subsets of the positive cone, $u$ is comparable to $|A^\circ|^2$ near the diagonal. Its first derivative as a function of the matrix is $O(\sqrt u)$ and its second derivative is bounded. The chain rule gives
\[
 \begin{aligned}
 | D_A(f\circ u)|&=O(u^{37/34}),&
 | D_A^2(f\circ u)|&=O(u^{10/17}),\\
 | D_A(B\circ u)|+| D_A(W\circ u)|&=O(u^{3/34}).
 \end{aligned}
\]
In particular, $f\circ u$ is twice continuously differentiable at umbilics, and $B\circ u,W\circ u$ are continuously differentiable there. Indeed, their difference quotients tend to zero there, as do the difference quotients of the first derivative of $f\circ u$. The weighted terms in \eqref{eq:27} extend continuously by zero. In \eqref{eq:28}, $d^2\ell$ and $d^2R_f$ remain bounded, as do the components $l_i,Z_i$ on each compact time interval.

\zwi{Positive junction levels.}
For $u>0$, the functions $f',B,W$ are locally Lipschitz. Their continuity precludes jump measures in the weak derivatives. On a junction level $\{u=u_0\}$, the subset where $\nabla u\ne0$ is locally a one-dimensional submanifold and thus has zero area. On the remaining subset, $Z_i=0$ since ${\mathfrak d}_i\ne0$. The choice of one-sided values for $f'',B',W'$ therefore does not affect the integrals.

At the five breakpoints listed in Section~\ref{teil13}, $f'$ is continuous and extends from each side with bounded derivative. Thus $f'$ is locally Lipschitz there. Smoothness of $u(A)$ and the calculation at umbilics imply $f\circ u\in C^{1,1}_{\rm loc}$ on the positive cone. For $g\in\{f',B,W\}$ and any critical point $x$ on a positive transition level we have in local coordinates
\[
 |g(u(y))-g(u(x))|\le C|u(y)-u(x)|=o(|y-x|).
\]
Thus the composition is differentiable at every such point with derivative zero. This also covers level sets of positive area.

This justifies the spatial integrations by parts. The time derivative of $E$ requires only $f'$ and exists in the classical sense. The curvature bounds in Theorem~\ref{rigidity} imply $d\le(C_*-c_*)/(C_*+c_*)<1$, so no regularity assumption at the excluded endpoint is needed.

\startsection{15}{B · Step 4 / The entropy inequality}{Quantitative entropy decay}\label{teil15}
The profiles and their extensions are now fixed. First we bound the matrices on all the pieces. Then we use the entire past of the limiting solution to conclude rigidity.

For $0<d<1$, let $Q_i$ represent the quadratic form in $(l_i,Z_i)$ after factoring out $W$ in \eqref{eq:27}. For both directions and both one-sided values at each interior junction we have
\[
  \boxed{\quad Q_i=
  \begin{pmatrix}
    \mathcal A_i & \mathcal B_i/2\\
    \mathcal B_i/2 &\mathcal C
  \end{pmatrix}
  \succ \delta I,\qquad \delta=\frac1{10000}.\quad}                    \tag{15.1}\label{eq:33}
\]
Sections~\ref{teilA2} and \ref{teilA3} prove positive definiteness of $Q_i-\delta I$. Section~\ref{teilA4} works directly with curvature derivatives and dispenses with \eqref{eq:28}. To state the optimal bound, set
\[
  \sharpQ=\lim_{d\uparrow989/1000,\,{\mathfrak d}_i=d}Q_i,\qquad
  \sharpd=\lambda_{\min}(\sharpQ).
\]
Section~\ref{teilA5} proves for the particular profiles \eqref{eq:30}--\eqref{eq:32} and variables above that
\[
 \boxed{\quad Q_i\succeq\sharpd I,\qquad
 0.0001866427844<\sharpd<0.0001866427845.\quad} \tag{15.2}\label{eq:33a}
\]
The difference is singular in the left limit at $d=989/1000$ for ${\mathfrak d}_i=d$. This accounts for the change from a strict to a weak matrix inequality.

\zwi{The weighted gradient term.} On a time slice of the normalized flow set
\[
 E=\int_{\partial K_\tau}H^{20}f(u)\dd\mu,\qquad
 \mathcal D=\int_{\partial K_\tau}H^{25}W(u)\sum_{i=1}^2(l_i^2+Z_i^2)\dd\mu .
\]
Away from umbilics, changing the signs or interchanging the principal axes preserves the sum. At umbilics we set the entire weighted integrand in $\mathcal D$ equal to zero. This extension is continuous by Section~\ref{teil14}.

\begin{CFlemma}{\hyperref[cf:proof:13]{Quantitative entropy decay}}\label{entr}\label{cf:item:13}
\CFhyp{For the normalized sixth power use $h=(a+b)/2$ and the cutoff $G$ at $d=(b-a)/(a+b)$ of \CFuse{react}{Lemma~\ref*{react}}. Let \eqref{eq:1} be a smooth flow of closed, strictly convex surfaces. Let $E=E_{20}$ be the weighted curvature integral of \CFuse{teil12}{Section~12}, $\mathcal D$ its nonnegative gradient integral above, and $\sharpd$ the eigenvalue bound in \eqref{eq:33a}. Assume $h^7G(d)\le427/432$ throughout a time slice at $\tau$.}
\CFcon At that time
\[
 \boxed{\quad E'(\tau)+\frac{3\sharpd}{32}\mathcal D(\tau)
                      \le -\frac5{24}E(\tau).\quad}                      \tag{15.3}\label{eq:34}
\]
Every eternal orbit as in Theorem~\ref{rigidity} satisfies this hypothesis at all times by Lemma~\ref{react}.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:13}
\CFproofhead{cf:item:13}{Lemma~\ref*{cf:item:13}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:entropy:312}
The reaction bound and the profile signs have different roles. We first keep the terms that give a quantitative decay rate.
\begingroup
The first line of \eqref{eq:29}, proved in Section~\ref{teil13}, gives
\[
 (10P+S-6)d^2+9P(1-h^{-7})\le-9P(h^{-7}-G).
\]
Substituting this bound and \eqref{eq:33a} in \eqref{eq:27} and using $PW=f$, $H^7 h^{-7}=128$ and $6/64=3/32$ gives
\[
 \begin{aligned}
 E'+\frac{3\sharpd}{32}\mathcal D
 &\le -18\int_{\partial K_\tau}H^{20} f(u)\big(1-h^7G(d)\big)\dd\mu\\
 &\le -18\left(1-\frac{427}{432}\right)E=-\frac5{24}E .
 \end{aligned}
\]
Using only \eqref{eq:33} gives the coefficient $3/320000$ in front of $\mathcal D$ by the same calculation. This version also suffices for rigidity.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\CFturn\CFwhere{\thesection\enspace / \enspace B · Step 5 / Using the past}\mathtext\resumeat{We have a differential inequality for \(E\). To force equality of the principal curvatures at an arbitrary time, we also need a uniform bound as the starting time goes to minus infinity.}
\variante{rigid}{From entropy to the unit sphere}
\zwi{Integration over a time interval.}
If the hypothesis of \eqref{eq:34} holds on $[\tau_0,\tau]$, multiplying by the integrating factor $e^{5r/24}$ and integrating in normalized time $r$ gives
\[
 E(\tau)+\frac{3\sharpd}{32}\int_{\tau_0}^\tau
                 e^{-5(\tau-r)/24}\mathcal D(r)\dd r
       \le e^{-5(\tau-\tau_0)/24}E(\tau_0).
\]
The integrand in the second term is nonnegative. In particular, $E'\le-5E/24$, which also implies $E'\le-E/5$. This estimate is independent of $c_*,C_*$. It gives decay of the functional on the stated time intervals. By itself it gives no $C^\infty$ rate of convergence for the general initial data in Theorem~\ref{main}.

\zwi{Using the entire past.}
Under the hypotheses of Theorem~\ref{rigidity} we have $E_*=\sup_{\tau\in\R}E(\tau)<\infty$. Indeed, in Gauss map coordinates $\dd\mu=K^{-1}\dd\omega\le c_*^{-2}\dd\omega$. Moreover, $H\le2C_*$ and
\[
 d\le d_*=\frac{C_*-c_*}{C_*+c_*}<1,\qquad
 E(\tau)\le\frac{4\pi(2C_*)^{20}}{c_*^2}
       \max_{0\le u\le-\log(1-d_*^2)} f(u).
\]
The right-hand side is finite by Section~\ref{teil14}. Consequently, for fixed $\tau$,
\[
 0\le E(\tau)\le e^{-5(\tau-\tau_0)/24}E_*
                              \xrightarrow[\tau_0\to-\infty]{}0 .
\]
If $u>0$ at some point, then $H^{20}f(u)>0$ there and, by continuity, on an open set. This contradicts $E(\tau)=0$. Hence $a=b$ on every time slice.

\zwi{Radius and center.}
For $A=\kappa I$, the Codazzi equations with $j\ne i$ give $\nabla_i\kappa=\nabla_i A_{jj}=\nabla_j A_{ij}=0$ in a geodesic orthonormal frame. Thus $\kappa$ is constant on the connected surface. Since $\dd\nu=\kappa\,\dd X$, the vector $X-\nu/\kappa$ is also constant. The Gauss map is onto $\Sph$, so the surface is an entire sphere.

Write its support function as $s(n,\tau)=r(\tau)+\langle c(\tau),n\rangle$. Since $F=r^{-6}$, the constant and linear parts of \eqref{eq:3} give
\[
      (r^7)'=7(r^7-1),\qquad c'=c .
\]
Hence $r^7=1+C e^{7\tau}$. For $C<0$ this violates positivity, and for $C>0$ it violates the bound $r\le1/c_*$. Thus $r\equiv1$. Since $c'=c$, the center $e^{-\tau}c(\tau)$ of $e^{-\tau}K_\tau$ is constant. By the centering hypothesis it tends to zero. Hence $c\equiv0$, so $\partial K_\tau=\Sph$ for all $\tau$, $s\equiv1$ and $M=1$. This proves Theorem~\ref{rigidity}. \hfill$\square$

\ret{B}
\startsection{16}{D / Variable exponents}{A barrier for all powers above one}\label{teil16}\label{proof:D}
\phantomsection\label{cf:guide:th:D}
\CFresume{th:D}{Theorem D\enspace ·\enspace Proof strategy}
We need late bounds uniform in the exponent even though their starting time can vary. A long segment and a bound on the smaller curvature turn a hypothetical record into an inradius contradiction.
\CFplan{First derive two comparisons. Step 3 uses both before the regularity argument.}{%
1 & speed evolution & \CFuse{p:barrier}{The barrier} bounds speed relative to the smaller curvature.\\
2 & segment and speed & \CFuse{cf:segment}{Section comparison} bounds the length in terms of the speed.\\
3 & 1 and 2 & \CFuse{sec17}{Exclude large records} and obtain eventual bounds.\\
4 & 3 and regularity & \CFuse{cf:proof:6}{Smooth compactness} for time translates.\\
}

Fix \(\sigma>1\) and use \(F=h^\sigma\), \(F_H=\sigma F/H\). The start of the estimates may depend on the solution. Their eventual constants will depend only on a compact interval of powers.

\subsection{Uniform conventions and comparison estimates}
Use the time variable $\widetilde t=2^\sigma(t-T)$ for the speed $\widehat h^{\,\sigma}$ and put
\[
 \widetilde t=-\frac{e^{-(\sigma+1)\tau}}{\sigma+1},\qquad X=e^\tau(\widehat X-z),\qquad
 e^{-\tau}=\normscale_\sigma(t).
\]
We have $\partial_\tau X=X-F\nu$. The derivation of \eqref{eq:3} gives
\begin{equation}\label{p:support}
 s_\tau=s-F,\quad h=\tfrac12\tr(\rr[s]^{-1}),\qquad
 s(n,\tau)=\int_0^\infty e^{-u}F(n,\tau+u)\dd u .
\end{equation}
By Schulze~\cite[Theorem~1.1]{Sz2} the original flow contracts to a point. Strict nesting places this point inside every earlier body. A normalized ball of radius \(r\) becomes a ball of radius \(e^{-\tau}r\) before scaling. Its remaining lifetime at speed \(\widehat h^\sigma\) is
\[
  \frac{(e^{-\tau}r)^{\sigma+1}}{\sigma+1}=(-\widetilde t)r^{\sigma+1}.
\]
Thus comparison excludes \(r>1\) for an inscribed ball and \(r<1\) for a containing ball. At a positive radius tensor \(R\), the linearization is
\[
 D_R(-F)=\tfrac{\sigma}{2}h^{\sigma-1}R^{-2}.
\]
In particular $b\le2N$ on any single slice implies $s\ge1/(2N)$ there.

\zwi{Why the single slice suffices.}
Suppose \(b\le2N\) at \(\tau_0\). On that slice put \(\rho=e^{-\tau_0}/(2N)\). The tensor \(\rr[\widehat s]-\rho\,\bar g\) is nonnegative, so the homogeneous extension of \(\widehat s-\rho\) is subadditive as in §\ref{teil1}. With \(P_e\) the reflection across \(e^\perp\), this gives, for \(n\cdot e\ge0\),
\[
 \widehat s(n)\le\widehat s(P_en)+2(n\cdot e)\gamma,\qquad
 \gamma=\widehat s(e,\widetilde t_0)-\rho .
\]
The right side evolves by the same equation, keeping \(\gamma\) fixed. The added linear function has zero radius tensor. The two sides agree on the equator and the positive linearization above gives comparison on every closed forward strip before extinction. Letting \(\widetilde t\uparrow0\) at \(n=e\) gives \(0\le 2\gamma\). This proves the claimed lower bound in every direction.

\flag{16.1}{D / Harnack at a fixed normal}
\resumeat{The finite-time estimate controls records. Its ancient form supplies a smooth scale for the moving barrier in Appendix~\ref{nw}.}
\zwi{Harnack at a prescribed normal.}
In the unnormalized equation write \(R=\rr[\widehat s]\), \(q=\tfrac12\tr R^{-1}\), \(U=q^\sigma\), \(C=-D_RU\). Section~\ref{teil1} proves \(D^2q\ge2Dq\otimes Dq/q\), so
\[
 D^2 U\ge\frac{\sigma+1}{\sigma U}DU\otimes DU .
\]
Here \(\rr[f]=\bar\nabla^2 f+f\bar g\) and \(C=\tfrac{\sigma}{2}q^{\sigma-1}R^{-2}\). At a fixed normal \(R_{\widetilde t}=-\rr[U]\), hence
\[
 U_{\widetilde t}=C:\rr[U],\quad
 U_{\widetilde t\widetilde t}=C:\rr[U_{\widetilde t}]+D^2U[R_{\widetilde t},R_{\widetilde t}] .
\]
For \(w=U_{\widetilde t}/U\) subtract \(wU_{\widetilde t}\) from the second equation. The difference \(C:(\rr[wU]-w\rr[U])\) leaves only derivatives of \(w\). Dividing by \(U\) gives
\[
 w_{\widetilde t}\ge C:\bar\nabla^2 w+2C(\bar\nabla\log U,\bar\nabla w)
                         +\frac{\sigma+1}{\sigma}w^2 .
\]
Compare with \(-\alpha/(\widetilde t-\widetilde t_i)\), \(\alpha=\sigma/(\sigma+1)\), which solves the scalar equality. Start at \(\widetilde t_i+\varepsilon\), where the comparison function lies below the bounded quotient for sufficiently small \(\varepsilon>0\). Up to any fixed negative end time the linearized difference has bounded coefficients on this strip. Apply the maximum principle, then let \(\varepsilon\downarrow0\).

\zwi{Integration.} Thus for \(\widetilde t_i<\widetilde t\le v<0\),
\[
 U(n,v)\ge U(n,\widetilde t)
 \left(\frac{\widetilde t-\widetilde t_i}{v-\widetilde t_i}\right)^\alpha
 \ge U(n,\widetilde t)/\beta(\widetilde t).
\]
Integrating to extinction and using \((-\widetilde t)U=e^{-\tau}F/(\sigma+1)\) gives
\begin{equation}\label{p:harnack}
 F\le(\sigma+1)\beta(\widetilde t)s,\qquad
 \beta(\widetilde t)=\left(\frac{-\widetilde t_i}{\widetilde t-\widetilde t_i}\right)^{\sigma/(\sigma+1)}
 \longrightarrow1\quad (\widetilde t\uparrow0).
\end{equation}
Keeping the time factor inside the integral gives the sharper finite-time estimate
\[
 F\le\frac{1-z_0^{\sigma+1}}{z_0^\sigma(1-z_0)}\,s,\qquad
 z_0=\left(\frac{\widetilde t-\widetilde t_i}{-\widetilde t_i}\right)^{1/(\sigma+1)} .
\]
Indeed the integrated multiplier is \((\sigma+1)(-\widetilde t_i)z_0^\sigma(1-z_0)\), and \(\widehat s(n,\widetilde t)=\int_{\widetilde t}^0 U(n,v)\dd v\).

For ancient flows send \(\widetilde t_i\to-\infty\). Then \(U_{\widetilde t}\ge0\), \(\beta=1\), and \(e^\tau h(n,\tau)=U(n,\widetilde t)^{1/\sigma}\) is nondecreasing at each fixed normal.

\stage{D / Time-dependent barrier}{The size of the comparison function must be adjustable before an upper curvature bound independent of the initial surface is available.}
\compacttext\subsection{A time-dependent comparison function}\label{var:finite}
Let $B(\tau)\ge\max h$ on a compact time interval, with $B$ positive and continuous, and $e^\tau B(\tau)$ nondecreasing. Fix $c\ge \sigma$ with $2c(\sigma-1)>\sigma$. The choice $c=c_\sigma:=\sigma^2/(\sigma-1)$ always works. Set
\[
  v=h/B,\qquad
  x(v)=\frac{(\sigma-1)v^{\sigma-1}}{2c(\sigma-1)-\sigma+\sigma v^{\sigma-1}},\qquad
  \varphi(H,\tau)=Hx(v).
\]
\begin{CFlemma}{\hyperref[cf:proof:14]{A time-dependent lower barrier}}\label{p:barrier}\label{cf:item:14}
\CFhyp{For $F=h^\sigma$, $h=(a+b)/2$, $\sigma>1$, take a positive continuous bound $B\ge\max h$ with $e^\tau B(\tau)$ nondecreasing. Use $c\ge\sigma$, $2c(\sigma-1)>\sigma$ and the barrier $\varphi=Hx(h/B)$ of \CFuse{var:finite}{the comparison formula}.}
\CFcon If $a>\varphi$ initially, then throughout the interval
\begin{equation}\label{p:bar}
                a>\varphi\ge \frac{F}{c B^{\sigma-1}} .
\end{equation}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:14}
\CFproofhead{cf:item:14}{Lemma~\ref*{cf:item:14}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:compactness:45}
At a hypothetical first zero at \(\tau_*\), use \(\widetilde B(\tau)=B(\tau_*)e^{\tau_*-\tau}\) for \(\tau\le\tau_*\). Then \(\widetilde B\ge B\), so the increasing profile tested with \(\widetilde B\) still touches from below. In the following identity \(B\) denotes a smooth comparison scale, here \(\widetilde B\).
\begingroup
The denominator is at most $2c(\sigma-1)$. With a dot denoting differentiation in $\log v$, we have
\[
 0<x\le\frac{1}{2c}\le\frac1{2\sigma},\qquad
 \dot x=(\sigma-1)x-\sigma x^2>0,\quad
 y=\partial_H\varphi=x+\dot x=\sigma x(1-x)<\tfrac12 .
\]
Thus $a=Hx<b$ is simple at any first contact. In the frame of Section~\ref{teil2}, $\LL=\partial_\tau-F_H\Delta$ satisfies
\[
\begin{aligned}
 \LL a&=\frac{(\sigma-1)F_H}{H}H_1^2+F_H|A|^2a-(\sigma-1)Fa^2-a
        +\frac{2F_H}{b-a}|\nabla A_{12}|^2,\\
 \LL H&=\frac{(\sigma-1)F_H}{H}|\nabla H|^2+F|A|^2-H .
\end{aligned}
\]
These follow from the same Simons and simple eigenvalue identities used in \eqref{eq:6}, with $F_{HH}=(\sigma-1)F_H/H$. At contact $\nabla a=y\nabla H$ and Codazzi gives $|\nabla A_{12}|^2=(1-y)^2H_1^2+y^2H_2^2$. The explicit time derivative of $\varphi$ at fixed $H$ is $-H(y-x)B'/B$. For any smooth profile \(x\), use \(y=x+\dot x,\ H\varphi_{HH}=\dot y\) and \(D_0=1-2x+2x^2\). The chain rule gives
\begin{equation}\label{p:contact}
\begin{aligned}
 \frac{\LL(a-\varphi)}{H}
 &= (y-x)(1+B'/B)+FH\big[(\sigma x-y)D_0-(\sigma-1)x^2\big]\\
 &\quad+\frac{F_H}{H^2}\big(G_1H_1^2+G_0H_2^2\big),\\
 G_i&=\dot y+(\sigma-1)(i-y)+\frac{2(i-y)^2}{1-2x},\qquad i=0,1 .
\end{aligned}
\end{equation}
Since $\dot y=\sigma(1-2x)\dot x$, direct expansion gives
\[
\begin{aligned}
 (\sigma x-y)D_0-(\sigma-1)x^2&=x^2(1-2\sigma x+2\sigma x^2)>0,\\
 (1-2x)G_0&=\sigma x^2\big[1+2(\sigma-1)x-2\sigma x^2\big]>0,\\
 G_1-G_0&=\sigma-1+2(1-2y)/(1-2x)>0 .
\end{aligned}
\]
With \(B'/B=-1\) the first term vanishes. The reaction is strictly positive even if the spatial gradient vanishes. Thus \(\LL(a-\varphi)>0\), whereas the spatial minimum and nonpositive left time derivative give the opposite sign. This argument needs no derivative of the original scale. At \(v=1\) the profile extends smoothly past the endpoint.
\unskip\nobreak\hfill\(\square\)\par\endgroup

At six take \(c=6\) and \(B=N\). For compactness the following bound suffices.
\[
         x(v)=\frac{5v^5}{54+6v^5},\qquad F/a\le6N^5 .
         \tag{16.4a}\label{eq:B}
\]
\CFturn\CFwhere{\thesection\enspace / \enspace D / A segment comparison}\mathtext\resumeat{The barrier controls \(F/a\). We now convert that control into a restriction on long segments using the inradius.}
\subsection{A one-dimensional comparison on each section}
\begin{CFclaim}{A segment forces an inradius bound}\label{cf:segment}
\CFhyp{For a normalized forward flow centered at extinction with principal curvatures $0<a\le b$, write $h=(a+b)/2$, $F=h^\sigma$ with $\sigma>1$ and $K_\tau$ for its convex body. Take $N,D>0$. Suppose $h\le N$ and $F\le Da$ on $[\tau_*-\log\lambda_0,\tau_*]$. Suppose also $[0,Re]\subset K_{\tau_*}$ for a unit vector $e$, and choose $\lambda_0=R/(\pi\sqrt D)>1$.}
\CFcon The length $R$ satisfies
\begin{equation}\label{p:segment}
   \min\left\{\frac R6,\frac{\mathrm e^{-1/2}}{4\pi}\frac{\lambda_0}{N}\right\}\le1 .
\end{equation}
\end{CFclaim}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:p:segment}
For \CFuse{cf:segment}{the segment estimate} we compare a long segment with the inradius. A change of time turns each section into a one-dimensional heat comparison.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:compactness:92}
The final segment has to fit inside the body throughout the comparison. We use this to bound the minimum in \eqref{p:segment}.
\begingroup
Use the sectional support function $v(x,\theta,\lambda)$ of Section~\ref{teil5} for $\lambda K_{\tau_*-\log\lambda}$ and $0\le x\le R$. The derivative of the full support function in $\lambda$ is $F$ by \eqref{p:support}, so for $\lambda>1$ the segment is interior. With $\Lambda^2=1+v_x^2$, the normal velocity and the lower bound for the normal curvature in the $x$ direction give
\[
        v_\lambda=\Lambda F\le D\Lambda a
        \le\frac{D\lambda}{\Lambda^2+v_{x\theta}^2}(-v_{xx})
        \le D\lambda(-v_{xx}).
\]
Only the first inequality of \eqref{eq:13} is needed. With $\vartheta=D(\lambda_0^2-\lambda^2)/2$, this reads $v_\vartheta\ge v_{xx}$ for every fixed angle.

At $\lambda_0$ the centered ball of radius $\lambda_0/(2N)$ is available by reflection. Its central disk and $Re$ span a cone giving
\[
 v(x,\theta,\lambda_0)\ge\frac{\lambda_0}{2N}\Big(1-\frac{x}{R}\Big)
 \ge \frac{\lambda_0}{2\pi N}\sin\frac{\pi x}{R}.
\]
Since $v$ is nonnegative at the endpoints, comparison with the first Dirichlet mode gives
\[
 v(x,\theta,\lambda)\ge
 \frac{\lambda_0}{2\pi N}e^{-\pi^2\vartheta/R^2}\sin\frac{\pi x}{R}.
\]
\par\CFtag{Pass to the endpoint.} We compare first down to $\lambda=1+\eps$ and then pass to $\lambda=1$ at every interior axial point by continuity. Consider first the middle third. There the sine is greater than $1/2$, and $\pi^2\vartheta/R^2\le1/2$. The bound in every direction gives a solid cylinder of length $R/3$ and radius $\mathrm e^{-1/2}\lambda_0/(4\pi N)$. Its inradius is at most one.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\zwi{A sharper version for the late-time estimate.}
For \(R>2\) take the slab \(|x-R/2|\le1\) in the same sine bound, with \(x\) now the axial coordinate. Its minimum sine is \(\cos(\pi/R)\ge1-2/R\) by concavity. If
\[
           R>2+2\pi^2\sqrt{\mathrm e}\,N\sqrt D ,
\]
the lower bound on the sectional radius exceeds one throughout the slab. The inequality is strict, so a slightly wider slab still has a uniform radius greater than one. Its cylinder contains a ball of radius greater than one, a contradiction. Thus the displayed right side bounds \(R\) from above whenever the comparison is available.

\zwi{The two different scalings.}
At fixed normal, \(\partial_\lambda(\lambda s)=s-s_\tau=F\), evaluated at \(\tau_*-\log\lambda\). This speed has no extra power of \(\lambda\). In contrast, the smaller principal curvature of the dilated body is \(a/\lambda\). At a section point the tangent obtained by varying \(x\) has squared length \(\Lambda^2+v_{x\theta}^2\) and second fundamental form \(-v_{xx}/\Lambda\) in that direction. Its normal curvature is at least \(a/\lambda\). This accounts for the single factor \(\lambda\) used in the heat comparison. Dividing by \(\dd\vartheta/\dd\lambda=-D\lambda\) reverses the inequality.

\zwi{Using one moment.}
For each angle set $I(\lambda)=\int_0^R v(x,\theta,\lambda)\zeta_R(x)\dd x$ with $\zeta_R(x)=\pi\sin(\pi x/R)/(2R)$. Two integrations by parts give
\[
 I'(\lambda)\le\frac{\pi^2D\lambda}{R^2}
       \left(I(\lambda)-\frac{v(0,\theta,\lambda)+v(R,\theta,\lambda)}2\right).
\]
The cone gives $I(\lambda_0)\ge\lambda_0/(4N)$. Integrating and using dominated convergence at $\lambda=1$ gives $I(1)\ge \mathrm e^{-1/2}\lambda_0/(4N)$. The domination follows from boundedness of the bodies on this fixed compact interval. By concavity and nonnegativity, $v(x,\theta,1)\ge v(y,\theta,1)/3$ for all interior $y$ and $R/3\le x\le2R/3$. Thus $v(x,\theta,1)\ge I(1)/3$ there. This even gives \eqref{p:segment} with $12$ in place of $4\pi$.

\zwi{What is known at each end of the comparison.}
Reflection is used on the earlier slice $\tau_*-\log\lambda_0$, where $b\le2N$ already holds. It gives the ball about the extinction center there, with no estimate on any later curvature outside the prescribed strip. In contrast, the bound $r_{\rm in}\le1$ is used at $\tau_*$. For $1<\lambda\le\lambda_0$ all sections on $[0,R]$ are regular by strict nesting. At $\lambda=1$ the tip may be singular, but every central section with $R/3\le x\le2R/3$ cuts the interior. For each such $x$, the inequalities for all transverse unit normals are precisely the support inequalities for containment of a disk about $xe$. Their union is the cylinder used above.

\startsection{17}{D / Late-time bounds}{Uniform curvature bounds at late times}\label{teil17}
The comparison on a long segment has two uses. A first record argument gives a bound for one forward solution. A second comparison near the limit superior removes dependence on the initial surface.

\subsection{The record argument}
For a single forward solution, write $\tau_i$ for the initial time. Suppose $\sup h=\infty$. Use the first times $\tau_j\to\infty$ at which $\max h$ reaches increasing record levels $N_j\to\infty$. Set $N=N_j$, $D=c_{\sigma}N^{\sigma-1}$, $R=\max s(\cdot,\tau_j)$ and $R_i=\max s(\cdot,\tau_i)$. For all sufficiently large $j$, \eqref{p:harnack} and nesting give
\[
           \frac{N^\sigma}{2(\sigma+1)}\le R\le R_i e^{\tau_j-\tau_i}.
\]
Indeed $\beta\le2$ on the final slice and we use the normal where $h=N$. On the fixed initial surface $a$ has a positive minimum and $Hx(h/N)\to0$ uniformly. Lemma~\ref{p:barrier} with $B=N$ gives $F\le Da$ throughout $[\tau_i,\tau_j]$. Choose $e$ so that $Re$ is a farthest point. For $\lambda_0=R/(\pi\sqrt D)$ we have
\begin{equation}\label{p:records}
 \frac{\lambda_0}{N}\ge
 \frac{N^{(\sigma-1)/2}}{2\pi(\sigma+1)\sqrt{c_\sigma}}\to\infty,\qquad
 \frac{\lambda_0}{e^{\tau_j-\tau_i}}\le\frac{R_i}{\pi\sqrt D}\to0 .
\end{equation}
The entire comparison interval is therefore available. Since $R\to\infty$ this contradicts \eqref{p:segment}. Hence every individual normalized forward solution has $\sup h<\infty$.

\subsection{Removing dependence on the initial data}\label{indep}
For this forward solution put $M=\limsup_{\tau\to\infty}\max h$ and choose $N>\max\{M,1\}$. From some time $\tau_0$ on, $h\le N$. Set
\[
        B(\tau)=\max\{N,B_0e^{-(\tau-\tau_0)/2}\}.
\]
Taking $B_0$ large enough makes the comparison strict at $\tau_0$. Lemma~\ref{p:barrier} then gives $F\le Da$ with $D=c_{\sigma}N^{\sigma-1}$ after a finite time $\tau_1$. The constant $B_0$ has disappeared.

Take $\tau_j\to\infty$ with $m_j=\max h(\cdot,\tau_j)\to M$. Equations \eqref{p:support} and \eqref{p:harnack} give, for $R_j=\max s(\cdot,\tau_j)$,
\[
 \frac{m_j^\sigma}{(\sigma+1)\beta(\widetilde t(\tau_j))}\le R_j\le N^\sigma .
\]
Thus $\lambda_j=R_j/(\pi\sqrt D)$ stays bounded. When $\lambda_j>1$ and $j$ is large, the whole interval in \eqref{p:segment} lies after $\tau_1$. Use the sharper slab estimate following \eqref{p:segment}. It gives \(R_j\le 2+2\pi^2\sqrt{\mathrm e}\,N\sqrt D\), also immediate if \(\lambda_j\le1\). Passing to the limit yields
\[
 M^\sigma\le(\sigma+1)\big(2+2\pi^2\sqrt{\mathrm e c_\sigma}\,N^{(\sigma+1)/2}\big).
\]
In fact \(M\ge1\). Otherwise \eqref{p:support} would give \(\max s<1\) on a late slice, and a containing sphere would disappear before the surface. Letting \(N\downarrow M\) and dividing by \(M^{(\sigma+1)/2}\ge1\) gives
\begin{equation}\label{p:limsup}
 1\le\limsup_{\tau\to\infty}\max h\le
 L(\sigma):=\left((\sigma+1)\big(2+2\pi^2\sqrt{\mathrm e c_\sigma}\big)\right)^{2/(\sigma-1)} .
\end{equation}
This bounds the size of the curvature. A lower bound is still needed.

\stage{D / A lower curvature bound}{The upper bound on each orbit now yields uniform estimates on compact intervals of exponents.}
Fix $I=[\sigma_-,\sigma_+]\Subset(1,\infty)$ and put $U=1+\max_{\sigma\in I}L(\sigma)$. Repeat the decreasing barrier with $N=U$, and use \eqref{p:support} and reflection. From a solution-dependent time on we have
\begin{equation}\label{p:uniform}
 h\le U,\qquad F\le D_Ia,\qquad
 s_-:=\frac1{2U}\le s\le U^{\sigma_+}=:s_+,\quad D_I:=\max_{\sigma\in I}c_\sigma U^{\sigma-1}.
\end{equation}

\subsection{The lower bound and compactness}
In the parametrization $\partial_\tau X=X-F\nu$, the support function along the surface satisfies $\LL s=(1+F_H|A|^2)s-(\sigma+1)F$. This follows as in \eqref{eq:6} using $\partial_\tau\nu=\nabla F$ and $\Delta s=H+\langle X,\nabla H\rangle-|A|^2s$. Let $m(\tau)=\min_{\partial K_\tau}hs^2$. At any spatial minimizer $\nabla h/h=-2\nabla s/s$, so
\[
 \frac{\LL(hs^2)}{hs^2}
 =1+\left(\frac{F}{H}+2F_H\right)|A|^2
 -\frac{2(\sigma+1)F}{s}+(4\sigma+2)F_H\frac{|\nabla s|^2}{s^2}.
\]
Indeed the gradient coefficient is $4(\sigma-1)-2+8$. At almost every time, the locally Lipschitz minimum has derivative equal to the time derivative at a minimizing point. Since $\Delta(hs^2)\ge0$ there, \eqref{p:uniform} yields
\[
            (\log m)'\ge1-2(\sigma+1)m^\sigma s_-^{-(2\sigma+1)} .
\]
Choose $\delta>0$ making the right side at least $1/2$ whenever $0<m\le\delta$, uniformly on $I$. On any connected interval with $m<\delta$ one has $m(v)\ge m(u)e^{(v-u)/2}$ for $v>u$ therein by absolute continuity. Such an interval cannot start at $m=\delta$, and one starting below $\delta$ ends in finite time. Eventually
\begin{equation}\label{p:lower}
  0<D_I^{-1}\min_{\sigma\in I}(\delta/s_+^2)^\sigma\le a\le b\le2U .
\end{equation}

\zwi{A second proof using just two slices.}
Put \(A_0=2s_+/s_-\), \(\tau_1=\tau_2-\log A_0\), \(t_j=\widetilde t(\tau_j)\). Choose \(\tau_2\) so late that \eqref{p:uniform} holds from \(\tau_1\) on and \(\beta(t_1)\le2\). At each fixed normal the comparison preceding \eqref{p:harnack} gives \(U(v)\le 2U(t_2)\) for \(t_1\le v\le t_2\), since \(\beta(v)\le\beta(t_1)\). Hence
\[
 e^{-\tau_2}s_+\le \widehat s(t_1)-\widehat s(t_2)\le 2(t_2-t_1)U(t_2),
 \qquad F(\tau_2)\ge\frac{(\sigma+1)s_+}{2(A_0^{\sigma+1}-1)} .
\]
This bound is uniform on \(I\). Dividing by \(D_I\) gives a positive lower bound for \(a\) without differentiating a spatial minimum.

\stage{D and C / Taking limits}{Both curvatures are now bounded above and away from zero. This completes the compactness argument and allows rigidity at six to identify every limit.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:6}
\CFproofhead{cf:item:6}{Theorem~\ref*{cf:item:6}, conclusion}
For each \(k\), apply the interior estimates on \([-k,k]\) using the bounds on \([-k-1,k+1]\). The latter must lie in the region of uniform estimates. No common starting time over all initial data is assumed.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:compactness:192}

\begingroup
The eigenvalues of $\rr[s]$ now lie in a fixed compact subset of $(0,\infty)$, $|X|\le s_+$ controls $\bar\nabla s$, and \eqref{p:support} controls $s_\tau$. In the charts of §\ref{teil2}, \(R=\rr[s]\) has covariant entries. For the matrix \(M\) of ordinary second derivatives and \(q=\tfrac12\tr(R^{-1}\bar g)\), the operator and its derivative are
\[
 \mathcal F=s-q^\sigma,\qquad
 \mathcal F_M=\tfrac{\sigma}{2}q^{\sigma-1}R^{-1}\bar gR^{-1}.
\]
These bounds give uniform ellipticity and uniform Lipschitz constants on the compact chart domains for \(\sigma\in I\). The extension in §\ref{teil2} allows \cite[Theorem~5]{APar} in two space variables. Interior Schauder estimates for the original smooth operator then give all higher bounds. Thus on compact substrips we obtain smooth convergence along a subsequence by diagonal extraction. If $\sigma_j\to \sigma_0$, the limit solves \eqref{p:support} with $\sigma=\sigma_0$. The positive radius tensor gives a strictly convex embedding as in §\ref{teil2}. The limiting supports are bounded and \(e^{-\tau}K_\tau\) contracts to zero. This also justifies the ancient Harnack argument on the limit, without any information about its roundness.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\ret{D}

\location{proof:C}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:5}
\CFproofhead{cf:item:5}{Theorem~\ref*{cf:item:5}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:compactness:199}
Theorem~\ref{th:D} supplies the limit, and Theorem~\ref{th:B} identifies it.
\begingroup
Take $\sigma=6$. Along any sequence of times tending to infinity, Theorem~\ref{compact} gives a subsequence converging after time translation to a centered eternal solution with $a$ bounded below by a positive constant. Theorem~\ref{rigidity} forces this solution to be the stationary unit sphere. Hence the whole orbit converges smoothly, since otherwise a sequence staying away from $1$ in a fixed $C^k$ norm would have a subsequence converging to $1$. The identity $X=sn+\bar\nabla s$ gives smooth convergence in the Gauss parametrization. The scale is $\normscale_6(t)=[448(T-t)]^{1/7}$, proving \eqref{eq:2}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\ret{C}
\zwi{No universal bound at the initial time.}
Consider an ellipsoid with semiaxes $R,1,1$ and $R>1$. It contains the unit ball, so $T\ge1/448$. At the tip of the long axis, the graph $x=R\sqrt{1-y^2-z^2}$ gives both principal curvatures equal to $R$. By \eqref{eq:2}, initially $\max h\ge R(448T)^{1/7}\ge R$. The assertion $M=1$ concerns the flows of Theorem~\ref{rigidity}. In Theorem~\ref{main} we obtain $\max h\to1$ and $\min h\to1$.

\zwi{Nonround ancient solutions.}
The speed $H^6$ satisfies (F1)--(F4) of \cite{RS2} on the open cone $\{H>0\}$. It is symmetric, smooth, positive and homogeneous of degree six, and each partial derivative with respect to a principal curvature equals $6H^5>0$. The ancient ovaloids of \cite[Theorem 2]{RS2} have a cylindrical backward limit along a sequence of rescalings $S^{-1}\widehat\Sigma_{S^7t}$ with $S\to\infty$. At fixed $t<0$, the normalization \eqref{eq:2} for $T=0$ differs from this rescaling only by the fixed factor $[448(-t)]^{-1/7}$. The cylinder has one vanishing principal curvature, so the uniform lower bound of Theorem~\ref{rigidity} cannot hold.

\startsection{18}{E / Openness and rigidity}{Openness and ancient solutions}\label{teilOp}\label{proof:E}
\phantomsection\label{cf:guide:th:E}
\CFresume{th:E}{Theorem E\enspace ·\enspace Proof strategy}
A pinched time slice is stable under small changes of the data. A time translate instead tests a whole orbit. These two observations connect openness with classification.
\CFplan{Step 1 proves openness. The rigidity equivalence follows the implication ring in Step 3 using Step 2.}{%
1 & pinching, D & Finite time continuity and eventual pinching yield openness.\\
2 & bounded diameter & Two-sided curvature bounds make eternal limits compact.\\
3 & 1, 2 and D & \CFuse{cf:proof:7}{Three implications} $(1)\Rightarrow(2)\Rightarrow(3)\Rightarrow(1)$.\\
}

We have compactness of late translates and a geometric conclusion at six. We first identify a pinching range that guarantees roundness, then show that the set of good exponents is open.
Put
\[
  \pin(\tau)=\max_{\partial K_\tau}\frac ba,\qquad
  R(\sigma)=\frac{\sigma+1}{\sigma-1},\qquad d=\frac{b-a}{H} .
\]
The pinching criterion of Andrews \cite[Section~5, Theorem~3]{ASurf} says that $\pin\le R(\sigma)$ on a single slice implies round-point convergence. The speed $h^\sigma$ has positive derivatives and equals one at $(1,1)$. We record the differential inequality because its uniformity will be useful.

\begin{CFlemma}{\hyperref[cf:proof:15]{Decay inside the pinching range}}\label{p:pinching}\label{cf:item:15}
\CFhyp{On a smooth strictly convex normalized flow with principal curvatures $0<a\le b$ and $H=a+b$, write $\pin=\max b/a$, $d=(b-a)/(a+b)$, $R(\sigma)=(\sigma+1)/(\sigma-1)$ and $F=((a+b)/2)^\sigma$ with $\sigma>1$.}
\CFcon If $\pin(\tau_0)\le R(\sigma)$, this bound persists. On any interval from $\tau_0$ where $4(\sigma-1)Fab/H\ge\kappa>0$ one has
\begin{equation}\label{p:dec}
         \max d^2(\tau)\le e^{-\kappa(\tau-\tau_0)}\max d^2(\tau_0).
\end{equation}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:15}
\CFproofhead{cf:item:15}{Lemma~\ref*{cf:item:15}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:16}
At first contact the spatial gradient vanishes. We retain the time derivative of the proposed bound to obtain the decay rate.
\begingroup
At a positive maximum of $d^2$, $x=a/H$ is minimal and $x<1/2$. Apply the calculation in \eqref{p:contact} to the linear function of $H$ with slope $x$ frozen at this point. Here $y=x$, $\dot y=0$, and $\nabla(a/H)=0$. This gives
\[
 \LL(a/H)=(\sigma-1)F\frac{ab}{H}(1-2x)
    +\frac{F_H}{H^2}(G_1 H_1^2+G_0 H_2^2).
\]
We have $G_1>0$ and $G_0=x(2x/(1-2x)-(\sigma-1))\ge0$ precisely in the indicated pinching range. Multiplying by $-4(1-2x)$ therefore gives $\LL d^2\le-4(\sigma-1)Fabd^2/H$ at this maximum. Since $d^2$ is smooth, the upper right derivative of its maximum is at most the largest time derivative at a maximizing point. Strict negativity at the positive threshold prevents upward crossing, including at equality. A zero maximum is a sphere and remains zero. Integration proves \eqref{p:dec}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

Together with Theorem~\ref{compact}, this also recovers the roundness criterion. The late-time bounds give a positive $\kappa$. Every translated limit is then umbilic at every time. Codazzi makes each slice a sphere as in Section~\ref{teil15}. The normalized radius $r$ satisfies $r^{\sigma+1}=1+C e^{(\sigma+1)\tau}$ and its center is $e^\tau z_0$. Positivity and boundedness on the entire real line force $C=0$ and $z_0=0$.

\CFturn\CFwhere{\thesection\enspace / \enspace E / Transferring roundness}\mathtext\resumeat{The pinching range is a sufficient condition for roundness. A limiting orbit will allow us to use this condition uniformly as the exponent varies.}
\location{openstep}
\subsection{Openness for arbitrary initial surfaces}
Suppose $\sigma_j\to \sigma_0\in\good$ but $\sigma_j\notin\good$. Enclose the exponents in a compact interval $I\subset(1,\infty)$. Choose one counterexample for each $\sigma_j$. By Theorem~\ref{compact}, we may shift time on each solution so that the common bounds hold on $[-j,\infty)$. A subsequence converges smoothly on compact time intervals to a centered eternal $\sigma_0$-flow. At every time each counterexample satisfies $\pin_j>R(\sigma_j)$ by Lemma~\ref{p:pinching} and the preceding paragraph. Therefore
\[
                  \pin_\infty(\tau)\ge R(\sigma_0)>1\qquad(\tau\in\R).
\]
Undoing the scaling from time zero gives a strictly convex solution extinguishing at the origin with the prescribed extinction time. Since $\sigma_0\in\good$ this implies $\pin_\infty(\tau)\to1$, a contradiction. This proves openness. Theorem~\ref{main} now gives the interval about six.

\zwi{A uniform gap.}
For each such $I$ there exists $\delta_I>0$ such that every solution with $\sigma\in I$ that fails to become round satisfies
\begin{equation}\label{p:gap}
       \liminf_{\tau\to\infty}\big(\pin(\tau)-R(\sigma)\big)\ge\delta_I .
\end{equation}
If this failed, take arbitrarily late slices with $\pin_j-R(\sigma_j)\to0$ and the common bounds already valid for $j$ units of time. A subsequential eternal limit would satisfy $\pin_\infty\ge R(\sigma_0)$ everywhere, with equality at zero. The criterion applied at zero gives a contradiction as before.

If the complement of \(\good\) is nonempty, it has a least element. Indeed, it is relatively closed and bounded below by $5$ by \cite[Theorem~A.1]{Sz2}, so its infimum belongs to it. This conclusion uses no monotonicity in the exponent.

\stage{E / Bounded eternal solutions}{The previous argument used forward solutions. We now recover the necessary uniform bounds on an entire orbit from its diameter.}
\subsection{Compactness on an eternal flow of bounded diameter}
\begin{CFlemma}{\hyperref[cf:proof:16]{Compactness on a bounded eternal orbit}}\label{p:diam-compact}\label{cf:item:16}
\CFhyp{Use normalized time $\tau$ for the power $\sigma>1$ of the curvature sum. Let $a\le b$ be the principal curvatures of $\partial K_\tau$.}
\CFcon For a centered eternal $\sigma$-flow with $\diam K_\tau\le L$ there are constants $0<c\le C<\infty$ with $c\le a\le b\le C$ on the whole orbit.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:16}
\CFproofhead{cf:item:16}{Lemma~\ref*{cf:item:16}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:50}
A diameter bound controls the outer scale. We use Harnack comparison to obtain a curvature bound from below on the same orbit.
\begingroup
By \eqref{p:harnack} with $\beta=1$ and reflection,
\[
 s\le L,\qquad b\le B_L:=2((\sigma+1)L)^{1/\sigma},\qquad s\ge B_L^{-1}.
\]
Fix a normal and any time $\tau_2$. Choose $\tau_1$ with $e^{\tau_2-\tau_1}=2LB_L$ and put $\widetilde t_i=-e^{-(\sigma+1)\tau_i}/(\sigma+1)$. The monotonicity of $U=\widehat h^{\,\sigma}$ gives
\[
 e^{-\tau_2}L
 \le\widehat s(\widetilde t_1)-\widehat s(\widetilde t_2)
 \le(\widetilde t_2-\widetilde t_1)U(\widetilde t_2)
 <\frac{(2LB_L)^{\sigma+1}}{\sigma+1}e^{-\tau_2}F(\tau_2).
\]
In particular $h$ has a positive lower bound. This argument alone gives no such bound for $a$.

\zwi{Radial coordinates.}
Write $X(\theta,\tau)=e^{\psi(\theta,\tau)}\theta$ in radial directions $\theta\in\Sph$, $v^2=1+|\bar\nabla \psi|^2$ and $P^{ij}=\bar g^{ij}-\psi^i\psi^j/v^2$. The support at this point is $e^\psi/v$. Thus $\psi$ and $|\bar\nabla \psi|$ are bounded by the two ball bounds. Differentiating $X$ and using $\nu=(\theta-\bar\nabla \psi)/v$ gives the induced metric and the second fundamental form
\[
 g_{ij}=e^{2\psi}(\bar g_{ij}+\psi_i \psi_j),\qquad
 A_{ij}=\frac{e^\psi}{v}(\bar g_{ij}+\psi_i \psi_j-\psi_{ij}),
\]
where $\psi_{ij}=\bar\nabla_{ij}\psi$. Since $0\le A_{ij}\le B_Lg_{ij}$ as forms, the Hessian is bounded. Tracing and taking the normal component of the velocity yields
\[
 h=\frac{e^{-\psi}}{2v}(2-P^{ij}\psi_{ij}),\qquad
 \psi_\tau=1-e^{-\psi}v h^\sigma,\qquad
 \frac{\partial \psi_\tau}{\partial \psi_{ij}}
       =\frac \sigma2 e^{-2\psi}h^{\sigma-1}P^{ij}.
\]
This is uniformly parabolic. To apply the estimates in Section~\ref{teil2} on a convex set of bounded jets, extend $r\mapsto r^\sigma$ smoothly outside the positive interval containing all values of $h$, with derivative bounded above and below by positive constants. One obtains such an extension by extending the derivative with constant positive tails and integrating. The resulting equation agrees with the original on the solutions. More explicitly, on the bounded chart jets $P$ has eigenvalues in $[v^{-2},1]$ in orthonormal coordinates. After the scalar extension take a convex box containing those jets and use the extension of §\ref{teil2} on this box. The chart estimates of \cite[Theorem~5]{APar} and Schauder iteration give smooth compactness of time translates in radial coordinates.

\zwi{Strict convexity of the limit.}
If $\inf a=0$, take a translated limit on which $a=0$ at some point at time zero. It is a smooth weakly convex radial graph with $h$ bounded below by a positive constant. Near any zero of $a$, the eigenvalue is simple, and the evolution formula in Lemma~\ref{p:barrier} gives
\[
      (\partial_\tau-F_H\Delta-W\cdot\nabla)a\ge-Ca .
\]
Here $W$ is the smooth tangential drift caused by the radial parametrization. The inequality follows by discarding nonnegative gradient terms and using bounded curvature. The strong parabolic minimum principle gives $a=0$ on a spatial neighborhood at the same time, using an earlier time cylinder and continuity. Thus the zero set on that slice is both open and closed. This would give $K=ab\equiv0$ on a sphere, contradicting Gauss--Bonnet. Hence $\inf a>0$.

\zwi{Order of the estimates.}
The scalar lower bound for $h$ makes the radial equation uniformly parabolic even along a sequence with $a\to0$. A limiting zero would have $b=2h>0$, so a single smooth eigenvalue branch suffices in its neighborhood. Only after excluding this case do we pass back to a uniformly regular inverse Gauss map.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\CFturn\CFwhere{\thesection\enspace / \enspace E / The three implications}\mathtext\resumeat{We now pass between a centered eternal solution and an ancient unnormalized one. The bound just proved permits time translation in both directions.}
\subsection{Equivalence of the rigidity statements}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:7}
\CFproofhead{cf:item:7}{Theorem~\ref*{cf:item:7}, equivalences}
The equivalence turns a convergence problem into a classification of complete orbits. Normalize at extinction and use time translates in opposite directions.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:89}
\CFstep{1}{Good powers force rigidity}
For (1) $\Rightarrow$ (2) we transfer pinching from times tending to the distant past.
\begingroup
Assume first that $\sigma\in\good$, and take a centered eternal solution of bounded diameter. By Lemma~\ref{p:diam-compact} it has uniform two-sided curvature bounds. A subsequence of translates by $\tau_j\to-\infty$ converges smoothly to a centered eternal flow. Starting from its zero slice, goodness gives $\pin<R(\sigma)$ at some finite positive elapsed time $\eta_0$. Thus the original solution satisfies this strict inequality at $\tau_j+\eta_0$ for all large $j$. Lemma~\ref{p:pinching} gives exponential decay forward from these times with the same positive $\kappa$. Sending $j\to\infty$ at any fixed time forces $d^2\equiv0$. The radius and center argument above gives the unit sphere.

\clearpage\CFwhere{18\enspace / \enspace E / Ancient and forward limits}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:92}
\CFstep{2}{Return to an ancient solution}
Assume (2). The pinching hypothesis in (3) will give bounded diameter after normalization of the ancient flow.
To deduce (3) from (2), take an ancient solution with a fixed positive pinching constant and normalize at extinction. It has bounded diameter. Indeed, the geometric calculation in the proof of Corollary~\ref{cor:ancient-pin} gives
\[
           \diam K_\tau\le16(2+\delta+\delta^{-1})\,r_{\rm in}(K_\tau)
                         \le16(2+\delta+\delta^{-1})
\]
for $0<\delta\le1$, independently of the speed. Assertion (2) now gives a spherical solution.
\CFstep{3}{Recover forward convergence}
Assume (3). For (1), we apply \CFuse{th:D}{Theorem D} to an arbitrary sequence of late times.
Every forward solution has, by Theorem~\ref{compact}, centered eternal limits with a fixed positive pinching constant. On undoing the normalization they are ancient solutions. Assertion (3) makes each limit spherical. This gives convergence of the whole orbit and proves (1).
\unskip\nobreak\hfill\(\square\)\par\endgroup

Equivalently, one can require rigidity of centered eternal solutions with $a$ bounded below. Such a bound gives a diameter bound by the Gauss map, and Lemma~\ref{p:diam-compact} gives the converse. Another equivalent condition on a centered eternal orbit is $\sup h<\infty$, since \eqref{p:support} then bounds $s$, and bounded diameter controls $h$ by \eqref{p:harnack}. These equivalences concern uniform bounds for the entire history.

\ret{E}

\startsection{19}{F / Rotational symmetry}{Roundness from rotational symmetry}\label{teilRot}\label{proof:F}
\phantomsection\label{cf:guide:th:F}
\CFresume{th:F}{Theorem F\enspace ·\enspace Proof strategy}
An axis reduces the flow to a scalar equation. A finite rotation does not, so we pass to the axial case by compactness.
\CFplan{Step 1 treats continuous symmetry. The uniform separation in Step 2 permits the final limit.}{%
1 & meridian equation & \CFuse{cf:proof:8}{A zero count} forces a stationary limit and roundness.\\
2 & 1 and compactness & \CFuse{cf:proof:17}{Separation} from axial symmetry in the nonround case.\\
3 & 1 and 2 & \CFuse{cf:proof:8b}{A sequence of rotations} with increasing order contradicts separation.\\
}

For a surface of revolution the time derivative of the support satisfies a scalar parabolic equation on a meridian. A zero count will give stationarity of every limiting flow.

\subsection{Stationary solutions and a meridian equation}
On any strictly convex stationary solution one has $h^\sigma=s$. A dilation by $2^{\sigma/(\sigma+1)}$ puts this in the form $H^\sigma=\langle X,\nu\rangle$. By Gao, Li and Ma \cite[Theorem~1.4 with $k=1$]{GLM} the surface is a sphere. The original equation then fixes its center at zero and its radius at one. We will apply this classification only after proving stationarity.

Let the initial surface be invariant under all rotations about a line. By uniqueness so is the flow, and its extinction point lies on that line. In centered coordinates write $s=s(\theta,\tau)$ with polar angle $0\le\theta\le\pi$. The radii are
\[
  r_1=s_{\theta\theta}+s,\qquad r_2=\cot\theta\,s_\theta+s,\qquad
  h=\tfrac12(r_1^{-1}+r_2^{-1}).
\]
Differentiating \eqref{p:support} in time, $v=s_\tau$ satisfies
\begin{equation}\label{p:meridian}
\begin{aligned}
 v_\tau&=A v_{\theta\theta}+B\cot\theta\,v_\theta+(1+A+B)v,\\
 A&=\sigma h^{\sigma-1}/(2r_1^2),\qquad B=\sigma h^{\sigma-1}/(2r_2^2).
\end{aligned}
\end{equation}
The letters $A,B$ in this calculation denote scalar coefficients. They are positive and bounded above and below on compact time strips. Both are smooth and even at the poles, and $v_\theta$ vanishes there. Indeed $s=g(\cos\theta,\tau)$ with $g$ smooth up to both endpoints, by smooth axial invariance in geodesic normal coordinates. Thus $r_1-r_2=\sin^2\theta\,g_{zz}$ for $z=\cos\theta$. In particular $(B-A)\cot\theta$ extends smoothly and vanishes at both poles.

\stage{F / The two poles}{The coefficient of the first derivative in the meridian equation is singular at the poles. We convert each end to a regular radial equation.}
\subsection{Counting zeros including the poles}
The equation has the form of \cite[(2.2), Lemma~2.5]{La} after separating $A\cot\theta\,v_\theta$ from the first-order term. The correction to (1.4) of that paper concerns a different identity. We give a local reduction to the radial zero-number theorem \cite[Lemma~3.2(i)--(iii) and Remark~3.3]{Po}. This also checks the endpoint issue for variable leading coefficients.

At any interior time at which $v$ is nonzero somewhere, choose a point of $(0,\pi)$ where $v$ stays nonzero on a small open time interval about that time. Cut the meridian there. On each part measure $x\in[0,b]$ from its pole, using $x=\pi-\theta$ on the southern part. The equation retains the form \eqref{p:meridian} in $x$. Define
\[
 m(\tau)=\left(\int_0^b A(x,\tau)^{-1/2}\dd x\right)^{-1},\qquad
 y=m(\tau)\int_0^x A(\xi,\tau)^{-1/2}\dd\xi,\qquad
 \frac{\dd T}{\dd\tau}=m^2 .
\]
Then $v=w(y,T)$, $0\le y\le1$, solves
\[
 w_T=w_{yy}+(y^{-1}+d)w_y+c w,\qquad
 d=\frac{A y_{xx}+B\cot x\,y_x-y_\tau}{m^2}-\frac1y,\qquad
 c=\frac{1+A+B}{m^2}.
\]
Near zero $y=m A(0,\tau)^{-1/2}x+O(x^3)$ is odd. Since $A(0,\tau)=B(0,\tau)$ the singular terms cancel and $d$ extends smoothly as an odd function vanishing at zero. Put $w=e^g u$ with $g_y=-d/2$ and $g(0,T)=0$. This gives
\[
 u_T=u_{yy}+y^{-1}u_y+
 \left(c-g_T-\tfrac12d_y-\tfrac14d^2-\frac{d}{2y}\right)u .
\]
The potential is smooth, even at zero and bounded on a smaller time interval. The even solution defines a smooth radial solution on the two-dimensional unit ball, nonzero at its outer radius. The changes preserve zeros and their multiplicities. By \cite[Lemma~3.2(i)--(iii) and Remark~3.3]{Po}, the number of zeros on each interval is finite, is nonincreasing, and drops strictly across any multiple zero, including a zero at the center. Adding the counts is legitimate since the cut point is nonzero. These local assertions give the same conclusion on any compact time interval of nontrivial slices by a finite covering.

\stage{F / A stationary limit}{The zero count drops at a multiple zero. At a pole the meridian derivative vanishes automatically, so every zero there forces a drop.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:8}
\CFproofhead{cf:item:8}{Theorem~\ref*{cf:item:8}, rotational case}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:148}
We use the zero count to identify a stationary limit and the classification to determine its shape.
\begingroup
If $v$ vanishes identically on a time slice, that slice is stationary and the solution remains there by uniqueness. Otherwise every zero of $v(0,\tau)$ is a multiple zero because $v_\theta(0,\tau)=0$. The finite zero count at any fixed positive time permits only finitely many subsequent drops. Hence $v(0,\tau)$ eventually has a fixed strict sign. The function $s(0,\tau)$ is then monotone and bounded by Theorem~\ref{compact}, so it has a finite limit.

On any smooth eternal time-translate limit, the north-pole value of $s_\infty$ is constant for all time. Thus $\partial_\tau s_\infty$ has a multiple zero at that pole at every time. If it were nontrivial on one slice, it would remain nontrivial on an open interval and the finite zero count would have to drop arbitrarily often there. This is impossible. The limit is stationary and therefore is the unit sphere by \cite{GLM}. Smooth compactness gives convergence of the whole orbit.
\unskip\nobreak\hfill\(\square\)\par\endgroup

In particular the surfaces of revolution constructed in the example following \cite[Theorem~3]{ASurf}, on which the maximum pinching ratio initially increases, also become round for the speed $h^\sigma$. This explains why an initial increase of that ratio cannot by itself furnish a counterexample.

\scopebox{Where the symmetry enters}{At a zero of the normalized support velocity \(v=s_\tau\) at the pole, symmetry also gives \(v_\theta=0\). The original inward speed stays strictly positive. A multiple zero then forces the strict drop used above.}
\trail{\go{p:meridian}{Meridian equation}\qquad\go{th:F}{Theorem F}}
\stage{F / Finite rotations}{Axial symmetry of a limiting slice is already decisive. We measure how closely a late slice can approach that symmetry.}
\subsection{A finite rotation of sufficiently high order}
For $e\in\Sph$ let $R_{e,\alpha}$ be rotation about $\R e$ by angle $\alpha$. Define
\[
 \mathcal A_e s(n)=\frac{1}{2\pi}\int_0^{2\pi}s(R_{e,\alpha}n)\dd\alpha,\qquad
 d_{\rm ax}(s)=\min_{e\in\Sph}\|s-\mathcal A_e s\|_\infty .
\]
The minimum exists by compactness, vanishes precisely for an axially symmetric support function about some axis through zero and is Lipschitz with constant two in the supremum norm.

\begin{CFproposition}{\hyperref[cf:proof:17]{Uniform separation from axial symmetry}}\label{p:axgap}\label{cf:item:17}
\CFhyp{Use the normalized flow with exponent $\sigma>1$ and let $d_{\rm ax}$ measure distance of the support function to axial symmetry as defined above.}
\CFcon For every compact interval $I\subset(1,\infty)$ there is $\varepsilon_{\rm ax}>0$ such that every solution with exponent in $I$ which fails to become round satisfies
\[
              \liminf_{\tau\to\infty}d_{\rm ax}(s(\cdot,\tau))\ge\varepsilon_{\rm ax} .
\]
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:17}
\CFproofhead{cf:item:17}{Proposition~\ref*{cf:item:17}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:173}
A sequence approaching axial symmetry would have a round limit. We compare that conclusion with the pinching condition along the sequence.
\begingroup
Otherwise take counterexamples with $\sigma_j\to \sigma_0\in I$ after extraction, and arbitrarily late slices with $d_{\rm ax}<1/j$. Choose the slices so that the uniform bounds hold at least $j$ units into the past. Theorem~\ref{compact} gives an eternal limit with $d_{\rm ax}(s_\infty(\cdot,0))=0$ and $\pin_\infty(\tau)\ge R(\sigma_0)>1$ for every $\tau$. The forward solution from that zero slice is axially symmetric and must become round by the result just proved. This contradicts the uniform separation.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:8b}
\CFproofhead{cf:item:8}{Theorem~\ref*{cf:item:8}, finite symmetry}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:177}
The separation in Proposition~\ref{p:axgap} is uniform on the compact interval. It therefore suffices to approximate every axial rotation by a symmetry of the same surface.
\begingroup
If the initial surface is invariant under a rotation of order $m\ge2$, its powers include rotation through $2\pi/m$. The extinction point is fixed and hence the normalized axis passes through the origin. Each angle differs from some $2\pi k/m$ by at most $\pi/m$. Because $X=sn+\bar\nabla s$ and $\max |X|=\max s$, \eqref{p:uniform} gives, at late times,
\[
  |s(R_{e,\alpha}n)-s(n)|\le \frac{\pi}{m}\|\bar\nabla s\|_\infty
                      \le\frac{\pi s_+}{m}.
\]
Averaging and applying Proposition~\ref{p:axgap} proves the assertion for any integer $m_0(I)>\pi s_+/\varepsilon_{\rm ax}$ with $m_0(I)\ge2$. The proof does not give a numerical value for $\varepsilon_{\rm ax}$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\ret{F}
\clearpage\CFwhere{19\enspace / \enspace F / Positive times}
\begin{CFcorollary}{\hyperref[cf:proof:18]{Instant strict convexity extends the conclusions}}\label{cf:item:18}
\CFhyp{Let a smooth closed connected convex initial surface in $\R^3$ move inward with speed $H^\sigma$, $H$ the sum of principal curvatures, $\sigma>1$. Suppose the solution becomes strictly convex for every positive time. A good exponent gives smooth spherical convergence at extinction for all strictly convex initial data. See \CFuse{th:F}{Theorem F} for the rotational hypotheses.}
\CFcon The symmetry conclusions and all assertions of round-point convergence for good exponents remain valid for smooth, closed, connected convex initial surfaces with $H>0$ everywhere.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:18}
\CFproofhead{cf:item:18}{Corollary~\ref*{cf:item:18}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rigidity:190}
Strict convexity at a positive time allows a restart. We check that the required symmetry survives until then.
\begingroup
Schulze \cite[Theorem~1.1]{Sz2} gives strict convexity at every positive time under these hypotheses. Restart at such a time. Uniqueness preserves the required symmetries.
\unskip\nobreak\hfill\(\square\)\par\endgroup
\startsection{20}{The first correction}{The quadratic term and its sharp decay}\label{teil18}

The spectral argument for $\sigma=6$ extends to every $\sigma>1$ once smooth roundness is known. In particular it applies without any further hypothesis to the surfaces of Theorem~\ref{axial}. Our normalization fixes the time and space translations using the actual extinction time and point.

\begin{CFproposition}{\hyperref[cf:proof:19]{The leading degree-two harmonic and its sharp rate}}\label{p:rate}\label{cf:item:19}
\CFhyp{Let $\widehat M_t\subset\R^3$ move inward with speed $(\widehat\lambda_1+\widehat\lambda_2)^\sigma$ for principal curvatures $\widehat\lambda_i>0$. Center at extinction point $z$ and rescale by the sphere radius $\normscale_\sigma(t)$ with extinction time $T$. Suppose the solution with exponent $\sigma>1$ converges smoothly to a round point. Denote the centered, normalized support function by $s$ and set
\[
 e^{-\tau}=\normscale_\sigma(t),\qquad \varphi(n,\tau)=s(n,\tau)-1,\qquad \lambda_\sigma=2\sigma-1.
\]}
\CFcon There is a unique symmetric trace-free $3\times3$ matrix $\Phi$ such that, writing $q_\Phi(n)=\langle\Phi n,n\rangle$, we have for every integer $m\ge0$ and all sufficiently large $\tau$
\[
 \|\varphi(\cdot,\tau)\|_{C^m(\Sph)}\le C_m e^{-\lambda_\sigma\tau},\qquad
 \|\varphi(\cdot,\tau)-e^{-\lambda_\sigma\tau}q_\Phi\|_{C^m(\Sph)}\le C_m e^{-2\lambda_\sigma\tau}.
\]
In the original variables, as $t\uparrow T$,
\[
 d_{\rm H}\big(\widehat M_t,z+\normscale_\sigma(t)\Sph\big)=O\big((T-t)^{2\sigma/(\sigma+1)}\big),
 \qquad
 \max_{\widehat M_t}|\widehat\lambda_2-\widehat\lambda_1|
       =O\big((T-t)^{(2\sigma-2)/(\sigma+1)}\big),
\]
where $d_{\rm H}$ denotes Hausdorff distance.
\end{CFproposition}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:19}
\CFproofhead{cf:item:19}{Proposition~\ref*{cf:item:19}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:asymptotics:25}
The normalized equation determines the rate of each harmonic. To identify the first correction we must also control the modes of degree zero and one.
\begingroup
\textit{Linearization.}
By the assumed smooth convergence in Gauss coordinates, $\varphi\to0$ in $C^\infty(\Sph)$. Write $\rr[\varphi]=\bar\nabla^2\varphi+\varphi\bar g$, raising one index with the round metric. The radius tensor is $I+\rr[\varphi]$. For a symmetric endomorphism $J$ with operator norm at most $1/2$, Taylor expansion gives
\[
 \left(\tfrac12\tr (I+J)^{-1}\right)^\sigma
       =1-\tfrac \sigma2\tr J+\mathcal T(J),\qquad \mathcal T(0)=0,\quad D\mathcal T(0)=0 .
\]
Indeed, the differential of inversion at $I$ is $J\mapsto-J$. The expansion applies uniformly for all large $\tau$. By \eqref{p:support} and $\tr\rr[\varphi]=\bar\Delta\varphi+2\varphi$,
\[
 \varphi_\tau=\mathcal L_0\varphi+\mathcal N,\qquad
 \mathcal L_0=\tfrac \sigma2\bar\Delta+(\sigma+1),\qquad \mathcal N=-\mathcal T(\rr[\varphi]).
\]
On spherical harmonics of degree $\ell$ the eigenvalue is $\mu_\ell=\sigma+1-\tfrac \sigma2\ell(\ell+1)$. The first four are $\sigma+1,1,-\lambda_\sigma,-\mu$ where $\mu=5\sigma-1>2\lambda_\sigma$.

\zwi{Nonlinear estimate.}
Let $\mathsf P_\ell$ be the orthogonal projection onto degree $\ell$. For each integer $m\ge0$ use the Sobolev norm
\[
 \|v\|_m^2=\sum_{\ell\ge0}(1+\ell(\ell+1))^m\|\mathsf P_\ell v\|_{L^2}^2 .
\]
This norm is equivalent to the usual derivative norm on $\Sph$. For all sufficiently large $\tau$,
\[
 \|\mathcal N\|_m
 \le C_m \|\varphi\|_{C^{m+2}}^2
 \le C_m \|\varphi\|_{m+4}^2
 \le C_m \|\varphi\|_m^{3/2}\|\varphi\|_{m+16}^{1/2}.
\]
For the first inequality use $\mathcal T(J)=O(|J|^2)$ and $D\mathcal T(J)=O(|J|)$. In each differentiated term either a first differential of $\mathcal T$ occurs or at least two factors are derivatives of $J=\rr[\varphi]$. All differentials of $\mathcal T$ of the required orders are bounded on the indicated ball, and $\|\varphi\|_{C^{m+2}}\le1$ eventually. The second inequality is Sobolev embedding on the two-sphere. The third follows by Hölder's inequality in the spectral sum, since $m+4=\tfrac34 m+\tfrac14(m+16)$. Smooth convergence bounds the last factor uniformly in time.

\CFturn\CFwhere{\thesection\enspace / \enspace The modes of degrees zero and one}\mathtext\resumeat{The nonlinear forcing is small. We must also remove the two growing components, using the assumed convergence after centering and rescaling.}
\zwi{Control of the growing modes.}
Fix $m$. Let $\mathsf P_+=\mathsf P_0+\mathsf P_1$, $\mathsf P_-=I-\mathsf P_+$, and put $x=\|\mathsf P_+\varphi\|_m$, $y=\|\mathsf P_-\varphi\|_m$. Both tend to zero. The projections are orthogonal in every spectral norm. Differentiating the squared norms and using Cauchy--Schwarz gives
\[
 \tfrac12(x^2-y^2)'\ge x^2+\lambda_\sigma y^2-\|\mathcal N\|_m\|\varphi\|_m .
\]
Indeed, the nonlinear term pairs $\mathcal N$ with $(\mathsf P_+-\mathsf P_-)\varphi$, whose norm is $\|\varphi\|_m$. Since $\|\mathcal N\|_m\le C_m\|\varphi\|_m^{3/2}$, the right side is eventually nonnegative. Thus $x^2-y^2$ is eventually nondecreasing with limit zero, so $x\le y$ and $\|\varphi\|_m\le\sqrt2\,y$. Consequently
\[
 \tfrac12(y^2)'\le-\lambda_\sigma y^2+\|\mathcal N\|_m y
                     \le(-\lambda_\sigma+C_m y^{1/2})y^2 .
\]
Eventually the coefficient is at most $-\lambda_\sigma/2$, whence $y=O(e^{-\lambda_\sigma\tau/2})$. Now $y^{1/2}$ is integrable. Applying the integrating factor to the same inequality gives $y=O(e^{-\lambda_\sigma\tau})$, without dividing by $y$. This holds for every $m$. The bound by $\|\varphi\|_{m+4}^2$ now gives $\|\mathcal N\|_m=O(e^{-2\lambda_\sigma\tau})$.

\zwi{The leading harmonic.}
Write $\varphi_\ell=\mathsf P_\ell\varphi$ and $\mathcal N_\ell=\mathsf P_\ell\mathcal N$. For $\ell=0,1$, convergence to zero determines the integration constant in the mode equation,
\[
 \varphi_\ell(\tau)=-\int_\tau^\infty e^{\mu_\ell(\tau-r)}\mathcal N_\ell(r)\dd r
                   =O(e^{-2\lambda_\sigma\tau}).
\]
Since $(e^{\lambda_\sigma\tau}\varphi_2)'=e^{\lambda_\sigma\tau}\mathcal N_2=O(e^{-\lambda_\sigma\tau})$, the limit $\Psi=\lim_{\tau\to\infty}e^{\lambda_\sigma\tau}\varphi_2(\tau)$ exists and $\varphi_2=e^{-\lambda_\sigma\tau}\Psi+O(e^{-2\lambda_\sigma\tau})$. For $v=\sum_{\ell\ge3}\varphi_\ell$, variation of constants in each mode and $\mu_\ell\le-\mu$ give, for fixed large $\tau_0$,
\[
 \|v(\tau)\|_m
 \le e^{-\mu(\tau-\tau_0)}\|v(\tau_0)\|_m
   +C_m\int_{\tau_0}^\tau e^{-\mu(\tau-r)}e^{-2\lambda_\sigma r}\dd r
 =O(e^{-2\lambda_\sigma\tau}).
\]
The bound follows first for finite sums by the triangle inequality and then by passage to the limit. A degree-two harmonic is the restriction of a homogeneous harmonic quadratic polynomial. Thus $\Psi=q_\Phi$ for a unique symmetric $\Phi$ with $\tr\Phi=0$, since the Euclidean Laplacian of this polynomial is $2\tr\Phi$. Sobolev embedding $H^{m+2}(\Sph)\hookrightarrow C^m(\Sph)$ gives the asserted expansion.

\zwi{Original scale.}
The Gauss parametrization $X=sn+\bar\nabla s$ gives $|X-n|=O(e^{-\lambda_\sigma\tau})$ uniformly. Multiplication by $\normscale_\sigma(t)$ yields the Hausdorff bound. The eigenvalues of $(I+\rr[\varphi])^{-1}$ are $1+O(e^{-\lambda_\sigma\tau})$. Multiplication by $\normscale_\sigma(t)^{-1}$ gives the stated bound on the curvature difference.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\zwi{Interpretation.}
The ellipsoid $(I+e^{-\lambda_\sigma\tau}\Phi)\Sph$ has support function
\[
 |(I+e^{-\lambda_\sigma\tau}\Phi)n|=1+e^{-\lambda_\sigma\tau}q_\Phi(n)+O(e^{-2\lambda_\sigma\tau}).
\]
This follows by Taylor expansion in every $C^m$ norm. The exponent $\lambda_\sigma$ is sharp for the linearized equation because each nonzero degree-two mode decays at exactly this rate. If $\Phi=0$ the nonlinear solution satisfies the faster bound $O(e^{-2\lambda_\sigma\tau})$. Sharpness for the nonlinear equation requires a separate example with $\Phi\ne0$.

\par\medskip\CFwhere{20\enspace / \enspace A nonzero leading harmonic}\resumeat{The spectral calculation allows the first coefficient to vanish. An explicit family realizes a nonzero coefficient at each exponent.}

\subsection{Attainment of the rate for the nonlinear flow}
\begin{CFclaim}{An ellipsoid realizes the rate}\label{cf:ellipsoid}
\CFhyp{Use the inward speed $H^\sigma$ in $\R^3$ with $H$ the sum of principal curvatures and $\sigma>1$. Center at extinction and use the shrinking sphere radius as length unit. Write $\lambda_\sigma=2\sigma-1$. The trace-free symmetric matrix $\Phi$ gives the leading quadratic harmonic $n\mapsto\langle\Phi n,n\rangle$ of the normalized support function as in \CFuse{p:rate}{the expansion}.}
\CFcon For every $\gamma>0$, the initial ellipsoid with center $0$ and semiaxes $1,1,\sqrt{1+\gamma}$ along the coordinate axes has $\Phi\ne0$. Thus the exponent $\lambda_\sigma$ cannot be increased in the general estimate.
\end{CFclaim}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:cf:ellipsoid}
To prove \CFuse{cf:ellipsoid}{attainment}, we need a nonzero leading harmonic. An infinitesimal rotation of an ellipsoid detects a nonzero quadratic mode.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:asymptotics:98}
Reflection fixes the relevant symmetry class. The rotation argument must detect a nonzero amplitude within that class.
\begingroup
By Theorem~\ref{axial} the ellipsoid becomes round for every $\sigma>1$. The flow preserves the three coordinate reflections by uniqueness. Indeed, each reflected surface solves the same flow, and the support function comparison in Section~\ref{teil1} applies in both directions. The extinction point is fixed by all three reflections, hence $z=0$. Let $T$ be the actual extinction time and $\tau_i=-\log \normscale_\sigma(0)$. At the initial normalized time we have
\[
 s(n,\tau_i)=\normscale_\sigma(0)^{-1}\sqrt{1+\gamma n_3^2}.
\]
Set $\zeta(n)=n_1n_3$, $\Omega=\{n\in\Sph:n_1>0,\ n_3>0\}$, and let $\mathcal Z=n_1\partial_{n_3}-n_3\partial_{n_1}$ be the infinitesimal rotation on $\Sph$. The function $\psi=\mathcal Zs$ is odd in $n_1$ and in $n_3$. Thus $\psi=0$ on $\partial\Omega$ and, on $\Omega$,
\[
 \psi(n,\tau_i)=\frac{\gamma\,\zeta(n)}{\normscale_\sigma(0)\sqrt{1+\gamma n_3^2}}
       \ge c_\gamma\zeta(n),\qquad
 c_\gamma=\frac{\gamma}{\normscale_\sigma(0)\sqrt{1+\gamma}}>0 .
\]

Rotating the argument of $s$ gives another solution of \eqref{p:support}. Differentiating this family at angle zero yields the exact linear equation, with $R=\rr[s]$,
\[
 \psi_\tau=\mathcal L_s\psi,\qquad
 \mathcal L_s u=u+\mathsf C_s:\rr[u],\qquad
 \mathsf C_s=\tfrac \sigma2\big(\tfrac12\tr R^{-1}\big)^{\sigma-1}R^{-2}.
\]
Here $\mathsf C_s$ is positive definite, and the operator at $s=1$ is $\mathcal L_0$. Since $\zeta$ is a degree-two harmonic, the $C^4$ estimate for $\varphi$ yields
\[
 E_\zeta=\mathcal L_s\zeta+\lambda_\sigma\zeta
         =(\mathsf C_s-\tfrac \sigma2 I):\rr[\zeta],\qquad
 \|E_\zeta(\cdot,\tau)\|_{C^2}=O(e^{-\lambda_\sigma\tau}).
\]
The two reflections defining $\Omega$ commute with $\mathcal L_s$ because they preserve $s$. Hence $E_\zeta$ is odd in both coordinates, and
\[
 |E_\zeta(n,\tau)|\le \beta(\tau)\zeta(n)\quad(n\in\Omega),\qquad
 \beta(\tau)=C\|E_\zeta(\cdot,\tau)\|_{C^2}.
\]
To see this near either corner, use $n_1,n_3$ as local coordinates and integrate the mixed derivative over $[0,n_1]\times[0,n_3]$. Away from the corners one integration in the vanishing coordinate suffices near each side, while $\zeta$ is bounded below on the remaining compact set. Thus one fixed $C$ suffices, and $\beta$ is integrable on $[\tau_i,\infty)$ by smoothness and the decay above.

\stage{A lower bound for the quadratic term}{The error in the rotational derivative is now integrable in time. We absorb it into a comparison function with the desired decay.}
It follows that
\[
 \underline\psi(n,\tau)=
 c_\gamma\exp\!\left(-\lambda_\sigma(\tau-\tau_i)-\int_{\tau_i}^\tau\beta(r)\dd r\right)\zeta(n)
\]
satisfies $(\partial_\tau-\mathcal L_s)\underline\psi\le0$ on $\Omega$. It vanishes on the sides and lies below $\psi$ initially. On each finite time interval choose $A>\sup(1+\tr\mathsf C_s)$. A negative minimum of $e^{-A(\tau-\tau_i)}(\psi-\underline\psi)$ would be spatially interior at a time after $\tau_i$, contradicting the supersolution inequality with strictly negative zeroth-order coefficient. This also covers the corners, where both functions vanish. Hence $\psi\ge\underline\psi$ for all times. At any fixed $n\in\Omega$ the $C^1$ expansion gives
\[
 \mathcal Z q_\Phi(n)=\lim_{\tau\to\infty}e^{\lambda_\sigma\tau}\psi(n,\tau)
 \ge c_\gamma \exp\!\left(\lambda_\sigma\tau_i-\int_{\tau_i}^{\infty}\beta(r)\dd r\right)\zeta(n)>0 .
\]
Thus $\Phi\ne0$ and $e^{\lambda_\sigma\tau}\|\varphi\|_{C^0}\to\|q_\Phi\|_{C^0}>0$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\zwi{Sharpness in the original scale.} If $\Phi\ne0$, both exponents $2\sigma/(\sigma+1)$ and $(2\sigma-2)/(\sigma+1)$ are optimal as well. The supremum norm of the difference of two support functions is at most the Hausdorff distance of the boundaries. This follows by comparing each support point with a nearest point on the other surface and taking scalar products. Thus $\normscale_\sigma(t)\|\varphi\|_{C^0}$ gives the required lower bound for the distance.

Let $\chi_1\le\chi_2\le\chi_3$ be the eigenvalues of $\Phi$ and $n$ a unit eigenvector for $\chi_2$. Differentiating $q_\Phi$ twice along great circles gives $\rr[q_\Phi](n)=2\Phi|_{n^\perp}-\chi_2 I$. The $C^2$ expansion yields the normalized Weingarten map
\[
 A(n,\tau)=I-e^{-\lambda_\sigma\tau}\rr[q_\Phi](n)+O(e^{-2\lambda_\sigma\tau}).
\]
The variational characterization of eigenvalues now gives $b-a=2(\chi_3-\chi_1)e^{-\lambda_\sigma\tau}+O(e^{-2\lambda_\sigma\tau})$ at this normal. Since $\tr\Phi=0$ and $\Phi\ne0$, we have $\chi_3>\chi_1$. Multiplication by $\normscale_\sigma(t)^{-1}$ gives the second lower bound.

\flag{20.2}{The nonlinear correction}
\subsection{The second term and the mean support function}\label{second}
The leading harmonic alone determines the first nonlinear correction. Its average is particularly informative. The linear term averages to zero, so the first change in the mean support appears at twice the decay exponent.

\begin{CFproposition}{\hyperref[cf:proof:20]{The second term and its spherical mean}}\label{secondterm}\label{cf:item:20}
\CFhyp{Assume smooth round convergence under inward speed $H^\sigma$ in $\R^3$, with $H$ the curvature sum and $\sigma>1$. Let $s$ be the normalized support function about the extinction point, $\tau$ minus the log of the shrinking sphere radius, and $\lambda_\sigma=2\sigma-1$. Write $\Phi$ for the symmetric trace-free amplitude of the leading quadratic harmonic and $\mathsf P_j$ for projection onto spherical harmonics of degree $j$.}
\CFcon Under the hypotheses of Proposition~\ref{p:rate}, write \(q_\Phi(n)=\langle\Phi n,n\rangle\) and define
\[
\begin{aligned}
 Q(n)&=2\sigma\tr(\Phi^2)-4\sigma\langle\Phi^2 n,n\rangle
                 +\sigma(2\sigma+3)q_\Phi(n)^2,\\
 \Theta&=\frac{\mathsf P_0 Q}{5\sigma-1}
      +\frac{\mathsf P_2 Q}{2\sigma-1}
      -\frac{\mathsf P_4 Q}{5\sigma+1}.
\end{aligned}
\]
Then in each \(C^m(\Sph)\) norm,
\begin{equation}\label{secondexp}
s=1+e^{-\lambda_\sigma\tau}q_\Phi+e^{-2\lambda_\sigma\tau}\Theta
      +o(e^{-2\lambda_\sigma\tau}).
\end{equation}
In particular the spherical mean satisfies
\[
\lim_{\tau\to\infty}e^{2\lambda_\sigma\tau}
\left(\frac1{4\pi}\int_{\Sph}s\dd\omega-1\right)
=\frac{4\sigma(\sigma+4)}{15(5\sigma-1)}\tr(\Phi^2).
\]
\end{CFproposition}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:20}
\CFproofhead{cf:item:20}{Proposition~\ref*{cf:item:20}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:asymptotics:179}
To recover the spherical mean we need only the constant projection of the quadratic forcing.
\begingroup
Put \(J=\rr[q_\Phi]\). Since \(\rr[\varphi]=e^{-\lambda_\sigma\tau}J+O(e^{-2\lambda_\sigma\tau})\) with all spatial derivatives, expansion of the inverse matrix and the scalar power gives, in every Sobolev norm,
\[
 \mathcal N=-e^{-2\lambda_\sigma\tau}\left(\frac{\sigma}{2}\tr(J^2)+
 \frac{\sigma(\sigma-1)}8(\tr J)^2\right)+O(e^{-3\lambda_\sigma\tau}).
\]
In fact \((I+U)^{-1}=I-U+U^2+O(|U|^3)\). In the power of half the trace, the quadratic term receives contributions from \(\tr(U^2)/2\) and from the square of \(-\tr U/2\). This explains the two summands.
For \(\Pi=I-n\otimes n\), we have \(J=2\Pi\Phi\Pi-q_\Phi I\) on \(n^\perp\). Hence
\[
 \tr J=-4q_\Phi,\qquad
 \tr(J^2)=4\tr(\Phi^2)-8\langle\Phi^2n,n\rangle+10q_\Phi^2 .
\]
The term in parentheses is \(Q\).
\flag{20.2}{The three denominators}
\resumeat{The forcing term at order \(e^{-2\lambda_\sigma\tau}\) is \(-Q\). We solve for its contribution in each spherical harmonic and estimate what remains.}
The even polynomial \(Q\) on the sphere has only degrees \(0,2,4\). Substituting \(e^{-2\lambda_\sigma\tau}\Theta\) gives
\((\mathcal L_0+2\lambda_\sigma)\Theta=Q\).
Indeed the three eigenvalues of this shifted operator are
\[
\begin{array}{c|l|l}
 \ell & \mu_\ell & \mu_\ell+2\lambda_\sigma\\ \hline
 0&\sigma+1&5\sigma-1\\
 2&1-2\sigma&2\sigma-1\\
 4&1-9\sigma&-5\sigma-1 .
\end{array}
\]
All three are nonzero for \(\sigma>1\). This gives the stated formula for \(\Theta\).

\zwi{The remaining modes.}
Subtract the first two decaying terms in \eqref{secondexp} from \(\varphi\). The remainder \(v=O(e^{-2\lambda_\sigma\tau})\) satisfies \(v_\tau=\mathcal L_0v+O(e^{-3\lambda_\sigma\tau})\). For degrees \(0,1,2\), integrate the mode equations from the future, using \(e^{-\mu_\ell\tau}\mathsf P_\ell v\to0\). This gives \(O(e^{-3\lambda_\sigma\tau})\) in those degrees. On degrees at least three, the variation-of-constants estimate in Proposition~\ref{p:rate} gives
\[
 O\left((1+\tau)e^{-\min\{5\sigma-1,3\lambda_\sigma\}\tau}\right).
\]
Both exponents exceed \(2\lambda_\sigma\), which proves \eqref{secondexp}.

\zwi{The constant mode.}
In an eigenbasis of \(\Phi\), write \([\,\cdot\,]\) for the spherical mean. The averages of \(n_i^2,n_i^4,n_i^2n_j^2\) for \(i\ne j\) are \(1/3,1/5,1/15\), respectively. Indeed a single coordinate has constant density \(1/2\) on \([-1,1]\), giving the first two moments by integration. Averaging \(n_i^2\sum_j n_j^2=n_i^2\) then gives \(1/5+2[n_i^2 n_j^2]=1/3\) for \(j\ne i\). Since \(\tr\Phi=0\),
\[
 [q_\Phi]=0,\qquad [q_\Phi^2]=\tfrac{2}{15}\tr(\Phi^2),\qquad
 [\langle\Phi^2 n,n\rangle]=\tfrac13\tr(\Phi^2).
\]
Consequently,
\[
 [Q]=\left(2\sigma-\tfrac43\sigma+
             \tfrac{2\sigma(2\sigma+3)}{15}\right)\tr(\Phi^2)
      =\tfrac{4\sigma(\sigma+4)}{15}\tr(\Phi^2).
\]
Only the first denominator contributes to the mean of \(\Theta\), giving the asserted limit.
\unskip\nobreak\hfill\(\square\)\par\endgroup
\scopebox{At the sixth power}{The limit is \((16/29)\tr(\Phi^2)\). For \(\Phi\ne0\) this is positive, so even the remainder order \(e^{-22\tau}\) after the first harmonic term is sharp.}
\startsection{21}{A limit exponent}{Continuity and the first entry time}\label{teil21}\label{proof:G}
We now fix a single initial surface $\widehat M_0$. Let $\sigma_j\in\good$ and $\sigma_j\to \sigma_*>1$, and take a compact interval $I\subset(1,\infty)$ containing these exponents. The normalized start time $\tau_i=\tau_i(\sigma)$ depends on $\sigma$. We use $\eta=\tau-\tau_i$ to compare the solutions, with $\eta=0$ at the start. In particular $s_\sigma(\cdot,0)$ is the support function of the \emph{normalized} initial body and depends on $\sigma$.

\subsection{Dependence at finite times}
Use original time $t$ starting at zero for the speed $\widehat H^\sigma$ in \eqref{eqflow}. Write $T_\sigma,z_\sigma$ for the extinction time and point. On every compact time interval before $T_{\sigma_*}$ the unnormalized support functions converge in $C^2$ as $\sigma_j\to \sigma_*$. Indeed the reference radii stay in a compact subset of the positive cone. The map taking $(\sigma,s)$ to the parabolic equation residual and the initial trace is smooth from an open neighborhood in $\R\times C^{2+\alpha,1+\alpha/2}$ to $C^{\alpha,\alpha/2}\times C^{2+\alpha}$ on this strip, $0<\alpha<1$. Its derivative in $s$ is an isomorphism by linear parabolic Schauder theory on the closed sphere. The implicit function theorem and uniqueness give the claim.

Thus $\liminf T_{\sigma_j}\ge T_{\sigma_*}$. If at time $t<T_{\sigma_*}$ the reference body is contained in $B_r(z_{\sigma_*})$, then for large $j$ the others lie inside $B_{2r}(z_{\sigma_*})$. Comparison and nesting yield
\[
          T_{\sigma_j}\le t+\frac{(2r)^{\sigma_j+1}}{2^{\sigma_j}(\sigma_j+1)},\qquad
          |z_{\sigma_j}-z_{\sigma_*}|\le2r .
\]
As $t\uparrow T_{\sigma_*}$ one can take $r\downarrow0$, so $T_{\sigma_j}\to T_{\sigma_*}$ and $z_{\sigma_j}\to z_{\sigma_*}$. The formula
\[
        t=T_\sigma(1-e^{-(\sigma+1)\eta}),\qquad
        e^{-\tau_i}=[(\sigma+1)2^\sigma T_\sigma]^{1/(\sigma+1)}
\]
now gives convergence of the normalized supports in $C^2$ on every bounded $\eta$-interval.

\stage{Uniformity from the initial slice}{Here the initial surface is fixed. The estimates need to hold simultaneously for the entire converging sequence of exponents.}
\subsection{Uniform bounds from the common start}\label{p:family}
The eventual bounds of Theorem~\ref{compact} need not start at a time uniform over arbitrary initial surfaces. For the present family they hold with adjusted constants from $\eta=0$, independently of roundness at $\sigma_*$. To see this, the initial normalized bodies have uniformly bounded radii about zero and two-sided curvature bounds by the preceding continuity. If $\sup_{j,\eta}\max h_j=\infty$, choose first hits of increasing record levels $N_j\to\infty$ after passing to a subsequence. The hitting times must tend to infinity by finite-time continuity. In \eqref{p:harnack}, $\beta=(1-e^{-(\sigma+1)\eta})^{-\sigma/(\sigma+1)}$ is then at most two. The initial comparison for $B=N_j$ holds uniformly, since $x(h/N_j)\to0$ uniformly on the initial slices. Both limits in \eqref{p:records} hold uniformly as $\inf I>1$. This again contradicts \eqref{p:segment}.

Choose a single sufficiently large constant $B$ in Lemma~\ref{p:barrier} so that $B$ dominates every $h_j$ and the comparison holds strictly at the start. This gives a common bound for $F_j/a_j$. Reflection and \eqref{p:support} bound $s_j$ above and away from zero. In the minimum argument of Section~\ref{teil17}, use the smaller of the adjusted $\delta$ and the common positive initial lower bound for $h_js_j^2$. The claimed estimates follow. In particular we can extract a smooth eternal limit about \emph{any} sequence of times $\eta_j\to\infty$ for this family.

\subsection{The first entry time}
Choose $1<q<\min_{\sigma\in I}R(\sigma)$ and define
\[
     \eta_j(q)=\inf\{\eta\ge0:\pin_{\sigma_j}(\eta)\le q\}.
\]
Each time is finite. We claim that
\begin{equation}\label{p:entry}
 M_0\text{ becomes round at }\sigma_*
 \quad\Longleftrightarrow\quad
 \liminf_{j\to\infty}\eta_j(q)<\infty .
\end{equation}
Indeed, if the limiting solution becomes round then at some finite time its ratio is strictly below $q$. By continuity the same holds for all large $j$, so even $\sup_j\eta_j(q)<\infty$. Conversely a bounded subsequence of entry times has a further subsequence tending to some $\eta_*\ge0$. At this time $\pin_{\sigma_*}(\eta_*)\le q<R(\sigma_*)$. Lemma~\ref{p:pinching} and compactness imply roundness.

\stage{Two distinct translation limits}{The first entry time stays bounded precisely in the round case. A diverging entry time gives a second choice of origin in time.}
\begin{CFproposition}{\hyperref[cf:proof:21]{Two eternal limits at a boundary exponent}}\label{p:two}\label{cf:item:21}
\CFhyp{Take a limit $\sigma_*>1$ of good exponents for the normalized flow as in \CFuse{th:G}{Theorem G}. Let $\pin$ be the maximum curvature ratio.}
\CFcon If $\sigma_*\notin\good$, there is a centered eternal $\sigma_*$-flow $S$ with
\[
             \pin_S(\tau)\ge R(\sigma_*)+\delta_I\qquad(\tau\in\R).
\]
For every $1<q<R(\sigma_*)$ there is also a centered eternal $\sigma_*$-flow $U$ with
\[
 \pin_U(\tau)\ge q\ (\tau<0),\qquad
 \pin_U(0)=q,\qquad \pin_U(\tau)\to1\quad(\tau\to+\infty).
\]
Both flows have two-sided positive curvature bounds. Neither is stationary.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:21}
\CFproofhead{cf:item:21}{Proposition~\ref*{cf:item:21}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:51}
The same sequence has two natural time origins. We compare the limits before entry and at the first time of entry.
\begingroup
Choose one initial surface $M_0$ witnessing failure at $\sigma_*$. Start every $\sigma_j$-flow from this same unnormalized surface. A forward limit of its normalized orbit gives $S$ by Theorem~\ref{compact} and \eqref{p:gap}. For the given $q$ discard finitely many indices and shrink $I$ about $\sigma_*$ if needed for \eqref{p:entry}. Then $\eta_j(q)\to\infty$. Translate the $\sigma_j$-flows by precisely these times. Section~\ref{p:family} gives a subsequential eternal limit $U$. The first two properties of $U$ follow by continuity and first entry. The final one follows from Lemma~\ref{p:pinching}. The stationary classification in Section~\ref{teilRot} excludes stationarity in both cases.
\unskip\nobreak\hfill\(\square\)\par\endgroup
The first solution in the proposition already exists at any bad exponent. The second construction uses approximation by good exponents.

\startsection{22}{G / Integrated speed}{An integrated criterion for roundness}\label{teil22}
For a centered normalized solution put
\[
  \jump(\tau)=\int_{\Sph}(s-F)^2\dd\omega
             =\|\partial_\tau s\|_{L^2(\Sph)}^2 ,
\]
where $\dd\omega$ denotes the area element of the unit sphere. We use $\jump$ to distinguish this expression from the dissipation of the sixth-power entropy.

\subsection{One almost stationary sequence}
For each single solution with $\sigma>1$,
\begin{equation}\label{p:almost}
 \text{round-point convergence}\quad\Longleftrightarrow\quad
             \liminf_{\tau\to\infty}\jump(\tau)=0 .
\end{equation}
The forward implication follows from \eqref{p:support}. Conversely extract a smoothly convergent subsequence of slices along which $\jump\to0$, using Theorem~\ref{compact}. The limiting slice satisfies $s=h^\sigma$, so is the unit sphere by \cite{GLM}. Thus $\pin<R(\sigma)$ on a sufficiently late member of the sequence, and roundness follows. This argument needs just one stationary slice of a limit. It does not assume that all limit flows are stationary.

\location{finish:G}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:9}
\CFproofhead{cf:item:9}{Theorem~\ref*{cf:item:9}}
The key is the order of the quantifiers. To bound $B(L)$ below we may choose a different index $j$ for each $L$. An upper bound must work for all $j$ at once.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:73}
\CFstep{1}{Set up the alternative}
Changing the exponent changes the extinction scale. We first put the solutions on a common time interval.
\begingroup
For the fixed initial surface and sequence in Section~\ref{teil21}, put $\eta_j=\eta_j(q)$. The bounds of Section~\ref{p:family} apply on the whole half-line, with constants allowed to depend on this surface and this sequence.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:76}
\CFstep{2}{Failure of roundness}
Failure for the limiting surface must leave a contribution to the accumulated energy on long intervals.
If the limiting solution fails to become round, \eqref{p:entry} gives $\eta_j\to\infty$. We claim that there is $c>0$ with
\begin{equation}\label{p:away}
             \inf_{0\le\eta\le\eta_j}\jump_j(\eta)\ge c
             \qquad\text{for all sufficiently large }j.
\end{equation}
Otherwise choose $\eta'_j\in[0,\eta_j]$ along a subsequence with $\jump_j(\eta'_j)\to0$. For large $j$, $\pin_{\sigma_j}(\eta'_j)\ge q$. For bounded times we may extract a limit by finite-time continuity. For times tending to infinity we use the compactness in Section~\ref{p:family}. In either case the limiting slice satisfies $s=h^{\sigma_*}$ and $\pin\ge q>1$, contradicting the stationary classification. This proves \eqref{p:away}. Given $L>0$, choose $j$ so large that $\eta_j\ge L$. Integration gives $B(L)\ge cL$.

\CFturn\CFwhere{\thesection\enspace / \enspace G / Integrable speed}\mathtext\resumeat{We have proved the lower bound in the nonround case. We now use a uniform entry time to prove boundedness of the entire integral in the round case.}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:85}
\CFstep{3}{Roundness}
Once the limiting surface enters the pinching regime, uniform decay controls the entire remaining integral.
If the limiting solution becomes round, $\eta_0:=\sup_j\eta_j<\infty$. The bounds of Section~\ref{p:family} give a common positive lower bound for $4(\sigma_j-1)F_ja_jb_j/H_j$. By Lemma~\ref{p:pinching} there are constants $C,\gamma>0$ such that
\[
            \max d_j^2(\eta)\le C e^{-2\gamma(\eta-\eta_0)}
                 \qquad(\eta\ge\eta_0).
\]
We give a uniform estimate on the speed, keeping track of the translation and dilation modes. The individual constants in Proposition~\ref{p:rate} would not suffice here.

Suppress the index $j$, put $E_0(\eta)=e^{-\gamma(\eta-\eta_0)}$, and decompose orthogonally in $L^2(\Sph)$,
\[
        s=m+\ell\cdot n+v,\qquad v\perp\{1,n_1,n_2,n_3\}.
\]
The trace-free part of $\rr[s]$ is $(\bar\nabla^2v)^\circ$ and has pointwise norm $|b-a|/(\sqrt2\,ab)$. Hence
\[
 \|v\|_{H^2}\le C\|(\bar\nabla^2v)^\circ\|_{2}\le C E_0,\qquad
                  \|F-m^{-\sigma}\|_{2}\le C E_0 .
\]
For the first inequality use the integrated Bochner identity
$\|(\bar\nabla^2v)^\circ\|_2^2=\frac12\|\bar\Delta v\|_2^2-\|\bar\nabla v\|_2^2$. The remaining eigenvalues of $-\bar\Delta$ are at least six. For the last inequality use $\rr[\ell\cdot n]=0$ and the uniform Lipschitz bound for $F$ on the segment from $\rr[s]$ to $m\bar g$. The mean $m$ is bounded above and away from zero.

Projecting \eqref{p:support} gives $(m-1)'=k(\eta)(m-1)+O(E_0)$ and $\ell'=\ell+O(E_0)$ with $k\ge1$ by the mean value theorem applied to $x-x^{-\sigma}$. For a bounded solution of $y'=ky+f$ with $k\ge1$ and $f=O(E_0)$,
\[
 y(\eta)=-\int_\eta^\infty \exp\left(-\int_\eta^r k(w)\dd w\right) f(r)\dd r .
\]
Thus $|m-1|+|\ell|\le C E_0$ and $\|s-F\|_2\le C E_0$ uniformly. Integrating the square and adding the uniformly bounded contribution before $\eta_0$ gives $\sup_L B(L)<\infty$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\ret{G}

\flag{22.2}{Mean width at a limit exponent}
\subsection{A scalar criterion using mean support}\label{meancor}
A single translation-invariant measurement of each normalized body suffices. For a function on the unit sphere write
\[
 [v]=\frac1{4\pi}\int_{\Sph}v\dd\omega,\qquad
 \delta_\sigma(\eta)=[s_\sigma(\cdot,\eta)]-1 .
\]
Thus \(\delta_\sigma\) is half the mean width minus one. The width in direction \(n\) is \(s(n)+s(-n)\). Translation adds opposite linear terms to the two supports, so the width is unchanged. For the family of Theorem~\ref{th:G} put \(\delta^{(j)}=\delta_{\sigma_j}\).

\begin{CFcorollary}{\hyperref[cf:proof:22]{Mean width detects roundness at the limit}}\label{width}\label{cf:item:22}
\CFhyp{Fix a smooth closed strictly convex initial surface and take good exponents converging to $\sigma_*>1$ as in \CFuse{th:G}{Theorem G}.}
\CFcon The functions \(\delta_\sigma\) are nonnegative. For the fixed initial surface in Theorem~\ref{th:G}, roundness at \(\sigma_*\) is equivalent to either condition
\[
\liminf_{\eta\to\infty}\sup_j\delta^{(j)}(\eta)=0,\qquad
\liminf_{L\to\infty}\frac1L\sup_j\int_0^L\delta^{(j)}(\eta)\dd\eta=0 .
\]
In the round case \(\sup_j\delta^{(j)}(\eta)\) decays exponentially. Otherwise there is a constant \(c>0\) such that
\[
 \sup_j\delta^{(j)}(\eta)\ge c\quad(\eta\ge0),\qquad
 \sup_j\int_0^L\delta^{(j)}(\eta)\dd\eta\ge cL\quad(L>0).
\]
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:22}
\CFproofhead{cf:item:22}{Corollary~\ref*{cf:item:22}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:135}
The useful property of the mean excess is its equality case. If the excess vanishes, both principal radii must be one.
\begingroup
Let \(r_1,r_2\) be the eigenvalues of \(\rr[s]\) and \(f=(r_1+r_2)/2=s+\bar\Delta s/2\). Convexity of \(h\mapsto h^\sigma\) gives the pointwise estimate
\[
 \mathcal D_\sigma=h^\sigma-1+\sigma(f-1)
 \ \ge\ \sigma(h+f-2)
 =\frac{\sigma}{2}\sum_{i=1}^2\frac{(r_i-1)^2}{r_i}.
\]
The equality uses \(2h=1/r_1+1/r_2\). Since \([f]=[s]\), taking the mean in \eqref{p:support} gives \(\delta_\sigma'=(\sigma+1)\delta_\sigma-[\mathcal D_\sigma]\). Boundedness in the future yields the exact representation
\[
 \delta_\sigma(\eta)=\int_0^\infty e^{-(\sigma+1)u}
                 [\mathcal D_\sigma(\cdot,\eta+u)]\dd u\ge0 .
\]
This holds also on every bounded eternal limit. If \(\delta_\sigma\) vanishes at one time, then continuity forces \(r_1=r_2=1\) everywhere on that slice and on every later slice. In particular its pinching ratio is one.

\zwi{Uniformity over the sequence.}
In the round case the estimate for \(|m-1|\) in the proof of Theorem~\ref{th:G} gives the claimed uniform exponential bound. Otherwise \(\pin_{\sigma_*}(\eta)>R(\sigma_*)>1\) at every time by Lemma~\ref{p:pinching} and the roundness criterion. We claim \(\inf_{\eta\ge0}\delta_{\sigma_*}(\eta)>0\).
A sequence tending to zero in mean excess would give a slice with zero excess, either by continuity at a finite time or by Theorem~\ref{th:D} on a translated eternal limit. The pinching ratio there would be at least \(R(\sigma_*)\), contradicting the preceding paragraph. Take \(c\) equal to this positive infimum. On every fixed interval \([0,L]\), finite-time continuity gives \(\delta^{(j)}\to\delta_{\sigma_*}\) uniformly. Taking the supremum over \(j\) separately for the values and the integrals proves both lower bounds.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\par\medskip\CFwhere{\thesection\enspace / \enspace An identity for the speed}\mathtext\resumeat{The mean-width test gives one scalar criterion. Separating a nonnegative term in the integrated speed gives another, with an explicit remainder.}
\subsection{An exact identity and its remainder}
For a fixed exponent put $\alpha=1/\sigma$, $R=\rr[s]$, $f=\frac12\tr R=s+\frac12\bar\Delta s$, and $D=\det R$. In dimension two, $h=f/D$. The quantity
\[
 \mathcal P=\int_{\Sph}(F-s)(s^{-\alpha}f-D)\dd\omega
            =\int_{\Sph}D(F-s)\big((F/s)^\alpha-1\big)\dd\omega
\]
is nonnegative. It is comparable to $\jump$ whenever $s$ and the curvatures have common positive upper and lower bounds and $\sigma$ ranges in a compact subinterval of $(1,\infty)$. This follows from the mean value theorem. Consider
\[
 \mathcal E=\int_{\Sph}\left(\frac{s^{2-\alpha}}{2-\alpha}
       -\frac14s^{-\alpha}|\bar\nabla s|^2\right)\dd\omega
            -\operatorname{Vol}(K_\tau).
\]
The volume variation is $\int_{\Sph}s_\tau D\dd\omega$. Differentiation and one integration by parts on the sphere yield
\[
 \mathcal E'=\int_{\Sph}s_\tau
       \left(s^{-\alpha}f-D-\frac{\alpha}{4}s^{-\alpha-1}|\bar\nabla s|^2\right)\dd\omega .
\]
Substituting $s_\tau=s-F$ gives the identity
\begin{equation}\label{p:energy}
 \boxed{\quad \mathcal E'=-\mathcal P+\mathcal R_{\rm rem},\qquad
  \mathcal R_{\rm rem}=\frac{\alpha}{4}\int_{\Sph}
                 (F-s)s^{-\alpha-1}|\bar\nabla s|^2\dd\omega .\quad}
\end{equation}
The sign of the remainder in \eqref{p:energy} is undetermined. The monotonicity established in \eqref{eq:34} applies to a different functional at $\sigma=6$.

\clearpage\CFwhere{22\enspace / \enspace Remainder criterion}
\begin{CFcorollary}{\hyperref[cf:proof:23]{The criterion in terms of the remainder}}\label{p:remainder}\label{cf:item:23}
\CFhyp{Use the fixed initial surface and convergent sequence of good exponents in \CFuse{th:G}{Theorem G}.}
\CFcon For the family of Theorem~\ref{dicho}, define
\[
          C(L)=\sup_j\int_0^L\mathcal R_{{\rm rem},j}(\eta)\dd\eta .
\]
The initial surface becomes round at $\sigma_*$ if and only if $\liminf_{L\to\infty} C(L)/L\le0$.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:23}
\CFproofhead{cf:item:23}{Corollary~\ref*{cf:item:23}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:187}
The integrated identity separates the remainder from the term controlled by Theorem~\ref{th:G}.
\begingroup
Section~\ref{p:family} gives $c_0\jump_j\le\mathcal P_j\le C_0\jump_j$ and $|\mathcal E_j|\le C_0$ with common $c_0,C_0>0$. Integrate \eqref{p:energy} before taking the supremum to get
\[
          c_0 B(L)-2C_0\le C(L)\le C_0 B(L)+2C_0 .
\]
Theorem~\ref{dicho} gives the claim.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\stage{A compact invariant set}{A nonround orbit has a sequence of late translates. Passing to a minimal compact invariant set gives a recurrence statement.}
\subsection{A recurrent obstruction}
The first flow in Proposition~\ref{p:two} can be chosen to return arbitrarily close to itself, with bounded gaps between returns to each prescribed neighborhood. More precisely, for a fixed $\sigma>1$ let $T_t s(n,\tau)=s(n,\tau+t)$ act on eternal solutions, with the topology of smooth convergence on compact time intervals. We call $s$ \emph{uniformly recurrent} if, for each neighborhood $\mathcal U$ of $s$, there is $L>0$ such that every interval of length $L$ contains a $t$ with $T_t s\in\mathcal U$.

\begin{CFproposition}{\hyperref[cf:proof:24]{Recurrence under failure of roundness}}\label{p:recurrence}\label{cf:item:24}
\CFhyp{Use the normalized power flow on smooth closed strictly convex surfaces, with $\good$ the exponents giving round convergence for all initial data.}
\CFcon An exponent $\sigma>1$ lies outside $\good$ if and only if there is a nonstationary, uniformly recurrent, centered eternal solution of bounded diameter. When $\sigma\notin\good$ such a solution can be chosen so that
\[
  \inf_{\tau\in\R}(\pin(\tau)-R(\sigma))>0,\quad
  \inf_{\tau\in\R}d_{\rm ax}(s(\cdot,\tau))>0,\quad
  \inf_{\tau\in\R}\jump(\tau)>0 .
\]
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:24}
\CFproofhead{cf:item:24}{Proposition~\ref*{cf:item:24}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:exponents:207}
Time translation preserves the limiting family, so we can test recurrence on the compact closure of an orbit.
\begingroup
One implication follows at once from Theorem~\ref{open}. For the other, choose a counterexample at $\sigma$ and take a smooth eternal limit of its forward translates by times going to infinity. By \eqref{p:gap}, Proposition~\ref{p:axgap} and \eqref{p:almost}, all three quantities have positive lower bounds on that limit. The closure of its translates is compact by the interior estimates and two-sided bounds. It is invariant under every $T_t$. All the displayed bounds persist on this closure.

Choose a minimal nonempty compact invariant subset $\mathcal M$ of the closure. Such a set exists since a nested chain of nonempty compact invariant subsets has nonempty invariant intersection. The orbit closure of every point in $\mathcal M$ is all of $\mathcal M$ by minimality. Fix $s\in\mathcal M$ and an open neighborhood $\mathcal U$ of $s$. Finitely many sets $T_{-t_i}\mathcal U$ cover $\mathcal M$ by compactness and density of each orbit. Hence for each $r\in\R$ some $r+t_i$ is a return time of $s$. As $r$ varies, this gives the claimed bounded gaps. The lower bound for $\jump$ excludes stationarity.
\unskip\nobreak\hfill\(\square\)\par\endgroup

The statement concerns time-dependent solutions. Stationary classification alone does not give the recurrence conclusion, and recurrence does not imply periodicity.

\stage{Why the supremum comes first}{The following planar example illustrates the distinction between convergence for each parameter and convergence uniform over a sequence.}
\subsection{Uniformity over the exponent sequence}
Even compactness, uniqueness of a stationary point and uniform local stability do not in general imply closedness of the parameters for global convergence. For example, on the closed disk $|x|\le2$ consider
\[
 \dot x=Jx-\big((|x|^2-1)^2+\xi^2\big)x,\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The origin is the only equilibrium and is uniformly attracting nearby. For $r>0$ the equations are $\dot r=-r((r^2-1)^2+\xi^2)$ and $\dot\theta=1$. Every solution tends to the origin for $\xi\ne0$, whereas the unit circle is periodic for $\xi=0$. By finite-time continuity the travel times from $r=1$ to $r=1/2$ tend to infinity as $\xi\to0$ through nonzero values. This example only explains the logical issue with interchanging limits.
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{At zero the radial speed vanishes at radius one. The travel time from one to one half diverges as the parameter tends to zero.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.55){Inward radial speed \(-\dot r\)};
\draw[axis,-Stealth] (0,3.15)--(0,0)--(5.3,0) node[right]{\(r\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0.5\)};
\draw[axis] (3.657,0)--++(0,-.045) node[below]{\(1\)};
\draw[axis] (5.12,0)--++(0,-.045) node[below]{\(1.2\)};
\draw[draw=Navy!22] (0,1.5)--(5.12,1.5);\node[left] at (0,1.5){\(0.2\)};
\draw[draw=Navy!22] (0,3)--(5.12,3);\node[left] at (0,3){\(0.4\)};
\draw[curve] plot coordinates {(0.00000,2.10938) (0.04267,2.10073) (0.08533,2.09119) (0.12800,2.08077) (0.17067,2.06947) (0.21333,2.05730) (0.25600,2.04427) (0.29867,2.03038) (0.34133,2.01564) (0.38400,2.00006) (0.42667,1.98365) (0.46933,1.96642) (0.51200,1.94837) (0.55467,1.92953) (0.59733,1.90990) (0.64000,1.88949) (0.68267,1.86832) (0.72533,1.84639) (0.76800,1.82373) (0.81067,1.80035) (0.85333,1.77626) (0.89600,1.75147) (0.93867,1.72602) (0.98133,1.69990) (1.02400,1.67315) (1.06667,1.64577) (1.10933,1.61779) (1.15200,1.58922) (1.19467,1.56010) (1.23733,1.53043) (1.28000,1.50024) (1.32267,1.46956) (1.36533,1.43840) (1.40800,1.40679) (1.45067,1.37475) (1.49333,1.34232) (1.53600,1.30951) (1.57867,1.27635) (1.62133,1.24287) (1.66400,1.20910) (1.70667,1.17507) (1.74933,1.14081) (1.79200,1.10634) (1.83467,1.07170) (1.87733,1.03693) (1.92000,1.00204) (1.96267,0.96709) (2.00533,0.93210) (2.04800,0.89710) (2.09067,0.86214) (2.13333,0.82725) (2.17600,0.79246) (2.21867,0.75783) (2.26133,0.72338) (2.30400,0.68915) (2.34667,0.65520) (2.38933,0.62155) (2.43200,0.58825) (2.47467,0.55535) (2.51733,0.52289) (2.56000,0.49091) (2.60267,0.45947) (2.64533,0.42861) (2.68800,0.39837) (2.73067,0.36880) (2.77333,0.33997) (2.81600,0.31191) (2.85867,0.28467) (2.90133,0.25832) (2.94400,0.23290) (2.98667,0.20847) (3.02933,0.18508) (3.07200,0.16279) (3.11467,0.14166) (3.15733,0.12175) (3.20000,0.10310) (3.24267,0.08580) (3.28533,0.06989) (3.32800,0.05543) (3.37067,0.04250) (3.41333,0.03116) (3.45600,0.02146) (3.49867,0.01348) (3.54133,0.00729) (3.58400,0.00294) (3.62667,0.00052) (3.66933,0.00008) (3.71200,0.00171) (3.75467,0.00548) (3.79733,0.01145) (3.84000,0.01970) (3.88267,0.03031) (3.92533,0.04336) (3.96800,0.05892) (4.01067,0.07706) (4.05333,0.09788) (4.09600,0.12145) (4.13867,0.14785) (4.18133,0.17717) (4.22400,0.20949) (4.26667,0.24489) (4.30933,0.28347) (4.35200,0.32530) (4.39467,0.37049) (4.43733,0.41911) (4.48000,0.47126) (4.52267,0.52703) (4.56533,0.58652) (4.60800,0.64981) (4.65067,0.71701) (4.69333,0.78821) (4.73600,0.86350) (4.77867,0.94300) (4.82133,1.02679) (4.86400,1.11499) (4.90667,1.20769) (4.94933,1.30499) (4.99200,1.40701) (5.03467,1.51384) (5.07733,1.62560) (5.12000,1.74240)};\draw[axis,dashed] plot coordinates {(0.00000,2.44687) (0.04267,2.44216) (0.08533,2.43656) (0.12800,2.43008) (0.17067,2.42272) (0.21333,2.41449) (0.25600,2.40539) (0.29867,2.39544) (0.34133,2.38464) (0.38400,2.37300) (0.42667,2.36052) (0.46933,2.34723) (0.51200,2.33312) (0.55467,2.31822) (0.59733,2.30252) (0.64000,2.28605) (0.68267,2.26882) (0.72533,2.25083) (0.76800,2.23211) (0.81067,2.21266) (0.85333,2.19251) (0.89600,2.17166) (0.93867,2.15014) (0.98133,2.12796) (1.02400,2.10515) (1.06667,2.08171) (1.10933,2.05766) (1.15200,2.03304) (1.19467,2.00785) (1.23733,1.98212) (1.28000,1.95587) (1.32267,1.92912) (1.36533,1.90190) (1.40800,1.87423) (1.45067,1.84613) (1.49333,1.81763) (1.53600,1.78876) (1.57867,1.75954) (1.62133,1.73000) (1.66400,1.70017) (1.70667,1.67007) (1.74933,1.63974) (1.79200,1.60922) (1.83467,1.57852) (1.87733,1.54768) (1.92000,1.51673) (1.96267,1.48571) (2.00533,1.45466) (2.04800,1.42360) (2.09067,1.39258) (2.13333,1.36162) (2.17600,1.33078) (2.21867,1.30008) (2.26133,1.26956) (2.30400,1.23928) (2.34667,1.20926) (2.38933,1.17955) (2.43200,1.15019) (2.47467,1.12123) (2.51733,1.09270) (2.56000,1.06466) (2.60267,1.03716) (2.64533,1.01023) (2.68800,0.98393) (2.73067,0.95830) (2.77333,0.93340) (2.81600,0.90928) (2.85867,0.88598) (2.90133,0.86357) (2.94400,0.84209) (2.98667,0.82159) (3.02933,0.80214) (3.07200,0.78379) (3.11467,0.76660) (3.15733,0.75062) (3.20000,0.73592) (3.24267,0.72255) (3.28533,0.71057) (3.32800,0.70006) (3.37067,0.69107) (3.41333,0.68366) (3.45600,0.67790) (3.49867,0.67386) (3.54133,0.67160) (3.58400,0.67119) (3.62667,0.67270) (3.66933,0.67621) (3.71200,0.68178) (3.75467,0.68948) (3.79733,0.69939) (3.84000,0.71158) (3.88267,0.72613) (3.92533,0.74311) (3.96800,0.76260) (4.01067,0.78469) (4.05333,0.80945) (4.09600,0.83695) (4.13867,0.86729) (4.18133,0.90055) (4.22400,0.93680) (4.26667,0.97614) (4.30933,1.01866) (4.35200,1.06443) (4.39467,1.11355) (4.43733,1.16611) (4.48000,1.22220) (4.52267,1.28190) (4.56533,1.34533) (4.60800,1.41256) (4.65067,1.48369) (4.69333,1.55883) (4.73600,1.63807) (4.77867,1.72150) (4.82133,1.80923) (4.86400,1.90136) (4.90667,1.99800) (4.94933,2.09924) (4.99200,2.20520) (5.03467,2.31597) (5.07733,2.43167) (5.12000,2.55240)};\filldraw[goldpoint] (3.65700,0.00000) circle(2.5pt) ;\end{scope}
\begin{scope}[shift={(7,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.55){Time from 1 to 1/2};
\draw[axis,-Stealth] (0,3.15)--(0,0)--(5.3,0) node[right]{\(\xi\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (2.56,0)--++(0,-.045) node[below]{\(0.2\)};
\draw[axis] (5.12,0)--++(0,-.045) node[below]{\(0.4\)};
\draw[draw=Navy!22] (0,1.5)--(5.12,1.5);\node[left] at (0,1.5){\(20\)};
\draw[draw=Navy!22] (0,3)--(5.12,3);\node[left] at (0,3){\(40\)};
\draw[curve] plot coordinates {(0.26880,2.93979) (0.28820,2.74823) (0.30761,2.58066) (0.32701,2.43283) (0.34642,2.30142) (0.36582,2.18383) (0.38523,2.07798) (0.40463,1.98218) (0.42404,1.89506) (0.44344,1.81548) (0.46285,1.74250) (0.48225,1.67532) (0.50166,1.61327) (0.52106,1.55578) (0.54047,1.50237) (0.55987,1.45260) (0.57928,1.40612) (0.59868,1.36260) (0.61809,1.32177) (0.63749,1.28339) (0.65690,1.24724) (0.67630,1.21312) (0.69571,1.18087) (0.71511,1.15034) (0.73452,1.12139) (0.75392,1.09390) (0.77332,1.06776) (0.79273,1.04287) (0.81213,1.01915) (0.83154,0.99651) (0.85094,0.97488) (0.87035,0.95419) (0.88975,0.93438) (0.90916,0.91539) (0.92856,0.89718) (0.94797,0.87969) (0.96737,0.86289) (0.98678,0.84673) (1.00618,0.83117) (1.02559,0.81619) (1.04499,0.80174) (1.06440,0.78781) (1.08380,0.77436) (1.10321,0.76137) (1.12261,0.74882) (1.14202,0.73668) (1.16142,0.72493) (1.18083,0.71355) (1.20023,0.70253) (1.21964,0.69184) (1.23904,0.68148) (1.25844,0.67143) (1.27785,0.66167) (1.29725,0.65220) (1.31666,0.64299) (1.33606,0.63404) (1.35547,0.62533) (1.37487,0.61687) (1.39428,0.60862) (1.41368,0.60060) (1.43309,0.59278) (1.45249,0.58517) (1.47190,0.57774) (1.49130,0.57050) (1.51071,0.56344) (1.53011,0.55655) (1.54952,0.54982) (1.56892,0.54326) (1.58833,0.53684) (1.60773,0.53058) (1.62714,0.52445) (1.64654,0.51847) (1.66595,0.51261) (1.68535,0.50689) (1.70476,0.50129) (1.72416,0.49581) (1.74356,0.49044) (1.76297,0.48519) (1.78237,0.48004) (1.80178,0.47500) (1.82118,0.47006) (1.84059,0.46522) (1.85999,0.46048) (1.87940,0.45583) (1.89880,0.45127) (1.91821,0.44679) (1.93761,0.44240) (1.95702,0.43809) (1.97642,0.43387) (1.99583,0.42972) (2.01523,0.42564) (2.03464,0.42164) (2.05404,0.41771) (2.07345,0.41385) (2.09285,0.41005) (2.11226,0.40632) (2.13166,0.40266) (2.15107,0.39906) (2.17047,0.39551) (2.18988,0.39203) (2.20928,0.38860) (2.22868,0.38523) (2.24809,0.38192) (2.26749,0.37865) (2.28690,0.37544) (2.30630,0.37228) (2.32571,0.36917) (2.34511,0.36611) (2.36452,0.36309) (2.38392,0.36012) (2.40333,0.35720) (2.42273,0.35432) (2.44214,0.35148) (2.46154,0.34868) (2.48095,0.34592) (2.50035,0.34321) (2.51976,0.34053) (2.53916,0.33789) (2.55857,0.33529) (2.57797,0.33272) (2.59738,0.33019) (2.61678,0.32770) (2.63619,0.32524) (2.65559,0.32281) (2.67500,0.32041) (2.69440,0.31805) (2.71380,0.31572) (2.73321,0.31342) (2.75261,0.31115) (2.77202,0.30890) (2.79142,0.30669) (2.81083,0.30451) (2.83023,0.30235) (2.84964,0.30022) (2.86904,0.29812) (2.88845,0.29604) (2.90785,0.29399) (2.92726,0.29196) (2.94666,0.28996) (2.96607,0.28798) (2.98547,0.28603) (3.00488,0.28410) (3.02428,0.28219) (3.04369,0.28031) (3.06309,0.27845) (3.08250,0.27661) (3.10190,0.27479) (3.12131,0.27299) (3.14071,0.27121) (3.16012,0.26945) (3.17952,0.26771) (3.19892,0.26599) (3.21833,0.26429) (3.23773,0.26261) (3.25714,0.26095) (3.27654,0.25930) (3.29595,0.25768) (3.31535,0.25607) (3.33476,0.25448) (3.35416,0.25290) (3.37357,0.25134) (3.39297,0.24980) (3.41238,0.24827) (3.43178,0.24676) (3.45119,0.24527) (3.47059,0.24379) (3.49000,0.24233) (3.50940,0.24088) (3.52881,0.23944) (3.54821,0.23802) (3.56762,0.23662) (3.58702,0.23523) (3.60643,0.23385) (3.62583,0.23248) (3.64524,0.23113) (3.66464,0.22980) (3.68404,0.22847) (3.70345,0.22716) (3.72285,0.22586) (3.74226,0.22457) (3.76166,0.22330) (3.78107,0.22203) (3.80047,0.22078) (3.81988,0.21954) (3.83928,0.21832) (3.85869,0.21710) (3.87809,0.21590) (3.89750,0.21470) (3.91690,0.21352) (3.93631,0.21235) (3.95571,0.21118) (3.97512,0.21003) (3.99452,0.20889) (4.01393,0.20776) (4.03333,0.20664) (4.05274,0.20553) (4.07214,0.20443) (4.09155,0.20333) (4.11095,0.20225) (4.13036,0.20118) (4.14976,0.20012) (4.16916,0.19906) (4.18857,0.19802) (4.20797,0.19698) (4.22738,0.19595) (4.24678,0.19493) (4.26619,0.19392) (4.28559,0.19292) (4.30500,0.19192) (4.32440,0.19094) (4.34381,0.18996) (4.36321,0.18899) (4.38262,0.18803) (4.40202,0.18708) (4.42143,0.18613) (4.44083,0.18519) (4.46024,0.18426) (4.47964,0.18334) (4.49905,0.18242) (4.51845,0.18151) (4.53786,0.18061) (4.55726,0.17972) (4.57667,0.17883) (4.59607,0.17795) (4.61548,0.17708) (4.63488,0.17621) (4.65428,0.17535) (4.67369,0.17450) (4.69309,0.17365) (4.71250,0.17281) (4.73190,0.17198) (4.75131,0.17115) (4.77071,0.17033) (4.79012,0.16951) (4.80952,0.16870) (4.82893,0.16790) (4.84833,0.16710) (4.86774,0.16631) (4.88714,0.16553) (4.90655,0.16475) (4.92595,0.16397) (4.94536,0.16320) (4.96476,0.16244) (4.98417,0.16168) (5.00357,0.16093) (5.02298,0.16019) (5.04238,0.15945) (5.06179,0.15871) (5.08119,0.15798) (5.10060,0.15726) (5.12000,0.15654)};\node at (2.8,2.1){\(T\sim\pi/(4\xi)\)};\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Loss of uniformity.} The solid curve on the left has \(\xi=0\), the dashed curve \(\xi=0.3\). For \(\xi>0\) the time is \(\int_{1/2}^1\dd r/(r((1-r^2)^2+\xi^2))\). Substituting \(1-r^2\) gives the displayed asymptotic. The time plot starts at \(\xi=0.021\).}\label{fig:limit}
\end{center}
\endgroup

For the geometric flow, relative closedness of $\good$ is equivalent to the following estimate for \emph{each} fixed initial surface and \emph{each} sequence $\sigma_j\in\good$ tending to $\sigma_*>1$,
\begin{equation}\label{avgcriterion}
       \liminf_{L\to\infty}\frac1L
          \sup_j\int_0^L\|\partial_\eta s_j\|_2^2\dd\eta=0 .
\end{equation}
The supremum must be taken before passage to large times. For each fixed index the average tends to zero by roundness. Since \(\good\) is nonempty and relatively open, relative closedness is equivalent to \(\good=(1,\infty)\) by connectedness. Section~\ref{proof:A} verifies \eqref{avgcriterion} on the two explicit ranges by first proving rigidity.

\zwi{A geometric formulation.}
By Corollary~\ref{width}, failure at \(\sigma_*\) forces the mean width of the corresponding normalized solution to stay uniformly above two. That lower bound also holds on each of its forward translation limits. For such a limit \(s\), write \(\delta=[s]-1\). Integrating the mean equation on \([0,L]\) gives
\[
 \frac1L\int_0^L[\mathcal D_{\sigma_*}]\dd\eta
 =(\sigma_*+1)\frac1L\int_0^L\delta\dd\eta+
         \frac{\delta(0)-\delta(L)}L .
\]
The last term vanishes as \(L\to\infty\) by boundedness. Thus the averaged defect on the left has a strictly positive lower time average. This identifies a persistent geometric obstruction without interchanging the limits in \eqref{avgcriterion}.
\flag{23}{Extending the entropy argument}
\section{A connected interval of good powers}\label{sec23}
At six, a curvature barrier and a weighted integral worked together. To vary the power we adjust both, keeping the normalization \(h=H/2\), \(F=h^\sigma\) and \(s_\tau=s-F\) on the unit sphere.

\begin{CFmain}{\hyperref[proof:H]{Round points through the exponent \(301/50\)}}\label{th:H}\label{cf:item:25}
\CFhyp{Contract smooth closed connected strictly convex surfaces in $\R^3$ by the inward power $H^\sigma$ of the curvature sum. Membership in $\good$ means that every such surface converges smoothly to the unit sphere when centered at extinction and scaled by the shrinking sphere radius. For the integrated bound only, fix one initial surface and let $\sigma_j\in\good$ tend to $\sigma_*>1$. With $\eta$ the elapsed negative logarithm of that radius and $s_j$ the normalized support function, write $B(L)=\sup_j\int_0^L\|\partial_\eta s_j\|_{L^2(\Sph)}^2\,\dd\eta$ for $L>0$.}
\CFcon The guaranteed range is
\[
                 (1,301/50]\subset\good .
\]
Consequently $\liminf_{L\to\infty} B(L)/L$ is zero whenever \(1<\sigma_*\le301/50\), even if the lower limit is replaced by a limit. Both conclusions extend to some open interval beyond \(301/50\).
\end{CFmain}
\proofpath{\go{proof:H}{Proof}\quad\go{certH}{Exact checks}\quad\go{proof:A}{Use in Theorem A}}
\phantomsection\label{proof:H}
\phantomsection\label{cf:guide:th:H}
\CFresume{th:H}{Theorem H\enspace ·\enspace Proof strategy}
The rigidity argument at six must hold with constants valid on a whole interval. Vary the barrier and entropy degree together, with exact bounds for their interaction.
\CFplan{After the reduction, Steps 2 and 3 supply independent inputs to the last estimate.}{%
1 & E and the known range & Reduce to bounded eternal solutions for $5\le\sigma\le301/50$.\\
2 & 1 and the barrier & The speed and diameter bounds give a reaction margin.\\
3 & 1 and the variation & \CFuse{varentropy}{Variable homogeneity} controls the gradient terms.\\
4 & 2 and 3 & \CFuse{intsign}{Strict decay} gives rigidity via \CFprog{8}. Apply E and G.\\
}
\CFlane{H · Step 1}{Reduce the range.}
By Theorem~\ref{th:E} and Schulze and Schnürer~\cite[Theorem~A.1]{Sz2} for \(1<\sigma\le5\), it suffices to prove rigidity of centered eternal solutions with bounded diameter for
\[
  5\le\sigma\le 6.02,\qquad k=\sigma-1,\qquad r=k/5 .
\]
Fix such a solution. Sections~\ref{sec16} and~\ref{sec18} give two-sided positive bounds for both principal curvatures, smooth compactness of the translates and \(F\le(\sigma+1)s\). We use the last inequality with the common factor \(7.02\). All terminating decimals in bounds are rational numbers.

\subsection{The curvature barrier}
\CFlane{H · Step 2}{Bound the reaction through the curvature and diameter.}
Write \(M=\sup_\tau\max h\) and choose \(N\ge M\). Put \(X_0=0.287\) and
\[
\begin{aligned}
 P_b(x)&=6.5+5.2x-0.5x^2+21.7x^3,\\
 g(x)&=rx(5-xP_b(x)),\qquad Y(x)=x+g(x).
\end{aligned}
\]
For \(0<\alpha\le X_0\) solve \(\dd x/\dd\log v=g(x)\) backwards from \(x(1)=\alpha\). Since \(0<g(x)\le kx\) on \(0<x\le X_0\), integrating the inequality for \(\log x\) from \(v\) to \(1\) gives \(\alpha v^k\le x(v)\le\alpha\) on \(0<v\le1\).

\CFturn\CFwhere{23.1--2\enspace / \enspace From speed to diameter}\mathtext
\resumeat{At a first contact with \(a=Hx(h/N)\) we need a positive reaction and nonnegative gradient terms.}
Put \(D_0=1-2x+2x^2\). The calculation in \eqref{p:contact}, with \(y=Y\) and \(\dot y=gY'\), gives the reaction divided by \(H\) and the two gradient coefficients as
\[
  g+FHr x^2(P_bD_0-5),\qquad
  G_i=gY'+k(i-Y)+\frac{2(i-Y)^2}{1-2x},\quad i=0,1 .
\]
Here \(Y'\) is the derivative in \(x\). The certificate in \hyperref[certH]{§\ref*{certH}} gives \(P_bD_0-5>0,\ G_0>0,\ G_1>0\). Sliding \(\alpha\) from zero as in §\ref{sec3} yields \(a\ge Hx(h/N)\) with \(\alpha=X_0\). Indeed, a first zero of the space-time infimum is attained on a translated limit, where \(a<b\) and the strict reaction contradicts the minimum principle.

\zwi{Averaging the profile.}
For a sharper estimate set \(T=v^k\) locally, writing \(x(T)\) for the same profile. Now
\(T\,\dd x/\dd T=x(1-xP_b/5)\), hence
\[
 \frac{\mathrm d}{\mathrm dT}\frac{T}{x}=\frac{P_b(x)}{5}.
\]
The right side is at least \(1.3\). Integrating from \(T\) to \(1\), then using \(1/(1-u)\ge1+u\) for \(0\le u<1\), gives
\[
 x(T)\ge \frac{X_0T}{1-1.3X_0(1-T)}
      \ge X_0T\big(1+1.3X_0(1-T)\big).
\]
Since \(P_b(x)\ge6.5+5x+21.7x^3\) on this interval, we have
\[
 P_b(x(T))/5\ge1.3+X_0T\big(1+1.3X_0(1-T)\big)+\tfrac{21.7}{5}X_0^3T^3 .
\]
The polynomial lower bound is increasing, so its average on \([T,1]\) is at least its average on \([0,1]\). Multiplying the latter by \(X_0\) gives
\(1.3X_0+X_0^2/2+1.3X_0^3/6+21.7X_0^4/20>0.426\).
A second integration gives \(X_0T/x\le1-0.426(1-T)\). Since \(a\ge2hx\), we have \(F/(Da)\le X_0T/x\) for \(v=h/N\), with \(D\) below. Thus
\begin{equation}\label{intDC}
 \frac Fa\le DC(F),\qquad D=\frac{N^k}{0.574},\qquad
 C(F)=0.574+0.426(F/N^\sigma)^{k/\sigma}.
\end{equation}

\subsection{A uniform bound on the speed}
Let \(L=\sup_\tau\diam K_\tau\). If \(L\ge400\), pass to a limit with diameter \(L\) at time zero. We retain the bounds for all translates. Take \(N=(7.02L)^{1/\sigma}\), so \(N>3.73\), and put \(\kappa_D=\pi^2D/L^2\). Then
\[
 D/L=7.02/(0.574N)<3.28,\qquad \kappa_D<0.081 .
\]
For \(\sigma\le23/4\) we have \(N>3.97\) and hence \(\kappa_D<0.077\).

\flag{23.2}{From projections to dilation three}
\zwi{Projections.}
We record the exponent dependence in the argument of §§\ref{sec4}--\ref{sec8}. For each fixed projection onto a plane \(\Pi\), the area satisfies
\(\mathcal A_\Pi'=2\mathcal A_\Pi-\int Fr_\Pi\dd\theta\), where \(r_\Pi\le1/a\) is the radius of curvature of the projected boundary. As in §\ref{sec4}, integration into the future and concavity of \(C\) yield
\[
 \mathcal A_\Pi\le\pi DC(L)
 \le\pi D\big(0.574+0.426\cdot 7.02^{-4/5}\big)<0.664\,\pi D .
\]
Indeed, the average of \(F\) under \(2e^{-2z}\dd z\,\dd\theta/(2\pi)\) is at most \(L\) by \(s=\int_0^\infty e^{-z}F(\cdot,\tau+z)\dd z\) and the width bound.

\zwi{Sections.}
Use the fixed diameter segment of length \(L\) at time zero. Let \(v\) be the sectional support function of \(\lambda K_{-\log\lambda}\) along this segment, \(w=v+v_{\theta\theta}\) and \(\Lambda=(1+v_x^2)^{1/2}\), as in §\ref{sec5}. For \(\lambda>1\),
\[
 v_\lambda=\Lambda F,\qquad
 -v_{xx}\ge \Lambda^3 a/\lambda,\qquad h\ge\lambda/(2\Lambda w).
\]
Together with \eqref{intDC} these give
\begin{equation}\label{intsection}
 v_\lambda\le D\lambda(-v_{xx}),\qquad
 D(-v_{xx})\ge\frac{\lambda^{\sigma-1}}{2^\sigma C(F)\Lambda^{\sigma-3} w^\sigma}.
\end{equation}
For the first inequality use \(C(F)\le1\) and \(\Lambda\ge1\). For the second, insert \(Da\ge F/C(F)\) before bounding \(F=h^\sigma\) from below. The powers \(\Lambda^3\) and \(\Lambda^{-\sigma}\) combine to give the exponent \(3-\sigma\).

\zwi{Two bounds at dilation three.}
\resumeat{The inequalities in \eqref{intsection} constrain the same weighted average. We evaluate them at \(\lambda=3\).}
Take the probability average \(\av\) of §\ref{sec6} with longitudinal density \(\zeta=\pi\sin(\pi x/L)/(2L)\) and angular density \(\mathsf k\) constructed there from an inscribed ball. In particular \(\mathsf k''+\mathsf k=\mathfrak m\) is a probability measure and \(\mathsf k\) has zero first moment. Write \(I_v=\av[v]\), \(I_w=\av[w]\).
The inradius is at most one by sphere comparison, so the contact-normal estimate in §\ref{sec6} gives \(I_w(1)\le(1-2/L)^{-1}<1.006\). The projection bound and the enclosing disk argument of §\ref{sec7} give
\[
 I_v(1)\le \frac{0.664\,\pi^2D}{2\sqrt3 L}.
\]
In fact the projected area bounds the width of the body with support \(\int\zeta v\dd x\) by \(\pi\mathcal A_\Pi/(2L)\). Its enclosing disk has radius at most the width bound divided by \(\sqrt3\).

Twice integrating in \(x\) gives \(\av[-v_{xx}]\le(\pi/L)^2I_v\). The first inequality of \eqref{intsection} thus gives \(I_v'\le\kappa_D\lambda I_v\) and, using \(I_w=\int\zeta v\dd x\,\dd\mathfrak m\), also \(I_w'\le\kappa_D\lambda I_w\).
Right continuity at one follows as in §\ref{sec6}. Since \(e^{4\kappa_D}<e^{0.324}<1.383\), at \(\lambda=3\) we obtain
\[
\begin{aligned}
 I_w&<1.392,\qquad I_v<8.6,\qquad \av[F]\le3\kappa_D I_v<2.1,\\
 \av[C(F)]&\le0.574+0.426(2.1/2808)^{4/5}<0.58 .
\end{aligned}
\]
Concavity of \(v\) in \(x\) gives \(\av[|v_x|]\le2\pi I_v/L\) by §\ref{sec8}. Thus
\((\sigma-3)\av[\log\Lambda]\le3.02\pi I_v/L<0.21\).
Using the second inequality of \eqref{intsection} and Jensen's inequality for the exponential and logarithm gives
\[
 \kappa_D I_v\ge
 \frac{3^{\sigma-1}}{2^\sigma}\frac{\exp(-(\sigma-3)\av[\log\Lambda])}{\av[C(F)]I_w^\sigma}
 >\frac{0.80}{3\cdot0.58}\left(\frac3{2\cdot1.392}\right)^\sigma .
\]
The last expression increases. At \(5\) it exceeds \(0.077\cdot8.6\), and at \(23/4\) it exceeds \(0.081\cdot8.6\). These contradict the respective upper bounds on \([5,23/4]\) and \([23/4,6.02]\). We conclude
\begin{equation}\label{intdiam}
 L<400,\qquad M^\sigma<2808 .
\end{equation}

\flag{23.3}{The reaction margin}
\subsection{The reaction estimate}
Use \(d=(b-a)/H,\ \varepsilon=1-d\) and \(G=\max\{0,0.00072/\varepsilon-0.015\}\).
Where \(G>0\) we have \(0<\varepsilon<0.048\). Apply \eqref{intDC} with \(N=M\) and use \(a=h\varepsilon\) to obtain
\[
 (h/M)^k\le Q:=\frac{\varepsilon}{1-c\varepsilon}<1/20,\qquad c=426/574 .
\]
By \eqref{intdiam}, \(h^{\sigma+1}<2808^{1+1/\sigma}Q^{1+2/(\sigma-1)}\). This upper bound increases with \(\sigma\) on our interval. Indeed for \(\sigma<\sigma'\le6.02\) there,
\[
 \frac{2/(\sigma-1)-2/(\sigma'-1)}{1/\sigma-1/\sigma'}
 =\frac{2\sigma\sigma'}{(\sigma-1)(\sigma'-1)}>14/5,\qquad
 20^{14}>2808^5 .
\]
Using \(1+1/6.02<7/6\) and \(1+2/5.02>q:=1.398\) gives
\[
 h^{\sigma+1}G<
 2808^{7/6}\left(\frac{\varepsilon}{1-c\varepsilon}\right)^q
       (\alpha_G/\varepsilon-\beta_G),\qquad
 \alpha_G=0.00072,\quad \beta_G=0.015 .
\]
The logarithmic derivative on the right has the sign of
\((q-1)\alpha_G-(q\beta_G-c\alpha_G)\varepsilon\).
The unique maximizer is \(\varepsilon_*=(q-1)\alpha_G/(q\beta_G-c\alpha_G)\).
Raising to power \(1500\) clears both rational exponents because \(1500(7/6)=1750\) and \(1500q=2097\). The comparison of rational numbers at this maximum, including the trivial case \(G=0\) separately, gives
\begin{equation}\label{intreact}
                    h^{\sigma+1}G<0.999 .
\end{equation}
In the magnified view compare the maximum of the bound with \(0.999\). The plotted expression extends continuously to zero at \(\varepsilon=0\) since \(q>1\). At \(0.048\) the factor \(\alpha_G/\varepsilon-\beta_G\) vanishes. Thus neither endpoint can exceed the interior value.
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{A zoom shows that the reaction maximum near 0.01402 lies strictly below the dashed line at 0.999.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.45){Upper bound};
\draw[axis,-Stealth] (0,3.05)--(0,0)--(5.23,0) node[right]{\(\varepsilon\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (2.525,0)--++(0,-.045) node[below]{\(0.024\)};
\draw[axis] (5.05,0)--++(0,-.045) node[below]{\(0.048\)};
\draw[draw=Navy!22] (0,1.38095)--(5.05,1.38095);\node[left] at (0,1.38095){\(0.5\)};
\draw[draw=Navy!22] (0,2.7619)--(5.05,2.7619);\node[left] at (0,2.7619){\(1\)};
\draw[axis,dashed] (0,2.75914)--(5.05,2.75914);\draw[curve] plot coordinates {(0.00000,0.00000) (0.02295,0.72885) (0.04591,0.95623) (0.06886,1.11879) (0.09182,1.24901) (0.11477,1.35900) (0.13773,1.45481) (0.16068,1.53998) (0.18364,1.61678) (0.20659,1.68677) (0.22955,1.75106) (0.25250,1.81051) (0.27545,1.86576) (0.29841,1.91733) (0.32136,1.96563) (0.34432,2.01100) (0.36727,2.05373) (0.39023,2.09405) (0.41318,2.13216) (0.43614,2.16825) (0.45909,2.20246) (0.48205,2.23492) (0.50500,2.26576) (0.52795,2.29508) (0.55091,2.32296) (0.57386,2.34950) (0.59682,2.37477) (0.61977,2.39883) (0.64273,2.42174) (0.66568,2.44356) (0.68864,2.46435) (0.71159,2.48415) (0.73455,2.50299) (0.75750,2.52093) (0.78045,2.53800) (0.80341,2.55423) (0.82636,2.56965) (0.84932,2.58430) (0.87227,2.59819) (0.89523,2.61136) (0.91818,2.62383) (0.94114,2.63562) (0.96409,2.64676) (0.98705,2.65726) (1.01000,2.66714) (1.03295,2.67643) (1.05591,2.68512) (1.07886,2.69326) (1.10182,2.70084) (1.12477,2.70788) (1.14773,2.71439) (1.17068,2.72040) (1.19364,2.72591) (1.21659,2.73092) (1.23955,2.73547) (1.26250,2.73954) (1.28545,2.74316) (1.30841,2.74634) (1.33136,2.74908) (1.35432,2.75139) (1.37727,2.75328) (1.40023,2.75476) (1.42318,2.75584) (1.44614,2.75652) (1.46909,2.75681) (1.49205,2.75673) (1.51500,2.75627) (1.53795,2.75544) (1.56091,2.75425) (1.58386,2.75270) (1.60682,2.75080) (1.62977,2.74856) (1.65273,2.74599) (1.67568,2.74307) (1.69864,2.73983) (1.72159,2.73627) (1.74455,2.73239) (1.76750,2.72819) (1.79045,2.72369) (1.81341,2.71888) (1.83636,2.71377) (1.85932,2.70836) (1.88227,2.70266) (1.90523,2.69667) (1.92818,2.69039) (1.95114,2.68383) (1.97409,2.67700) (1.99705,2.66988) (2.02000,2.66250) (2.04295,2.65485) (2.06591,2.64694) (2.08886,2.63876) (2.11182,2.63032) (2.13477,2.62163) (2.15773,2.61268) (2.18068,2.60348) (2.20364,2.59404) (2.22659,2.58435) (2.24955,2.57441) (2.27250,2.56424) (2.29545,2.55383) (2.31841,2.54318) (2.34136,2.53230) (2.36432,2.52119) (2.38727,2.50985) (2.41023,2.49828) (2.43318,2.48649) (2.45614,2.47447) (2.47909,2.46224) (2.50205,2.44979) (2.52500,2.43712) (2.54795,2.42424) (2.57091,2.41114) (2.59386,2.39784) (2.61682,2.38432) (2.63977,2.37060) (2.66273,2.35667) (2.68568,2.34254) (2.70864,2.32820) (2.73159,2.31367) (2.75455,2.29893) (2.77750,2.28400) (2.80045,2.26887) (2.82341,2.25355) (2.84636,2.23803) (2.86932,2.22232) (2.89227,2.20642) (2.91523,2.19034) (2.93818,2.17406) (2.96114,2.15760) (2.98409,2.14095) (3.00705,2.12412) (3.03000,2.10711) (3.05295,2.08992) (3.07591,2.07254) (3.09886,2.05499) (3.12182,2.03726) (3.14477,2.01935) (3.16773,2.00127) (3.19068,1.98301) (3.21364,1.96458) (3.23659,1.94598) (3.25955,1.92720) (3.28250,1.90826) (3.30545,1.88914) (3.32841,1.86986) (3.35136,1.85041) (3.37432,1.83080) (3.39727,1.81102) (3.42023,1.79107) (3.44318,1.77096) (3.46614,1.75069) (3.48909,1.73026) (3.51205,1.70967) (3.53500,1.68891) (3.55795,1.66800) (3.58091,1.64693) (3.60386,1.62570) (3.62682,1.60432) (3.64977,1.58278) (3.67273,1.56109) (3.69568,1.53924) (3.71864,1.51723) (3.74159,1.49508) (3.76455,1.47277) (3.78750,1.45031) (3.81045,1.42770) (3.83341,1.40495) (3.85636,1.38204) (3.87932,1.35898) (3.90227,1.33578) (3.92523,1.31243) (3.94818,1.28893) (3.97114,1.26529) (3.99409,1.24150) (4.01705,1.21757) (4.04000,1.19349) (4.06295,1.16927) (4.08591,1.14491) (4.10886,1.12041) (4.13182,1.09576) (4.15477,1.07098) (4.17773,1.04605) (4.20068,1.02098) (4.22364,0.99578) (4.24659,0.97043) (4.26955,0.94495) (4.29250,0.91933) (4.31545,0.89358) (4.33841,0.86769) (4.36136,0.84166) (4.38432,0.81550) (4.40727,0.78920) (4.43023,0.76277) (4.45318,0.73620) (4.47614,0.70950) (4.49909,0.68267) (4.52205,0.65570) (4.54500,0.62861) (4.56795,0.60138) (4.59091,0.57402) (4.61386,0.54653) (4.63682,0.51891) (4.65977,0.49116) (4.68273,0.46328) (4.70568,0.43527) (4.72864,0.40714) (4.75159,0.37888) (4.77455,0.35049) (4.79750,0.32197) (4.82045,0.29332) (4.84341,0.26455) (4.86636,0.23566) (4.88932,0.20663) (4.91227,0.17749) (4.93523,0.14822) (4.95818,0.11882) (4.98114,0.08930) (5.00409,0.05966) (5.02705,0.02989) (5.05000,0.00000)};\filldraw[goldpoint] (1.47529,2.75683) circle(2.5pt) ;\end{scope}
\begin{scope}[shift={(7.2,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.45){Near the maximum};
\draw[axis,-Stealth] (0,3.05)--(0,0)--(5.23,0) node[right]{\(\varepsilon\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0.013\)};
\draw[axis] (2.525,0)--++(0,-.045) node[below]{\(0.014\)};
\draw[axis] (5.05,0)--++(0,-.045) node[below]{\(0.015\)};
\draw[draw=Navy!22] (0,0)--(5.05,0);\node[left] at (0,0){\(0.996\)};
\draw[draw=Navy!22] (0,1.45)--(5.05,1.45);\node[left] at (0,1.45){\(0.998\)};
\draw[draw=Navy!22] (0,2.9)--(5.05,2.9);\node[left] at (0,2.9){\(1\)};
\draw[axis,dashed] (0,2.175)--(5.05,2.175);\draw[curve] plot coordinates {(0.00000,0.44173) (0.02295,0.46194) (0.04591,0.48196) (0.06886,0.50180) (0.09182,0.52145) (0.11477,0.54091) (0.13773,0.56018) (0.16068,0.57926) (0.18364,0.59816) (0.20659,0.61687) (0.22955,0.63539) (0.25250,0.65372) (0.27545,0.67187) (0.29841,0.68983) (0.32136,0.70760) (0.34432,0.72519) (0.36727,0.74259) (0.39023,0.75980) (0.41318,0.77683) (0.43614,0.79367) (0.45909,0.81033) (0.48205,0.82680) (0.50500,0.84308) (0.52795,0.85918) (0.55091,0.87510) (0.57386,0.89083) (0.59682,0.90637) (0.61977,0.92173) (0.64273,0.93690) (0.66568,0.95189) (0.68864,0.96670) (0.71159,0.98132) (0.73455,0.99576) (0.75750,1.01001) (0.78045,1.02408) (0.80341,1.03797) (0.82636,1.05167) (0.84932,1.06519) (0.87227,1.07852) (0.89523,1.09168) (0.91818,1.10465) (0.94114,1.11743) (0.96409,1.13004) (0.98705,1.14246) (1.01000,1.15470) (1.03295,1.16676) (1.05591,1.17863) (1.07886,1.19033) (1.10182,1.20184) (1.12477,1.21317) (1.14773,1.22432) (1.17068,1.23529) (1.19364,1.24607) (1.21659,1.25668) (1.23955,1.26710) (1.26250,1.27735) (1.28545,1.28741) (1.30841,1.29729) (1.33136,1.30700) (1.35432,1.31652) (1.37727,1.32586) (1.40023,1.33503) (1.42318,1.34401) (1.44614,1.35281) (1.46909,1.36143) (1.49205,1.36988) (1.51500,1.37814) (1.53795,1.38623) (1.56091,1.39414) (1.58386,1.40187) (1.60682,1.40942) (1.62977,1.41679) (1.65273,1.42398) (1.67568,1.43100) (1.69864,1.43783) (1.72159,1.44449) (1.74455,1.45097) (1.76750,1.45728) (1.79045,1.46340) (1.81341,1.46935) (1.83636,1.47512) (1.85932,1.48071) (1.88227,1.48613) (1.90523,1.49137) (1.92818,1.49644) (1.95114,1.50132) (1.97409,1.50603) (1.99705,1.51057) (2.02000,1.51492) (2.04295,1.51911) (2.06591,1.52311) (2.08886,1.52694) (2.11182,1.53060) (2.13477,1.53408) (2.15773,1.53738) (2.18068,1.54051) (2.20364,1.54346) (2.22659,1.54624) (2.24955,1.54884) (2.27250,1.55127) (2.29545,1.55353) (2.31841,1.55561) (2.34136,1.55751) (2.36432,1.55924) (2.38727,1.56080) (2.41023,1.56218) (2.43318,1.56339) (2.45614,1.56443) (2.47909,1.56529) (2.50205,1.56598) (2.52500,1.56650) (2.54795,1.56684) (2.57091,1.56701) (2.59386,1.56701) (2.61682,1.56683) (2.63977,1.56648) (2.66273,1.56596) (2.68568,1.56527) (2.70864,1.56440) (2.73159,1.56336) (2.75455,1.56215) (2.77750,1.56077) (2.80045,1.55922) (2.82341,1.55749) (2.84636,1.55560) (2.86932,1.55353) (2.89227,1.55129) (2.91523,1.54888) (2.93818,1.54630) (2.96114,1.54355) (2.98409,1.54063) (3.00705,1.53753) (3.03000,1.53427) (3.05295,1.53084) (3.07591,1.52723) (3.09886,1.52346) (3.12182,1.51951) (3.14477,1.51540) (3.16773,1.51112) (3.19068,1.50666) (3.21364,1.50204) (3.23659,1.49725) (3.25955,1.49229) (3.28250,1.48716) (3.30545,1.48186) (3.32841,1.47639) (3.35136,1.47075) (3.37432,1.46495) (3.39727,1.45897) (3.42023,1.45283) (3.44318,1.44652) (3.46614,1.44004) (3.48909,1.43340) (3.51205,1.42658) (3.53500,1.41960) (3.55795,1.41245) (3.58091,1.40513) (3.60386,1.39765) (3.62682,1.39000) (3.64977,1.38218) (3.67273,1.37419) (3.69568,1.36604) (3.71864,1.35772) (3.74159,1.34923) (3.76455,1.34058) (3.78750,1.33176) (3.81045,1.32277) (3.83341,1.31362) (3.85636,1.30431) (3.87932,1.29482) (3.90227,1.28517) (3.92523,1.27536) (3.94818,1.26538) (3.97114,1.25523) (3.99409,1.24492) (4.01705,1.23444) (4.04000,1.22380) (4.06295,1.21299) (4.08591,1.20202) (4.10886,1.19088) (4.13182,1.17958) (4.15477,1.16812) (4.17773,1.15649) (4.20068,1.14469) (4.22364,1.13273) (4.24659,1.12061) (4.26955,1.10832) (4.29250,1.09587) (4.31545,1.08326) (4.33841,1.07048) (4.36136,1.05754) (4.38432,1.04443) (4.40727,1.03117) (4.43023,1.01774) (4.45318,1.00414) (4.47614,0.99038) (4.49909,0.97646) (4.52205,0.96238) (4.54500,0.94814) (4.56795,0.93373) (4.59091,0.91916) (4.61386,0.90443) (4.63682,0.88953) (4.65977,0.87448) (4.68273,0.85926) (4.70568,0.84388) (4.72864,0.82834) (4.75159,0.81263) (4.77455,0.79677) (4.79750,0.78074) (4.82045,0.76456) (4.84341,0.74821) (4.86636,0.73170) (4.88932,0.71503) (4.91227,0.69820) (4.93523,0.68120) (4.95818,0.66405) (4.98114,0.64674) (5.00409,0.62927) (5.02705,0.61163) (5.05000,0.59384)};\filldraw[goldpoint] (2.58196,1.56703) circle(2.5pt) ;\node[above] at (3.6,2.175){\(0.999\)};\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The reaction estimate.} The right panel enlarges the neighborhood of \(\varepsilon_*\simeq0.01402\). The dashed line marks \(0.999\). The exact power comparison above proves the strict gap in \eqref{intreact}.}\label{fig:reaction}
\end{center}
\endgroup
\flag{23.4}{A variable degree}
\subsection{An entropy with variable degree}\label{varentropy}
\CFlane{H · Step 3}{Vary the weight in the integral.}
Let \(u=-\log(1-d^2)\). The parameter \(r=(\sigma-1)/5\) changes the homogeneity and \(\theta\) changes the profile. Set
\[
 m=2+18r,\qquad \theta=\frac{\sigma+2}{8},\qquad S=1+\theta(S_6-1).
\]
Here \(S_6\) is the profile from §\ref{sec13}. Explicitly,
\[
 S_6(d)=
 \begin{cases}
 0.9+2.22d-3.2d^2&0\le d\le0.7,\\
 1.586-d&0.7\le d\le0.806,\\
 0.78&0.806\le d\le0.984,\\
 0.78+4(d-0.984)&0.984\le d\le0.989,\\
 1-200(1-d)/11&0.989\le d<1.
 \end{cases}
\]
For \(d\le d_0=0.989\) put
\[
 P=\frac{(\sigma-S)d^2}{(m/2)d^2+(m/2-1)(1-G)} .
\]
Extend \(P\) constantly from \(d_0\) to \(1\). For \(d\le d_0\), \(G\le0.00072/0.011-0.015<0.051\) on its positive branch. Also \(0.78\le S_6<1.29\) by the five formulas, so \(0<S<\sigma\). Hence the denominator is positive and \(P,S>0\) throughout \(0<d<1\). With primes denoting differentiation in \(u\), define
\[
\begin{aligned}
 \ell&=\frac{S-P'}P,& W(u)&=\exp\left(\int_1^u\ell(v)\dd v\right),\\
 f&=PW,&B&=(S-1)W,\qquad R_f=(1-S)(1+\ell)-S'.
\end{aligned}
\]
In particular \(f'=SW\) and \(B+B'=-R_f W\) on smooth pieces.
\route{Checking the specialization}{At six we have \(r=\theta=1\), \(m=20\) and \(S=S_6\). Thus the profiles of §\ref{sec13} reappear. The bound \(0.999\) in \eqref{intreact} works throughout the interval, while §\ref{sec9} gives \(427/432\) at six.}

\zwi{Variables in the variation.}
Set \(E=\int H^m f(u)\dd\mu\) on the evolving surface. Use the principal directions and the variables of §\ref{sec10}. For \(j\ne i\) let
\[
 \xi=\lambda_i/H,\quad t=2\xi-1=\pm d,\quad
 l_i=\nabla_i\log H,\quad Z_i=\nabla_i A_{jj}/\lambda_j-\nabla_i A_{ii}/\lambda_i .
\]
Here \(t\) is a signed curvature gap. It is local to this calculation.

\flag{23.4}{The coefficients after integration}
\compacttext
\resumeat{We combine the variation of \(E\) with the weighted divergence. The coefficients below are the inputs for the exact sign tests.}
\phantomsection\label{def:Lsigma}For \(\LL_\sigma=2^\sigma\partial_\tau-\sigma H^{\sigma-1}\Delta\), the Simons calculation of §\ref{sec2} for speed \(h^\sigma\) gives
\[
 \LL_\sigma A=-2^\sigma A-(\sigma-1)H^\sigma A^2+\sigma H^{\sigma-1}|A|^2A
   +\sigma(\sigma-1)H^{\sigma-2}\nabla H\otimes\nabla H .
\]
Thus, using \(u=2\log H-\log\det A-\log4\), we obtain
\[
\begin{aligned}
 \LL_\sigma\log H&=-2^\sigma+H^{\sigma-1}|A|^2+\sigma^2H^{\sigma-1}\sum_i l_i^2,\\
 \LL_\sigma u&=-kH^{\sigma+1}d^2+
 \sigma H^{\sigma-1}\sum_i\big[(2\sigma-(\sigma+1)/\xi)l_i^2-2l_iZ_i-Z_i^2\big].
\end{aligned}
\]
The contraction of the derivative-square terms for \(\log\det A\) uses \(\sum_i(2l_i^2/\xi+2l_iZ_i+Z_i^2)\) as in §\ref{sec10}. The chain rule, \(\nabla_i u=-tZ_i\), \(\partial_\tau\dd\mu=(2-FH)\dd\mu\), and integration by parts of the variable diffusion coefficient give the analogue of the variation in §\ref{sec11}. The reaction divided by \(H^{m+\sigma+1}\) in \(2^\sigma E'\) is
\[
 (\tfrac m2 f-kf')d^2+(\tfrac m2-1)f(1-h^{-\sigma-1}).
\]
After factoring out \(-\sigma H^{m+\sigma-1}\), the coefficients of \(l_i^2,l_iZ_i,Z_i^2\) are
\[
 m(m-1)f+((\sigma+1)/\xi-2\sigma)f',\quad
 [2-(2m+\sigma-1)t]f',\quad f'+d^2 f'' .
\]
The weighted divergence of §\ref{sec11} is an identity on each surface. Using \(H^{m+\sigma-1}BV/K\) there with \(V=A\nabla H-\nabla|A|^2/2\) and \(K=ab\) gives
\[
 \int H^{m+\sigma+1}Bd^2\dd\mu
 =\int H^{m+\sigma-1}\sum_i(U_{0i}l_i^2+U_{1i}l_i Z_i+U_{2i}Z_i^2)\dd\mu ,
\]
where the three coefficients are
\[
 (m+\sigma-1)Bt/\xi,\quad ((m+\sigma+1)t-2)B-(B+B')d^2/\xi,\quad -B-d^2B'.
\]
Add \(\sigma\) times the left side and subtract \(\sigma\) times the right side. This yields
\begin{equation}\label{intvar}
\begin{aligned}
 2^\sigma E'&=\int H^{m+\sigma+1}W
 \big[(\tfrac m2P+S-\sigma)d^2+(\tfrac m2-1)P(1-h^{-\sigma-1})\big]\dd\mu\\
 &\quad-\sigma\int H^{m+\sigma-1}W
 \sum_i(\Aff_i l_i^2+\Bff_i l_iZ_i+\Cff Z_i^2)\dd\mu ,
\end{aligned}
\end{equation}
with
\begin{equation}\label{intcoeff}
\begin{aligned}
 \Aff_i&=m(m-1)P+2S+\big((m-2)S-(m+\sigma-1)\big)t/\xi,\\
 \Bff_i&=2-\big(m+\sigma+1+(m-2)S\big)t+d^2R_f/\xi,\\
 \Cff&=1+d^2\ell .
\end{aligned}
\end{equation}

\flag{23.5}{From strict signs to rigidity}
\zwi{Regularity.}
The argument of §\ref{sec14} applies here. With \(S_0=1-\theta/10\) and \(P_1=(\sigma-S_0)/(m/2-1)\),
\[
 S=S_0+O(\sqrt u),\quad P=P_1u+O(u^{3/2}),\quad
 \ell=\kappa/u+O(u^{-1/2}),\quad\kappa=S_0/P_1-1>1/2 .
\]
Indeed \(S_0>0.899\) and \((1-S_0)/(\sigma-1)\le0.101/4\). The expansions are convergent in \(\sqrt u\) after removing the leading powers. Consequently \(W=O(u^\kappa)\), \(f=O(u^{1+\kappa})\), \(f'',B',W'=O(u^{\kappa-1})\).
As \(D_Au=O(\sqrt u)\) near an umbilic, \(f\) extends by zero as a \(C^2\) function of \(A\) there, and \(B,W\) extend as \(C^1\) functions. At positive junctions \(f',B,W\) are continuous and piecewise Lipschitz. Thus weak spatial differentiation produces no singular measure. Almost everywhere on a junction level \(\nabla u=0\), so \(Z_i=0\) there and either one-sided formula works.

\subsection{Signs and conclusion}\label{intsign}
\CFlane{H · Step 4}{Join the two sign estimates.}
The rational certificate establishes on every piece, for both signs of \(t\),
\begin{equation}\label{intsigns}
\begin{gathered}
 \Cff>0,\qquad 4\Aff_i\Cff-\Bff_i^2>0,\\
 (\tfrac m2P+S-\sigma)d^2+(\tfrac m2-1)P(1-G)\le0 .
\end{gathered}
\end{equation}
The last inequality is an equality through \(d_0\) by definition. On the final piece we check the derivative of its negative. Subtract the last expression in \eqref{intsigns} from the reaction bracket in \eqref{intvar}. The difference is \((m/2-1)P(G-h^{-\sigma-1})\). Thus by \eqref{intreact},
\[
 E'\le-(m-2)\int H^m f(u)(1-h^{\sigma+1}G)\dd\mu
 \le-0.001(m-2)E .
\]
The curvature bounds keep \(d\) away from one and bound the area by Gauss--Bonnet. Hence \(E\) is bounded throughout the past. Integration from \(\tau_0\) to \(\tau\) followed by \(\tau_0\to-\infty\) gives \(E=0\). Each surface is totally umbilic, so \(s=R+z\cdot n\). The equations \(z'=z\) and \((R^{\sigma+1})'=(\sigma+1)(R^{\sigma+1}-1)\), together with boundedness, force \(z=0\) and \(R=1\).

This proves rigidity. Theorems~\ref{th:E} and~\ref{th:G} give Theorem~\ref{th:H}. In fact for each fixed initial surface and each sequence in that theorem, \(\sup_{L\ge0}B(L)<\infty\). \hfill\(\square\)

\subsection{Reproducible rational certificate}\label{certH}
Write \(x=d\), \(\sigma=5+51z/50\) with \(0\le z\le1\). The check covers the entire rectangle by proving polynomial signs on subrectangles. Exactly eight coefficients vanish, all for the negative choice of \(t\) on the final piece and all on the edge \(x=1\). The coefficients in the opposite edge row are strictly positive. Its Bernstein weight in \(x\) remains positive for every \(x<1\), and the weights in \(z\) sum to one even at \(z=0,1\). Thus the sign is strict everywhere required. At \(d=0\) the extended entropy is zero and the regularity argument above applies.
\trail{\go{appinterval}{Polynomials and counts}\quad\go{th:H}{Theorem H}}
\flag{24}{Why the inradius matters}
\section{Diameter relative to the inradius}\label{sec24}\label{proof:I}
\phantomsection\label{cf:guide:th:I}
On very wide bodies, the change in total mean curvature helps control the speed. To use it we need bounds on two scales, the size of the whole orbit and the size of an inscribed ball on the slice under study.
\begin{CFmain}{\hyperref[finish:I]{Round points from exponent twenty}}\label{th:I}\label{cf:item:27}
\CFhyp{Let a smooth closed connected strictly convex surface in $\R^3$ move inward with speed $H^\sigma$, where $H$ is the curvature sum and $\sigma\ge20$ is real. Center at extinction and divide by the shrinking sphere radius. Write $\good$ for the powers giving smooth round convergence for every such initial surface.}
\CFcon Every centered solution of bounded diameter defined for all normalized times is the stationary unit sphere. Consequently $[20,\infty)\subset\good$.
\end{CFmain}
\phantomsection\label{cf:proof:27}
\CFplan{Steps 1 and 2 supply two estimates on one slice. Steps 3 and 4 turn them into a statement about every time.}{%
1 & §§16--18 & \CFuse{bigdiam}{A diameter bound} relative to the inradius and a uniform bound on the principal radii from below.\\
2 & Step 1 & \CFuse{oneslice}{Inner parallel bodies} bound the volume in terms of the inradius and the mean width.\\
3 & Steps 1 and 2 & A \CFuse{mw:phi}{correction for wide bodies} and a \CFuse{variance}{weighted variance} exclude nonspherical slices at an extremum.\\
4 & Step 3 & \CFuse{finish:I}{Both extrema} have the same value. Apply \CFuse{th:E}{Theorem E} to the resulting rigidity.\\}
\zwi{The quantity to watch.}
Write $V$ for volume, ${\mathcal A}$ for area and ${\mathcal W}=\int h\dd\mu$ for total mean curvature. On slices of large mean width we add a piecewise linear function of ${\mathcal W}$ to the volume and area terms,
\[
                 {\mathcal J}=V-\tfrac12{\mathcal A}+\Phi_\sigma({\mathcal W}).
\]
Its derivative contains the Gauss curvature $K$. The bound $K\le h^2$ then gives a stronger restriction on slices with large mean width. At small mean width the correction vanishes and a curvature-weighted variance estimate finishes the argument.

\trail{\go{bigdiam}{Diameter estimates}\qquad\go{mw:phi}{Correction}\qquad\go{mw:boxes}{Exact tests}}

\flag{24.1}{A uniform rolling radius}
\subsection{Two scales on a bounded eternal orbit}
\begin{CFlemma}{\hyperref[cf:proof:26]{Diameter bounds on an orbit and on a slice}}\label{bigdiam}\label{lem:diam}\label{cf:item:26}
\CFhyp{Fix a real $\sigma\ge6$. Consider a smooth strictly convex eternal solution in $\R^3$ with support $s$ centered at extinction, $s_\tau=s-h^\sigma$ and $h$ half the curvature sum. At time $\tau$ let $\ell$ and $q$ be the diameter and inradius. Suppose $L=\sup_\tau\ell<\infty$. Put}
\[
 N=((\sigma+1)L)^{1/\sigma},\qquad D=\tfrac{5\sigma}{11}N^{\sigma-1},\qquad
 M(\sigma)=(100\sigma(\sigma+1)^2)^{1/(\sigma+1)} .
\]
\CFcon We have $h\le N$ throughout the orbit and
\begin{equation}
 L\le\sqrt{220D},\qquad N\le M(\sigma),\qquad
 L\le\frac{100\sigma(\sigma+1)}{M(\sigma)}.\label{mw:global}
\end{equation}
For $\sigma\ge20$, set $N_0=1.920$ and $r=0.2752$. Then
\begin{equation}
 \ell\le q\sqrt{220D},\qquad
 N\le M(\sigma)<N_0,\qquad
 \ell\le q\,\frac{N_0^{20}}{21}\,1.4^{\sigma-20}.\label{mw:length}
\end{equation}
In this latter range every principal radius is greater than $r$.
\end{CFlemma}
\phantomsection\label{cf:proof:26}
\CFproofhead{bigdiam}{Lemma~\ref*{bigdiam}}
The global estimate fixes a curvature scale. A thin slice also needs the factor $q$ in \eqref{mw:length}. This factor enters the first row of the width test in §\ref{mw:phi}.
To obtain one curvature ceiling \(N\) on the whole orbit, we first combine compactness with the Harnack and reflection estimates.
By Lemma~\ref{p:diam-compact} and its proof, the time translates have compact closure and two-sided curvature bounds. With $F=h^\sigma$, Harnack gives $F\le(\sigma+1)s\le(\sigma+1)L$ and hence $h\le N$. Reflection as in Section 16 gives $s\ge1/(2N)$ since the larger curvature satisfies $b\le2N$. Sphere comparison gives $q\le1$ and $L\ge1$.

Indeed, an inscribed ball with radius strictly greater than one would expand without bound in normalized time. The containing ball about the extinction center has radius at most $\ell$. A radius below one would force extinction in finite normalized time. Both alternatives contradict the hypotheses.
\scopebox{How to read the two conclusions}{Only the global comparison will use a slice realizing $L$ on a translated limit. For the second estimate, keep the slice fixed and measure lengths against its own inradius.}
\flag{24.1}{Sliding a curvature barrier}
\compacttext
\subhead{A stronger lower barrier for the smaller curvature}
Write $a\le b$ for the principal curvatures. For $0<\alpha\le1.1/\sigma$ solve backwards in $v=h/N$ from $\xi(1)=\alpha$ by
\[
  \frac{\dd\xi}{\dd\log v}=g(\xi)=Y_1(\xi)-\xi,\qquad
  Y_1(\xi)=\sigma\xi-B_1\xi^2-C_1\xi^3,\quad
  B_1=\sigma+\tfrac12,\quad C_1=2\sigma/3.
\]
Since $0<g(\xi)\le(\sigma-1)\xi$ on $(0,1.1/\sigma]$, this defines a profile on $0<v\le1$ with $\alpha v^{\sigma-1}\le\xi(v)\le\alpha$. We claim $a\ge H\xi(h/N)$ on the whole orbit.

Use the contact formula \eqref{p:contact} with fixed height $N$. The derivative of $H\xi(h/N)$ in $H$ is $Y_1(\xi)$, whose derivative in $\log v$ is $gY_1'$. At a contact the reaction for $a-H\xi$, divided by $H$, is
\[
 g+FH\,\xi^2\big((B_1+C_1\xi)(1-2\xi+2\xi^2)-(\sigma-1)\big)>0 .
\]
Indeed the bracket equals $3/2-(4\sigma/3+1)\xi+2(B_1-C_1)\xi^2+2C_1\xi^3$. It decreases on this interval since $4(B_1-C_1)\xi+6C_1\xi^2<3$. At the right endpoint it is at least $1/30-22/(75\sigma)+2/\sigma^2>0$. The two gradient coefficients in the same formula are
\[
 G_i=gY_1'+(\sigma-1)(i-Y_1)+2(i-Y_1)^2/(1-2\xi),\qquad i=0,1 .
\]
Direct expansion, also checked by \CFprog{15}, gives
\[
 \begin{aligned}
 \frac{(1-2\xi)G_0}{\xi^2}
 &=\tfrac12+(4\sigma/3-\tfrac12)\xi\\
 &\quad+\big(5B_1C_1-2B_1^2+(2\sigma-4)C_1\big)\xi^2\\
 &\quad+(3C_1^2-6B_1C_1)\xi^3-4C_1^2\xi^4>0 .
 \end{aligned}
\]
The three coefficients starting in degree two are respectively greater than $2\sigma^2,-5\sigma^2,-2\sigma^2$, and $\xi\le11/60$ so $2-5\xi-2\xi^2>0$. Since $Y_1\le\sigma\xi\le1.1$, we have $G_1-G_0=\sigma-1+2(1-2Y_1)/(1-2\xi)>0$.

Slide $\alpha$ up from zero. The gap is uniformly positive for small $\alpha$ by the two-sided curvature bounds. Its infimum is continuous in $\alpha$ by compactness, including at zero by $\xi\le\alpha$. A first zero of the infimum would be attained at time zero on a translated limit. There $a<H/2$, so the smaller eigenvalue is smooth. The time derivative of the gap vanishes and its spatial Laplacian is nonnegative, contradicting the strict reaction and gradient signs. A tangential drift vanishes at this minimum.

Taking $\alpha=1.1/\sigma$ and using $\xi\ge1.1v^{\sigma-1}/\sigma$ now gives
\begin{equation}
 F\le Da,\qquad b\le 2N(1-1/\sigma)\,1.1^{-1/(\sigma-1)} .\label{mw:curv}
\end{equation}
For the first bound observe that
\[
 a\ge2h\cdot\frac{1.1}{\sigma}\left(\frac hN\right)^{\sigma-1}
  =\frac{11}{5\sigma N^{\sigma-1}}F .
\]
For the second, maximize $2Nv(1-1.1v^{\sigma-1}/\sigma)$ at $v=1.1^{-1/(\sigma-1)}$ and use $b=2h-a$.

\flag{24.2}{Two possible diameter violations}
\compacttext
\subsection{How a projection controls a long body}
The three inequalities in \eqref{mw:global} are equivalent. Indeed $L=N^\sigma/(\sigma+1)$ and $220D=100\sigma N^{\sigma-1}$. Also $M$ decreases on $[6,\infty)$ by logarithmic differentiation, since $\log(100\sigma(\sigma+1)^2)>3+1/\sigma$. In particular $1<M\le M(6)<5$.

\zwi{Set-up for the global comparison.}
Suppose $L>\sqrt{220D}$. Use a translated limit realizing $\ell=L$ at time zero. We have $N>M(\sigma)$, so
\[
  \ell>100\sigma(\sigma+1)/M(\sigma)>840,\qquad
  D/\ell=5\sigma(\sigma+1)/(11N).
\]
Here we set $Q=1$ and $\varepsilon=0.003$, so $-\log(1-2q/\ell)\le2/(\ell-2)<\varepsilon$.

\zwi{Set-up for the comparison on a single slice.}
Once \eqref{mw:global} is proved, take $\sigma\ge20$ and suppose $\ell>q\sqrt{220D}$ at some time, designated time zero. Use $Q=q$ and $\varepsilon=0.0004$. Now
\[
 D/\ell<\sqrt{D/220}/Q\le 5\sigma(\sigma+1)/(11QM(\sigma))
\]
by substituting $N\le M(\sigma)$. Also $Q\ge1/(2N)>1/4.4$, since $M(20)<1.920$. Squaring $L\ge\ell>Q\sqrt{220D}$ and retaining $Q^2>1/4.4^2>1/20$ gives
\[
 N^{\sigma+1}>100 Q^2\sigma(\sigma+1)^2>5\sigma(\sigma+1)^2.
\]
Thus $220D>2000(5\cdot20\cdot21^2)^{9/10}>5400^2$, since $(\sigma-1)/(\sigma+1)\ge9/10$. Now $2q/\ell<1/2700$ gives $-\log(1-2q/\ell)<1/2699<\varepsilon$.

\zwi{Common bounds.}
The next argument applies to either case. In each we have
\begin{equation}
 q\le Q\le1,\quad \frac D{\ell^2}<\frac1{220Q^2},\quad
 \frac D\ell<\frac{5\sigma(\sigma+1)}{11QM(\sigma)},\quad
 \frac q{1-2q/\ell}\le Qe^\varepsilon .\label{mw:Q}
\end{equation}

\zwi{Projection bound.}
For a fixed plane $\Pi$ let $\rho_\Pi$ be the radius of curvature of the projected boundary. As in §\ref{sec4}, $\rho_\Pi\le1/a$ and the projected area satisfies
${\mathcal A}_\Pi'=2{\mathcal A}_\Pi-\int F\rho_\Pi\dd\theta$. Since $F\rho_\Pi\le D$ and ${\mathcal A}_\Pi\le\pi L^2$, integrating the equation into the future gives
\[
        {\mathcal A}_\Pi(\tau)=\int_0^\infty e^{-2u}\!\int_0^{2\pi}
          (F\rho_\Pi)(\theta,\tau+u)\dd\theta\dd u\le\pi D .
\]

\flag{24.2}{Means of transverse sections}
\subhead{What the maximal ball tells us}
At time zero take the diameter $P+[0,\ell]e$. For the nested bodies $\lambda K_{-\log\lambda}$, $\lambda\ge1$, let $v(x,\theta,\lambda)$ be the support of the transverse section at $P+xe$ in direction $n(\theta)\perp e$, relative to that point. With $w=v+v_{\theta\theta}$ and $\Lambda=\sqrt{1+v_x^2}$, §\ref{sec5} gives $v_\lambda=\Lambda F$, $-v_{xx}\ge a\Lambda^3/\lambda$ and $2h\ge\lambda/(\Lambda w)$. Thus for $\lambda>1$,
\begin{equation}
 v_\lambda\le D\lambda(-v_{xx}),\qquad
 D(-v_{xx})\ge\frac{\lambda^{\sigma-1}}{2^\sigma\Lambda^{\sigma-3} w^\sigma}.\label{mw:section}
\end{equation}

Take the probability density $\zeta(x)=\pi\sin(\pi x/\ell)/(2\ell)$ and the angular probability density $\mathsf k$ of §\ref{sec6}. Write $\mathbb E$ for the resulting average, $I_v=\mathbb E v$, $I_w=\mathbb E w$. We recall the construction to keep the dependence on $q$ explicit.

Choose contact normals $c_i e+\beta_i n_i$ of a maximal ball with weights $m_i\ge0$ of sum one and weighted mean normal zero. Otherwise separation would give a direction in which to move the ball and increase its radius. The supporting distances from $P$ have weighted mean $q$ and dominate $\ell(c_i)_+$. Thus $\sum m_i |c_i|\le2q/\ell$ and $J=\sum m_i\beta_i\ge1-2q/\ell$ for $\beta_i=\sqrt{1-c_i^2}$. The probability measure $\mathfrak m$ with masses $m_i\beta_i/J$ at $n_i$ has zero first moment. Take $\mathsf k$ to be its circular convolution with the periodic extension of $(\pi-t)\sin t/(2\pi)$ on $[0,2\pi]$. This is a probability density with zero first moment and $\mathsf k''+\mathsf k=\mathfrak m$. Consequently the angular average of $w$ is $\int v\dd\mathfrak m$, which also defines $I_w$ after the $x$ average at $\lambda=1$.

If $d_i$ are the supporting distances, then $c_i x+\beta_i v(x,n_i,1)\le d_i$. The sum with weights $m_i$ cancels the $x$ term and gives $I_w(1)\le q/J$. For the planar body with support $\int\zeta v(x,\cdot,1)\dd x$, each width is bounded by $4{\mathcal A}_\Pi/(\pi\ell)$ using the plane spanned by $e$ and the width direction. Indeed the integral of the unweighted sectional widths is ${\mathcal A}_\Pi$, so apply the first inequality of \eqref{mw:der} below. Its enclosing disk has radius at most its diameter divided by $\sqrt3$ as in §\ref{sec7}. Translation cancels in $I_v$, giving
\[
 I_v(1)\le\frac{4D}{\sqrt3\,\ell}<2.31D/\ell,\qquad
 I_w(1)\le\frac q{1-2q/\ell}.
\]
Using both angular measures in the first inequality of \eqref{mw:section}, two integrations by parts in $x$ show that both means grow by at most $\exp(\kappa(\lambda^2-1)/2)$, where $\kappa=\pi^2D/\ell^2$. Indeed,
\[
 -\int_0^\ell\zeta v_{xx}\dd x
 =\frac{\pi^2}{\ell^2}\int_0^\ell\zeta v\dd x
 -\frac{\pi^2}{2\ell^2}\big(v(0)+v(\ell)\big).
\]
The endpoint term is nonpositive. With either measure the resulting inequality $I'(\lambda)\le\lambda\kappa I(\lambda)$ integrates from $1+\epsilon$ to $\lambda$. Right continuity at one follows by dominated convergence applied to $v$.

\flag{24.2}{Why the middle tent is extremal}
\subhead{Two comparisons with tents}
For continuous nonnegative concave $v$ (smooth for the second bound) we use
\begin{equation}
 \int_0^\ell\zeta v\dd x\le\frac4{\pi\ell}\int_0^\ell v\dd x,\qquad
 \int_0^\ell\zeta |v_x|\dd x\le\frac\pi\ell\int_0^\ell\zeta v\dd x . \label{mw:der}
\end{equation}
Here $v$ is a scalar profile. In particular we may take the sum of two opposite supports, the sectional width. In the drawing $T$ has vertex $x_0=t\ell$ and height $H_0$.
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{The tent sits under an illustrative concave section. Its weighted mean divided by height ranges from a limiting one half to two over pi.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.6){A tent under a concave profile};
\draw[axis,-Stealth] (0,3.2)--(0,0)--(5.68,0) node[right]{\(x\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (1.65,0)--++(0,-.045) node[below]{\(x_0\)};
\draw[axis] (5.5,0)--++(0,-.045) node[below]{\(\ell\)};
\draw[draw=Navy!22] (0,2)--(5.5,2);\node[left] at (0,2){\(1\)};
\filldraw[fill=Note,draw=Navy] (0,0)--(1.65,2)--(5.5,0)--cycle;\draw[guide](1.65,0)--(1.65,2);\draw[curve] plot coordinates {(0.00000,0.95000) (0.07857,1.02041) (0.15714,1.08878) (0.23571,1.15510) (0.31429,1.21939) (0.39286,1.28163) (0.47143,1.34184) (0.55000,1.40000) (0.62857,1.45612) (0.70714,1.51020) (0.78571,1.56224) (0.86429,1.61224) (0.94286,1.66020) (1.02143,1.70612) (1.10000,1.75000) (1.17857,1.79184) (1.25714,1.83163) (1.33571,1.86939) (1.41429,1.90510) (1.49286,1.93878) (1.57143,1.97041) (1.65000,2.00000) (1.72857,2.02755) (1.80714,2.05306) (1.88571,2.07653) (1.96429,2.09796) (2.04286,2.11735) (2.12143,2.13469) (2.20000,2.15000) (2.27857,2.16327) (2.35714,2.17449) (2.43571,2.18367) (2.51429,2.19082) (2.59286,2.19592) (2.67143,2.19898) (2.75000,2.20000) (2.82857,2.19898) (2.90714,2.19592) (2.98571,2.19082) (3.06429,2.18367) (3.14286,2.17449) (3.22143,2.16327) (3.30000,2.15000) (3.37857,2.13469) (3.45714,2.11735) (3.53571,2.09796) (3.61429,2.07653) (3.69286,2.05306) (3.77143,2.02755) (3.85000,2.00000) (3.92857,1.97041) (4.00714,1.93878) (4.08571,1.90510) (4.16429,1.86939) (4.24286,1.83163) (4.32143,1.79184) (4.40000,1.75000) (4.47857,1.70612) (4.55714,1.66020) (4.63571,1.61224) (4.71429,1.56224) (4.79286,1.51020) (4.87143,1.45612) (4.95000,1.40000) (5.02857,1.34184) (5.10714,1.28163) (5.18571,1.21939) (5.26429,1.15510) (5.34286,1.08878) (5.42143,1.02041) (5.50000,0.95000)};\filldraw[goldpoint] (1.65000,2.00000) circle(2.5pt) ;\draw[axis,dashed] plot coordinates {(0.00000,0.00000) (0.07857,0.14095) (0.15714,0.28161) (0.23571,0.42171) (0.31429,0.56095) (0.39286,0.69907) (0.47143,0.83578) (0.55000,0.97081) (0.62857,1.10388) (0.70714,1.23472) (0.78571,1.36309) (0.86429,1.48870) (0.94286,1.61132) (1.02143,1.73069) (1.10000,1.84658) (1.17857,1.95875) (1.25714,2.06698) (1.33571,2.17104) (1.41429,2.27073) (1.49286,2.36584) (1.57143,2.45620) (1.65000,2.54160) (1.72857,2.62189) (1.80714,2.69690) (1.88571,2.76647) (1.96429,2.83048) (2.04286,2.88878) (2.12143,2.94127) (2.20000,2.98783) (2.27857,3.02838) (2.35714,3.06283) (2.43571,3.09111) (2.51429,3.11316) (2.59286,3.12895) (2.67143,3.13843) (2.75000,3.14159) (2.82857,3.13843) (2.90714,3.12895) (2.98571,3.11316) (3.06429,3.09111) (3.14286,3.06283) (3.22143,3.02838) (3.30000,2.98783) (3.37857,2.94127) (3.45714,2.88878) (3.53571,2.83048) (3.61429,2.76647) (3.69286,2.69690) (3.77143,2.62189) (3.85000,2.54160) (3.92857,2.45620) (4.00714,2.36584) (4.08571,2.27073) (4.16429,2.17104) (4.24286,2.06698) (4.32143,1.95875) (4.40000,1.84658) (4.47857,1.73069) (4.55714,1.61132) (4.63571,1.48870) (4.71429,1.36309) (4.79286,1.23472) (4.87143,1.10388) (4.95000,0.97081) (5.02857,0.83578) (5.10714,0.69907) (5.18571,0.56095) (5.26429,0.42171) (5.34286,0.28161) (5.42143,0.14095) (5.50000,0.00000)};\node at (3.35,3.04)[right]{\(\ell\zeta\)};\node at (2.18,.73){\(T/H_0\)};\node[right] at (4.45,2.28){\(v/H_0\)};\end{scope}
\begin{scope}[shift={(7.6,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.6){Weighted mean of the tent};
\draw[axis,-Stealth] (0,3.2)--(0,0)--(5.18,0) node[right]{\(t\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (2.5,0)--++(0,-.045) node[below]{\(1/2\)};
\draw[axis] (5,0)--++(0,-.045) node[below]{\(1\)};
\draw[draw=Navy!22] (0,0.38)--(5,0.38);\node[left] at (0,0.38){\(1/2\)};
\draw[draw=Navy!22] (0,2.7)--(5,2.7);\node[left] at (0,2.7){\(2/\pi\)};
\draw[curve] plot coordinates {(0.00050,0.38085) (0.05049,0.46518) (0.10048,0.54837) (0.15047,0.63041) (0.20046,0.71126) (0.25045,0.79088) (0.30044,0.86925) (0.35043,0.94633) (0.40042,1.02210) (0.45041,1.09652) (0.50040,1.16957) (0.55039,1.24121) (0.60038,1.31143) (0.65037,1.38018) (0.70036,1.44744) (0.75035,1.51319) (0.80034,1.57741) (0.85033,1.64005) (0.90032,1.70110) (0.95031,1.76054) (1.00030,1.81834) (1.05029,1.87448) (1.10028,1.92893) (1.15027,1.98168) (1.20026,2.03270) (1.25025,2.08197) (1.30024,2.12947) (1.35023,2.17518) (1.40022,2.21909) (1.45021,2.26117) (1.50020,2.30141) (1.55019,2.33979) (1.60018,2.37630) (1.65017,2.41092) (1.70016,2.44364) (1.75015,2.47445) (1.80014,2.50333) (1.85013,2.53026) (1.90012,2.55525) (1.95011,2.57827) (2.00010,2.59933) (2.05009,2.61840) (2.10008,2.63549) (2.15007,2.65058) (2.20006,2.66368) (2.25005,2.67477) (2.30004,2.68385) (2.35003,2.69091) (2.40002,2.69596) (2.45001,2.69899) (2.50000,2.70000) (2.54999,2.69899) (2.59998,2.69596) (2.64997,2.69091) (2.69996,2.68385) (2.74995,2.67477) (2.79994,2.66368) (2.84993,2.65058) (2.89992,2.63549) (2.94991,2.61840) (2.99990,2.59933) (3.04989,2.57827) (3.09988,2.55525) (3.14987,2.53026) (3.19986,2.50333) (3.24985,2.47445) (3.29984,2.44364) (3.34983,2.41092) (3.39982,2.37630) (3.44981,2.33979) (3.49980,2.30141) (3.54979,2.26117) (3.59978,2.21909) (3.64977,2.17518) (3.69976,2.12947) (3.74975,2.08197) (3.79974,2.03270) (3.84973,1.98168) (3.89972,1.92893) (3.94971,1.87448) (3.99970,1.81834) (4.04969,1.76054) (4.09968,1.70110) (4.14967,1.64005) (4.19966,1.57741) (4.24965,1.51319) (4.29964,1.44744) (4.34963,1.38018) (4.39962,1.31143) (4.44961,1.24121) (4.49960,1.16957) (4.54959,1.09652) (4.59958,1.02210) (4.64957,0.94633) (4.69956,0.86925) (4.74955,0.79088) (4.79954,0.71126) (4.84953,0.63041) (4.89952,0.54837) (4.94951,0.46518) (4.99950,0.38085)};\filldraw[goldpoint] (2.50000,2.70000) circle(2.5pt) ;\draw[axis,dashed] (0,.38)--(5,.38);\foreach \x in {0,5}\draw[fill=white,draw=Navy] (\x,.38) circle(2.4pt);\node at (2.5,1.57){\(\dfrac{\sin(\pi t)}{2\pi t(1-t)}\)};\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Extremal tents.} The left panel illustrates \(v/H_0\), the tent \(T/H_0\) and the dashed weight \(\ell\zeta\). The right panel plots the exact ratio \(\int_0^\ell\zeta T\dd x/H_0\) against \(t=x_0/\ell\). Its maximum is \(2/\pi\) and its infimum is \(1/2\).}\label{fig:tent}
\end{center}
\endgroup
Piecewise linear interpolants are nonnegative sums of unit tents by adding to the endpoint interpolation the tents for the downward slope jumps. For a jump of size $c$ at $t\ell$, the unit tent has coefficient $c\ell t(1-t)$. This suffices by uniform approximation for the first bound and convergence of slopes and the triangle inequality for the second. A tent with vertex at $t\ell$ has integral $\ell/2$ and weighted mean $\sin(\pi t)/(2\pi t(1-t))$, with endpoint values by continuity. The lower endpoint $1/2$ follows from $\sin z\ge z-z^3/6$ at $z=\pi\min(t,1-t)$ and $\pi^2<12$. For the upper endpoint use $\sin(\pi t)\le4t(1-t)$ by the chord bound for sine on $[0,\pi/4]$ applied to $1-\sin(\pi t)=2\sin^2(\pi|t-1/2|/2)$. By symmetry take $0<t\le1/2$. The ratio for the second bound is
\[
 \frac\pi\ell\frac{1+(2t-1)\cos(\pi t)}{\sin(\pi t)}\le \frac\pi\ell .
\]
Below the midpoint this follows from $\tan(\pi/4-\pi t/2)\le1-2t$ by convexity. At the midpoint there is equality. Hence $\mathbb E\log\Lambda\le\pi I_v/(2\ell)$ by $\log(1+z^2)\le|z|$.

\flag{24.3}{The scale comparison}
\subsection{One inequality for the two diameter tests}
Write $z=1/Q$ and choose a scale parameter $t>z$. Evaluate the averages at $\lambda=tQ>1$. Set
\[
      u=\frac{\pi^2(t^2-z^2)}{440},\qquad w_*=\frac{3.63\,z^2 e^u}{220}.
\]
By \eqref{mw:Q} we have $\kappa(\lambda^2-1)/2\le u$, $\lambda\kappa\le t\pi^2 z/220$ and $D/\ell^2<z^2/220$. Using $\pi\cdot2.31/2<3.63$, the preceding estimates give
\begin{equation}
 I_w\le Qe^{u+\varepsilon},\qquad
 \mathbb E\log\Lambda\le w_*,\qquad
 \lambda\kappa I_v\le
 \frac{2.31\,t\pi^2\sigma(\sigma+1) z^2 e^u}{484 M(\sigma)} .
 \label{mw:upper}
\end{equation}
For the opposite inequality, $\mathbb E(-v_{xx})\le\pi^2 I_v/\ell^2$ by the endpoint signs. Average the second inequality of \eqref{mw:section}, multiply by $\lambda$ and use Jensen twice,
\[
 \begin{aligned}
 \lambda\kappa I_v
 &\ge(\lambda/2)^\sigma\,\mathbb E
     \exp\big(-\sigma\log w-(\sigma-3)\log\Lambda\big)\\
 &\ge\left(\frac{\lambda}{2I_w}\right)^\sigma
       \exp\big(-(\sigma-3)\mathbb E\log\Lambda\big).
 \end{aligned}
\]
Consequently the following comparison is necessary for every $t>z$,
\begin{equation}
 \exp\!\left(\sigma\big(\log(t/2)-u-\varepsilon\big)-(\sigma-3)w_*-u\right)
 \le\frac{2.31\, t\pi^2\sigma(\sigma+1) z^2}{484M(\sigma)} .
 \label{mw:comparison}
\end{equation}

\zwi{Checking the constants.} The upper estimate for $I_v$ uses the product of two bounds in \eqref{mw:Q},
\[
 \lambda\kappa I_v
 \le 2.31\,\pi^2 t Q\,\frac{D}{\ell^2}\frac{D}{\ell}\,e^u
 <\frac{2.31\,\pi^2 t\,\sigma(\sigma+1)}{484M(\sigma)}\,\frac{e^u}{Q^2}.
\]
The remaining factor $e^u$ is moved to the left of \eqref{mw:comparison}. In the lower estimate Jensen first replaces the exponential by the exponential of its average. Concavity of $\log$ then gives $-\mathbb E\log w\ge-\log I_w$.
 
\zwi{Where the scale enters.} The single power $(\lambda/2)^\sigma$ on the lower side will have to dominate the quadratic factor $\sigma(\sigma+1)$ on the upper side. Increasing $t$ also enlarges $u$ and $w_*$. We choose one fixed scale for each of the two comparisons.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Comparison & $Q$ & $z$ & $t$ & $\lambda=tQ$\\ \midrule
Orbit diameter & $1$ & $1$ & $4$ & $4$\\
Diameter on a slice & $q$ & $1/q$ & $5$ & $5q>1$\\
\bottomrule
\end{tabular}
\end{center}
\flag{24.3}{The global estimate from six}
\subhead{The global bound for all powers at least six}
Take $z=1$, $t=4$ and $\varepsilon=0.003$. Then
\[
 u=\frac{15\pi^2}{440}<0.337,\quad w_*<0.024,\quad
 \log2>0.693,\quad \frac{2.31\cdot4\pi^2}{484}<0.189 .
\]
Thus \eqref{mw:comparison} requires
\[
 M(\sigma)\,B(\sigma)<0.189,\qquad
 B(\sigma)=\frac{\exp(0.329\sigma-0.265)}{\sigma(\sigma+1)}.
\]
But $B$ is increasing, since $0.329>1/6+1/7$. For $6\le\sigma\le20$ we have
\[
 M(\sigma)B(\sigma)\ge M(20)B(6)>
 \frac{1.5\exp(1.709)}{42}>0.189 .
\]
For $\sigma\ge20$ we already have $M(\sigma)B(\sigma)>B(20)>0.189$. These comparisons use only elementary Taylor bounds, included in \CFprog{9}. This contradiction proves \eqref{mw:global}.

The factor $1/M(\sigma)$ in \eqref{mw:upper} is useful here. It comes from retaining the factor $1/N$ in $D/L$ when the diameter is assumed too large. For the estimate on a single slice, $z$ can exceed one. The resulting factor $z^2$ in both $w_*$ and the last bound of \eqref{mw:upper} requires a separate argument.

\subhead{The bound relative to the inradius from twenty}
Assume now $\sigma\ge20$. In the second case of \eqref{mw:Q}, choose $t=5$, $z=1/q\in[1,4.4]$ and $\varepsilon=0.0004$. Since $M(\sigma)>1$, dropping $1/M(\sigma)$ on the right of \eqref{mw:comparison} only weakens the necessary condition. Here $u=\pi^2(25-z^2)/440$.

Since $\log(5/2)>0.916$, $\log(2.31\cdot5\pi^2\cdot20\cdot21/484)<4.60$ and $\log z\le\log3+(z-3)/3<1.10+(z-3)/3$, a contradiction follows once
\begin{equation}
 \sigma(0.916-u-0.0004)-(\sigma-3)w_*
 >4.60+2.20+\frac{2(z-3)}3+\log\frac{\sigma(\sigma+1)}{20\cdot21}+u .\label{mw:log}
\end{equation}

The only unbounded variable is now $\sigma$. First check a strict margin at twenty. A derivative estimate will then preserve it at all larger powers.
\flag{24.3}{Sixty-eight scale intervals}
\compacttext
\zwi{A finite rational test.}
For each $j=20,\ldots,87$ use the closed interval $[z_-,z_+]=[j/20,(j+1)/20]$ and define
\[
 \begin{gathered}
 u_+=\frac{9.87(25-z_-^2)}{440},\qquad v_-=0.916-u_+-0.0004,\\
 w_+=\frac{3.63 z_+^2}{220}
  \left(1+u_++\frac{u_+^2}2+\frac{u_+^3}{6(1-u_+/4)}\right).
 \end{gathered}
\]
Thus $u\le u_+$, $w_*\le w_+$ and $0.916-u-0.0004\ge v_-$. Indeed $\pi^2<9.87$ and the series for the exponential from the cubic term onward is bounded by the geometric tail shown. Direct rational evaluation for the 68 pairs gives
\[
 v_- - w_+>2/20,\qquad
 20v_- - 17w_+>4.60+2.20+2(z_+-3)/3+u_+ .
\]
The checks are reproduced in \CFprog{9}, including the three logarithm bounds by Taylor estimates. The logarithmic term on the right of \eqref{mw:log} has derivative at most $2/20$. This proves \eqref{mw:log} for every real $\sigma\ge20$ and rules out the second case in \eqref{mw:Q}.

\begin{center}
\CFfigurealt{All 68 lower bounds for the second margin are positive. The minimum occurs for reciprocal inradius from 2.75 to 2.80.}%
\begin{tikzpicture}[x=0.196cm,y=2.1cm,font=\footnotesize]
\foreach \h in {0,0.5,1.0,1.5}{
   \draw[Navy!22,line width=0.35pt] (0,\h)--(68,\h);
   \node[anchor=east,text=Navy] at (-0.4,\h) {$\h$};}
\newcommand{\drawbar}[2]{%
 \fill[Blue] (#1,0) rectangle ++(.91,#2);
}
\drawbar{0}{0.976513}
\drawbar{1}{0.941137}
\drawbar{2}{0.906030}
\drawbar{3}{0.871225}
\drawbar{4}{0.836758}
\drawbar{5}{0.802666}
\drawbar{6}{0.768987}
\drawbar{7}{0.735759}
\drawbar{8}{0.703022}
\drawbar{9}{0.670820}
\drawbar{10}{0.639193}
\drawbar{11}{0.608187}
\drawbar{12}{0.577845}
\drawbar{13}{0.548213}
\drawbar{14}{0.519339}
\drawbar{15}{0.491270}
\drawbar{16}{0.464055}
\drawbar{17}{0.437743}
\drawbar{18}{0.412385}
\drawbar{19}{0.388031}
\drawbar{20}{0.364734}
\drawbar{21}{0.342547}
\drawbar{22}{0.321522}
\drawbar{23}{0.301714}
\drawbar{24}{0.283177}
\drawbar{25}{0.265967}
\drawbar{26}{0.250138}
\drawbar{27}{0.235747}
\drawbar{28}{0.222850}
\drawbar{29}{0.211504}
\drawbar{30}{0.201766}
\drawbar{31}{0.193694}
\drawbar{32}{0.187345}
\drawbar{33}{0.182777}
\drawbar{34}{0.180049}
\drawbar{35}{0.179217}
\drawbar{36}{0.180341}
\drawbar{37}{0.183478}
\drawbar{38}{0.188687}
\drawbar{39}{0.196026}
\drawbar{40}{0.205553}
\drawbar{41}{0.217325}
\drawbar{42}{0.231401}
\drawbar{43}{0.247838}
\drawbar{44}{0.266693}
\drawbar{45}{0.288022}
\drawbar{46}{0.311883}
\drawbar{47}{0.338332}
\drawbar{48}{0.367423}
\drawbar{49}{0.399213}
\drawbar{50}{0.433757}
\drawbar{51}{0.471107}
\drawbar{52}{0.511319}
\drawbar{53}{0.554444}
\drawbar{54}{0.600536}
\drawbar{55}{0.649645}
\drawbar{56}{0.701824}
\drawbar{57}{0.757121}
\drawbar{58}{0.815587}
\drawbar{59}{0.877270}
\drawbar{60}{0.942218}
\drawbar{61}{1.010478}
\drawbar{62}{1.082096}
\drawbar{63}{1.157116}
\drawbar{64}{1.235584}
\drawbar{65}{1.317542}
\drawbar{66}{1.403033}
\drawbar{67}{1.492097}
\fill[Gold] (35,0) rectangle ++(.95,.179217);
\draw[Navy] (0,0)--(68,0);
\foreach \k/\v in {0/1,10/1.5,20/2,30/2.5,40/3,50/3.5,60/4,68/4.4}{
 \draw[Navy] (\k,0)--(\k,-.045);
 \node[below,text=Navy] at (\k,-.045){$\v$};}
\node[below,text=Navy] at (34,-.235){Reciprocal inradius $z=1/q$};
\draw[Navy,->,>=stealth,line width=.65pt] (35.45,1.05)--(35.45,.24);
\node[Navy,above,fill=white,inner sep=2pt] at (35.45,1.08){Smallest margin on $[2.75,2.80]$};
\end{tikzpicture}
\CFfigureend
\captionof{figure}{\textbf{The local comparison at $\sigma=20$.} Each bar is a lower bound for the second margin on a closed interval of length $1/20$. The minimum exceeds $0.179$. The first margin, after subtracting $2/20$, exceeds $0.231$ everywhere. \CFprog{16}}\label{fig:scale}
\end{center}
\zwi{Reading the minimum.} The interval $[2.75,2.80]$ has the smallest second margin. The first margin is smallest on $[2.40,2.45]$. The two minima need not occur at the same inradius. Both are positive on every interval.
\flag{24.3}{From the diameter to a rolling ball}
\subhead{Finishing the diameter estimate}
We have $\ell\le q\sqrt{220D}$ and $N\le M(\sigma)$. Substitution gives $\ell\le q\,100\sigma(\sigma+1)/M(\sigma)$. As above $M(\sigma)\le M(20)<N_0$. Moreover $M(\sigma)(1-1/\sigma)\,1.1^{-1/(\sigma-1)}$ decreases since its logarithmic derivative multiplied by $(\sigma+1)^2$ is
\[
  \frac{\sigma+1}{\sigma}+2-\log(100\sigma(\sigma+1)^2)+\frac{(\sigma+1)^2}{\sigma(\sigma-1)}+\log(1.1)\frac{(\sigma+1)^2}{(\sigma-1)^2}<0 .
\]
The first term is at most $1.05$ and the last two are at most $441/380$ and $44.1/361$ respectively. The fractions decrease, $\log(1.1)<0.1$ and $\log(100\sigma(\sigma+1)^2)>5$. Thus \eqref{mw:curv} and $(2rN_0(1-1/20))^{19}<1.1$ give the radius bound. The logarithmic derivative of $100\sigma(\sigma+1)/M(\sigma)$ is at most
\[
 \frac1\sigma+\frac1{\sigma+1}+\frac{\log M(\sigma)}{\sigma+1}<0.14<\log1.4.
\]
Here $\log M(\sigma)<0.7$ and $\log1.4\ge 2/7$. To see the last step explicitly put $B_0(\sigma)=100\sigma(\sigma+1)/M(\sigma)$. Then
\[
 \log\frac{B_0(\sigma)}{B_0(20)}
 \le(\sigma-20)\log1.4,\qquad
 B_0(20)=\frac{M(20)^{20}}{21}<\frac{1.920^{20}}{21}.
\] This proves \eqref{mw:length}.
\hfill$\square$

\zwi{Two uses of the same bound.} Since $b$ is the larger principal curvature, $b<1/r$ puts a ball of radius $r$ against every supporting plane from inside. In support coordinates $\rr[s-r]=\rr[s]-r\,\mathrm{Id}$ is positive definite. The inner parallel body is therefore smooth and strictly convex. Separately, the bound for $\ell/q$ controls how far a point can be from the incenter in the widest bodies.
\scopebox{The role of twenty}{The estimate for $L$ starts at six. The local comparison uses twenty for both the margin and its derivative. Appendix~\ref{mw:scale} shows why changing the scale alone cannot justify the same step for all smaller powers.}
\trail{\go{bigdiam}{Lemma}\qquad\go{oneslice}{Inner bodies}\qquad\go{mw:phi}{Mean width correction}}

\flag{25}{Comparing a slice with a sphere}
\section{Rigidity from volume, area and mean width}\label{sec25}
\subsection{Inner parallel bodies and two deficits}\label{oneslice}
In §§25.1--25.4 take $\sigma\ge20$. We use both bounds of Lemma~\ref{lem:diam}. Appendices \ref{ext}, \ref{bridge} and \ref{nw} specify which arguments apply with different radii and powers. Write $V$ for volume, $\mathcal A$ for area and $\mathcal W=\int h\dd\mu$ for total mean curvature. For the support function $s$ and any integrable $g$ use
\[
 [g]=\frac1{4\pi}\int_{\Sph}g\dd\omega,\qquad
 \avg{g}=\frac1{\mathcal A}\int_{\partial K_\tau}g\dd\mu .
\]
The following variables do not depend on the origin.
\[
 R=[s]=\frac{{\mathcal W}}{4\pi},\quad x=\frac{{\mathcal W}}{{\mathcal A}},\quad y=\frac{3V}{{\mathcal A}},\quad
 k=1-xy,\quad \delta=Rx-1,\quad \theta=rx.
\]
Here $R$ is half the mean width. Write $f=s+\bar\Delta s/2$ for the arithmetic mean of the two principal radii. Then $h\dd\mu=f\dd\omega$, $[f]=R$ and $h\ge1/f$. Hence $R'=R-[F]\le R-R^{-\sigma}$ by Jensen. A value $R<1$ would force $R$ to vanish in finite forward time. Thus $R\ge1$. The mean support of a diameter segment gives $4R\ge\ell$.

\zwi{Why the deficits are nonnegative.}
The divergence theorem gives $3V=\int s\dd\mu$. The first variation of area under dilation gives $\mathcal A=\int hs\dd\mu=\int sf\dd\omega$. Thus $x=\avg{h}$ and $y=\avg{s}$. Integration by parts with $g=s-R$ gives
\begin{equation}\label{biggap}
 R^2-\frac{\mathcal A}{4\pi}=
 \big[\tfrac12|\bar\nabla g|^2-g^2\big]\ge0 .
\end{equation}
The first positive eigenvalue of $-\bar\Delta$ is two. After removal of the first harmonics the next eigenvalue is six, so the right side is at least $2[g^2]$ in Steiner coordinates. In particular $\delta=4\pi R^2/\mathcal A-1\ge0$. The parallel volume polynomial
\[
 V(K_\tau+v\mathbb B^3)=V+v\mathcal A+v^2\mathcal W+4\pi v^3/3
\]
has concave cube root for $v\ge0$ by Brunn--Minkowski~\cite[Sections 4.2 and 7.1]{Sch}. Its second derivative test at zero gives $\mathcal A^2\ge3V\mathcal W$, hence $k\ge0$.
\trail{\go{mw:phi}{Width correction}\qquad\go{variance}{Variance at small width}}
\flag{25.1}{The erosion bound}
\compacttext
The Minkowski identities $\avg{s}=y$ and $\avg{hs}=1$ hold for every origin. At an incenter $s\ge q$, giving $qx\le1$ and $y\ge\max(q,0.5208)$ since $h<N_0<1/0.5208$. Moreover, $0<x\le N_0$ and $0<\theta<1$. We need the stronger relation
\begin{equation}
          (\theta(1-\theta)-k)\delta\le (1-\theta)k. \label{mw:af}
\end{equation}
Write $K_{-v}$ for the centers of closed balls of radius $v$ contained in this slice. Use a subscript $-v$ on its volume, area and total mean curvature. For $K_{-r}$ the support is $s-r$ by the strict bound on principal radii. Substitute $-r$ in the parallel volume polynomial, valid down to this distance by the radius bound. Put
\[
 \begin{aligned}
 A_0&=\frac{\mathcal A_{-r}}{\mathcal A}=1-2rx+\frac{r^2x}{R},\qquad
 b_0=\frac{\mathcal W_{-r}}{\mathcal A}=x\left(1-\frac rR\right),\\
 d_0&=\frac{3(V-V_{-r})}{\mathcal A}=3r-3r^2x+\frac{r^3x}{R}.
 \end{aligned}
\]
In particular $q>r$ since the inner body has interior. Applying the volume inequality to the inner body gives $A_0^2\ge b_0(y-d_0)$. Multiplication of the difference by $1+\delta$ gives $(1-\theta+\delta)k-\theta(1-\theta)\delta$, proving \eqref{mw:af}.

\zwi{Extent of the inner parallel bodies.}
Let $H_0=q-r$. We claim
\begin{equation}
 b_0H_0\le A_0,\qquad
 y\le d_0+3A_0H_0-3b_0H_0^2+\frac{b_0^2}{A_0}H_0^3 . \label{mw:erosion}
\end{equation}
For $0\le v<H_0$ the support $w$ of the inner body at distance $r+v$ satisfies $w\le s-r-v$. Mixed area with $s-r$ is at most ${\mathcal A}(A_0-b_0v)$ by integrating against the positive density $f-r$. Its square is at least ${\mathcal A}_{-r-v}{\mathcal A}_{-r}$ by Alexandrov--Fenchel. In this dimension the latter follows directly from the mixed area form $\int u(w+\bar\Delta w/2)\dd\omega$. It has just one positive direction by the spherical spectrum, so the reverse Cauchy inequality holds on positive support functions of bodies with interior. Indeed, splitting $w$ into a multiple of $s-r$ and an orthogonal remainder for this form leaves a nonpositive square for the remainder. Take an incenter as origin for positivity. Approximation by smooth convex bodies and continuity of mixed areas give the general case.

Taking $v\uparrow H_0$ gives the first assertion. The distance to the boundary has gradient of length one almost everywhere in the interior. Coarea therefore gives
\[
 \frac{3V_{-r}}{\mathcal A}\le3\int_0^{H_0}\frac{(A_0-b_0v)^2}{A_0}\dd v,
\]
which proves the second assertion, including when later inner bodies cease to be smooth.

\flag{25.1}{Distances measured from an incenter}
\subhead{Bounding the farthest point}
At an incenter the slice contains the ball of radius $q$ and the origin lies in its inner parallel body at distance $r$.
Let $S=\max s$ at this origin. Then $s(n)\ge\max(q,S\,n\cdot e)$ for a farthest direction $e$. The spherical mean of a function of $t=n\cdot e$ is its uniform average on $[-1,1]$. Thus
\[
 R-q\ge \frac12\int_{q/S}^1(St-q)\dd t
       =\frac{(S-q)^2}{4S}.
\]
Solving the quadratic inequality gives
\begin{equation}
             S-q\le2\big(R-q+\sqrt{R(R-q)}\big).\label{mw:sup}
\end{equation}

There is a related comparison for the inner body. A farthest point of that body has distance $S-r$ from the origin. Its segment to zero gives
\begin{equation}\label{bigS}
 s(n)-r\ \ge\ (S-r)(n\cdot e)_+ .
\end{equation}
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{A ball of radius r rolls around an inner ellipsoid. The support of the inner body dominates the support of the segment to the farthest point.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\node[font=\sml\bfseries] at (0,2.34){The inner parallel body};\filldraw[fill=Result,draw=Navy,thick] plot coordinates {(2.83000,0.00000) (2.82639,0.09024) (2.81566,0.17967) (2.79805,0.26753) (2.77394,0.35318) (2.74380,0.43610) (2.70816,0.51592) (2.66753,0.59242) (2.62241,0.66548) (2.57326,0.73511) (2.52048,0.80136) (2.46439,0.86434) (2.40528,0.92420) (2.34338,0.98109) (2.27886,1.03516) (2.21189,1.08654) (2.14259,1.13538) (2.07106,1.18179) (1.99740,1.22587) (1.92168,1.26772) (1.84399,1.30741) (1.76439,1.34499) (1.68296,1.38053) (1.59977,1.41406) (1.51490,1.44561) (1.42842,1.47521) (1.34041,1.50288) (1.25096,1.52862) (1.16015,1.55246) (1.06807,1.57440) (0.97481,1.59443) (0.88048,1.61256) (0.78516,1.62879) (0.68897,1.64312) (0.59200,1.65555) (0.49436,1.66607) (0.39616,1.67468) (0.29752,1.68138) (0.19853,1.68617) (0.09932,1.68904) (0.00000,1.69000) (-0.09932,1.68904) (-0.19853,1.68617) (-0.29752,1.68138) (-0.39616,1.67468) (-0.49436,1.66607) (-0.59200,1.65555) (-0.68897,1.64312) (-0.78516,1.62879) (-0.88048,1.61256) (-0.97481,1.59443) (-1.06807,1.57440) (-1.16015,1.55246) (-1.25096,1.52862) (-1.34041,1.50288) (-1.42842,1.47521) (-1.51490,1.44561) (-1.59977,1.41406) (-1.68296,1.38053) (-1.76439,1.34499) (-1.84399,1.30741) (-1.92168,1.26772) (-1.99740,1.22587) (-2.07106,1.18179) (-2.14259,1.13538) (-2.21189,1.08654) (-2.27886,1.03516) (-2.34338,0.98109) (-2.40528,0.92420) (-2.46439,0.86434) (-2.52048,0.80136) (-2.57326,0.73511) (-2.62241,0.66548) (-2.66753,0.59242) (-2.70816,0.51592) (-2.74380,0.43610) (-2.77394,0.35318) (-2.79805,0.26753) (-2.81566,0.17967) (-2.82639,0.09024) (-2.83000,0.00000) (-2.82639,-0.09024) (-2.81566,-0.17967) (-2.79805,-0.26753) (-2.77394,-0.35318) (-2.74380,-0.43610) (-2.70816,-0.51592) (-2.66753,-0.59242) (-2.62241,-0.66548) (-2.57326,-0.73511) (-2.52048,-0.80136) (-2.46439,-0.86434) (-2.40528,-0.92420) (-2.34338,-0.98109) (-2.27886,-1.03516) (-2.21189,-1.08654) (-2.14259,-1.13538) (-2.07106,-1.18179) (-1.99740,-1.22587) (-1.92168,-1.26772) (-1.84399,-1.30741) (-1.76439,-1.34499) (-1.68296,-1.38053) (-1.59977,-1.41406) (-1.51490,-1.44561) (-1.42842,-1.47521) (-1.34041,-1.50288) (-1.25096,-1.52862) (-1.16015,-1.55246) (-1.06807,-1.57440) (-0.97481,-1.59443) (-0.88048,-1.61256) (-0.78516,-1.62879) (-0.68897,-1.64312) (-0.59200,-1.65555) (-0.49436,-1.66607) (-0.39616,-1.67468) (-0.29752,-1.68138) (-0.19853,-1.68617) (-0.09932,-1.68904) (-0.00000,-1.69000) (0.09932,-1.68904) (0.19853,-1.68617) (0.29752,-1.68138) (0.39616,-1.67468) (0.49436,-1.66607) (0.59200,-1.65555) (0.68897,-1.64312) (0.78516,-1.62879) (0.88048,-1.61256) (0.97481,-1.59443) (1.06807,-1.57440) (1.16015,-1.55246) (1.25096,-1.52862) (1.34041,-1.50288) (1.42842,-1.47521) (1.51490,-1.44561) (1.59977,-1.41406) (1.68296,-1.38053) (1.76439,-1.34499) (1.84399,-1.30741) (1.92168,-1.26772) (1.99740,-1.22587) (2.07106,-1.18179) (2.14259,-1.13538) (2.21189,-1.08654) (2.27886,-1.03516) (2.34338,-0.98109) (2.40528,-0.92420) (2.46439,-0.86434) (2.52048,-0.80136) (2.57326,-0.73511) (2.62241,-0.66548) (2.66753,-0.59242) (2.70816,-0.51592) (2.74380,-0.43610) (2.77394,-0.35318) (2.79805,-0.26753) (2.81566,-0.17967) (2.82639,-0.09024) (2.83000,-0.00000)}--cycle;
\filldraw[fill=white,draw=Blue] (0,0) ellipse(2.24 and 1.1);
\filldraw[fill=Note,draw=Navy] (2.24,0) circle(.59);
\node at (0,1.38){\(K\)};\node at (-1.14,0){\(K_{-r}\)};
\draw[axis,-Stealth] (0,0)node[below]{\(O\)}--(2.24,0)node[midway,above]{\(S-r\)};
\draw[axis,-Stealth] (2.24,0)--(2.83,0)node[midway,above]{\(r\)};
\draw[axis,-Stealth] (0,-.65)--(.7,-.65) node[right]{\(e\)};
\draw[axis,Stealth-Stealth] (0,-1.95)--(2.83,-1.95)node[midway,fill=white]{\(S\)};
\draw[guide](2.83,0)--(2.83,-1.95);
\filldraw[goldpoint] (2.24,0) circle(2pt);\begin{scope}[shift={(5.3,-1.4)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.75){A lower support bound};
\draw[axis,-Stealth] (0,3.35)--(0,0)--(5.53,0) node[right]{\(n\cdot e\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(-1\)};
\draw[axis] (2.675,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (5.35,0)--++(0,-.045) node[below]{\(1\)};
\draw[draw=Navy!22] (0,3.2)--(5.35,3.2);\node[left] at (0,3.2){\(1\)};
\draw[curve] plot coordinates {(0.00000,3.20000) (0.07643,3.13086) (0.15286,3.06224) (0.22929,2.99416) (0.30571,2.92666) (0.38214,2.85979) (0.45857,2.79359) (0.53500,2.72811) (0.61143,2.66340) (0.68786,2.59952) (0.76429,2.53653) (0.84071,2.47450) (0.91714,2.41351) (0.99357,2.35363) (1.07000,2.29495) (1.14643,2.23757) (1.22286,2.18159) (1.29929,2.12712) (1.37571,2.07428) (1.45214,2.02319) (1.52857,1.97399) (1.60500,1.92683) (1.68143,1.88186) (1.75786,1.83925) (1.83429,1.79915) (1.91071,1.76174) (1.98714,1.72719) (2.06357,1.69569) (2.14000,1.66740) (2.21643,1.64248) (2.29286,1.62110) (2.36929,1.60340) (2.44571,1.58949) (2.52214,1.57948) (2.59857,1.57345) (2.67500,1.57143) (2.75143,1.57345) (2.82786,1.57948) (2.90429,1.58949) (2.98071,1.60340) (3.05714,1.62110) (3.13357,1.64248) (3.21000,1.66740) (3.28643,1.69569) (3.36286,1.72719) (3.43929,1.76174) (3.51571,1.79915) (3.59214,1.83925) (3.66857,1.88186) (3.74500,1.92683) (3.82143,1.97399) (3.89786,2.02319) (3.97429,2.07428) (4.05071,2.12712) (4.12714,2.18159) (4.20357,2.23757) (4.28000,2.29495) (4.35643,2.35363) (4.43286,2.41351) (4.50929,2.47450) (4.58571,2.53653) (4.66214,2.59952) (4.73857,2.66340) (4.81500,2.72811) (4.89143,2.79359) (4.96786,2.85979) (5.04429,2.92666) (5.12071,2.99416) (5.19714,3.06224) (5.27357,3.13086) (5.35000,3.20000)};\draw[axis,dashed] (0,0)--(2.675,0)--(5.35,3.2);
\node at (2.45,2.45){\(\dfrac{s-r}{S-r}\)};
\node at (4.47,.73){\((n\cdot e)_+\)};\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{A support comparison.} The left meridian is that of an ellipsoid with the outer parallel body \(K_{-r}+r\mathbb B^3\). On the right the dashed segment support is bounded above by \((s-r)/(S-r)\). Here \(S>r\). Equation~\eqref{bigS} uses the undivided inequality.}\label{fig:body}
\end{center}
\endgroup
The first comparison is useful when $R$ is close to $q$. The second will bound a normalized support by four in §\ref{variance}, with the origin moved to the Steiner point.
\flag{25.2}{A correction for wide bodies}
\subsection{The mean width correction}\label{mw:phi}
The first variations along normalized flow, with $K$ the Gauss curvature, are
\[
 V'=3V-{\mathcal A}\avg{F},\qquad {\mathcal A}'=2{\mathcal A}(1-\avg{hF}),\qquad
 {\mathcal W}'={\mathcal W}-{\mathcal A}\avg{KF}.
\]
The third identity follows from ${\mathcal W}=4\pi[s]$ and $K\dd\mu=\dd\omega$.
\begin{CFdefinition}{The corrected volume and area functional}\label{mw:def}
\CFdata{Fix the flow exponent $\sigma\ge20$. On a smooth strictly convex normalized slice in $\R^3$ let $V$ be volume, $\mathcal A$ area, $\dd\mu$ area measure and $h$ half the curvature sum. Put $\mathcal W=\int h\dd\mu$. Write $R=\mathcal W/(4\pi)$ for half the mean width.}
Set $R_i=C_i a_i^\sigma$ and $\lambda_i=(a_i-1)/a_i^2$ for the positive pairs $(a_i,C_i)$ in rows $i=1,\ldots,5$ below. Set $R_0=\infty$ and let $w\ge0$ denote a possible total mean curvature. With $t_+=\max(t,0)$ define
\[
 \Phi_\sigma(w)=\sum_{i=1}^{3}(\lambda_i-\lambda_{i+1})(w-4\pi R_i)_+,
 \qquad
 \mathcal J=V-\tfrac12\mathcal A+\Phi_\sigma(\mathcal W).
\]
Thus $\Phi_\sigma$ vanishes for $R\le R_3$ and has slope $\lambda_i$ in $\mathcal W$ when $R_i<R<R_{i-1}$. At a corner test either adjacent slope.
\end{CFdefinition}
In the table $q$ is the inradius, $S$ the maximum support at an incenter and $N_0=1.920$. The last column lists the tangent points $T$ in hundredths. Rows 4 and 5 have slope zero and use different estimates.
\begin{center}
\begin{tabular}{@{}crrll@{}}
\toprule
$i$ & $a_i$ & $C_i$ & upper bound on $S-q$ & trial values $100T$\\
\midrule
1&1.24&25&$q\,N_0^{20}1.4^{\sigma-20}/21$ &147, 148, \ldots, 160\\
2&1.20&15&$4R_1$ &147, 148, \ldots, 160\\
3&1.11&10&$4R_2$ &139, 140, \ldots, 150\\
4&1&4&$4R_3$ &127, 128, \ldots, 136\\
5&1&1&$\min(4R-q,\,4(R-q)+R/2)$ &105, 106, \ldots, 120\\
\bottomrule
\end{tabular}
\end{center}
The bounds follow from $S\le\ell$, \eqref{mw:length}, $\ell\le4R$ and \eqref{mw:sup} with $2\sqrt{R(R-q)}\le2(R-q)+R/2$. In this calculation only, the letter $a$ stands for a table entry. Abbreviate $a=a_i$, $C=C_i$, $\lambda=\lambda_i$.

\zwi{The one-slice test.} Suppose that for one applicable slope
\begin{equation}
 0\ge \frac{V'-{\mathcal A}'/2+\lambda{\mathcal W}'}{{\mathcal A}}
     = y-1+\lambda x+\avg{(h-1-\lambda K)F}. \label{mw:bad}
\end{equation}
We will prove that the slice must be a sphere of radius one.

\flag{25.2}{Gain in the speed term}
\subhead{How mean width helps control high curvature}
Put $Y=1.0185$ and $G(z)=z^\sigma(z-1-\lambda z^2)_+$. The quadratic inside the positive part is increasing on $[0,N_0]$ since $2\lambda N_0<2/3$, and vanishes at $a$. When $h\ge a$ use $K\le h^2$. When $h<a$ use $F\le a^\sigma$ in the Gaussian term. This gives
\[
     (h-1-\lambda K)F\ge G(h)-(1-h)_+ F-\lambda K a^\sigma .
\]
Since $t^\sigma\le\exp(-\sigma(1-t))$ for $0<t<1$, we have $(1-h)_+F\le1/(\mathrm e\sigma)<Y-1$. Using $\avg{K}=x/R$ and $R\ge C a^\sigma$, we get
\begin{equation}
       0\le\avg{G(h)}\le Z-y,\qquad
       Z=Y-\lambda(1-1/C)x. \label{mw:Z}
\end{equation}
The derivative bound for the quadratic gives $G(z)\ge(z-1.24)_+z^\sigma/3$ on $[0,N_0]$. Jensen applied to the latter convex function gives $x<1.5$ since $0.26\cdot1.5^{20}/3>Y$. Thus $\theta<1/2$ on all candidate slices.

In row 5 one also has $1/4\le x<1.10$. Indeed $Rx\ge1$ and $R\le4$ give the lower bound. Now $G(z)=(z-1)_+ z^\sigma$ is convex. If $x\ge1.10$, Jensen would give $Y-0.5208\ge G(x)\ge0.10\cdot1.10^{20}$, contrary to direct comparison.

\zwi{The five ranges of widths.} If $R$ is large, the term $\lambda x$ on the right of \eqref{mw:bad} is helpful. The possible cost $\lambda a^\sigma\avg{K}$ in the lower bound is at most $\lambda x/C$. A larger slope improves the saving but raises the point $a$ at which $G$ starts growing. The first three rows balance the two effects. With slope zero the same argument works down to $R=4$. Near the sphere the variance supplies an additional constraint.
\begin{center}
\CFfigurealt{Moving to the right as R increases, rows five and four have slope zero. The slope jumps at R three, R two and R one. Each corner allows the values on both sides.}%
\begin{tikzpicture}[x=2.46cm,y=1cm,font=\sml,text=Navy]
\fill[Result] (0,-.17) rectangle (2,2.4);
\fill[Note] (2,-.17) rectangle (5,2.4);
\foreach \x/\lab in {0/1,1/4,2/R_3,3/R_2,4/R_1}{
 \draw[Navy!50,densely dashed] (\x,0)--(\x,2.37);
 \node[below] at (\x,-.19){$\lab$};}
\foreach \x/\i/\y in {0/5/0,1/4/0,2/3/.893,3/2/1.389,4/1/1.561}{
 \node at (\x+.5,2.12){Row \i};
 \draw[Blue,line width=1.5pt] (\x,\y)--(\x+1,\y);
 \fill[Navy] (\x,\y) circle(1.7pt);
 \ifnum\x<4 \fill[Navy] (\x+1,\y) circle(1.7pt);\fi}
\draw[Navy,->] (0,-.17)--(5.15,-.17) node[right]{$R$};
\node[fill=Result,inner sep=2pt] at (1,.74){$\Phi_\sigma=0$};
\node at (2.5,.5){$\lambda_3$};
\node at (3.5,1.0){$\lambda_2$};
\node at (4.5,1.17){$\lambda_1$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The slope of the correction.} The horizontal spacing is schematic. The two dots at each jump indicate the admissible one-sided slopes. At $R=4$ the estimate changes while the slope stays zero.}\label{fig:slopes}
\end{center}
\trail{\go{mw:phi}{Table of slopes}\qquad\go{mw:boxes}{Exact comparisons}}
\flag{25.2}{Tangent lines for the speed test}
\subhead{From a power to a linear bound}
For a tabulated $T$, put $g_0(z)=z-1-\lambda z^2$, $A_*(z)=z^{20}g_0(z)$, $d_*=A_*'(T)$ and $\alpha=T-A_*(T)/d_*$. On $[a,N_0]$ the function $A_*$ is strictly convex, since
\[
 A_*''(z)=z^{18}\big(380g_0(z)+40zg_0'(z)-2\lambda z^2\big)>0 .
\]
Thus $a<\alpha<T$, $d_*>0$ and $G(h)\ge\alpha^{\sigma-20}d_*(h-\alpha)$ for $h>\alpha$ by the tangent at $T$. Let $U_\sigma$ denote the tabulated bound on $S-q$. In the first four rows the respective growth bases $1.4,a_1,a_2,a_3$ are smaller than each corresponding $\alpha$ by rational comparison. In row 5 keep $q,R$ fixed. Hence $U_\sigma\le U_{20}\alpha^{\sigma-20}$. Indeed, for $h>\alpha$,
\[
 G(h)=h^{\sigma-20}A_*(h)\ge \alpha^{\sigma-20}d_*(h-\alpha).
\]
Multiply by $s-q\ge0$ at the incenter to get $(h-\alpha)(s-q)\le U_{20}G(h)/d_*$, also true for $h\le\alpha$. Use the Minkowski identities at the incenter to compute
\[
 \avg{(h-\alpha)(s-q)}
 =\avg{hs}-q\avg h-\alpha\avg s+\alpha q
 =1-\alpha y+(\alpha-x)q .
\]
Averaging and using \eqref{mw:Z} gives
\begin{equation}
 1-\alpha y+(\alpha-x)q\le c_\alpha(Z-y),\qquad
 c_\alpha=U_{20}/d_* .\label{mw:test}
\end{equation}
As $Z-y\ge0$ we may increase $c_\alpha$ in this test.

\zwi{Using all the trial values.}
When $c_\alpha<\alpha$, the inequality can be read as a lower bound,
\[
 y\ge\frac{1-c_\alpha Z+(\alpha-x)q}{\alpha-c_\alpha}.
\]
The direction of the inequality depends on $\alpha-c_\alpha>0$. If only an upper bound $c_+$ is available, first replace $c_\alpha$ by $c_+$ in \eqref{mw:test} and then check this sign. Each retained tangent gives a valid lower bound. Compare the largest of these bounds with \eqref{mw:erosion}. A contradiction excludes a whole set of geometries at once. Appendix~\ref{mw:boxes} carries this out with rational endpoints, including values at the corners of $\Phi_\sigma$.
 
\scopebox{Why one power suffices for the tangents}{In row 1 the geometric bound can grow like $1.4^{\sigma-20}$. For each of its trial points we have $\alpha>1.4$, so $\alpha^{\sigma-20}$ absorbs that growth. Rows 2--4 use the preceding value $a_{i-1}$ instead of $1.4$. Row 5 needs only $\alpha>1$.}
\flag{25.3}{The remaining range of widths}
\subsection{Curvature-weighted variance near the sphere}\label{variance}
In row 5 the slope is zero. We derive a second necessary condition on a nonspherical slice satisfying \eqref{mw:bad}. In this subsection, center the support at the Steiner point. The body with support $s-r$ has the same Steiner point, since a constant is orthogonal to the first harmonics. Indeed, $[sn]=0$ here. The inverse Gauss map has average $[(s-r)n+\bar\nabla s]=3[sn]=0$ by integration by parts. This puts zero in the inner body, so $s\ge r$.

\zwi{A lower bound for the variance.}
By \eqref{mw:bad} and $x+y\ge2\sqrt{xy}$,
\begin{equation}
 {\mathcal D}:=\avg{(h-1)(F-1)}\le2-x-y\le \frac{k}{\gamma},
 \qquad \gamma=\frac{1+\sqrt{xy}}2 .\label{mw:diss}
\end{equation}
If $k=0$ then \eqref{mw:af} gives $\delta=0$, and ${\mathcal D}=0$ forces $h=1$. Equation~\eqref{biggap} and the spectral gap after removing first harmonics give $s=R$. Thus the slice is a unit sphere. Assume henceforth that $k>0$.

Put $v=s-y$ and $b_*=y-\min s$. For $h\ne1$,
\begin{equation}
 \frac{h-1}{h^\sigma-1}\le\frac{h}{\sigma}+(1-h)_+. \label{mw:young}
\end{equation}
Above one this follows by convexity. At one the quotient has limiting value $1/\sigma$. Below one it is equivalent to $h^{1-\sigma}\ge1+(\sigma-1)(1-h)$. The factor $h$ on the right permits an upper bound using the linear density $h\dd\mu=f\dd\omega$.

Let $I=\{(h-1)v>0\}$ and $j=\avg{\mathbf1_I(h-1)v}$. Then $j\ge\avg{(h-1)v}=k$. On $I$ where $h<1$ we have $-b_*\le v<0$. Cauchy--Schwarz, \eqref{mw:diss} and \eqref{mw:young} imply
\[
 j^2\le{\mathcal D}\avg{\mathbf1_I v^2\frac{h-1}{h^\sigma-1}}
 \le\frac{k}{\gamma}\left(\frac1\sigma\avg{hv^2}+b_* j\right).
\]
Here $\avg{(h-1)(s-y)}=\avg{hs}-xy=1-xy$. On $I\cap\{h<1\}$ the term $(1-h)v^2$ is at most $b_*(h-1)v$. This explains the two terms in the last parenthesis.

If $\gamma>b_*$, division by $k$ gives $\avg{hv^2}/\sigma\ge j(\gamma j/k-b_*)\ge k(\gamma-b_*)$. Since $b_*\le y-m_*$ for any lower bound $m_*\le\min s$ and $\gamma\ge1-k/2$, we have in all cases, including a nonpositive right side,
\begin{equation}
        \avg{hv^2}\ge 20 k(1-k/2-y+m_*). \label{mw:lower}
\end{equation}

\flag{25.3}{Spectral control of the variance}
\subhead{An upper bound in Steiner coordinates}
Write $m=R-r$ and $u=(s-r)/m$. Since the inner body contains the origin, $u\ge0$, $[u]=1$ and the first harmonic projection $P_1u$ vanishes. We have $u\le4$ by averaging \eqref{bigS} in this frame, since $[(n\cdot e)_+]=1/4$. Put
\[
 V_2=[(u-1)^2],\qquad V_3=[u(u-1)^2],\qquad z=u^{3/2}.
\]
Thus $[z^2]=1+2V_2+V_3$ and $[z]^2\le[u][u^2]=1+V_2$. Also
\[
 [|P_1 z|^2]\le[(z-u)^2]
   =\left[\frac{u}{(\sqrt u+1)^2}u(u-1)^2\right]\le\tfrac49 V_3 .
\]
The two lowest nonzero eigenvalues of $-\bar\Delta$ are 2 and 6. Consequently
\[
 [u|\bar\nabla u|^2]=\tfrac49[|\bar\nabla z|^2]
 \ge \tfrac83(V_2+V_3)-\tfrac{16}9[|P_1z|^2]\ge \tfrac83 V_2+V_3 .
\]
Now $[u^3]=1+2V_2+V_3$. Using $f=r+m(u+\bar\Delta u/2)$ and integrating by parts now yields
\[
 [fu^2]=r(1+V_2)+m\big([u^3]-[u|\bar\nabla u|^2]\big)
 \le R+(r-2m/3)V_2\le R ,
\]
since $R\ge1$ and $2(1-r)>3r$. With $\avg{h}=x$ and $\avg{hs}=1$ we obtain
\[
 \avg{h(s-r)^2}\le x(R-r)^2,\qquad
 x\avg{h(s-y)^2}\le (1+\delta-\theta)^2-(1-\theta)^2+k^2 .
\]
To verify the second step, write $s-y=(s-1/x)+(1/x-y)$. The cross term vanishes because $\avg{h(s-1/x)}=0$. Do the same for $s-r$ to obtain
\[
\begin{aligned}
 x\avg{h(s-y)^2}
 &=x\avg{h(s-r)^2}-(1-rx)^2+(1-xy)^2\\
 &\le x^2(R-r)^2-(1-\theta)^2+k^2\\
 &=\big(2(1-\theta)+\delta\big)\delta+k^2 .
\end{aligned}
\]
 Combining with \eqref{mw:lower} yields the necessary inequality
\begin{equation}
       (2(1-\theta)+\delta)\,\frac{\delta}{k}+k
          \ \ge\ 20x(1-k/2-y+m_*).\label{mw:terminal}
\end{equation}

\flag{25.3}{From the incenter to the Steiner point}
\subhead{A stronger lower bound on the support}
Let $c$ be an incenter in Steiner coordinates, $e=c/|c|$ if $c\ne0$ and any unit vector otherwise. We can improve the simple bound $\min s\ge r$ near a sphere. We assert
\begin{equation}
    \min s\ge m_*:=\max\{r,\,3q-2R-R(0.035+0.75\delta)\} .\label{mw:minimum}
\end{equation}
Indeed, use the test function $\psi=(1+n\cdot e)^2$ of the normal $n$. With $t=n\cdot e$, the spherical mean of a function of $t$ is the uniform average over $[-1,1]$. Thus $[\psi]=4/3$, $[t\psi]=2/3$, and $\psi$ has degree-two component $t^2-1/3$ with squared norm $4/45$. Since $s\ge q+|c|t$ and $s-R$ is orthogonal to constants and first harmonics,
\[
 \tfrac43(q-R)+\tfrac23|c|\le[(s-R)\psi]\le 2\sqrt{[(s-R)^2]/45}.
\]
The same spectral gap used above gives $2[(s-R)^2]\le R^2-{\mathcal A}/(4\pi)=R^2\delta/(1+\delta)$. Hence
\[
 \min s\ge q-|c|\ge 3q-2R-R\sqrt{\delta/10}.
\]
The arithmetic--geometric mean inequality gives $\sqrt{\delta/10}\le0.035+0.75\delta$, proving \eqref{mw:minimum}.

\zwi{Why the choice of origin matters.}
The incenter makes $s-q$ nonnegative in the speed test, whereas the Steiner point removes the first harmonics in the spectral estimate. The quantities $x,y,q,R$ are translation invariant. Only $\min s$ in the weighted lower bound needs to be estimated in the new frame. Inequality~\eqref{mw:minimum} makes this dependence explicit.
\zwi{Checking the constants.}
The bounds on the degree-two component imply $|c|\le 2(R-q)+R\sqrt{\delta/(10(1+\delta))}$. Dropping $1+\delta$ weakens the estimate. The affine majorant then follows from
\[
 (0.035+0.75\delta)^2-\delta/10
 =(0.035-0.75\delta)^2+0.005\delta\ge0 .
\]
\scopebox{What remains on one slice}{For $1\le R\le4$ a nonspherical candidate must satisfy the speed test \eqref{mw:test} and the variance test \eqref{mw:terminal} at once. Both now involve only scalar geometric data.}
\trail{\go{mw:phi}{Five rows}\qquad\go{mw:boxes}{Closed rectangles}}
\flag{25.4}{The two extrema}
\subsection{From one slice to the whole orbit}\label{finish:I}
\begin{CFlemma}{\hyperref[mw:boxes]{A nonpositive variation forces a sphere}}\label{mw:lemma}
\CFhyp{Let a smooth strictly convex eternal flow in $\R^3$ have bounded diameter and support $s$ centered at extinction with $s_\tau=s-h^\sigma$, $h$ half the curvature sum and $\sigma\ge20$. Write $V,\mathcal A,\mathcal W$ for volume, area and the integral of $h$. Put $R=\mathcal W/(4\pi)$, $R_0=\infty$ and $R_i=C_i a_i^\sigma$ with}
\[
 (a_i)_{i=1}^5=(1.24,1.20,1.11,1,1),\qquad (C_i)_{i=1}^5=(25,15,10,4,1).
\]
Take any $i$ with $R_i\le R\le R_{i-1}$ and set $\lambda_i=(a_i-1)/a_i^2$. Primes denote derivatives with respect to normalized time $\tau$.\par
\CFcon If $V'-\mathcal A'/2+\lambda_i\mathcal W'\le0$, the slice is a unit sphere. Only row 5 can occur.
\end{CFlemma}
\CFproofhead{mw:lemma}{Lemma~\ref*{mw:lemma}}
The same sign test must work on both sides of each corner of the correction.

By \eqref{mw:bad}--\eqref{mw:Z}, $x<1.5$ in every row. The bounds on $y$ in \eqref{mw:erosion} and \eqref{mw:test} exclude rows 1--4. For row 5 with $k>0$, add \eqref{mw:terminal}. Appendix~\ref{mw:boxes} proves these exclusions on closed rectangles using \CFprog{9}. The case $k=0$ was proved directly in §\ref{variance} before dividing by $k$. \hfill$\square$

\zwi{Conclusion of Theorem~\ref{th:I}.}
The diameter, curvature and support bounds pass to translated limits by smooth convergence on compact time intervals. In particular these limits meet the hypotheses of Lemma~\ref{mw:lemma}. On the compact closure of all time translates, ${\mathcal J}$ attains a maximum and a minimum at time zero on possibly different orbits. At the maximum the forward derivative is nonpositive. At the minimum the left derivative is nonpositive. The closure is invariant under every fixed time shift. Thus each one-sided comparison at time zero is a comparison along an orbit. Each derivative is given by an adjacent slope in \eqref{mw:bad}, even if ${\mathcal W}'=0$. Both slices must therefore be unit spheres, with $R=1$, $\Phi_\sigma=0$ and the same value $-2\pi/3$ of ${\mathcal J}$. The functional is constant on the closure. By time translation the derivative test now applies to every slice. Each slice is therefore a unit sphere. Its center satisfies $c'=c$ in extinction coordinates. Boundedness gives $c=0$.

Theorem~\ref{th:E} gives $[20,\infty)\subset\good$. \hfill$\square$
\trail{\go{th:I}{Theorem I}\qquad\go{mw:boxes}{Verification}\qquad\go{proof:A}{Theorem A}}
\flag{25.4}{The one-slice test at any power}
\subhead{A necessary condition on one slice}\phantomsection\label{sec:test}
The following consequence of the variance argument holds for every $\sigma>1$. Use the uncorrected quantity $\mathcal J_0=V-\mathcal A/2$. Suppose $\sigma\notin\good$. Proposition~\ref{p:recurrence} gives a centered eternal solution with compact time-translation closure and pinching ratio bounded away from one. Maximize $\mathcal J_0$ on this closure at time zero. By time-translation invariance $\mathcal J_0'=0$ there. Thus
\[
 1-y=\avg{(h-1)h^\sigma}\ge-1/(\mathrm e\sigma).
\]
On that slice $k>0$. Indeed $k=0$ would imply $\mathcal D=0$ by \eqref{mw:diss}, which requires only the uncorrected sign. Applying \eqref{mw:af} with any sufficiently small rolling radius would force $\delta=0$, hence a sphere by \eqref{biggap}.

\zwi{Removing the curvature weight.} For $h\ne1$,
\[
 \frac{h-1}{h^\sigma-1}\le\frac1\sigma+(1-h)_+ .
\]
For $h>1$ use convexity at one. For $h<1$ the right side is larger than in \eqref{mw:young}. For any interior origin put $v=s-y$, $b_0=y-\min s$ and take $I,j,\gamma$ as in §\ref{variance}. Restricted Cauchy--Schwarz gives
\[
 j^2\le\frac{k}{\gamma}\big(\sigma^{-1}\avg{v^2}+b_0j\big),
 \qquad j\ge k .
\]
If $\gamma>b_0$, rearrange and use $j\ge k$. Otherwise use nonnegativity. We have found a nonspherical slice with $y\le1+1/(\mathrm e\sigma)$ and
\[
 \boxed{\quad\frac{\langle(s-y)^2\rangle}{1-xy}
 \ge \sigma\left(\frac{1+\sqrt{xy}}2-y+\min s\right)_+ .\quad}
\]
Here $u_+=\max(u,0)$ denotes the positive part. The condition $y\le1+1/(\mathrm e\sigma)$ comes from the same slice that satisfies the variance inequality. This simultaneity is needed when combining the tests.

\zwi{Scope of the test.} This test involves only one slice. For $\theta(1-\theta)\le k$, inequality~\eqref{mw:af} by itself gives no upper bound for $\delta$.
\flag{25.5}{All powers above one}
\subsection{Proof of Theorem A and the integrated bound}\label{proof:A}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:1}
\CFproofhead{th:A}{Theorem~\ref*{th:A}}
We cover the entire half-line of exponents using three arguments. Each applies to every initial surface in the standing class.

\subhead{Entropy up to \(63/10\)}
Theorem~\ref{th:H} combines Schulze and Schnürer~\cite[Theorem~A.1]{Sz2} up to five with weighted entropy on $[5,301/50]$. The sign tests in \CFprog{8} cover both endpoints of the latter interval. Proposition~\ref{en:prop} covers $[109/20,63/10]$ with the profiles checked by \CFprog{23}. The two intervals overlap.

\subhead{Mean width from \(35/4\) onwards}
For $\sigma\ge20$ apply Theorem~\ref{th:I} with Appendix~\ref{mw:boxes}. Appendix~\ref{ext} covers $[15,20]$ by \CFprog{18}. Appendix~\ref{bridge} uses two weights on the same slice and \CFprog{21} to cover $[12,15]$. Appendix~\ref{nw} covers $[35/4,12]$ by \CFprog{24}. These results use the estimates on a single limiting flow or its translates.

\subhead{The closed interval between the two bounds}
Proposition~\ref{inter:prop} uses the compactness of Theorem~\ref{th:D}. On the compact family of limit flows, a corrected volume attains its extrema. Sections~\ref{ki:reduction}--\ref{ki:small} derive necessary inequalities for an extremal slice. The finite tests in \CFprog{29} and \CFprog{30} exclude every case except the unit sphere. A second implementation, \CFprog{32} with \CFprog{33}, uses rational bounds. Thus \([63/10,35/4]\subset\good\). In total
\[
  (1,63/10]\ \cup\ [63/10,35/4]\ \cup\ [35/4,\infty)=(1,\infty).
\]
Since \(\good\) is defined only for \(\sigma>1\), this proves Theorem~\ref{th:A}.\hfill\(\square\)

\scopebox{Dependence of the conclusion}{The middle interval uses no prior roundness conclusion for these powers. The estimates for the endpoints are closed on each side. Openness alone would give no quantitative overlap.}
\trail{\go{th:A}{Theorem A}\qquad\go{inter}{Intermediate powers}\qquad\go{ki:cert}{Certificate}}

\clearpage\CFwhere{25.5\enspace / \enspace Uniformity in the exponent}
\subhead{The order of the suprema}
Now fix the initial surface and the sequence of Theorem~\ref{th:G}. By Theorem~\ref{th:A} that surface becomes round at every \(\sigma_*>1\). Thus, by Theorem~\ref{th:G} and monotone convergence for each \(j\),
\[
\begin{aligned}
 C&=\sup_j\int_0^\infty\|\partial_\eta s_j\|_2^2\dd\eta\\
  &=\sup_j\sup_{L>0}\int_0^L\|\partial_\eta s_j\|_2^2\dd\eta
   =\sup_{L>0}B(L)<\infty .
\end{aligned}
\]
The indices need only satisfy $\sigma_j\in\good$. For instance, if $\sigma_*=35/4$, the sequence may approach $35/4$ from below. The constant $C$ may depend on the initial surface and the sequence. The two suprema commute because each expression takes the supremum over all pairs \((j,L)\). Consequently \(0\le B(L)/L\le C/L\), and the limit in \eqref{avgcriterion} is zero.

\subhead{The sixth power in the two arguments}
Theorem~\ref{th:C} gives roundness at six, and Theorem~\ref{th:H} places six in an interval reaching from the classical result to \(301/50\). To see the distinction between convergence and the test, compare the bounds
\[
  \underbrace{s_+(1)}_{\text{Paper 2}}<5.4956157
  <\underbrace{11/2}_{\text{Theorem J}}
  <6<\underbrace{301/50}_{\text{Theorem H}} .
\]
Here \(s_+(1)\) is the largest exponent for which \(H^\sigma\) admits a global MPF in the surface atlas~\cite[Table~1]{CF2}. Section~\ref{mpf:class} gives a separate proof of exclusion from \(11/2\) onwards. Its argument needs neither the sharp threshold nor the interval certificates of Paper~2. At six it is the integral estimate on a limiting flow that forces the two curvatures to agree.
\vfill\trail{\go{th:G}{Uniformity in the exponent}\qquad\go{th:J}{The MPF obstruction}}
\startsection{26}{The MPF test}{The limit of the MPF method for powers of H}\label{teil19}

In this section we consider the unnormalized flow with speed $F=H^\sigma$, $H=a+b$. The conditions are imposed on the entire positive quadrant. At a spatial maximum of $w(a,b)$ there are two independent derivative directions to control. Their interplay gives the obstruction.

\subsection{The class of curvature tests}\label{mpf:class}

\begin{CFdefinition}{A maximum-principle function for \(H^\sigma\)}\label{def:mpf}\label{cf:item:28}
\CFdata{Here $a,b>0$ are the principal curvatures, $H=a+b$, and $F=H^\sigma$ is the inward speed of degree $\sigma>1$, so $F(ta,tb)=t^\sigma F(a,b)$ for $t>0$. Subscripts are partial derivatives. The positive scale $t$ also acts on the test by $w(ta,tb)=t^\chi w(a,b)$, with degree $\chi>0$. For any twice differentiable function $f$ of the two curvatures, $D_\alpha^2 f$ uses the slope $\alpha$ of a level line of $w$ and $B_\times$ is the mixed coefficient.}
An MPF for $F$ here is a symmetric function $w\in C^2((0,\infty)^2)$, homogeneous of degree $\chi>0$, with $w(a,a)=0$, $w(a,b)>0$ for $a\ne b$, and
\[
  w_a<0\quad(a<b),\qquad w_a>0\quad(a>b).
\]
We also require $C_w,E_w,G_w\le0$ for all $a\ne b$. \phantomsection\label{def:hessian}To define the coefficients, evaluate the Hessian on the fixed vector \((1,\alpha)\). Put
\[
 \alpha=-w_a/w_b,\quad
 D_\alpha^2 f=f_{aa}+2\alpha f_{ab}+\alpha^2 f_{bb},\quad
 B_\times=\frac{w_b F_a-w_a F_b}{a-b}.
\]
The three coefficients are
\[
\begin{aligned}
 C_w&=(aw_a+bw_b)(a^2F_a+b^2F_b)+(1-\sigma)F(a^2w_a+b^2w_b),\\
 E_w&=w_aD_\alpha^2 F-F_aD_\alpha^2 w+2\alpha^2B_\times,\\
 \alpha^2G_w&=w_bD_\alpha^2 F-F_bD_\alpha^2 w+2B_\times .
\end{aligned}\tag{26.1}\label{eq:35}
\]
\end{CFdefinition}
For contracting speeds we use conditions~{(1)}--{(4)} of \cite[Definition~4.2]{Fr}, evaluating the coefficients off the diagonal. The identity $aF_a+bF_b=\sigma F$ puts the expression for $C_w$ there in the form \eqref{eq:35}. Condition~{(5)} of that definition prescribes the behavior of $\alpha$ and $\partial_a\alpha$ at $(a,b)=(\rho,1)$ as $\rho\downarrow0$. We omit it. Thus every MPF in the earlier sense belongs to the class considered here. We do not need the converse.

\begin{CFmain}{\hyperref[proof:J]{An obstruction without boundary data}}\label{noMPF}\label{th:J}\label{cf:item:29}
\CFhyp{For positive principal curvatures $a,b$, put $H=a+b$. Test the whole quadrant using symmetric $C^2$ functions $w$ of positive homogeneity degree, zero exactly on the diagonal, positive elsewhere, with $w_a<0$ for $a<b$, $w_a>0$ for $a>b$, and the nonpositive reaction and gradient coefficients of \CFuse{def:mpf}{Definition~\ref*{def:mpf}}.}
\CFcon For every $\sigma\ge11/2$, the speed $F=H^\sigma$ admits no MPF in this class. In particular this holds for $F=H^6$.
\end{CFmain}
\proofpath{\go{proof:J}{Proof of J}\quad\go{recheck}{The positive example}}

\stage{J / Origin of the three tests}{The evolution at a critical point has one reaction coefficient and two independent gradient coefficients. We derive all three before restricting to a ratio.}
\zwi{Origin of \eqref{eq:35}.}
Write $h_{ij;k}=\nabla_k h_{ij}$ for the derivative of the second fundamental form and $m=F_a=F_b=\sigma H^{\sigma-1}$. The Simons identity used in Section~\ref{teil2} gives for the unnormalized flow
\[
 (\partial_t-m\Delta)A
 = F_{HH}\nabla H\otimes\nabla H+m|A|^2A+(1-\sigma)FA^2 .
\]
Indeed, $\partial_t A=\nabla^2 F+FA^2$ and $mH=\sigma F$. In an orthonormal principal frame the second derivative of the spectral function $w$ in a symmetric direction $V$ is
\[
 w_{aa}V_{11}^2+2w_{ab}V_{11}V_{22}+w_{bb}V_{22}^2+
 2\frac{w_a-w_b}{a-b}V_{12}^2 ,
\]
by the simple eigenvalue calculation of Section~\ref{teil2}. At a critical point, $\nabla w=0$ and the Codazzi equations give, with $\xi_1=h_{11;1}$ and $\xi_2=h_{22;2}$,
\[
 (h_{ij;1})=\begin{pmatrix}\xi_1&\xi_2/\alpha\\ \xi_2/\alpha&\alpha \xi_1\end{pmatrix},
 \qquad
 (h_{ij;2})=\begin{pmatrix}\xi_2/\alpha&\alpha \xi_1\\ \alpha \xi_1&\xi_2\end{pmatrix}.
\]

Both diagonals are multiples of $(1,\alpha)$. The off-diagonal entries contribute $2B_\times(\alpha^2\xi_1^2+\xi_2^2/\alpha^2)$. The chain rule therefore gives $(\partial_t-m\Delta)w=C_w+E_w\xi_1^2+G_w\xi_2^2$.

\scopebox{Why both signs are needed}{The two free components of the derivative tensor can be varied separately in the algebraic test. Taking just one nonzero isolates the corresponding gradient coefficient. The reduction must carry both inequalities to the same ratio variable.}
\trail{\go{def:mpf}{Definition}\qquad\go{redmpf}{Scalar reduction}}
\stage{J / Reduction to one ratio}{Homogeneity removes the scale. Both gradient tests must constrain the derivative of the same scalar function.}
\subsection{Reduction to one function}\label{redmpf}\label{proof:J}
\phantomsection\label{cf:guide:th:J}
\CFresume{th:J}{Theorem J\enspace ·\enspace Proof strategy}
A contradiction must use the interior inequalities alone. The singular endpoint is approached by comparison without prescribing data there.
\CFplan{The two barriers constrain the same scalar function. Compare them only after justifying the singular endpoint.}{%
1 & homogeneity & The reaction gives a lower bound and both gradient tests become scalar inequalities.\\
2 & 1 and the gradients & \CFuse{mpf:bar}{The polynomial barrier} passes the sign tests by \CFprog{6}.\\
3 & 1 and 2 & \CFuse{mpf:compare}{Endpoint comparison} contradicts the required inequalities.\\
}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:mpf:1}
\CFstep{1}{One scalar function}
The signs in \CFuse{def:mpf}{the MPF definition} allow us to describe a level set by its slope. Homogeneity then makes the reaction and gradient inequalities act on the same scalar function.
Suppose such an MPF exists. Consider $0<a<b$ and evaluate the conditions at $(a,b)=(\rho,1)$, $0<\rho<1$. Put
\[
 k=\sigma-1,\qquad \vartheta=1/k\in(0,2/9],\qquad
 {\mathsf S}=1+\rho,\quad \omega=1-\rho,\quad y=\rho\alpha(\rho,1).
\]
Symmetry gives $w_b>0$. Since $w_a<0$ and Euler's identity gives $w_b(1-y)=\chi w>0$, we have $0<y<1$. Introduce the scalar function ${\mathsf Z}\in C^1((0,1))$ by
\[
 {\mathsf Z}=k\omega\frac{\rho+y}{1-y},\qquad
 {\mathsf D}=\vartheta {\mathsf Z}+\omega,\quad {\mathsf N}=\vartheta {\mathsf Z}-\rho\omega,\quad y={\mathsf N}/{\mathsf D} .
 \tag{26.2}\label{eq:36}
\]
Then ${\mathsf D}>0$, $1-y={\mathsf S}\omega/{\mathsf D}$ and $1-\rho y=\omega(\vartheta {\mathsf Z}+1+\rho^2)/{\mathsf D}$. Since $F/m={\mathsf S}/\sigma$, the first line of \eqref{eq:35} becomes
\[
 \frac{C_w}{m w_b}
 =(1-y)(1+\rho^2)-\frac{k{\mathsf S}}{\sigma}(1-\rho y)
 =\frac{{\mathsf S}\omega}{\sigma {\mathsf D}}(1+\rho^2-{\mathsf Z}).
\]
Consequently ${\mathsf Z}\ge {\mathsf Z}_0$, where ${\mathsf Z}_0(\rho)=1+\rho^2$.

\zwi{The two gradient conditions.}
Primes denote derivatives with respect to $\rho$. Since $\alpha$ is homogeneous of degree zero, differentiating $w_a+\alpha w_b=0$ in the direction $(1,\alpha)$ gives $D_\alpha^2 w=-w_b(1-y)\alpha'$. Also $D_\alpha^2 F=km(1+\alpha)^2/{\mathsf S}$ and $B_\times=-mw_b(1+\alpha)/\omega$. Set
\[
 T=\rho {\mathsf S}\omega {\mathsf Z}'+{\mathsf Z}(\rho {\mathsf S}-{\mathsf D}).
\]
The quotient rule for $\alpha={\mathsf N}/(\rho {\mathsf D})$ gives
\[
 1+\alpha=\frac{\vartheta {\mathsf S}{\mathsf Z}}{\rho {\mathsf D}},\qquad
 \rho^2{\mathsf D}^2\alpha'=\rho({\mathsf N}'{\mathsf D}-{\mathsf N}{\mathsf D}')-{\mathsf N}{\mathsf D}=\vartheta T .
\]
Substitution in \eqref{eq:35} gives
\[
 \begin{aligned}
 \frac{\alpha^2G_w}{m w_b}&=\frac{\vartheta {\mathsf S}}{\rho^2\omega {\mathsf D}^3}
 \underbrace{\big(\omega^2T+\omega {\mathsf Z}^2{\mathsf D}-2\rho {\mathsf Z}{\mathsf D}^2\big)}_{P_G[{\mathsf Z}]},\\
 \frac{E_w}{m w_b}&=\frac{\vartheta {\mathsf S}}{\rho^3\omega {\mathsf D}^3}
 \underbrace{\big(\rho\omega^2T-\omega {\mathsf N}{\mathsf Z}^2-2{\mathsf Z}{\mathsf N}^2\big)}_{P_E[{\mathsf Z}]} .
 \end{aligned}
\]
All prefactors are positive. Expanding with \eqref{eq:36} thus gives
\[
 \begin{aligned}
 A[{\mathsf Z}]&=\rho\omega^3 {\mathsf S} {\mathsf Z}'+\omega^2 {\mathsf Z}({\mathsf Z}-1+\rho^2),\\
 P_G[{\mathsf Z}]&=A[{\mathsf Z}]+\vartheta\omega {\mathsf Z}^2({\mathsf Z}-1-3\rho)-2\vartheta^2\rho {\mathsf Z}^3\le0,\\
 P_E[{\mathsf Z}]&=\rho A[{\mathsf Z}]+\vartheta\omega {\mathsf Z}^2\big(\rho(3+\rho)-{\mathsf Z}\big)-2\vartheta^2 {\mathsf Z}^3\le0.
 \end{aligned}\tag{26.3}\label{eq:37}
\]

\zwi{What a comparison must achieve.}
Suppose $\mathsf Z$ agrees with a barrier $\mathsf U$ at some $0<\rho<1$. The terms without derivatives agree at that point. Each coefficient of the derivative in \eqref{eq:37} is positive. Thus even one strict inequality $P_G[\mathsf U]>0$ or $P_E[\mathsf U]>0$ forces $\mathsf Z'<\mathsf U'$ there, using right derivatives. This freedom lets us switch inequalities. Section~\ref{mpf:compare} explains how to start the comparison without specifying $\mathsf Z(0)$.
\clearpage\CFwhere{\thesection\enspace / \enspace J / The upper barrier}\mathtext\resumeat{The reaction gives a lower bound. We compare the two differential inequalities with a piecewise polynomial upper barrier.}
\subsection{An upper barrier of degree six}\label{mpf:bar}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:mpf:2}
\CFstep{2}{Strict comparison signs}
The two gradient inequalities exchange roles at the join. We need a continuous barrier with the correct one-sided derivative on each piece (§\ref{mpf:compare}, \CFprog{6}). Put $\rho_j=9/20$, $\rho_b=13/20$. For each of the two intervals $[l,r]$ in the table set
\[
 x=\frac{\rho-l}{r-l},\qquad B_{i,n}(x)=\binom ni x^i(1-x)^{n-i},
 \qquad {\mathsf U}(\rho)=1+10^{-4}\sum_{i=0}^6 v_i B_{i,6}(x).
 \tag{26.4}\label{eq:38}
\]
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$[l,r]$ & $v_0$&$v_1$&$v_2$&$v_3$&$v_4$&$v_5$&$v_6$\\
\midrule
$[0,\rho_j]$      & 0 & 259 & 539 & 799 & 1188 & 1586 & 2461\\
$[\rho_j,\rho_b]$ & 2461 & 2849 & 3163 & 3402 & 3624 & 3782 & 4214\\
\bottomrule
\end{tabular}
\end{center}
The endpoint coefficients give ${\mathsf U}(0)=1$ and continuity at the join. Each row is strictly increasing, so differentiation gives
\[
 {\mathsf U}'=\frac{6\cdot10^{-4}}{r-l}\sum_{i=0}^5(v_{i+1}-v_i)B_{i,5}(x)>0 .
\]
In particular ${\mathsf U}\ge1$. We claim, using each piece's own derivative, that
\[
 P_G[{\mathsf U}]>0\quad(0<\rho\le\rho_j),\qquad
 P_E[{\mathsf U}]>0\quad(\rho_j\le\rho\le\rho_b).
 \tag{26.5}\label{eq:39}
\]
\zwi{Why one parameter value suffices.}
Write $P$ for the relevant expression in \eqref{eq:39} at fixed $\rho$. The coefficients of $\vartheta^2$ in \eqref{eq:37} are $-2\rho {\mathsf U}^3$ and $-2{\mathsf U}^3$. Concavity therefore gives
\[
 P(\vartheta)\ge (1-\lambda)P(0)+\lambda P(2/9),\qquad
 \lambda=\tfrac92\vartheta\in[0,1].
\]
At zero the expressions are $A[{\mathsf U}]$ and $\rho A[{\mathsf U}]$. Both are positive for $0<\rho\le\rho_b$ by $\mathsf U\ge1$ and $\mathsf U'>0$. A strict sign at $2/9$ now covers $\vartheta=1/(\sigma-1)$ for every $\sigma\ge11/2$, including equality.

\stage{J / Exact coefficient signs}{The endpoint value of the parameter suffices by concavity. We check the signs on both pieces of the barrier.}
\zwi{Exact calculation at $\vartheta=2/9$.}
Both expressions in \eqref{eq:37} have degree at most 19 in $x$ after substitution of \eqref{eq:38}. The constant term of $P_G[{\mathsf U}]$ on the first piece vanishes. We express $P_G[{\mathsf U}]/\rho$ there in degree 18 and $P_E[{\mathsf U}]$ on the second piece in degree 19. We use
\[
 B_{i,m}B_{j,n}
 =\frac{\binom mi\binom nj}{\binom{m+n}{i+j}}B_{i+j,m+n},
 \qquad 1=\sum_{i=0}^q B_{i,q}.
\]
The first identity follows from the definition, the second from the binomial theorem. Start with the vectors $(l,r)$ for $\rho$ and $(1+10^{-4}v_i)_{i=0}^6$ for ${\mathsf U}$. Before each addition raise the lower degree by multiplying by the second sum. If $c_i$ are the degree 19 coefficients of $P_G[{\mathsf U}]$, then $c_0=0$ and $\rho=\rho_j x$ give
\[
 \frac{P_G[{\mathsf U}]}{\rho}=\sum_{i=0}^{18}
 \frac{19c_{i+1}}{(i+1)\rho_j}B_{i,18}(x).
\]
For both resulting polynomials the table gives all values $\lfloor10^6 \beta_i\rfloor$ of their coefficients $\beta_i$ in increasing index order.
\begin{center}\small
\begin{tabular}{@{}llrrrrrrrrrr@{}}
\toprule
& $i$ &\multicolumn{10}{c}{$\lfloor10^6 \beta_i\rfloor$}\\
\midrule
$P_G[{\mathsf U}]/\rho$ & 0--9 &1975&9958&9852&6754&3495&1311&421&492&1003&1482\\
              & 10--18 &1652&1463&1070&739&723&1121&1737&1951&564&\\
\midrule
$P_E[{\mathsf U}]$ & 0--9 &5&119&114&74&46&47&71&104&126&125\\
         & 10--19 &99&59&26&30&98&243&446&627&613&73\\
\bottomrule
\end{tabular}
\end{center}
The smallest coefficients occur at $i=6$ in the first expansion and $i=0$ in the second. Their respective values are
\[
 \frac{63378578713031}{150368400000000000}>\frac{4}{10^4},
 \qquad
 \frac{1119270719}{202500000000000}>\frac{5}{10^6}.
\]
This proves \eqref{eq:39}, since the Bernstein polynomials are nonnegative and sum to one. The script \texttt{anc/barrier\_mpf.py} performs the calculation over $\mathbb Q$. It also checks the two polynomials against the unexpanded expressions preceding \eqref{eq:37} at $x=(i+1)/(n+1)$ for $0\le i\le n$, $n=18,19$. The degree bounds make these values sufficient to determine the polynomials uniquely.

\stage{J / The singular endpoint}{No boundary value of the candidate has been specified at zero. The comparison must start without one.}
\subsection{Comparison at the singular endpoint}\label{mpf:compare}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:mpf:3}
\CFstep{3}{Exclude crossing}
The direction of a first crossing determines which endpoint bound we can compare with the reaction inequality.
At any zero of $e={\mathsf Z}-{\mathsf U}$ in $(0,\rho_b)$ we have $e'_+<0$. Indeed, the terms without derivatives in \eqref{eq:37} and \eqref{eq:39} coincide there. The coefficients of the derivative are $\rho\omega^3 {\mathsf S}$ and $\rho^2\omega^3 {\mathsf S}$, both positive. At the join we use the right derivative and $P_E$. If $e$ were positive at some point, it would be positive at all smaller positive arguments. Otherwise its last zero before that point would have nonnegative right derivative.

Fix $0<\vartheta\le2/9$. On the first piece \eqref{eq:37} and \eqref{eq:39} imply $\rho {\mathsf Z}'\le\Psi(\rho,{\mathsf Z})$ and $\rho {\mathsf U}'>\Psi(\rho,{\mathsf U})$ with
\[
 \Psi(\rho,z)=
 \frac{2\vartheta^2\rho z^3-\vartheta\omega z^2(z-1-3\rho)
       -\omega^2 z(z-1+\rho^2)}{\omega^3 {\mathsf S}}.
\]
Regard $\Psi(\rho,{\mathsf U}+e)-\Psi(\rho,{\mathsf U})$ as a polynomial in $e$. Its coefficients are continuous down to $\rho=0$. Since ${\mathsf U}(0)=1$, its value there is
\[
 -(1+\vartheta)e-(1+2\vartheta)e^2-\vartheta e^3 .
\]
Thus for all sufficiently small $\rho>0$ the linear and quadratic coefficients are negative and the cubic coefficient is at most $-\vartheta/2$. This holds regardless of the size of $e$. If $e>0$ near zero, it follows that
\[
 \rho e'<-\tfrac{\vartheta}{2}e^3,\qquad
 (e^{-2})'>\frac{\vartheta}{\rho},\qquad
 e(\rho_0)^{-2}>e(\varepsilon)^{-2}+\vartheta\log(\rho_0/\varepsilon)
\]
for fixed sufficiently small $\rho_0$ and $0<\varepsilon<\rho_0$. This is impossible as $\varepsilon\downarrow0$. Thus ${\mathsf Z}\le {\mathsf U}$ up to and including $\rho_b$, without any assumption on a limit of ${\mathsf Z}$ at zero. At the right endpoint \eqref{eq:36}--\eqref{eq:39} give
\[
 \boxed{\quad \frac{569}{400}=1+\rho_b^2\le {\mathsf Z}(\rho_b)
 \le {\mathsf U}(\rho_b)=\frac{7107}{5000}.\quad} \tag{26.6}\label{eq:40}
\]
The left side exceeds the right side by $11/10000$. This contradiction proves Theorem~\ref{noMPF}.\hfill$\square$

\noindent The right panel below resolves the small negative gap at the endpoint.
\begingroup\let\CFcap\captionof
\renewcommand{\captionof}[2]{\CFcap{#1}{#2 \CFprog{14}}}%
\begin{center}
\CFfigurealt{The upper barrier minus the required lower bound is negative at 0.65. The second panel enlarges the gap at the endpoint.}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sml,text=Navy,line cap=round,line join=round,axis/.style={draw=Navy,line width=.65pt},curve/.style={draw=Blue,line width=1.35pt},guide/.style={draw=Navy!60,densely dashed},goldpoint/.style={draw=Navy,fill=Gold,line width=.8pt}]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.15){Gap between the bounds};
\draw[axis,-Stealth] (0,2.75)--(0,0)--(5.38,0) node[right]{\(\rho\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0\)};
\draw[axis] (3.6,0)--++(0,-.045) node[below]{\(0.45\)};
\draw[axis] (5.2,0)--++(0,-.045) node[below]{\(0.65\)};
\draw[draw=Navy!22] (0,0)--(5.2,0);\node[left] at (0,0){\(0\)};
\draw[draw=Navy!22] (0,1.6)--(5.2,1.6);\node[left] at (0,1.6){\(0.04\)};
\draw[curve] plot coordinates {(0.00000,0.00000) (0.02364,0.04052) (0.04727,0.08044) (0.07091,0.11976) (0.09455,0.15848) (0.11818,0.19659) (0.14182,0.23408) (0.16545,0.27097) (0.18909,0.30723) (0.21273,0.34288) (0.23636,0.37791) (0.26000,0.41231) (0.28364,0.44609) (0.30727,0.47924) (0.33091,0.51177) (0.35455,0.54368) (0.37818,0.57496) (0.40182,0.60562) (0.42545,0.63565) (0.44909,0.66507) (0.47273,0.69386) (0.49636,0.72203) (0.52000,0.74959) (0.54364,0.77653) (0.56727,0.80286) (0.59091,0.82858) (0.61455,0.85369) (0.63818,0.87820) (0.66182,0.90210) (0.68545,0.92541) (0.70909,0.94813) (0.73273,0.97025) (0.75636,0.99179) (0.78000,1.01275) (0.80364,1.03312) (0.82727,1.05293) (0.85091,1.07216) (0.87455,1.09083) (0.89818,1.10894) (0.92182,1.12649) (0.94545,1.14350) (0.96909,1.15995) (0.99273,1.17587) (1.01636,1.19125) (1.04000,1.20610) (1.06364,1.22043) (1.08727,1.23424) (1.11091,1.24754) (1.13455,1.26033) (1.15818,1.27262) (1.18182,1.28441) (1.20545,1.29571) (1.22909,1.30653) (1.25273,1.31687) (1.27636,1.32674) (1.30000,1.33615) (1.32364,1.34510) (1.34727,1.35359) (1.37091,1.36164) (1.39455,1.36925) (1.41818,1.37643) (1.44182,1.38318) (1.46545,1.38952) (1.48909,1.39544) (1.51273,1.40096) (1.53636,1.40608) (1.56000,1.41081) (1.58364,1.41516) (1.60727,1.41913) (1.63091,1.42273) (1.65455,1.42598) (1.67818,1.42887) (1.70182,1.43142) (1.72545,1.43363) (1.74909,1.43552) (1.77273,1.43708) (1.79636,1.43833) (1.82000,1.43928) (1.84364,1.43994) (1.86727,1.44031) (1.89091,1.44041) (1.91455,1.44024) (1.93818,1.43981) (1.96182,1.43914) (1.98545,1.43822) (2.00909,1.43708) (2.03273,1.43573) (2.05636,1.43416) (2.08000,1.43241) (2.10364,1.43046) (2.12727,1.42835) (2.15091,1.42607) (2.17455,1.42364) (2.19818,1.42108) (2.22182,1.41839) (2.24545,1.41559) (2.26909,1.41269) (2.29273,1.40970) (2.31636,1.40664) (2.34000,1.40353) (2.36364,1.40037) (2.38727,1.39719) (2.41091,1.39399) (2.43455,1.39080) (2.45818,1.38763) (2.48182,1.38449) (2.50545,1.38141) (2.52909,1.37840) (2.55273,1.37548) (2.57636,1.37266) (2.60000,1.36998) (2.62364,1.36745) (2.64727,1.36508) (2.67091,1.36290) (2.69455,1.36093) (2.71818,1.35920) (2.74182,1.35772) (2.76545,1.35652) (2.78909,1.35563) (2.81273,1.35506) (2.83636,1.35485) (2.86000,1.35502) (2.88364,1.35560) (2.90727,1.35661) (2.93091,1.35809) (2.95455,1.36006) (2.97818,1.36256) (3.00182,1.36561) (3.02545,1.36925) (3.04909,1.37351) (3.07273,1.37843) (3.09636,1.38403) (3.12000,1.39037) (3.14364,1.39746) (3.16727,1.40536) (3.19091,1.41409) (3.21455,1.42370) (3.23818,1.43424) (3.26182,1.44574) (3.28545,1.45824) (3.30909,1.47179) (3.33273,1.48645) (3.35636,1.50224) (3.38000,1.51923) (3.40364,1.53746) (3.42727,1.55698) (3.45091,1.57785) (3.47455,1.60011) (3.49818,1.62383) (3.52182,1.64906) (3.54545,1.67586) (3.56909,1.70428) (3.59273,1.73439) (3.61636,1.76497) (3.64000,1.79303) (3.66364,1.81845) (3.68727,1.84125) (3.71091,1.86143) (3.73455,1.87900) (3.75818,1.89399) (3.78182,1.90641) (3.80545,1.91627) (3.82909,1.92361) (3.85273,1.92845) (3.87636,1.93080) (3.90000,1.93071) (3.92364,1.92819) (3.94727,1.92328) (3.97091,1.91601) (3.99455,1.90641) (4.01818,1.89453) (4.04182,1.88038) (4.06545,1.86401) (4.08909,1.84547) (4.11273,1.82478) (4.13636,1.80198) (4.16000,1.77713) (4.18364,1.75026) (4.20727,1.72142) (4.23091,1.69065) (4.25455,1.65801) (4.27818,1.62354) (4.30182,1.58731) (4.32545,1.54936) (4.34909,1.50975) (4.37273,1.46856) (4.39636,1.42583) (4.42000,1.38165) (4.44364,1.33608) (4.46727,1.28920) (4.49091,1.24109) (4.51455,1.19185) (4.53818,1.14156) (4.56182,1.09032) (4.58545,1.03824) (4.60909,0.98542) (4.63273,0.93199) (4.65636,0.87807) (4.68000,0.82380) (4.70364,0.76932) (4.72727,0.71478) (4.75091,0.66035) (4.77455,0.60619) (4.79818,0.55249) (4.82182,0.49946) (4.84545,0.44728) (4.86909,0.39619) (4.89273,0.34643) (4.91636,0.29823) (4.94000,0.25186) (4.96364,0.20761) (4.98727,0.16577) (5.01091,0.12666) (5.03455,0.09060) (5.05818,0.05796) (5.08182,0.02909) (5.10545,0.00440) (5.12909,-0.01570) (5.15273,-0.03078) (5.17636,-0.04037) (5.20000,-0.04400)};\filldraw[goldpoint] (5.20000,-0.04400) circle(2.5pt) ;\end{scope}
\begin{scope}[shift={(7.45,0)}]
\node[anchor=west,font=\sml\bfseries] at (-.08,3.15){At the right endpoint};
\draw[axis,-Stealth] (0,2.75)--(0,0)--(5.38,0) node[right]{\(\rho\)};
\draw[axis] (0,0)--++(0,-.045) node[below]{\(0.64\)};
\draw[axis] (2.6,0)--++(0,-.045) node[below]{\(0.645\)};
\draw[axis] (5.2,0)--++(0,-.045) node[below]{\(0.65\)};
\draw[draw=Navy!22] (0,0.557143)--(5.2,0.557143);\node[left] at (0,0.557143){\(-0.001\)};
\draw[draw=Navy!22] (0,1.48571)--(5.2,1.48571);\node[left] at (0,1.48571){\(-0.0005\)};
\draw[draw=Navy!22] (0,2.41429)--(5.2,2.41429);\node[left] at (0,2.41429){\(0\)};
\draw[curve] plot coordinates {(0.00000,2.01782) (0.02364,2.00387) (0.04727,1.98998) (0.07091,1.97614) (0.09455,1.96235) (0.11818,1.94861) (0.14182,1.93493) (0.16545,1.92131) (0.18909,1.90773) (0.21273,1.89421) (0.23636,1.88075) (0.26000,1.86734) (0.28364,1.85398) (0.30727,1.84068) (0.33091,1.82743) (0.35455,1.81424) (0.37818,1.80110) (0.40182,1.78801) (0.42545,1.77498) (0.44909,1.76201) (0.47273,1.74909) (0.49636,1.73622) (0.52000,1.72341) (0.54364,1.71065) (0.56727,1.69795) (0.59091,1.68530) (0.61455,1.67271) (0.63818,1.66018) (0.66182,1.64770) (0.68545,1.63527) (0.70909,1.62290) (0.73273,1.61059) (0.75636,1.59833) (0.78000,1.58613) (0.80364,1.57398) (0.82727,1.56189) (0.85091,1.54986) (0.87455,1.53788) (0.89818,1.52595) (0.92182,1.51409) (0.94545,1.50228) (0.96909,1.49052) (0.99273,1.47883) (1.01636,1.46718) (1.04000,1.45560) (1.06364,1.44407) (1.08727,1.43260) (1.11091,1.42119) (1.13455,1.40983) (1.15818,1.39853) (1.18182,1.38729) (1.20545,1.37610) (1.22909,1.36497) (1.25273,1.35390) (1.27636,1.34288) (1.30000,1.33193) (1.32364,1.32103) (1.34727,1.31018) (1.37091,1.29940) (1.39455,1.28867) (1.41818,1.27800) (1.44182,1.26739) (1.46545,1.25684) (1.48909,1.24634) (1.51273,1.23591) (1.53636,1.22553) (1.56000,1.21521) (1.58364,1.20495) (1.60727,1.19474) (1.63091,1.18460) (1.65455,1.17451) (1.67818,1.16448) (1.70182,1.15451) (1.72545,1.14460) (1.74909,1.13475) (1.77273,1.12496) (1.79636,1.11523) (1.82000,1.10555) (1.84364,1.09594) (1.86727,1.08638) (1.89091,1.07688) (1.91455,1.06745) (1.93818,1.05807) (1.96182,1.04875) (1.98545,1.03949) (2.00909,1.03029) (2.03273,1.02116) (2.05636,1.01208) (2.08000,1.00306) (2.10364,0.99410) (2.12727,0.98520) (2.15091,0.97636) (2.17455,0.96759) (2.19818,0.95887) (2.22182,0.95021) (2.24545,0.94162) (2.26909,0.93308) (2.29273,0.92461) (2.31636,0.91619) (2.34000,0.90784) (2.36364,0.89955) (2.38727,0.89131) (2.41091,0.88314) (2.43455,0.87504) (2.45818,0.86699) (2.48182,0.85900) (2.50545,0.85108) (2.52909,0.84321) (2.55273,0.83541) (2.57636,0.82767) (2.60000,0.81999) (2.62364,0.81238) (2.64727,0.80482) (2.67091,0.79733) (2.69455,0.78990) (2.71818,0.78253) (2.74182,0.77523) (2.76545,0.76798) (2.78909,0.76080) (2.81273,0.75368) (2.83636,0.74663) (2.86000,0.73964) (2.88364,0.73270) (2.90727,0.72584) (2.93091,0.71903) (2.95455,0.71229) (2.97818,0.70561) (3.00182,0.69900) (3.02545,0.69244) (3.04909,0.68596) (3.07273,0.67953) (3.09636,0.67317) (3.12000,0.66687) (3.14364,0.66063) (3.16727,0.65446) (3.19091,0.64836) (3.21455,0.64231) (3.23818,0.63633) (3.26182,0.63042) (3.28545,0.62457) (3.30909,0.61878) (3.33273,0.61306) (3.35636,0.60740) (3.38000,0.60181) (3.40364,0.59628) (3.42727,0.59081) (3.45091,0.58541) (3.47455,0.58008) (3.49818,0.57481) (3.52182,0.56960) (3.54545,0.56446) (3.56909,0.55939) (3.59273,0.55438) (3.61636,0.54943) (3.64000,0.54456) (3.66364,0.53974) (3.68727,0.53500) (3.71091,0.53031) (3.73455,0.52570) (3.75818,0.52115) (3.78182,0.51666) (3.80545,0.51224) (3.82909,0.50789) (3.85273,0.50360) (3.87636,0.49938) (3.90000,0.49523) (3.92364,0.49114) (3.94727,0.48712) (3.97091,0.48317) (3.99455,0.47928) (4.01818,0.47546) (4.04182,0.47171) (4.06545,0.46802) (4.08909,0.46440) (4.11273,0.46085) (4.13636,0.45736) (4.16000,0.45394) (4.18364,0.45059) (4.20727,0.44731) (4.23091,0.44409) (4.25455,0.44094) (4.27818,0.43786) (4.30182,0.43485) (4.32545,0.43190) (4.34909,0.42902) (4.37273,0.42622) (4.39636,0.42347) (4.42000,0.42080) (4.44364,0.41820) (4.46727,0.41566) (4.49091,0.41319) (4.51455,0.41079) (4.53818,0.40846) (4.56182,0.40620) (4.58545,0.40401) (4.60909,0.40188) (4.63273,0.39983) (4.65636,0.39784) (4.68000,0.39593) (4.70364,0.39408) (4.72727,0.39230) (4.75091,0.39059) (4.77455,0.38895) (4.79818,0.38738) (4.82182,0.38588) (4.84545,0.38445) (4.86909,0.38309) (4.89273,0.38180) (4.91636,0.38058) (4.94000,0.37943) (4.96364,0.37835) (4.98727,0.37734) (5.01091,0.37640) (5.03455,0.37553) (5.05818,0.37473) (5.08182,0.37400) (5.10545,0.37335) (5.12909,0.37276) (5.15273,0.37225) (5.17636,0.37180) (5.20000,0.37143)};\filldraw[goldpoint] (5.20000,0.37143) circle(2.5pt) ;\node at (3.35,1.9){\(-11/10\,000\)};\draw[axis,->](3.4,1.62)--(5.05,.53);\end{scope}

\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The endpoint contradiction.} Both plots show \(\mathsf U(\rho)-(1+\rho^2)\) using \eqref{eq:38}. The second resolves the sign at \(13/20\). The exact contradiction in \eqref{eq:40} is independent of the plot.}\label{fig:barrier}
\end{center}
\endgroup
\ret{J}
\stage{An independent numerical comparison}{The preceding contradiction completes the proof of J. The following finite mesh computation is illustrative only.}
\subsection{Remark on numerical evidence}\label{mpf:num}
For this experiment take $\sigma>1$ and $\vartheta=1/(\sigma-1)$. Both expressions in \eqref{eq:37} are affine in the derivative. Define $f_G,f_E$ for $0<\rho<1$ by
\[
 P_j[{\mathsf Z}]=b_j(\rho)\big({\mathsf Z}'-f_j(\rho,{\mathsf Z};\sigma)\big),\qquad
 b_G=\rho\omega^3 {\mathsf S},\qquad b_E=\rho b_G .
\]
We follow the smaller of the two upper bounds on ${\mathsf Z}'$ numerically. With mesh size $\Delta\rho=0.66/m$ we use the classical fourth-order Runge--Kutta method for
\[
 Y'=\min\{f_G(\rho,Y;\sigma),f_E(\rho,Y;\sigma)\},\qquad
 Y(\Delta\rho)=1+\frac{3\vartheta+2\vartheta^2}{2+\vartheta}\,\Delta\rho .
\]
The starting value comes from formally inserting $Y=1+c\rho+O(\rho^2)$ into $P_G[Y]=0$. The linear coefficient is $(2+\vartheta)c-3\vartheta-2\vartheta^2$. This choice for the experiment imposes no boundary condition on an MPF.

On the grid $\rho_i=i\Delta\rho$, \texttt{anc/contact.py} computes the minimum of $(Y_i-1-\rho_i^2)/\rho_i$ over $1\le i\le m$.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$m$ & $\sigma=5.4956$ & $\sigma=5.4957$\\
\midrule
$6600$ & $+3.609\cdot10^{-5}$ & $-1.952\cdot10^{-4}$\\
$26400$ & $+3.607\cdot10^{-5}$ & $-1.952\cdot10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
The sign change suggests contact near $\sigma=5.4956$. There is no rigorous error estimate for the discretization or the starting value. The experiment establishes neither a threshold nor existence.

\stage{The known MPF through five}{We close the comparison by applying the same scalar reduction to the classical positive example.}
\subsection{The function of Schulze and Schnürer}\label{recheck}
We can check the reduction on the function $w_\sigma$ from \cite[Lemma A.2]{Sz2}. The identities preceding the sign conditions apply to any $\sigma>1$ with $\vartheta=1/(\sigma-1)$. Take $1<\sigma\le5$. The function is symmetric of degree $2\sigma-2>0$ and vanishes exactly on the diagonal. At $(a,b)=(\rho,1)$ with $0<\rho<1$,
\[
 \frac{w_a}{2w}=\frac{\sigma}{{\mathsf S}}-\frac1{\rho\omega}<0,\qquad
 \frac{w_b}{2w}=\frac{\sigma}{{\mathsf S}}+\frac{\rho}{\omega}>0 .
\]
Indeed, ${\mathsf S}-\sigma\rho\omega\ge1-4\rho+5\rho^2>0$. It follows that
\[
 y=\rho\alpha=\frac{{\mathsf S}-\sigma\rho\omega}{\sigma\omega+\rho {\mathsf S}},
 \qquad {\mathsf Z}=1+\rho^2={\mathsf Z}_0,\qquad C_w=0 .
\]
The last two equalities follow by substitution into \eqref{eq:36} and the ensuing formula for $C_w$. Since $y$ is analytic at zero with $y(0)=1/\sigma$, we have $\alpha=1/(\sigma\rho)+O(1)$ and $\alpha'=-1/(\sigma\rho^2)+O(1)$. This also verifies the boundary condition of \cite[Definition~4.2]{Fr}.

For ${\mathsf Z}={\mathsf Z}_0$ we have $A[{\mathsf Z}_0]=4\rho^2\omega^2$. Both $P_E[{\mathsf Z}_0]$ and $P_G[{\mathsf Z}_0]/\rho$ decrease strictly as $\vartheta$ increases from $1/4$. Their derivatives with respect to $\vartheta$, divided by ${\mathsf Z}_0^2$, are $\omega(3\rho-1)-4\vartheta {\mathsf Z}_0$ and $\omega(\rho-3)-4\vartheta {\mathsf Z}_0$. The first is at most $-1-(2\rho-1)^2$ and the second is negative as well. At $\vartheta=1/4$, \eqref{eq:37} gives
\[
 \begin{aligned}
 -8P_E[{\mathsf Z}_0]&=P_{\rm SS}(\rho),\qquad -8P_G[{\mathsf Z}_0]/\rho=\rho^6 P_{\rm SS}(1/\rho),\\
 P_{\rm SS}(x)&=(1+x^2)^2(7x^2-8x+3)-32x^3(1-x)^2 .
 \end{aligned}
\]
For $0<x<1$, direct expansion gives the following coefficients of $64(1+t)^6P_{\rm SS}(x)$ in ascending powers of $t\ge0$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$x$ & $1$ & $t$ & $t^2$ & $t^3$ & $t^4$ & $t^5$ & $t^6$\\
\midrule
$1/(2+2t)$ & 11 & 120 & 740 & 1728 & 1808 & 896 & 192\\
$(1+2t)/(2+2t)$ & 11 & 12 & 200 & 1152 & 2240 & 1792 & 512\\
\bottomrule
\end{tabular}
\end{center}
For $x=1+t\ge1$ we also have
\[
 P_{\rm SS}(1+t)=8+40t+53t^2+16t^3+2t^5+7t^2(t^2-1)^2 .
\]
Hence $P_{\rm SS}(x)>0$ for all $x>0$. This gives $E_w,G_w<0$ for $a<b$. By symmetry the two coefficients are interchanged on swapping $a,b$. Thus $w_\sigma$ is an MPF.

\scopebox{The sixth power revisited}{Return to the ellipsoid on page~\pageref{overview}. For every smooth closed connected strictly convex surface in \(\R^3\), Theorem~\ref{th:C} gives smooth convergence to \(\Sph\) after centering at extinction and dividing by \([448(T-t)]^{1/7}\). At the same exponent, Theorem~\ref{th:J} excludes every maximum-principle function in §\ref{mpf:class}. The integral entropy detects the equality of the two curvatures on each limiting flow.}
\trail{\go{th:C}{Roundness}\qquad\go{th:J}{Exclusion}\qquad\go{fig:entry}{The two conclusions}}
\clearpage\CFwhere{Author contributions and review status}\normaltext
\phantomsection\label{credits}\section*{Author contributions}\addcontentsline{toc}{section}{Author contributions}
Martin Franzen formulated the questions during his doctoral work at the University of Konstanz \cite[Chapter~15, p.~81]{Diss}. As Digital Learning Manager at Aalen University, he returned to the sixth power as a test case for mathematical work with AI. He chose the problem, questioned successive arguments and requested revisions to the proofs and their presentation.

\subhead{Mathematical antecedents}
Schulze's contraction theorem~\cite{Sz1} supplies the extinction time and point. Schulze and Schnürer's joint appendix to~\cite{Sz2} gives roundness up to the fifth power. Their result supplies part of the interval in Theorem~\ref{th:H}. The proofs above identify where they use earlier results, including the classification of self-similar solutions by Gao, Li and Ma~\cite{GLM} and the zero-number argument in Poláčik~\cite{Po}. Section~\ref{mpf:class} records the change from the MPF conditions in~\cite{Fr}.

\CFai
\subhead{Development of Appendices I and J}
Claude (Anthropic) developed the first drafts of Appendices~\ref{en} and \ref{nw}, including the moving barrier, \CFprog{23} and an initial numerical test for Appendix~\ref{nw}. They build on earlier work with ChatGPT (OpenAI) on entropy and Appendices~\ref{ext} and \ref{bridge}. The revision with ChatGPT extends the profiles to \(6.3\), sharpens the diameter and support estimates down to \(8.75\) and adds the secant test. \CFprog{24} replaces the initial numerical test. \CFprog{27} and \CFprog{28} check selected steps separately.

\subhead{Computations and review status}
Independent human review is pending for §§1--26 and Appendices A--K. The analytic steps include the projection and section estimates, the weighted variation, compactness as the exponent varies, and the passage from one-slice inequalities to rigidity. Appendix~\ref{detail} records endpoint and equality arguments.

Appendix~\ref{inter} and the expanded proofs in §§16--17 and J.2 were developed with ChatGPT. Claude also checked the argument for Theorem~\ref{th:D} in the earlier manuscript. The finite computations in Appendix~\ref{inter} use two implementations with shared input data. They verify the inequalities after the geometric reductions. The analytic proofs require separate review.

{\sml\textbf{Revision.} The previous version \href{https://hexagonmath.org/2612.12787v1}{Hexagon 2612.12787v1} covered \(1<\sigma\le6.3\) and \(\sigma\ge8.75\). Appendix~\ref{inter} adds the intervening closed interval.\par}
\vfill\trail{\go{certcode}{Verification programs}\qquad\go{index}{Notation}}
\input{appendices}
\input{appendix-k}
\clearpage\CFwhere{Glossary\enspace / \enspace A--H}\normaltext
\setlength{\parskip}{1pt}\CFglossary\label{glossary}
\newcommand{\term}[3]{\par\addvspace{8pt}{\sffamily\bfseries\color{Navy}#1\hfill\hyperref[#2]{p.\,\pageref*{#2}}\par}\nobreak #3\par}
\term{Ancient solution}{cor:ancient-pin}{An unnormalized flow that exists back to arbitrarily negative times. When it contracts to a point at a finite time, extinction rescaling makes its normalized time interval the entire real line.}
\term{Barrier for the smaller curvature}{sec3}{A lower bound \(a\ge\varphi(H)\). At the first equality the spatial derivatives of the two sides agree. This converts the evolution equation into inequalities for a function of one variable.}
\term{Bernstein certificate}{teilA3}{An expansion in nonnegative basis polynomials on an interval, or on a rectangle in Appendix~\ref{appinterval}. Coefficient signs give a weak inequality. Strictness requires checking which terms survive on each face.}
\term{Centering at extinction}{th:B}{The unnormalized bodies shrink to the origin, or equivalently \(e^{-\tau}K_\tau\to\{0\}\). This removes the freedom to translate a normalized solution by \(e^\tau z\).}
\term{Curvature entropy}{sec10}{An integral \(E_m\) of a function of the curvature gap weighted by \(H^m\). At six the degree \(m=20\) and a suitable density give exponential decay. Boundedness in the entire past then forces vanishing.}
\term{Curvature gap}{react}{The number \(d=(b-a)/H\) lies in \([0,1)\). It is zero at an umbilic and approaches one for very unequal curvatures. The entropy uses \(u=-\log(1-d^2)\).}
\term{Eternal solution}{th:B}{A normalized solution defined at every real time. Translating late portions of a forward orbit and passing to a limit produces such a solution. A diameter or curvature bound is a separate hypothesis.}
\term{Good exponent}{th:A}{An exponent in \(\good\). Every initial surface in the standing class becomes round at that exponent. Roundness for a single surface does not give membership.}
\term{Harnack estimate}{eq:4}{An inequality comparing speed at different times. On a centered ancient flow its integrated form yields \(F\le(\sigma+1)s\) after normalization. In particular, a diameter bound controls the speed.}

\clearpage\CFwhere{Glossary\enspace / \enspace I--Z}
\heading{Glossary of key concepts}
\term{Inner parallel body}{oneslice}{The set of centers of radius-\(r\) balls contained in the body. Under the strict radius bound of §25.1 it has support \(s-r\). Its volume, area and total mean curvature control the deficit of the original body.}
\term{Maximum-principle function (MPF)}{def:mpf}{A positive-degree symmetric test of the two curvatures whose spatial maximum cannot increase under the original flow. Definition~\ref{def:mpf} requires the signs on the full positive quadrant off the diagonal, with no prescribed boundary asymptotics.}
\term{Mean width}{meancor}{Average the distance \(s(n)+s(-n)\) between parallel supporting planes over unit normals. The result is \(2[s]\), independent of the origin. In §\ref{mw:phi} half this width selects the slope. Appendices \ref{ext:switch}, \ref{br:rows} and \ref{nw:def} also use area.}
\term{Pinching}{p:pinching}{A bound on the ratio \(b/a\). Entering the range \(b/a\le R(\sigma)\) everywhere on a single slice suffices for roundness. Theorem~\ref{th:A} needs no such bound on the initial slice.}
\term{Rigidity}{th:E}{Under stated geometric bounds a whole class of solutions consists of spheres. Theorem~\ref{th:E} relates this property of entire orbits to the limiting behavior of forward solutions.}
\term{Round point}{eqround}{After centering at extinction and dividing by the radius of the comparison sphere, the images converge smoothly to the unit sphere up to reparametrization. Contraction to one point alone says nothing about the rescaled shape.}
\term{Spherical harmonic of degree two}{p:rate}{A function \(q_\Phi(n)=\langle\Phi n,n\rangle\) with \(\Phi\) symmetric and trace-free. It is the first possible decaying mode after time and center have been fixed. The coefficient can vanish.}
\term{Support function}{six}{The largest scalar product with a prescribed unit normal. It measures the signed distance to the supporting plane. Its spherical derivatives recover the contact point and the two principal radii.}
\term{Umbilic}{sec14}{A point where \(a=b\). The gap vanishes there and the principal directions cease to be unique. The extension argument in §14 permits differentiation and integration across this set.}
\term{Zero number}{proof:F}{The count of zeros in a one-dimensional parabolic comparison. Its drop at a multiple zero restricts recurrent behavior of rotationally symmetric limits.}

\clearpage\CFwhere{Glossary\enspace / \enspace The intermediate powers}\normaltext
\subhead{How the geometric tests in Appendix K fit together}
\term{Active size}{ki:reduction}{For area \(\mathcal A\) and total normalized mean curvature \(\mathcal W=\int h\dd\mu\), the larger of \(\mathcal W\) and \(\mathcal A/4\) sets the size \(4\pi Z\). At equality both derivatives must be considered.}
\term{Constrained incenter}{ki:contact}{A center of a largest inscribed ball among centers in the plane perpendicular to a chosen diameter through its midpoint. Only transverse contact forces must balance.}
\term{Free incenter}{ki:contact}{A center of a largest inscribed ball among all centers. Its axial displacement from the diameter midpoint must be retained until the contact terms are summed.}
\term{Inner parallel body}{ki:parallel}{The body whose points can serve as centers of balls of the prescribed radius \(r\) contained in the original body. With the strict rolling radius in K.2 its support is \(s-r\).}
\term{Steiner point}{ki:steiner}{The average of the inverse Gauss map over the unit sphere. Taking it as origin removes the degree-one component of the support.}
\term{Width witness}{ki:width}{Stored coefficients for pointwise lower bounds. They are accepted only after the inequalities and all required box corners have been checked.}
\term{Weighted support variance}{ki:small}{The area average of \(h(s-y)^2\), with \(y=3V/\mathcal A\), calculated at the Steiner point. For small widths the two variance bounds use the same rolling radius.}
\vfill\trail{\go{inter}{Proposition}\qquad\go{ki:worked}{Worked box}\qquad\go{ki:replay}{Notation and replay}}
\clearpage\CFwhere{Notation\enspace / \enspace Geometry and flow}\normaltext
\CFnotation\label{index}
A hat keeps the original length scale. Bars refer to the round metric on the unit sphere. A dot or prime denotes a derivative in the variable named locally. In the entropy profiles, primes are always derivatives with respect to \(u\). Subscripts on a function denote partial derivatives unless they label a family.\par
\begingroup\fontsize{10.5}{12.35}\selectfont
\renewcommand{\arraystretch}{1.05}
\newcommand{\nr}[3]{\(#1\)& #2 & \hyperref[#3]{p.\,\pageref*{#3}}\\[0.9pt]}
\newcommand{\notationgroup}[1]{\addlinespace[4pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{Navy}#1}\\[2pt]}
\newcommand{\nh}{\toprule\textbf{Symbol}&\textbf{Meaning and scope}&\textbf{Defined on}\\\midrule}
\begin{tabularx}{\linewidth}{@{}p{32mm}>{\raggedright\arraybackslash}Xr@{}}
\nh
\notationgroup{Surface geometry}
\nr{\widehat M_t,\widehat X,\nu}{Original surface, immersion and outer unit normal.}{eqflow}
\nr{a,b,H,h}{Principal curvatures \(0<a\le b\), sum \(a+b\) and average \(H/2\).}{conventions}
\nr{K,A,h_{ij}}{Gauss curvature \(ab\), Weingarten map and second fundamental form.}{conventions}
\nr{g,\bar g,\Delta,\bar\Delta}{Surface and sphere metrics, with their respective Laplacians.}{conventions}
\nr{X,K_\tau,n}{Normalized position, enclosed convex body and fixed normal in \(\Sph\).}{six}
\nr{s,\rr[s]}{Support \(\langle X,n\rangle\) and tensor of principal radii \(\bar\nabla^2s+s\bar g\).}{eq:3}
\nr{\dd\mu,\dd\omega}{Surface area element and round area element on \(\Sph\), respectively.}{sec10}
\notationgroup{Flow and normalization}
\nr{\sigma,\good}{Power above one and set of powers giving roundness for every initial surface.}{th:A}
\nr{t,T,z}{Time for speed \(\widehat H^\sigma\), extinction time and extinction point.}{sec1}
\nr{\normscale_\sigma(t)}{Radius \([2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}\) of the comparison sphere.}{sec1}
\nr{\widetilde t,\tau,\eta}{Time \(2^\sigma(t-T)\) for speed \(\widehat h^\sigma\), logarithmic time \(-\log\normscale_\sigma(t)\) and elapsed time \(\tau-\tau_i\).}{conventions}
\nr{F,F_H}{Normalized speed \(h^\sigma\) and \(\partial_H F=\sigma F/H\). In §§1.6 and 2--15 the power is six.}{sec2}
\nr{\LL}{Diffusion operator \(\partial_\tau-F_H\Delta\).}{sec2}
\nr{\LL_6}{At six, \(64\LL=64\partial_\tau-6H^5\Delta\).}{def:Lsix}
\nr{\LL_\sigma}{In §23, \(2^\sigma\LL\) for variable \(\sigma\).}{def:Lsigma}
\notationgroup{Geometric bounds and transverse sections}
\nr{M}{Supremum of \(h\) along the entire orbit in B.}{th:B}
\nr{N}{Upper bound for \(h\) in the barrier.}{sec3}
\nr{M,N\ \text{in §17}}{Forward \(\limsup_{\tau\to\infty}\max h\) and \(N>\max\{M,1\}\).}{indep}
\nr{L}{Diameter supremum over the orbit.}{proofroute}
\nr{D,\kappa_D}{Factor in \(F\le Da\) and coefficient \(\pi^2D/L^2\).}{eq:11}
\nr{s_\Pi,r_\Pi,\mathcal A_\Pi}{Support, radius of curvature and area of a projection in §4. In §7 the plane is indexed by \(\theta\).}{sec4}
\nr{\lambda,v,w,\Lambda}{Dilation \(e^{-\tau}\), transverse support, planar radius \(v+v_{\theta\theta}\) and \(\sqrt{1+v_x^2}\).}{sec5}
\nr{\av,I_v,I_w}{Weighted average in \(x,\theta\) and averages of \(v,w\).}{averages}
\bottomrule
\end{tabularx}\par
\clearpage\CFwhere{Notation\enspace / \enspace Local arguments}
\heading{Index of notation}
\renewcommand{\arraystretch}{1.00}
\renewcommand{\nr}[3]{\(#1\)& #2 & \hyperref[#3]{p.\,\pageref*{#3}}\\[0.4pt]}
\begin{tabularx}{\linewidth}{@{}p{32mm}>{\raggedright\arraybackslash}Xr@{}}
\nh
\notationgroup{Entropy and pinching}
\nr{d,G(d),u}{Relative gap \((b-a)/H\), reaction cutoff and logarithmic gap \(-\log(1-d^2)\).}{react}
\nr{f,E_m,l_i,Z_i}{Density \(f(u)\), integral of \(H^m f(u)\), derivative of \(\log H\) and difference of logarithmic curvature derivatives.}{sec10}
\nr{\Aff_i,\Bff_i,\Cff}{Coefficients of the gradient form in \(l_i,Z_i\).}{eq:27}
\nr{P,S,W}{Decomposition \(f=PW,\ f'=SW\) in §12.}{teil12}
\nr{S,P}{Sixth-power profiles (13.1) and (13.2).}{teil13}
\nr{W,f}{Integrated weight and density in (13.3).}{eq:32}
\nr{\pin,R(\sigma),d^2}{Peak \(b/a\), threshold \((\sigma+1)/(\sigma-1)\), squared gap.}{sec18}
\nr{r,m,\theta,S_6}{In §23, \((\sigma-1)/5\), degree \(2+18r\), factor \((\sigma+2)/8\) and profile at six.}{varentropy}
\nr{Q_b,J,c_0,\varpi}{In I, barrier polynomial, integral along the barrier, constant in \(C(F)\) and quotient \(P/d^2\).}{en:bar}
\notationgroup{Convergence, modes and a varying exponent}
\nr{\varphi,\lambda_\sigma,\mathsf P_\ell}{Perturbation \(s-1\), decay rate \(2\sigma-1\) and projection onto degree \(\ell\) harmonics.}{sec20}
\nr{\Phi,q_\Phi}{Trace-free symmetric matrix and harmonic \(\langle\Phi n,n\rangle\).}{firstmode}
\nr{\Theta}{Second coefficient in the support expansion.}{secondterm}
\nr{\sigma_j,\sigma_*,s_j}{Powers in \(\good\), limit power and normalized supports.}{th:G}
\nr{L,B(L)}{Time horizon and supremum of the integrals in §§21--22.}{th:G}
\nr{\jump}{Squared \(L^2(\Sph)\) norm of \(s-F\).}{sec22}
\nr{[s],\delta_\sigma}{Spherical mean of \(s\) and its excess over one.}{meancor}
\nr{\mathcal E,\mathcal P,\mathcal R_{\rm rem}}{Energy, nonnegative dissipation and signed remainder in §22.3.}{p:energy}
\bottomrule
\end{tabularx}\par
\clearpage\CFwhere{Notation\enspace / \enspace Diameter and curvature tests}
\heading{Index of notation}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}p{32mm}>{\raggedright\arraybackslash}Xr@{}}
\nh
\notationgroup{Diameter, area and mean width in §§24--25 and Appendices G, H and J}
\nr{\ell,q,L,N,D}{Diameter, inradius, orbit diameter bound, curvature ceiling and bound for \(F/a\).}{bigdiam}
\nr{V,\mathcal A,\mathcal W}{Volume, area and total mean curvature \(\int h\dd\mu\).}{sec25}
\nr{R,S,\theta,\delta}{Mean support, maximum support, \(rx\), \(Rx-1\).}{oneslice}
\nr{\langle\cdot\rangle,x,y,k}{Surface average, \(\langle h\rangle,\langle s\rangle\) and \(1-xy\).}{sec25}
\nr{K,r,K_{-r}}{Gauss curvature, §25 radius \(0.2752\), inner body.}{oneslice}
\nr{\mathcal J,\Phi_\sigma,\lambda_i}{\(V-\mathcal A/2+\Phi_\sigma(\mathcal W)\), width correction and slope in row \(i\).}{mw:def}
\nr{\mathcal J_*,Z_*,w_i}{In G, corrected functional, \(\max(\mathcal W,\mathcal A/4)\) and slope.}{ext:switch}
\nr{p,N_*,r,L_0}{In G, \(\sigma-15,\ 2.234,\ 0.2413,\ 10780\), respectively.}{ext:diam}
\nr{p,N_*,r,L_0}{In H, \(\sigma-12,\ 2.56,\ 0.2149,\ 6095\), respectively.}{br:scale}
\nr{\mathcal J_{12},Z_{12}}{In H, corrected functional and \(\max(\mathcal W,\mathcal A/3)\).}{br:rows}
\nr{\eta,\psi,T_d}{Height, tent weight and curvature tests in H.}{br:height}
\nr{N(\tau),D(\tau),X_0}{In J, curvature ceiling and bound for \(F/a\) from the diameter of the slice, barrier constant.}{nw:barlem}
\nr{\mathcal J,Z,w}{In J, corrected functional, \(\max(\mathcal W,\mathcal A/4)/(4\pi)\) and slope.}{nw:J}
\nr{c_*,P_s}{Kernel norm squared and transverse perimeter in J.}{nw:circle}
\nr{W_*,C_*}{Normalized speed bound in the mean and correction to the diameter test.}{nw:local}
\nr{\mathcal B,L,G_1,G_2,c_2}{In J, local integrand, piecewise affine minorant, two gains and variance constant.}{nw:large}
\nr{U,N_+,D_+,r(U)}{Diameter ceiling, curvature bound, bound for \(F/a\) and lower radius on a box.}{nw:radius}
\nr{\alpha,t,e,z}{In J, level, mixing fraction and coefficients of the support and tent tests.}{nw:point}
\nr{\mu,w',\nu}{Area coefficient, width slope and Gauss curvature multiplier in the active branch.}{nw:bad}
\nr{\mathcal V,\lambda_1,m_*}{Weighted variance, Young parameter and lower support bound at small width.}{nw:var}
\notationgroup{Maximum-principle functions in §26}
\nr{F,w,\chi}{Speed \(H^\sigma\), curvature test and its degree \(\chi>0\).}{def:mpf}
\nr{\rho,\alpha}{Ratio \(a/b\) and derivative quotient \(-w_a/w_b\).}{def:mpf}
\nr{D_\alpha^2 f,B_\times}{Hessian on the fixed vector \((1,\alpha)\) and mixed coefficient in (26.1).}{def:hessian}
\nr{C_w,E_w,G_w}{Reaction coefficient and two gradient coefficients in the maximum test.}{eq:35}
\bottomrule
\end{tabularx}\par
\clearpage\endgroup
\CFwhere{Notation\enspace / \enspace Appendix K}\normaltext
\phantomsection\label{ki:replay}
\subhead{Notation in Appendix K}
\begingroup
\newcommand{\A}{\mathcal A}\newcommand{\W}{\mathcal W}\newcommand{\V}{\mathcal V}
\renewcommand{\av}[1]{\left\langle #1\right\rangle}
\begin{tabularx}{\linewidth}{@{}p{.235\linewidth}X@{}}
\toprule
\(p=\sigma,\rho\)& Power of the curvature sum and exponent \(1-1/p\).\\
\(s,h,F,K\)& Support, normalized half sum of curvatures, \(h^p\), Gauss curvature.\\
\(\av{\cdot},[\,\cdot\,]\)& Probability means over surface area and round normals.\\
\(R,x,y,Z\)& Mean support, area mean of \(h\), \(3V/\A\), active size parameter on page~\pageref{ki:reduction}.\\
\(r,q\)& Strict rolling radius and radius of the chosen ball. The latter is unconstrained on the area branch and at small size.\\
\(\ell,L,A_c\)& Diameter, inner diameter and inner surface area. In the orbit argument \(L\) denotes a global diameter bound.\\
\(P,d,J_*\)& Transverse offset of the axis, axial offset of the midpoint, total transverse contact weight.\\
\(v,w_s,\mathsf k\)& Sectional support, sectional curvature radius, angular averaging density in K.4--K.6.\\
\(B,u,T_B\)& Upper height bound, \(s-q\) and its tent weight in K.7--K.8. In sections of a body \(u\) is measured axially from its midpoint.\\
\(\delta,k,\V\)& Deficits \(Rx-1,1-xy\) and weighted support variance.\\
\(w,w'\)& Slope of \(\Phi\) and the coefficient of \(\W'\) in the variation.\\
\bottomrule
\end{tabularx}
\endgroup
\subhead{Replaying the intermediate interval}
From the directory containing \texttt{main.tex}, use Python 3.12 with assertions enabled. The first three commands use \texttt{python-flint==0.8.0}. The last uses only the standard library.
\begin{verbatim}
python3 anc/k/verify.py --jobs 4
python3 anc/k/verify.py --bits 176 --jobs 4
python3 anc/k/second.py --jobs 4
python3 -S anc/k/rational.py --jobs 4
\end{verbatim}
Read the profile coefficients as exact decimals and the stored floating-point width data as binary values. Both Arb precisions give the counts in §\ref{ki:cert}. The supplementary scalar check verifies 76\,874 calls. The rational run may split boxes differently. The programs share the geometric argument. The calculations do not check the derivation of the inequalities.

\trail{\go{ki:geometry}{Coverage}\qquad\go{ki:arith}{Arithmetic}\qquad\go{cfprog:29}{Programs}}
\clearpage\CFwhere{References\enspace / \enspace Literature}
\phantomsection\label{refs}\addcontentsline{toc}{section}{References}
\providecommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begingroup\fontsize{10.8}{13.35}\selectfont

\endgroup
\clearpage\CFwhere{Program sources}\CFnormal
\phantomsection\section*{Program sources}\label{sources:prog}\addcontentsline{toc}{section}{Program sources}
\noindent Paths refer to the source archive accompanying this edition. The runtime baseline is Python 3.12.16 with assertions enabled. Use a copy for scripts that write files. Unless specified, inputs are constants and formulas in the source, arithmetic in proof scripts is exact except for the interval arithmetic in [Prog 23], [Prog 24] and the Arb programs for K, and output is written to the terminal. Records are relative to \texttt{anc/} unless a figure is named. See \texttt{anc/README.yaml} for details.
\par\CFtag{Reading the roles.} Only entries marked \emph{Part of the proof} can supply a required finite calculation. Independent checks are supplementary. Illustrations and explorations use approximate values where appropriate. A driver runs other tests.
\par Run commands from the directory containing \texttt{main.tex}.
For [Prog 1]--[Prog 10] and [Prog 15]--[Prog 17] use the standard library with assertions enabled. Only the two numerical error columns of the ellipsoid example allow rounding differences.
\begingroup\setlength{\parskip}{3pt}\raggedright
\CFprogram{1}{verify.py}{Part of the proof}{Expand the rational expressions for the chosen entropy profile and certify the required Bernstein signs in Appendix A.}{\texttt{python3 anc/verify.py}\par Record\enspace \texttt{verification.log}\enspace $\cdot$\enspace\CFuse{app:cert}{See the calculation}}
\CFprogram{2}{sturm.py}{Independent check}{Count real roots on the prescribed intervals with exact Sturm chains for the profile comparisons.}{\texttt{python3 anc/sturm.py}\par Record\enspace \texttt{sturm.log}\enspace $\cdot$\enspace\CFuse{app:cert}{See the calculation}}
\CFprogram{3}{graph\_check.py}{Part of the proof}{Check the interpolation and matrix bounds by exact arithmetic on the stated pieces.}{\texttt{python3 anc/graph\_check.py}\par Record\enspace \texttt{graph\_check.log}\enspace $\cdot$\enspace\CFuse{app:cert}{See the calculation}}
\CFprogram{4}{audit.py}{Part of the proof}{Verify the barrier comparisons, scalar bounds and identities in the alternative variation calculation.}{\texttt{python3 anc/audit.py}\par Record\enspace \texttt{audit.log}\enspace $\cdot$\enspace\CFuse{app:cert}{See the calculation}}
\CFprogram{5}{sharp.py}{Part of the proof}{Check the endpoint and interior comparisons for the optimal matrix bound.}{\texttt{python3 anc/sharp.py}\par Record\enspace \texttt{sharp.log}\enspace $\cdot$\enspace\CFuse{app:cert}{See the calculation}}
\CFprogram{6}{barrier\_mpf.py}{Part of the proof}{Verify the rational polynomial signs in the MPF obstruction at and above 11/2 and the comparison through five.}{\texttt{python3 anc/barrier\_mpf.py}\par Record\enspace \texttt{barrier\_mpf.log}\enspace $\cdot$\enspace\CFuse{mpf:bar}{See the calculation}}
\CFprogram{7}{powers.py}{Independent check}{Check contact coefficients, pinching and the rate identities for variable powers. The evolution and limiting arguments are analytic.}{\texttt{python3 anc/powers.py}\par Record\enspace \texttt{powers.log}\enspace $\cdot$\enspace\CFuse{sec16}{See the calculation}}
\CFprogram{8}{interval.py}{Part of the proof}{Certify the barrier and entropy signs on the closed interval from 5 to 301/50 by exact rational arithmetic.}{\texttt{python3 anc/interval.py}\par Record\enspace \texttt{interval.log}\enspace $\cdot$\enspace\CFuse{certH}{See the calculation}}
\CFprogram{9}{large.py}{Part of the proof}{Verify the scalar inequalities used for the diameter and volume argument in §§24--25 and Appendix F.}{\texttt{python3 anc/large.py}\par Record\enspace \texttt{large.log}\enspace $\cdot$\enspace\CFuse{sec24}{See the calculation}}
\CFprogram{10}{margins.py}{Independent check}{Repeat eight tight comparisons by rational arithmetic, retaining the directions of the one-sided bounds.}{\texttt{python3 anc/margins.py}\par Record\enspace \texttt{margins.log}\enspace $\cdot$\enspace\CFuse{app:margins}{See the calculation}}
\CFprogram{11}{contact.py}{Illustration}{Numerically locate a sign change for the MPF comparison. No sharp threshold follows from this calculation.}{\texttt{python3 anc/contact.py}\par Record\enspace \texttt{contact.log}\enspace $\cdot$\enspace\CFuse{mpf:num}{Figure context}}
\CFprogram{12}{ellipsoid.py}{Illustration}{Approximate the entropy variation by quadrature on ellipsoids with NumPy 2.3.5. The errors are numerical diagnostics.}{\texttt{python3 anc/ellipsoid.py}\par Record\enspace \texttt{ellipsoid.log}\enspace $\cdot$\enspace\CFuse{teil12}{Figure context}}
\CFprogram{13}{replay.py}{Driver}{Check twelve exact logs and two examples. Run [Prog 10], [Prog 17], [Prog 19], [Prog 20] and [Prog 22] through [Prog 28] separately.}{\texttt{python3 anc/replay.py --examples}\par Record\enspace \texttt{standard output}\enspace $\cdot$\enspace\CFuse{certcode}{See the calculation}}
\CFprogram{14}{figures.py}{Illustration}{Rebuild nine TikZ drawings. Use a copy to preserve the original figures.}{\texttt{python3 anc/figures.py}\par Record\enspace \texttt{fig-*.tex}\enspace $\cdot$\enspace\CFuse{firstmode}{Figure context}}
\CFprogram{15}{identities.py}{Independent check}{Check the barrier, deficit, coarea and variance identities.}{\texttt{python3 anc/identities.py}\par Record\enspace \texttt{identities.log}\enspace $\cdot$\enspace\CFuse{bigdiam}{See the calculation}}
\CFprogram{16}{scale\_bars.py}{Illustration}{Rebuild the 68 bars from [Prog 9]. Only the plot rounds down.}{\texttt{python3 anc/scale\_bars.py}\par Record\enspace \texttt{bars.tex}\enspace $\cdot$\enspace\CFuse{fig:scale}{Scale margins}}
\CFprogram{17}{cross20.py}{Independent check}{Verify the margins and exclude the rectangles by trisection.}{\texttt{python3 anc/cross20.py}\par Record\enspace \texttt{cross20.log}\enspace $\cdot$\enspace\CFuse{mw:scale}{See the calculation}}
\CFprogram{18}{extension.py}{Part of the proof}{Check the bounds and rectangles in Appendix G with exact fractions. For [Prog 18] through [Prog 22], python-flint is optional.}{\texttt{python3 anc/extension.py}\par Record\enspace \texttt{extension.log}\enspace $\cdot$\enspace\CFuse{ext:boxes}{Rectangle rules}}
\CFprogram{19}{cross15.py}{Independent check}{Trisect and verify all leaf areas for the area and width tests.}{\texttt{python3 anc/cross15.py}\par Record\enspace \texttt{cross15.log}\enspace $\cdot$\enspace\CFuse{ext:finish}{Final comparison}}
\CFprogram{20}{audit15.py}{Independent check}{Use Bernstein coefficients, four-way splits and exact minima of the tangent tests at the corners.}{\texttt{python3 anc/audit15.py}\par Record\enspace \texttt{audit15.log}\enspace $\cdot$\enspace\CFuse{ext:finish}{Final comparison}}
\CFprogram{21}{bridge.py}{Part of the proof}{Verify the polynomial bounds and all 37 starting domains for the closed interval from 12 to 15.}{\texttt{python3 anc/bridge.py}\par Record\enspace \texttt{bridge.log}\enspace $\cdot$\enspace\CFuse{br:tests}{Rectangle rules}}
\CFprogram{22}{check12.py}{Independent check}{Recompute the coefficients by binomial expansion and check the cover by trisection.}{\texttt{python3 anc/check12.py}\par Record\enspace \texttt{check12.log}\enspace $\cdot$\enspace\CFuse{br:finish}{Finite checks}}
\CFprogram{23}{entropy61.py}{Part of the proof}{Verify the barrier, the diameter test and the entropy signs of Appendix I on 95 closed intervals from 5.45 to 6.3. Data are in \texttt{entropy61.json}. Needs mpmath.}{\texttt{python3 anc/entropy61.py anc/entropy61.json 5.45 6.3}\par Record\enspace \texttt{entropy61.log}\enspace $\cdot$\enspace\CFuse{en:cert}{See the calculation}}
\CFprogram{24}{narrow.py}{Part of the proof}{Check all 108 intervals from 8.75 to 12. NumPy suggests tests and Arb verifies them. Requires python-flint and NumPy.}{\texttt{python3 anc/narrow.py --jobs 4}\par Record\enspace \texttt{narrow.log}\enspace $\cdot$\enspace\CFuse{nw:run}{See the calculation}}
\CFprogram{25}{check61.py}{Independent check}{Repeat the polynomial signs of [Prog 23] with Sturm sequences. Needs SymPy. The scalar constants are not repeated.}{\texttt{python3 anc/check61.py anc/entropy61.json}\par Record\enspace \texttt{check61.log}\enspace $\cdot$\enspace\CFuse{en:cert}{See the calculation}}
\CFprogram{26}{check96.py}{Numerical comparison}{The command checks one interval with NumPy. See the README for the two other runs in the log. This floating-point comparison is illustrative.}{\texttt{python3 anc/check96.py 9.6 9.62}\par Record\enspace \texttt{check96.log}\enspace $\cdot$\enspace\CFuse{nw:run}{See the calculation}}
\CFprogram{27}{constants61.py}{Independent check}{Verify the scalar bounds in Appendix I using Arb, a finer lower sum and a rescaled reaction test. Requires python-flint.}{\texttt{python3 anc/constants61.py}\par Record\enspace \texttt{constants61.log}\enspace $\cdot$\enspace\CFuse{en:cert}{See the calculation}}
\CFprogram{28}{recheck.py}{Independent check}{Check the quadratic barrier on 33 intervals by exact polynomial root counts and verify the kernel norm and cap identity. Requires SymPy and \texttt{narrow.log}.}{\texttt{python3 anc/recheck.py}\par Record\enspace \texttt{recheck.log}\enspace $\cdot$\enspace\CFuse{nw:barlem}{Barrier}}
\endgroup
\clearpage\CFwhere{Program sources\enspace / \enspace Appendix K}\normaltext
\subhead{The certificate for \(6.3\le\sigma\le8.75\)}
All records below are in \texttt{anc/k/}. For the first implementation and its scalar cross-check install \texttt{python-flint==0.8.0}. The rational implementation uses only Python 3.12. Run the commands from the directory containing \texttt{main.tex}.
\begingroup\raggedright
\CFprogram{29}{k/verify.py}{Part of the proof}{Check all 19 closed intervals with Arb, including the geometric cover, the coefficient tests and the width witnesses. Inputs are \texttt{barriers.json} and \texttt{certs/*.json}.}{\texttt{python3 anc/k/verify.py --jobs 4} and repeat with \texttt{--bits 176}.\par Records\enspace \texttt{check112.log}, \texttt{check176.log}\enspace $\cdot$\enspace\CFuse{ki:cert}{Coverage}}
\CFprogram{30}{k/bernstein.py}{Part of the proof}{Rational polynomial arithmetic and Bernstein checks used by the verifier.}{Module used by \CFprog{29}. See the same two records.\quad\CFuse{ki:bar}{Profile}}
\CFprogram{31}{k/second.py}{Independent check}{Check the one-variable inequalities of the width witnesses with a second scalar argument. The geometric cover is shared.}{\texttt{python3 anc/k/second.py --jobs 4}\par Record\enspace \texttt{second.log}\enspace $\cdot$\enspace\CFuse{ki:scalar}{Scalar estimates}}
\subhead{Which calculations share inputs?}
The verifier and its polynomial module check closed rectangles of powers and geometric parameters. The 112-bit and 176-bit runs use the same code. The second scalar argument changes the one-variable estimate. For the separate rational implementation see the next page.
\vfill\trail{\go{ki:bar}{Barrier}\qquad\go{ki:cert}{Counts}\qquad\go{ki:replay}{Commands}}
\clearpage\CFwhere{Program sources\enspace / \enspace Cross-checks for K}
\subhead{Rational enclosures and local checks}
\CFprogram{32}{k/rational.py}{Independent check}{Recompute the profiles, geometry, box coverage and scalar signs using directed rational enclosures and the stored input data.}{\texttt{python3 -S anc/k/rational.py --jobs 4}\par Record\enspace \texttt{rational.log}\enspace $\cdot$\enspace\CFuse{ki:arith}{Arithmetic}}
\CFprogram{33}{k/dyadic.py}{Independent check}{Provide integer endpoints, rational-power enclosures and elementary function bounds to the second implementation.}{Module used by \CFprog{32}. See \texttt{rational.log}.\quad\CFuse{ki:arith}{Enclosures}}
\CFprogram{34}{k/example.py}{Illustration}{Replay one width box with unrounded inputs and its sixteen corner tests.}{\texttt{python3 anc/k/example.py}\par Record\enspace \texttt{example.log}\enspace $\cdot$\enspace\CFuse{ki:worked}{Width box}}
\CFprogram{35}{k/algebra.py}{Independent check}{Test the axial offset example, angular derivatives and selected polynomial identities.}{\texttt{python3 -S anc/k/algebra.py}\par Record\enspace \texttt{algebra.log}\enspace $\cdot$\enspace\CFuse{ki:contact}{Centers}}
\CFprogram{36}{k/negative.py}{Consistency check}{Require rejection of six deliberately corrupted inputs in memory. This diagnostic is not used to exclude a geometric box.}{\texttt{python3 -S anc/k/negative.py}\par Record\enspace \texttt{negative.log}\enspace $\cdot$\enspace\CFuse{ki:arith}{Implementation}}
\endgroup
\subhead{What a successful run establishes}
The three complete runs check the stored finite cover with 19 power intervals and 1\,433 size rows. Each must terminate without an unresolved box. The counts for the geometric subdivisions can differ between implementations. The common conclusion is that the necessary inequalities cannot hold on a nonspherical extremal slice. The passage from that statement to convergence uses compactness, the one-sided derivative argument and the equality case in §\ref{ki:cert}.
\vfill\trail{\go{th:A}{Main result}\qquad\go{proof:A}{Proof of A}\qquad\go{inter}{Intermediate powers}\qquad\go{credits}{Contributions}}
\end{document}

%% file: appendices.tex
\clearpage\CFwhere{A.1\enspace / \enspace Rational certificates}\mathtext
\appendix
\section{Rational certificates and the optimal matrix bound}\label{app:cert}

\newcommand{\appendixstep}[2]{\flag{\thesubsection}{#1}\resumeat{#2}}
\newcommand{\kap}[3]{\flag{\thesubsection}{#2}\subsection{#3}\label{teil#1}}
\renewcommand{\variante}[2]{\subsubsection{#2}\label{var:#1}}

\mathtext
\compacttext\subsection{Sign checks with rational coefficients}\label{teilA1}

The algebraic verification of \eqref{eq:7} is independent of the surface. We give all details so that the crucial signs can be checked without a numerical ODE solver.

For $d=1-2x$ consider the four polynomials
\[
 \begin{aligned}
  \Pi_1 &= P_6(x)(1-2x+2x^2)-5,\\
  \Pi_2 &= \big\{d[g(x)Y'(x)-5Y(x)]+2Y(x)^2\big\}/x^2,\\
  \Pi_3 &= d[g(x)Y'(x)+5(1-Y(x))]+2(1-Y(x))^2,\\
  \Pi_4 &= Y'(x).
 \end{aligned}
\]
In $\Pi_2$ the constant and linear coefficients of the numerator vanish. Indeed, $Y=6x-6.5x^2+O(x^3)$ and $g=5x-6.5x^2+O(x^3)$. The leading term of the numerator is $(72-11\cdot6.5)x^2=x^2/2$. Divide $[0,29/100]$ into four equal subintervals. For each subinterval $[l,r]$ and each polynomial $P$ of degree $m$, write
\[
           P(l+(r-l)t)=\sum_{j=0}^m a_jt^j,\qquad
           \beta_i=\sum_{j=0}^i a_j\frac{\binom ij}{\binom mj}.
\]
The $\beta_i$ are the Bernstein coefficients, since
\[
           P(l+(r-l)t)=\sum_{i=0}^m \beta_i\binom mi t^i(1-t)^{m-i}.
\]
To see this, substitute $\beta_i$, interchange the sums and use the identity $\binom mi\binom ij=\binom mj\binom{m-j}{i-j}$. The contribution of $a_j$ then becomes $a_jt^j(t+(1-t))^{m-j}$. The basis functions are nonnegative and sum to one. The table gives strict lower bounds, rounded down, valid on all four subintervals.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Polynomial & Degree & Coefficients & Lower bound\\
\midrule
$\Pi_1$ & 5 & 24 & $0.001$\\
$\Pi_2$ & 8 & 36 & $0.009$\\
$\Pi_3$ &10 & 44 & $0.007$\\
$\Pi_4$ & 4 & 20 & $0.18$\\
\bottomrule
\end{tabular}
\end{center}
\zwi{Verification of the numerical constants.}
The program \texttt{verify.py} \CFprog{1} computes the Bernstein coefficients of the four polynomials after subtracting the tabulated lower bounds. For $\pi$ it suffices to use $\pi<22/7$, and for $\sqrt3$ to use $\sqrt3>1.73$. For the exponential in \eqref{eq:17}, we evaluate the Taylor series at $0.32$ through degree eight and bound the remainder from above by a geometric series. Section~\ref{teilA3} verifies the bound $5/24$ from Section~\ref{teil15} by direct calculation. A zero endpoint coefficient is admissible if strict positivity is required only in the interior and all other coefficients are positive.

\back{bar}{the barrier in Section 3}
\kap{A2}{Entropy certificate}{Exact sign checks for degree twenty}

\zwi{Reaction terms.}
Set ${\varepsilon}=1-d$, $z=1-d^2$ and $j=0.00072-0.015{\varepsilon}$. For $d\ge0.952$ we have $G=j/{\varepsilon}$. As a second check of the middle inequality in \eqref{eq:22} and the first in \eqref{eq:29}, we use
\[
 \begin{aligned}
 H_G&=(580-419{\varepsilon})^7-(3.76)^{35}\,581^7 {\varepsilon}^2j^5,\\
 H_4&=(6-S)d^2{\varepsilon}-P_*[10d^2{\varepsilon}+9({\varepsilon}-j)] .
 \end{aligned}
\]
For $H_G$ the partition points are $0.952$, $0.976$, $0.982$, $0.985$, $0.988$ and $1$. All Bernstein coefficients are positive. For $H_4$ on $[0.989,1]$ their signs in increasing index order are $0,+,+,+,+$. Indeed, dividing $H_G\ge0$ by $(581{\varepsilon})^7$ gives precisely the inequality in \eqref{eq:22} raised to the fifth power and multiplied by $(3.76)^{35}$. Moreover, $H_4={\varepsilon}B_*(d)$. In passing back to the original inequalities, we have ${\varepsilon}>0$.

\zwi{Gradient terms.}
Subdivide the interval at $0.7$, $0.806$, $0.952$, $0.984$ and $0.989$. On the first five pieces write $P=U/V$, where
\[
  T=\begin{cases}1&\text{pieces 1 to 3},\\ \varepsilon&\text{pieces 4 and 5},\end{cases}\quad
  N=(6-S)T,\quad U=d^2N,\quad V=10d^2T+9T(1-G).
\]
On each piece the polynomial formulas extend to both endpoints. Here $T(1-G)$ equals either $1$ or ${\varepsilon}-j$. At $d=0.952$ we have $j=0$, so $U,V$ are scaled by the same factor. Thus the quotient $P$ is well defined. At the partition points we take one-sided derivatives. On the last piece set $N=U=P_*$ and $V=1$. On all pieces let $J=2NV$. Using the subscript $d$ for ordinary differentiation with respect to $d$, set
\[
 L=\begin{cases}
 2SV^2-z[J+d(N_dV-NV_d)] & \text{pieces 1 to 5},\\
 2d^2S & \text{piece 6},
 \end{cases}\quad
 \mathcal R=(1-S)(d^2J+L)-dzS_dNV .
\]
Since $\frac{\mathrm{d}d}{\mathrm{d}u}=z/(2d)$, we have $P'/P=z/d^2+z(N_dV-NV_d)/(2dNV)$ on the first five pieces. Thus $L=Jd^2\ell$ there. On piece 6 we have $\ell=S/P_*$ because $P=P_*$, so again $L=Jd^2\ell$. Equation \eqref{eq:26} gives $\mathcal R=Jd^2R_f$ throughout.
For ${\mathfrak d}=\pm d$ and $Z=1+{\mathfrak d}$ form the polynomials
\[
 \begin{aligned}
  A_0 &= Z(380U+2SV)+2{\mathfrak d}V(18S-25),\\
  B_0 &= JZ[2-{\mathfrak d}(27+18S)]+2\mathcal R,\\
  C_0 &= J+L,\qquad Q=8ZNA_0 C_0-B_0^2 .
 \end{aligned}
\]
These definitions give
\[
 A_0=ZV\mathcal A_i,\quad B_0=JZ\mathcal B_i,\quad C_0=J\mathcal C,\quad
 Q=J^2Z^2(4\mathcal A_i\mathcal C-\mathcal B_i^2).
\]
All denominators are positive for $0<d<1$.

\appendixstep{The shifted determinant}{The constant used in the rigidity argument is a strict lower bound. Subtracting it makes the remaining tests polynomial.}
\variante{shift}{The shifted determinant}
Proving $Q>0$ in the preceding formula would not suffice to establish \eqref{eq:33}. We subtract $\delta=1/10000$ from both diagonal entries of the matrix in \eqref{eq:33} and define
\[
 A_\delta=A_0-\delta ZV,\qquad C_\delta=C_0-\delta J,\qquad
 Q_\delta=8ZNA_\delta C_\delta-B_0^2.
\]
Since $J=2NV$ and $Z=1+{\mathfrak d}=2\xi$, Section~\ref{teilA2} gives
\[
 \begin{aligned}
 A_\delta&=ZV(\mathcal A_i-\delta),\qquad C_\delta=J(\mathcal C-\delta),\\
 Q_\delta&=J^2Z^2\left[4(\mathcal A_i-\delta)(\mathcal C-\delta)
                                      -\mathcal B_i^2\right].
 \end{aligned}                                                         \tag{A.1}\label{eq:A.1}
\]
In particular, the factor of four in the determinant formula for $Q_\delta$ arises because the mixed term in \eqref{eq:27} is $\mathcal B_i l_iZ_i$. For $0<d<1$ the quantities $Z,V,J$ are positive. Setting $a_\delta=\mathcal A_i-\delta$ and $c_\delta=\mathcal C-\delta$ and completing the square for $a_\delta>0$ gives
\[
 a_\delta l^2+\mathcal B_i l z+c_\delta z^2=
 a_\delta\left(l+\frac{\mathcal B_i}{2a_\delta}z\right)^2+
 \frac{Q_\delta}{4a_\delta J^2 Z^2}\,z^2.
\]
Thus $A_\delta>0$ and $Q_\delta>0$ suffice to prove the claim. We also check $C_\delta$.

\zwi{Computational procedure.}
For each piece and each choice of sign the calculation is finite and takes place in $\mathbb Q$. Construct $S,N,U,V$ as in Section~\ref{teilA2}, then form $J,L,\mathcal R$ and finally $A_0,B_0,C_0$. Only then subtract the diagonal shift. Compute the Bernstein coefficients of $A_\delta,C_\delta,Q_\delta$ on the intervals in Section~\ref{teilA3}. Explicitly, for $\mathsf P(d)=\sum_{k=0}^m \mathsf P_k d^k$ on $[l,r]$ the binomial theorem gives
\[
 \beta_i=\sum_{j=0}^i \frac{\binom ij}{\binom mj}
             (r-l)^j\sum_{k=j}^m\binom kj \mathsf P_k l^{k-j}.
\]
This formula yields the bounds in the following table without a root search. Among these three polynomials the only zero coefficient occurs at the right endpoint for $d=1$, ${\mathfrak d}=-d$. Clearing denominators in \eqref{eq:A.1} is reversible only for $d<1$.

\info{\textbf{Dependencies.}
The derivation of \eqref{eq:33} from \eqref{eq:30} and \eqref{eq:31} via \eqref{eq:A.1} requires no geometric bound on $h$. The bound on $h^7G$ in \eqref{eq:22} enters only in the estimate of the reaction term in \eqref{eq:34}. Section~\ref{teilA5} gives the sharp matrix estimate used in the coefficient of $\mathcal D$.}

\back{eq:33}{the matrix inequality}
\kap{A3}{Two exact checks}{A finite check in the Bernstein basis}

We compute the Bernstein representations from Section~\ref{teilA1} for $S,N,V,C_\delta$ and for $A_\delta,Q_\delta$ with both signs of ${\mathfrak d}$. Only the first piece is further divided into four equal subintervals for this check. The table gives the degrees of the three key polynomials from Section~\ref{teilA2}.

\begin{center}
\begin{tabular}{clrrrc}
\toprule
Piece & Range of $d$ & $A_\delta$ & $C_\delta$ & $Q_\delta$ & Subintervals\\
\midrule
1 & $[0,\,0.7]$         & 4 & 6 & 14 & 4\\
2 & $[0.7,\,0.806]$   & 3 & 5 & 10 & 1\\
3 & $[0.806,\,0.952]$ & 3 & 4 &  8 & 1\\
4 & $[0.952,\,0.984]$ & 4 & 6 & 12 & 1\\
5 & $[0.984,\,0.989]$ & 4 & 7 & 14 & 1\\
6 & $[0.989,\,1]$       & 2 & 3 &  8 & 1\\
\bottomrule
\end{tabular}
\end{center}
All coefficients checked here are positive except for the last coefficient of $Q_\delta$ for ${\mathfrak d}=-d$ on the sixth piece. It vanishes at the excluded endpoint $d=1$. The strict determinant inequalities therefore hold on both sides of each interior partition point and throughout $0<d<1$.

\zwi{Reproducibility.}
The program \texttt{verify.py} \CFprog{1} contains the polynomial operations, the conversion to the Bernstein basis and all subintervals. The file \texttt{verification.log} records the output. The program checks 124 coefficients for the barrier, 45 for the reaction terms and 442 for the construction of the entropy and its gradient terms. Of the 611 coefficients, 609 are positive and two vanish. The program explicitly requires the two zeros to occur at their prescribed indices.

\zwi{Numerical bounds for Section~\ref{teil9}.}
For ${\varepsilon}_*=696/49493$, reduction to lowest terms gives
\[
 J({\varepsilon}_*)=\frac{14421210073978362507}{1962195942737211015625000000000000000000}.
\]
Denote the numerator and denominator of this fraction by $N_*,D_*$, respectively. Integer multiplication gives $250\cdot94^{35}N_*<249\cdot25^{35}D_*$, $10000\cdot2800^{35}N_*^6<7049D_*^6$ and $141\cdot432^{30}<200\cdot427^{30}$. Hence
\[
   (94/25)^{35}J({\varepsilon}_*)<249/250,\qquad
   2800^{35}J({\varepsilon}_*)^6<\frac{7049}{10000}<\frac{141}{200}<\left(\frac{427}{432}\right)^{30}.
\]
Even without the second calculation, \eqref{eq:21} and the first bound in \eqref{eq:22} give $h^7G\le(M/3.76)^7<2800/(3.76)^6$. Together with
\[
    18(1-2800/(3.76)^6)=\frac{3530267469}{21558430658}>\frac4{25}
\]
this would yield the weaker bound $E'\le-4E/25$, which also suffices for rigidity.

To test sensitivity, replace the parameter in $J$ alone, changing $\alpha_G$ to $0.000721$. The first expression then exceeds one even at the original ${\varepsilon}_*$. The estimate involving $3.76$ in \eqref{eq:22} uses the exact value $0.00072$.

\appendixstep{Lower bounds from coefficients}{We record the exact bounds used to test the two diagonal entries and the determinant.}
\variante{minima}{Coefficient bounds for the matrix estimate}
The summation formula on p.\,\pageref{var:shift} gives the following strict bounds for the shifted polynomials. The last column takes only positive coefficients into account.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrrc@{}}
\toprule
Polynomial & Total & Positive & Zero & Lower bound\\
\midrule
$A_\delta$ & 82 & 82 & 0 & $4$\\
$C_\delta$ & 58 & 58 & 0 & $8/100$\\
$Q_\delta$ & 234 & 233 & 1 & $5/100000$\\
\bottomrule
\end{tabular}
\end{center}
For $C_\delta$ a single calculation per piece suffices, since the polynomial is independent of the sign of ${\mathfrak d}$. The remaining 68 of the 442 coefficients belong to $S,N,V$ and are all positive.

\zwi{The twelve determinant checks.}
For each piece, denote the least positive Bernstein coefficient of $Q_\delta$ by $b_{\min}^+$. The table gives $\lfloor 10^6 b_{\min}^+\rfloor$. For the first piece we take the minimum over all four subintervals.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}crr@{}}
\toprule
Piece & ${\mathfrak d}=-d$ & ${\mathfrak d}=+d$\\
\midrule
1 & $613\,947\,160$ & $4\,615\,744\,430$\\
2 & $240\,176\,452\,307$ & $447\,134\,616\,986$\\
3 & $196\,448\,483\,546$ & $706\,114\,108\,221$\\
4 & $597$ & $3067$\\
5 & $59$ & $73$\\
6 & $109\,197$ & $899\,539$\\
\bottomrule
\end{tabular}
\end{center}
On the sixth piece with ${\mathfrak d}=-d$ the omitted final coefficient vanishes. All others are positive. At each parameter value below the right endpoint, at least one of the remaining Bernstein basis functions has positive weight. Thus $Q_\delta$ is positive throughout the required range. Together with \eqref{eq:A.1} this proves \eqref{eq:33}. \hfill$\square$

\zwi{A second calculation for the barrier.}
We can also recover the Bernstein coefficients of the four polynomials in Section~\ref{teilA1} from their values. On each quarter of the interval, for degree $m$ use the interior parameter values $t=j/(m+2)$, $1\le j\le m+1$. The linear system with entries $\binom mi t^i(1-t)^{m-i}$ is invertible, since a polynomial of degree at most $m$ with $m+1$ distinct roots vanishes identically. Before subtraction of the comparison bounds, Gaussian elimination over the rationals in \texttt{audit.py} \CFprog{4} gives the minima
\[
 0.0011752056,\quad 0.00960147\ldots,\quad
 0.00715232\ldots,\quad 0.1888089 .
\]
The exact fractions in \texttt{audit.log} confirm all bounds in Section~\ref{teilA1}.

\appendixstep{Counting roots by Sturm sequences}{The second calculation checks signs by ruling out interior roots after removing factors at the endpoints.}
\variante{sturm}{An independent check using Sturm sequences}
A second calculation in \texttt{sturm.py} \CFprog{2} checks the signs of the rational functions directly. It uses neither the code in \texttt{verify.py} \CFprog{1} nor the polynomials expanded there.

\zwi{Setup.}
Factor out $W$ pointwise and write $J_f=f''/W=S'+S\ell$. For a fixed direction, let $l=l_i$, ${\mathfrak d}={\mathfrak d}_i$, $\xi=(1+{\mathfrak d})/2$ and set $w=l-(1-\xi)Z_i$, $v=l+\xi Z_i$. With $u_i=2l-w-v$, the calculations in Sections~\ref{teilA4} and \ref{teil11} give the following expressions before expansion
\[
\begin{aligned}
 T_i={}&l\left[(m-1)(mP+2S)l+(mS+2J_f)u_i
                   -\frac{(m-2)Sl+(S+J_f)u_i}{\xi}\right],\\
 U_i={}&2wv-2(1-\xi)v^2/\xi+
            [(m+3)l+(1+\ell)u_i]\,{\mathfrak d}v/\xi .
\end{aligned}
\]
Here we set $m=20$. To compare with Section~\ref{teilA4}, take $x=\xi$, $y=1-x$, $t=xw$, $b_0=yv$ and $u_i=\nabla_i u$ there. Then $t/x^2+b_0/(xy)=(w+v)/x$ and $(xl-xt-yb_0)/(xy)={\mathfrak d}v/x$. Substituting $w+v=2l-u_i$ and $l=t+b_0$ gives precisely $T_i$ and $U_i$.

For $m=20$, evaluating $T_i-U_i$ at $(l,Z_i)=(1,0),(0,1),(1,1)$ gives precisely $\mathcal A_i,\mathcal C,\mathcal A_i+\mathcal B_i+\mathcal C$, respectively. The program verifies these identities in $\mathbb Q(d)$ and then subtracts $\delta=1/10000$ from both diagonal entries. It checks $\mathcal A_i-\delta$, $\mathcal C-\delta$ and $4(\mathcal A_i-\delta)(\mathcal C-\delta)-\mathcal B_i^2$.

\zwi{Counting roots.}
For the numerator and denominator of a rational function in lowest terms, remove the endpoint factors and record their multiplicities. Divide each remaining polynomial by its greatest common divisor with its derivative to obtain its square-free part $\mathsf P$. For nonconstant $\mathsf P$ form the sequence
\[
   \mathsf P_0=\mathsf P,\qquad \mathsf P_1=\mathsf P',\qquad
   \mathsf P_{j+1}=-\operatorname{rem}(\mathsf P_{j-1},\mathsf P_j)
\]
up to the last nonzero term. We may rescale the remainders by positive constants. The final term is constant because $\mathsf P$ is square-free. Consecutive terms have no common root. At a root of an interior term, its neighbors have opposite signs. Thus the number of sign changes is unchanged there. At a root of $\mathsf P$ it decreases by one as we pass from left to right, since $\mathsf P_1=\mathsf P'$ does not vanish there. We omit zeros when counting sign changes.

The difference between the counts at the two endpoints therefore gives the number of distinct interior roots. If neither numerator nor denominator has an interior root, evaluating the original function at the rational midpoint determines its sign on the entire open interval. We check the endpoint values separately.

\appendixstep{Root counts and endpoints}{The endpoint factors and the interior signs are checked separately.}
\subsubsection{Results of the second check}
The table gives the numbers of sign changes at the left and right endpoints for the numerator and denominator of $4(\mathcal A_i-\delta)(\mathcal C-\delta)-\mathcal B_i^2$ after reduction to lowest terms and removal of the endpoint factors. The rows correspond to the six pieces in the Bernstein check. In every case the difference is zero and the value at the midpoint is positive.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ccccc@{}}
\toprule
&\multicolumn{2}{c}{${\mathfrak d}_i=-d$}&\multicolumn{2}{c}{${\mathfrak d}_i=+d$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Piece & Numerator & Denominator & Numerator & Denominator\\
\midrule
1 & $7\to7$ & $3\to3$ & $7\to7$ & $2\to2$\\
2 & $4\to4$ & $2\to2$ & $5\to5$ & $1\to1$\\
3 & $2\to2$ & $2\to2$ & $2\to2$ & $1\to1$\\
4 & $6\to6$ & $3\to3$ & $5\to5$ & $3\to3$\\
5 & $9\to9$ & $4\to4$ & $7\to7$ & $4\to4$\\
6 & $1\to1$ & $0\to0$ & $2\to2$ & $0\to0$\\
\bottomrule
\end{tabular}
\end{center}

\zwi{Orders at the endpoints.}
At every interior partition point both one-sided values of the determinant function are strictly positive. For ${\mathfrak d}_i=-d$ on the last piece, it has a simple pole at $d=1$ and is positive on approach from the left. This corresponds to the simple zero of $Q_\delta$, since in Section~\ref{teilA2} we have $Z=1-d$ and $J$ is a positive constant on the last piece. The endpoint $d=1$ is excluded because $a>0$. Equality holds in the first line of \eqref{eq:29} for $0<d\le0.989$. On $[0.989,1]$ the only zero of $H_4$ is at the left endpoint.

\zwi{Further checks.}
The same procedure confirms the signs of the four barrier polynomials after subtraction of the stated bounds, the comparison with $G$ in \eqref{eq:22} and the positivity of $S,P,\mathcal A_i-\delta,\mathcal C-\delta$ for $0<d<1$. The profile $P$ has a double zero at the origin as a function of $d$. Both scripts also check the maximum of $J$ from Section~\ref{teil9}, the continuity of $P,S$ and the constants in the diameter argument.

The file \texttt{sturm.log} gives the full results of the Sturm check. All comparisons used in the proof employ only rational arithmetic. Both programs run on Python 3.8 or later without additional packages.

\info{\textbf{Scope of the certificates.}
Finite calculations verify the coefficient identities and signs. The text gives the geometric and analytic arguments using the standard results cited. The full proof has not been formalized in a proof assistant.}

\back{eq:33}{the entropy estimate}
\kap{A4}{Direct proof of the matrix bound}{Matrix bound by interpolation}

In Sections~\ref{teilA2} and \ref{teilA3} we shift the diagonal in the expanded polynomials. Here we start with the derivative of the integrand and the divergence term before expansion. We recover the required polynomials by interpolation and prove positivity using partial sums of their coefficients in the power basis.

\zwi{Initial data.}
Fix $0<d<1$ and a choice of sign. Set $x=(1\pm d)/2$, $y=1-x$ and $k=xy=K/H^2$. For the corresponding direction $i$ and $j\ne i$, write $l=l_i$ and $Z=Z_i$. Factoring out the homogeneous terms gives
\[
 t=\frac{\nabla_i A_{ii}}H=x(l-yZ),\qquad
 b_0=\frac{\nabla_i A_{jj}}H=y(l+xZ),\qquad
 g=t/x+b_0/y,\qquad u_i=2l-g .
\]
We have $t+b_0=l$, $g=\nabla_i\log K$ and $u_i=\nabla_i u$. The four independent components of the symmetric tensor $\nabla A$ split into two such pairs. Each of the two mixed components occurs in all three permutations of its indices.

\zwi{Direct contraction.}
For ${\mathcal I}=H^{20}f(u)$ and $J_f=f''/W$, differentiating with respect to $A$ using $u=2\log H-\log K-\log4$ gives
\[
 \dot{\mathcal I}=H^{19}(20f+2f')I-H^{20}f'A^{-1}.
\]
Since $D(A^{-1})[B]=-A^{-1}BA^{-1}$, in a principal frame we have
\[
  (\dv A^{-1})_i=-\sum_{m=1}^2\frac{\nabla_m A_{mi}}{\lambda_m\lambda_i}
      =-\frac1H\left(\frac{t}{x^2}+\frac{b_0}k\right).
\]
The second equality follows from the Codazzi equations. Applying the product rule to the two scalar factors in $\dot{\mathcal I}$, factoring out $H^{19}W$ and multiplying by $l$ gives
\[
 T=l\left[19(20P+2S)l+(20S+2J_f)u_i
       -\frac{20Sl+J_f u_i}{x}+S\left(\frac{t}{x^2}+\frac{b_0}k\right)\right].
\]
For the vector field $V$ from Section~\ref{teil11} we have $V_i/H^2=xl-xt-yb_0$. Differentiating $\log(H^{25}W/K)$ gives $25l+\ell u_i-g$. Since $b_0^2$ occurs three times in $|\nabla A|^2/H^2$, the gradient contribution is
\[
 U=\frac{l^2-t^2-3b_0^2+(25l+\ell u_i-g)(xl-xt-yb_0)}{k}.
\]
Substituting $t,b_0,g,u_i$ and collecting coefficients gives $q(l,Z):=T-U=\mathcal A_i l^2+\mathcal B_i lZ+\mathcal C Z^2$ as in \eqref{eq:28}. We can evaluate these formulas independently of the terms in \eqref{eq:28} and the choice of denominators in Section~\ref{teilA2}.

\appendixstep{Reconstructing the entries}{The preceding calculation evaluates each matrix directly. Polynomial interpolation recovers the entries before taking the determinant.}
\variante{interpol}{Interpolation and exact sign checks}
On each of the six pieces in Section~\ref{teilA3} write $P=A/B$. On the first three pieces take $A=(6-S)d^2$ and $B=10d^2+9$, and on pieces 4 and 5 take $A=(6-S)d^2{\varepsilon}$ and $B=10d^2{\varepsilon}+9({\varepsilon}-j)$ as in Section~\ref{teilA2}. On the last piece we have $A=139871303$ and $B=503995775$. All these quantities are positive in the interior. With $E_0=2dAB$, $z=1-d^2$ and ordinary derivatives with respect to $d$, we have
\[
 E_0\ell=2dSB^2-z(A_dB-AB_d),\qquad E_0J_f=ABz S_d+SE_0\ell .
\]
This follows from \eqref{eq:26} and $\dd d/\dd u=z/(2d)$.

\zwi{Polynomial degrees.}
The degrees of $A,B,S,E_0,E_0\ell,E_0J_f$ are at most $4,3,2,8,9,11$, respectively. For fixed $l,Z$, the degrees of $t,b_0$ are at most two and those of $g,u_i$ at most one. We have $x\mid t$, $y\mid b_0$ and $E_0P=2d A^2$. Thus $E_0 k$ clears all denominators in $q$. The term involving $E_0J_f u_i k$ has degree at most $11+1+2=14$. The term involving $(E_0\ell)u_i(xl-xt-yb_0)$ has degree at most $9+1+3=13$. All remaining terms have degree at most 14. With $\delta=1/10000$ define
\[
 \begin{aligned}
 \widetilde{a}_\delta&=E_0 k(q(1,0)-\delta),\quad \widetilde{c}_\delta=E_0 k(q(0,1)-\delta),\\
 \widetilde{b}_\delta&=E_0 k(q(1,1)-q(1,0)-q(0,1)).
 \end{aligned}
\]
It suffices to prove that $\widetilde{a}_\delta,\widetilde{c}_\delta$ and $4\widetilde{a}_\delta \widetilde{c}_\delta-\widetilde{b}_\delta^2$ are positive, since $E_0 k>0$ on the range in question.

\zwi{Reconstruction.}
After an affine change of variables mapping the subinterval onto $[0,1]$ with coordinate $r$, the 15 values at $r=j/17$, $1\le j\le15$, uniquely determine each of the three polynomials. Explicitly, let $v_j$ denote the sequence of values and set $\Delta v_j=v_{j+1}-v_j$. Then the required polynomial is
\[
 \sum_{m=0}^{14}\Delta^m v_1 \prod_{j=1}^m\frac{17r-j}{j}.
\]
At $r=k/17$ the product becomes $\binom{k-1}{m}$. Thus the sum is $((I+\Delta)^{k-1}v)_1=v_k$. This proves the formula and shows why the calculation covers the whole interval. We form the determinant only after reconstructing the polynomials.

\appendixstep{Partial sums and signs}{We can prove positivity even when individual coefficients have different signs.}
\variante{partial}{Positivity via partial sums}
From each of the three test polynomials in $r$ we first remove all factors of $r$ and $1-r$. We allow this operation at the left endpoint only on the first piece of the profile and at the right endpoint only on the last piece. For a polynomial $\mathsf P(r)=\sum_{j=0}^n \mathsf P_j r^j$ set $s_j=\sum_{m=0}^j \mathsf P_m$. The identity
\[
       \mathsf P(r)=(1-r)\sum_{j=0}^{n-1}s_j r^j+s_n r^n
\]
follows by comparing coefficients. If $s_j>0$ for all indices, then $\mathsf P$ is positive on $[0,1]$. Otherwise, replace $\mathsf P$ by the two polynomials $\mathsf P(r/2)$ and $\mathsf P((1+r)/2)$. Their coefficients of degree $j$ are $\mathsf P_j/2^j$ and $\sum_{m=j}^n\binom mj \mathsf P_m/2^m$, respectively. Thus every step is a finite calculation over the rationals.

\zwi{Results.}
For each sign the table gives the number of terminal subintervals on which the test succeeds for $\widetilde{a}_\delta,\widetilde{c}_\delta,4\widetilde{a}_\delta \widetilde{c}_\delta-\widetilde{b}_\delta^2$. Each entry is obtained by the bisection procedure above, stopping on each branch as soon as all partial sums are positive.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}crrrcrrr@{}}
\toprule
&\multicolumn{3}{c}{${\mathfrak d}_i=-d$}&&\multicolumn{3}{c}{${\mathfrak d}_i=+d$}\\
\cmidrule(lr){2-4}\cmidrule(lr){6-8}
Piece & $\widetilde{a}_\delta$ & $\widetilde{c}_\delta$ & $4\widetilde{a}_\delta \widetilde{c}_\delta-\widetilde{b}_\delta^2$ && $\widetilde{a}_\delta$ & $\widetilde{c}_\delta$ & $4\widetilde{a}_\delta \widetilde{c}_\delta-\widetilde{b}_\delta^2$\\
\midrule
1 &1&1&8 &&4&1&8\\
2 &1&1&1 &&1&1&1\\
3 &1&1&1 &&1&1&3\\
4 &2&3&10&&3&3&11\\
5 &1&1&5 &&1&1&5\\
6 &1&1&1 &&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
At the left endpoint of the first piece the orders of vanishing are $(3,3,6)$ for both directions. At the right endpoint of the last piece they are $(0,1,1)$ for ${\mathfrak d}_i=-d$ and $(1,1,2)$ for ${\mathfrak d}_i=d$. All other endpoint orders are zero. Thus the shifted matrix is positive definite for every $0<d<1$, including both one-sided values at the interior partition points. This proves \eqref{eq:33}. \hfill$\square$

\zwi{An upper bound on the possible improvement.}
For $d=98899/100000$ and ${\mathfrak d}_i=d$ we use the fifth piece of the profile. For $(l,Z)=(20,101)$ substitution into \eqref{eq:28} gives
\[
 \frac{188}{10^6}<
 \frac{400\mathcal A_i+2020\mathcal B_i+10201\mathcal C}{10601}
 <\frac{189}{10^6}<\frac1{5000}.
\]
In lowest terms the quotient is
\[
 \frac{2547127863162850460922900879680999891}
 {13532886673874622273595848564220000000000}.
\]
Thus doubling the constant in \eqref{eq:33} would make the estimate false. Section~\ref{teilA5} determines the optimal constant.

\back{eq:33}{the matrix comparison}
\kap{A5}{The optimal matrix bound}{The optimal lower eigenvalue bound}

We determine the largest constant in the matrix inequality \eqref{eq:33a}. We keep the profiles \eqref{eq:30}--\eqref{eq:32} and the variables $(l_i,Z_i)$ fixed and factor out $W$ as in \eqref{eq:27}. Number the six intervals from left to right with endpoints
\[
 (r_0,\ldots,r_6)=\frac{1}{1000}(0,700,806,952,984,989,1000).
\]
At each interior junction we include both one-sided values. The pair $(j,\pm)$ denotes the $j$th interval with ${\mathfrak d}_i=\pm d$.

\begin{CFproposition}{\hyperref[cf:proof:30]{The optimal matrix constant}}\label{cf:item:30}
\CFhyp{Consider the matrix inequality of Appendix A and its final profile junction. Let $r=r_5=989/1000$ and $\sharpQ=\lim_{d\uparrow r,\,{\mathfrak d}_i=d}Q_i$.}
\CFcon The sharp bound is
\[
 \min_{0<d<1,\,i}\lambda_{\min}(Q_i)
 =\sharpd=\lambda_{\min}(\sharpQ),\qquad
 \underbrace{\frac{1866427844}{10^{13}}}_{\lo}
 <\sharpd<
 \underbrace{\frac{1866427845}{10^{13}}}_{\hi}.
\]
Only the right endpoint of $(5,+)$ attains the minimum. If the junction values are omitted, $\sharpd$ is the infimum.
\end{CFproposition}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:30}
\CFproofhead{cf:item:30}{Proposition~\ref*{cf:item:30}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:certificates:396}
The endpoint comparison in \CFprog{5} determines which coefficient limits the matrix inequality.
\begingroup
We first clear denominators. In this section we use $d^2/P=U/V$ in place of the representation in Section~\ref{teilA2}. Set $\varepsilon=1-d$, $z=1-d^2$, ${\mathfrak d}={\mathfrak d}_i$ and $x=(1+{\mathfrak d})/2$. With $\alpha_G=9/12500$, $\beta_G=3/200$ from Section~\ref{teil9}, equation \eqref{eq:31} gives
\[
 (U,V)=
 \begin{cases}
 (9+10d^2,\,6-S),&j=1,2,3,\\
 (\varepsilon(10d^2+9(1+\beta_G))-9\alpha_G,\,\varepsilon(6-S)),&j=4,5,\\
 (d^2,\,P_*),&j=6 .
 \end{cases}
\]
Both $U$ and $V$ are positive on each closed interval, as the computation below also verifies. Write $M_0=UV$ and use a subscript $d$ for ordinary differentiation with respect to $d$. From $P=d^2V/U$ and $\partial_u=(z/(2d))\partial_d$, equation \eqref{eq:26} gives
\[
 K_0:=M_0d^2\ell=SU^2-zM_0+\tfrac12 dz(U_dV-UV_d).
\]
Substituting in \eqref{eq:28} and using $2x=1+{\mathfrak d}$ and $d^2=2{\mathfrak d}x-{\mathfrak d}$, we obtain
\[
 \begin{aligned}
 \widehat A&:=xM_0\Aff_i
      =380xd^2V^2+\big[(19{\mathfrak d}+1)S-25{\mathfrak d}\big]M_0,\\
 \widehat B&:=xM_0\Bff_i
      =\big[1-{\mathfrak d}((20x-1)S+25x)-\tfrac12 dzS_d\big]M_0+(1-S)K_0,\\
 \widehat C&:=M_0\Cff=M_0+K_0 .
 \end{aligned}
\]
The mixed coefficient is twice the off-diagonal entry. Hence
\[
 \mathcal F(d,t):=4x(\widehat A-txM_0)(\widehat C-tM_0)-\widehat B^2
       =4x^2M_0^2\det(Q_i-tI).
\]
Since $xM_0>0$ for $0<d<1$, $\mathcal F$ has the sign of the determinant.

\appendixstep{The critical endpoint}{At one endpoint the shifted determinant vanishes. We isolate its smaller eigenvalue before estimating the other pieces.}
\zwi{The critical endpoint.}
At $d=r$ on $(5,+)$ we have $S=4/5$ and $S_d=4$. On the next interval we would have $S_d=200/11$. Evaluation from the left gives
\[
 \sharpQ=\begin{pmatrix}a_\circ&b_\circ/2\\b_\circ/2&c_\circ\end{pmatrix},\qquad
 \begin{aligned}
 a_\circ&=\frac{3870170630902}{40097903859},\\
 b_\circ&=-\frac{1461448185182561057}{38226668345580000},\\
 c_\circ&=\frac{2182934393187046671}{576571166600000000}.
 \end{aligned}
\]
The trace and determinant are
\[
 \begin{aligned}
 T&=a_\circ+c_\circ=\frac{8848364350142018140663}{88215388489800000000},\\
 \Delta&=a_\circ c_\circ-b_\circ^2/4
 =\frac{109426354615705190795262525674159}
 {5845112691211871897222145600000000}.
 \end{aligned}
\]
For the characteristic polynomial $\mathcal P(t)=t^2-Tt+\Delta$, clearing the positive denominators gives
\[
 \mathcal P(\lo)>0>\mathcal P(\hi),\qquad 0<\lo<\hi<T/2 .
\]
Thus the smaller root $\sharpd=(T-\sqrt{T^2-4\Delta})/2$ lies strictly between $\lo$ and $\hi$.

\zwi{Factoring out the zero.}
At the right endpoint of $(5,+)$ we have $\mathcal F(r,\hi)<0$. We use $\mathcal P(\sharpd)=0$ to handle this interval. Write $\mathcal F(d,t)=f_0(d)+tf_1(d)+t^2f_2(d)$. Since $\mathcal F(r,t)=f_2(r)\mathcal P(t)$, the functions
\[
 q_0=\frac{f_0-\Delta f_2}{r-d},\qquad
 q_1=\frac{f_1+T f_2}{r-d}
\]
are polynomials in $d$. We have the identity
\[
 \mathcal F(d,t)=f_2(d)\mathcal P(t)+(r-d)(q_0(d)+tq_1(d)).
\]
It therefore suffices to prove that $q_0+\lo q_1$ and $q_0+\hi q_1$ are strictly positive throughout the fifth interval. Affine dependence on $t$ then gives $\mathcal F(d,\sharpd)>0$ for $d<r$ on this interval.

For every other pair we test $\mathcal F(d,\hi)$, first dividing out $1-d$ on $(6,-)$. There both $x$ and $\widehat B$ vanish at $d=1$, so the division is exact. The removed factor is positive throughout the domain of the matrix. On every interval we test the two diagonal terms
\[
 A^+=\widehat A-\hi xM_0,\qquad C^+=\widehat C-\hi M_0 .
\]

\appendixstep{Rational subdivisions}{After removal of the endpoint zero, interval subdivision supplies the remaining sign checks.}
\zwi{Rational sign certificate.}
For each polynomial $\mathsf P(d)=\sum_{k=0}^n \mathsf P_k d^k$, start with the corresponding closed interval $[a,b]$. Set $m=(a+b)/2$ and $h=(b-a)/2$. The binomial theorem gives
\[
 \mathsf P(m+hy)=\sum_{j=0}^n c_j y^j,\qquad
 c_j=h^j\sum_{k=j}^n\binom{k}{j}\mathsf P_k m^{k-j}.
\]
For $\lvert y\rvert\le1$, the polynomial is bounded below by $c_0-\sum_{j=1}^n\lvert c_j\rvert$. If it is positive, the test on this interval ends. Otherwise bisect the interval and repeat on both halves. The table gives the number of terminal intervals. The two counts in the determinant column for $(5,+)$ correspond to $q_0+\lo q_1$ and $q_0+\hi q_1$.
\begin{center}
\begin{tabular}{@{}crrrcrrr@{}}
\toprule
&\multicolumn{3}{c}{${\mathfrak d}=-d$}&&\multicolumn{3}{c}{${\mathfrak d}=d$}\\
\cmidrule(lr){2-4}\cmidrule(lr){6-8}
$j$&$A^+$&$C^+$&Det.&&$A^+$&$C^+$&Det.\\
\midrule
1&3&1&7&&5&1&9\\
2&1&1&1&&1&1&1\\
3&1&1&1&&1&1&1\\
4&2&2&7&&2&2&6\\
5&1&1&3&&1&1&$1+1$\\
6&1&1&1&&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
For $S,U,V$ the initial interval always suffices. No branch requires more than five bisections. On every terminal interval the lower bound above exceeds $10^{-6}$. The file \texttt{anc/sharp.py} performs the polynomial divisions and sign tests in rational arithmetic.

It follows that $Q_i-\hi I$ is positive definite outside $(5,+)$. On $(5,+)$ the matrix $Q_i-\sharpd I$ is positive definite except at the right endpoint, where it is positive semidefinite of rank one. Continuity of the smaller eigenvalue on this interval gives the assertion about the infimum.
\unskip\nobreak\hfill\(\square\)\par\endgroup

With both one-sided values included, $Q_i\succ\delta I$ holds for all $d,i$ precisely when $\delta<\sharpd$. This optimality concerns the pointwise matrices in \eqref{eq:27}. It does not imply optimality of the coefficient in the integrated entropy inequality or of a convergence rate for the flow.

\back{eq:33a}{the optimal constant}
\flag{A.6}{Verification programs}
\subsection{Scope of the exact checks}\label{certcode}
The replay driver \CFprog{13} compares the recorded results. The plots from \CFprog{14} illustrate the calculations. The separate margin check \CFprog{10} is listed in \CFuse{app:margins}{the constants table}.
The signs in Appendices A--H use finite calculations in $\mathbb Q$. The scripts and their logs are in \texttt{anc/} in the source archive. The file \texttt{anc/SHA256SUMS.log} covers the source files and logs. The standard library suffices. For Appendices G and H use \CFprog{18} through \CFprog{22}. The tests for Appendices I and J, \CFprog{23} and \CFprog{24}, also use interval arithmetic and need the libraries in the program list. For K see \CFprog{29}--\CFprog{36}.
\begin{itemize}
\item For \eqref{eq:7}--\eqref{eq:10}, \texttt{verify.py} \CFprog{1} checks four polynomials of degrees $5,8,10,4$ in the Bernstein basis on four equal parts of $[0,29/100]$. The script \texttt{audit.py} \CFprog{4} checks the barriers including \eqref{eq:B}, the diameter comparison and the margins in \eqref{eq:22}.
\item For \eqref{eq:29}--\eqref{eq:33} the knots are $0$, $0.7$, $0.806$, $0.952$, $0.984$, $0.989$, $1$. The shifted determinants have degrees at most $14,10,8,12,14,8$, respectively. The reaction polynomials have degree at most seven. Of the 611 Bernstein coefficients checked in total by \texttt{verify.py} \CFprog{1}, 609 are positive. The two zeros are at the endpoints specified in Section~\ref{teilA3}. The script \texttt{sturm.py} \CFprog{2} checks signs independently using Sturm sequences.
\item For \eqref{eq:33}, \texttt{graph\_check.py} \CFprog{3} interpolates the three entries at 15 interior nodes each (degree at most 14) before forming the determinant. For \eqref{eq:33a}, \texttt{sharp.py} \CFprog{5} checks the Taylor bounds in Section~\ref{teilA5}. Bound \eqref{eq:33} suffices for rigidity.
\item For the variable exponent, \texttt{powers.py} \CFprog{7} checks polynomial identities in $\sigma,x$ (the program writes $p$ for $\sigma$) used in Sections~\ref{teil16}--\ref{teilOp} and the four low eigenvalues and rate exponents in Section~\ref{teil18}. The coefficient checks are supplementary to the displayed computations.
\item For \eqref{eq:39}, \texttt{barrier\_mpf.py} \CFprog{6} gives the Bernstein coefficients of degrees 18 and 19 on $[0,9/20]$ and $[9/20,13/20]$. Their scaled integer floors appear in Section~\ref{mpf:bar}. The comparison near zero is analytic. The same script checks the polynomials in Section~\ref{recheck} by degree-six interpolation.
\item For the identities in Appendix~\ref{teilB}, \texttt{audit.py} \CFprog{4} checks the coefficients of $l^2,lZ,Z^2$. After the difference is multiplied by $x$, each coefficient is a polynomial of degree at most three in $x$ and affine in $(P,S,\ell,J_f)$. Four distinct values of $x$ and the five parameter points $0,e_1,e_2,e_3,e_4$ therefore suffice. Evaluation at $(l,Z)=(1,0),(0,1),(1,1)$ gives $60$ rational checks in all.
\item For §\ref{sec23}, \texttt{interval.py} \CFprog{8} checks the curvature barrier, the scalar reaction margin and the two-variable entropy inequalities of Appendix~\ref{appinterval}.
\item For §§\ref{sec24}--\ref{sec25}, \texttt{large.py} \CFprog{9} checks the diameter constants, the 68 scale intervals and the closed rectangles in Appendix~\ref{mw:boxes}. See \CFprog{15} for the algebraic identities.
\end{itemize}
The scripts \texttt{contact.py} \CFprog{11} and \texttt{ellipsoid.py} \CFprog{12} give numerical examples only. The proof of sharpness in Section~\ref{teil18} uses no quadrature.
\back{routes}{the ten proof routes}
\clearpage
\CFwhere{B\enspace / \enspace First variation on the sphere}\mathtext
\section{The entropy variation in Gauss coordinates}\label{teilB}

\renewcommand{\variante}[2]{\subsection{#2}\label{var:#1}}

Here we obtain \eqref{eq:27} from the support function and the sectional curvature of the round unit sphere. This also yields the required divergence term independently of \eqref{eq:25}.

\zwi{Change of variables.}
All barred derivatives are taken on $\Sph$. We use the round metric to regard the tensor of principal radii $\rr=\bar\nabla^2s+s\bar g$ as an endomorphism. In Gauss coordinates we have
\[
  A=\rr^{-1},\qquad \dd\mu=(\det\rr)\dd\omega,\qquad
  K=\det A,\qquad 64\partial_\tau\rr=64\rr-\bar\nabla^2H^6-H^6 I ,
\]
where the last identity follows from \eqref{eq:3}. Set
\[
 \Psi(\rr)=(\det\rr)H^{20}f(u),\qquad
 u=2\log H+\log\det\rr-\log4,\qquad E=\int_{\Sph}\Psi\dd\omega .
\]
For a symmetric variation $B$ we have $D A[B]=-ABA$ and $D H[B]=-\tr(A^2B)$. Using $D\log\det\rr[B]=\tr(AB)$, we find that the matrix derivative of $\Psi$ is
\[
 \dot\Psi=(\det\rr)\big[H^{20}(f+f')A-H^{19}(20f+2f')A^2\big].
\]
With $C_{\rr}=\operatorname{cof}\rr=(\tr\rr)I-\rr=(\det\rr)A$, the Cayley--Hamilton theorem gives $(\det\rr)A^2=HC_{\rr}-I$. Thus
\[
 \dot\Psi=H^{19}(20f+2f')I-H^{20}(19f+f')C_{\rr}.                   \tag{B.1}\label{eq:B.1}
\]

\zwi{Terms without spatial derivatives.}
Under $\rr\mapsto c\rr$ the quantity $u$ remains fixed and $\Psi$ scales by $c^{-18}$. Hence
\[
 64 E'=-64\cdot18 E-\int_{\Sph} H^6\tr\dot\Psi\,\dd\omega
                  -\int_{\Sph}\dot\Psi:\bar\nabla^2 H^6\dd\omega .
\]
Since $\tr C_{\rr}=\tr\rr=H/K$, we have
\[
 \begin{aligned}
 -K H^6\tr\dot\Psi
 &=H^{27}\left[19f+f'-\frac{2K}{H^2}(20f+2f')\right]\\
 &=H^{27}\big[9f+(10f+f')d^2\big].
 \end{aligned}
\]
Here we have used $2K/H^2=(1-d^2)/2$. By $\dd\omega=K\dd\mu$ and $h^{-7}=128/H^7$ the contribution of the first two terms becomes
\[
    \int_{\partial K_\tau} H^{27}\big[9f(1-h^{-7})+(10f+f')d^2\big]\dd\mu .
\]

\stage{Changing the metric}{Both sets of covariant derivatives enter the first variation. We relate them before evaluating the gradient terms.}
\variante{spheregrad}{Derivative terms in the first variation}
\zwi{Covariant derivatives in the two metrics.}
At the support point $X(n)$ both tangent spaces coincide with the plane $n^\perp$. Both Levi-Civita connections are given by orthogonal projection of the Euclidean derivative. In an orthonormal frame of principal directions, $\dd X(e_i)=r_i e_i$ with $r_i=1/\lambda_i$. For a scalar quantity $q$ and the pullback of the endomorphism $A$ the chain rule gives
\[
 \bar\nabla_i q=r_i\nabla_i q,\qquad
 \bar\nabla_i A=r_i\nabla_i A,\qquad
 \bar\nabla_i\rr=-r_i\rr(\nabla_i A)\rr .
\]
In the middle identity the derivative on the left is taken on the sphere and the one on the right on the moving surface. The identity also follows by applying the two connections to $A$ and an arbitrary tangential test field.

\zwi{The cofactor and integration by parts.}
On the round sphere $\rr$ is a Codazzi tensor. In the difference $\bar\nabla_i\rr_{jk}-\bar\nabla_j\rr_{ik}$ the commutator acting on $\bar\nabla s$ contributes the terms $-\bar g_{jk}s_i+\bar g_{ik}s_j$, which cancel the derivatives of $s\bar g$. Thus $\overline{\dv}\,\rr=\bar\nabla\tr\rr$ and $\overline{\dv}\, C_{\rr}=0$. Integrating over the closed sphere gives
\[
 -\int_{\Sph}\dot\Psi:\bar\nabla^2H^6\dd\omega
       =\int_{\Sph}\langle\overline{\dv}\,\dot\Psi,\bar\nabla H^6\rangle\dd\omega .
\]
We perform the following contractions on $u>0$ using piecewise derivatives. We justify the global integration at the end of the section.

For each direction write $x=\lambda_i/H$, $y=1-x$, ${\mathfrak d}=x-y$, $l=l_i$, $Z=Z_i$, $u_i=\nabla_i u=-{\mathfrak d}Z$ and $J_f=f''/W=S'+S\ell$. Differentiate the two factors in \eqref{eq:B.1} by the product rule. Set
\[
 I_1=19(20P+2S)l+(20S+2J_f)u_i,\qquad
 C_1=20(19P+S)l+(19S+J_f)u_i .
\]
Since $(C_{\rr})_{ii}=1/\lambda_j$ for $j\ne i$, we have
\[
 (\overline{\dv}\,\dot\Psi)_i
       =\frac{H^{19}W}{\lambda_i}\left(I_1-\frac{C_1}{y}\right),\qquad
 \bar\nabla_i H^6=\frac{6H^6}{\lambda_i}l .
\]
Using $K/\lambda_i^2=y/x$, we obtain the contribution
\[
    -6\int_{\partial K_\tau} H^{25} W\sum_i T_i\dd\mu,\qquad
    T_i=\frac l{x}(C_1-yI_1).                                         \tag{B.2}\label{eq:B.2}
\]

\stage{A divergence on the sphere}{The integrated identity below is taken on the fixed normal sphere. Its curvature term fixes the sign.}
\variante{spherediv}{Weighted divergence on the sphere}
Let $L=\tr\rr$ and $V_{\rr}=\rr\bar\nabla L-\tfrac12\bar\nabla|\rr|^2$. On the round sphere the Codazzi symmetry gives
\[
 \bar\Delta\rr_{ij}=\bar\nabla_i\bar\nabla_j L+
       \sum_k[\bar\nabla_k,\bar\nabla_i]\rr_{kj}
       =\bar\nabla_i\bar\nabla_j L+2\rr_{ij}-L\bar g_{ij}.
\]
Indeed, $\bar{\mathcal R}_{ki}e_j=\delta_{ij}e_k-\delta_{kj}e_i$. The two covariant indices contribute $\rr_{ij}$ and $\rr_{ij}-L\bar g_{ij}$ to the commutator. When we take the divergence, the terms involving $\bar\nabla^2L$ cancel. Since $2|\rr|^2-L^2=(r_1-r_2)^2$, we obtain
\[
 \overline{\dv}\,V_{\rr}=|\bar\nabla L|^2-|\bar\nabla\rr|^2-(r_1-r_2)^2 .
\]
Integrate $\overline{\dv}(H^{25}KW V_{\rr})$ and move the last term to the other side. By $K^2(r_1-r_2)^2=H^2d^2$ and $\dd\omega=K\dd\mu$ this term gives precisely $\int H^{27}Wd^2\dd\mu$.

\zwi{Calculation of the right-hand side.}
With $w=w_i=l-yZ$ and $v=v_i=l+xZ$ the derivative formulas above give
\[
 \bar\nabla_i\rr_{ii}=-w/\lambda_i^2,\qquad
 \bar\nabla_i\rr_{jj}=-v/K,\qquad
 (V_{\rr})_i=(r_i-r_j)\bar\nabla_i\rr_{jj}=\frac{(\lambda_i-\lambda_j)v}{K^2}.
\]
Set $a_i^*=\bar\nabla_i\rr_{ii}$ and $b_i^*=\bar\nabla_i\rr_{jj}$, where $j\ne i$. Full symmetry gives $|\bar\nabla\rr|^2=\sum_i[(a_i^*)^2+3(b_i^*)^2]$. Since $\bar\nabla_i L=a_i^*+b_i^*$, the contribution of each direction to $K^2(|\bar\nabla L|^2-|\bar\nabla\rr|^2)$ is
\[
  K^2(2a_i^*b_i^*-2(b_i^*)^2)=2ywv/x-2v^2.
\]
Moreover, $\nabla_i\log K=2l-u_i$. On $u>0$ we obtain
\[
 \bar\nabla_i\log(H^{25}KW)=\frac{27l+(\ell-1)u_i}{\lambda_i}.
\]
Thus on the moving surface we obtain
\[
\begin{aligned}
 \int H^{27}Wd^2\dd\mu &=\int H^{25}W\sum_i U_i^{\rr}\dd\mu,\\
 U_i^{\rr}&=2ywv/x-2v^2+[27l+(\ell-1)u_i]{\mathfrak d}v/x .
\end{aligned}                                                         \tag{B.3}\label{eq:B.3}
\]
The sign of the geometric term in \eqref{eq:B.3} follows from the curvature of the round unit sphere.

\stage{Matching the coefficients}{The last step is to recover the three coefficients of the surface calculation in each principal direction.}
\variante{sphereend}{Combining the three coefficients}
Subtract six times the left-hand side of \eqref{eq:B.3} from the first variation and add six times its right-hand side. The coefficient of $d^2$ in the reaction term is now
\[
            10f+f'-6W=W(10P+S-6).
\]
For the gradient term with factor $-6H^{25}W$ it remains to compute $T_i-U_i^{\rr}$ in each direction.

\zwi{Expansion.}
Use square brackets to denote the coefficients in the order $l^2,lZ,Z^2$. From \eqref{eq:B.2}, $u_i=-{\mathfrak d}Z$ and $2-1/x={\mathfrak d}/x$ we obtain
\[
 [T_i]=
 \left(380P+(38-18/x)S,\;
       -{\mathfrak d}\big[(20-1/x)S+({\mathfrak d}/x)J_f\big],\;0\right).
\]
For \eqref{eq:B.3}, using $w=l-yZ$ and $v=l+xZ$ gives
\[
 \begin{aligned}
 [2ywv/x-2v^2]&=\big(-2{\mathfrak d}/x,\; 2y{\mathfrak d}/x-4x,\;-2y^2-2x^2\big),\\
 [(27l+(\ell-1)u_i){\mathfrak d}v/x]&=
 \big(27{\mathfrak d}/x,\;27{\mathfrak d}-(\ell-1){\mathfrak d}^2/x,\;-(\ell-1){\mathfrak d}^2\big).
 \end{aligned}
\]
Since $x+y=1$, $2y{\mathfrak d}/x-4x=-2-2{\mathfrak d}^2/x$ and $2(x^2+y^2)=1+{\mathfrak d}^2$, the sum is
\[
 [U_i^{\rr}]=\big(25{\mathfrak d}/x,\;27{\mathfrak d}-2-(1+\ell){\mathfrak d}^2/x,\;-1-\ell {\mathfrak d}^2\big).
\]
Using $1/x=2-{\mathfrak d}/x$, ${\mathfrak d}^2=d^2$ and the identity $1+\ell-S-J_f=R_f$ from \eqref{eq:26}, we find
\[
 \begin{aligned}
 T_i-U_i^{\rr}
 &=\big[380P+2S+(18S-25){\mathfrak d}/x\big]l^2\\
 &\quad+\big[2-(27+18S){\mathfrak d}+d^2R_f/x\big]lZ
                  +(1+d^2\ell)Z^2 .
 \end{aligned}
\]
This is precisely \eqref{eq:28} and hence yields \eqref{eq:27}.

\zwi{Global justification.}
We integrate by parts on all of $\Sph$ using the full tensors $\dot\Psi$ and $H^{25}KW V_{\rr}$. Inversion $\rr\mapsto A$ is smooth on the positive cone. By Section~\ref{teil14}, $f$, $W$ and $f'=B+W$ are locally Lipschitz as matrix functions. At an umbilic they vanish along with their first derivatives. Hence the contributions of both divergences vanish there as well. At positive levels corresponding to partition points, the measure-zero argument of Section~\ref{teil14} applies. In particular, we used $\log W$ only in the calculation on $u>0$. No interior boundary term arises. \hfill$\square$

\back{eq:27}{the entropy variation}
\flag{C}{An interval of powers}
\section{Bernstein coefficients for the variable exponent}\label{appinterval}
\resumeat{For §\ref{certH}, clear positive denominators in \eqref{intsigns} and keep both choices \(t=\pm x\) from \eqref{intcoeff}.}
Set \(x=d\) and \(\sigma=5+51z/50\) for \(0\le z\le1\). The subdivision in \(x\) has endpoints
\(0,0.7,0.806,0.952,0.984,0.989,1\).
Use \(\partial_x\) for the ordinary derivative. On the first five pieces put \(c_0=1\) when \(G=0\) and \(c_0=1-x\) on the positive branch. Define
\[
\begin{aligned}
 u_0&=c_0(\sigma-S),\qquad U=x^2u_0,\qquad
 V=c_0\big(\tfrac m2 x^2+(\tfrac m2-1)(1-G)\big),\\
 J&=2u_0V,\\
 N_0&=2SV^2-(1-x^2)[2u_0V+x(V\partial_xu_0-u_0\partial_x V)].
\end{aligned}
\]
On the final piece freeze \(U,V\) at the left endpoint using their preceding formulas, and use \(J=U,\ N_0=x^2SV\).
Then \(P=U/V,\ x^2\ell=N_0/J\) and \(J,V>0\). The second relation follows by substituting \(\partial_u=(1-x^2)\partial_x/(2x)\) into \(\ell=(S-P')/P\). These letters are local to the certificate. Put
\[
\begin{aligned}
 C_*&=J+N_0,\\
 R_*&=(1-S)(x^2J+N_0)-\tfrac12x(1-x^2)J\partial_x S,\\
 A_*&=(m(m-1)U+2SV)(1+t)+2t((m-2)S-(m+\sigma-1))V,\\
 B_*&=(2-(m+\sigma+1+(m-2)S)t)(1+t)J+2R_*,\\
 \Delta_*&=4A_*C_*J(1+t)-B_*^2V,\qquad t=\pm x .
\end{aligned}
\]
Thus \(C_*=J\Cff\) and \(\Delta_*=VJ^2(1+t)^2(4\Aff_i\Cff-\Bff_i^2)\).
The last reaction check uses
\[
 (1-x)^2\partial_x\left(\big((\sigma-S)V-\tfrac m2U\big)x^2\right)
       +(\tfrac m2-1)\alpha_G U ,
\]
which is \(V(1-x)^2\) times the derivative of the negative of the last left-hand side in \eqref{intsigns}.
\route{Why the endpoint needs its own check}{For \(t=-x\) the factor \(1+t\) vanishes at \(x=1\). Strict positivity is needed at every \(x<1\). The endpoint itself would correspond to a vanishing principal curvature.}

\flag{C}{Counting the coefficients}
\subhead{Checking the whole rectangle}
For each \go{appinterval}{polynomial} use its actual degrees in \(x,z\). Divide the barrier interval \([0,0.287]\) into four equal parts and check \(P_bD_0-5,\ (1-2x)G_0/x^2,\ (1-2x)G_1\) there. For \(C_*,\Delta_*\) on the first piece use sixteen equal \(x\) intervals and two equal \(z\) intervals. No other subdivisions are needed.

For a monomial \(x^i\) on \([a,b]\), write \(x=a+(b-a)v\). First expand in powers \(v^h\). Then use the degree-\(n\) Bernstein representation of \(v^h\), whose coefficient at \(j\ge h\) is \(\binom jh/\binom nh\). Indeed, multiplying by \(\binom nj\) gives \(\binom{n-h}{j-h}\), so summing the basis terms gives \(v^h(v+1-v)^{n-h}\). The resulting coefficient for \(x^i\) at \(j\) is
\[
 \sum_{h=0}^{\min(i,j)}\binom ih a^{i-h}(b-a)^h
 \binom jh\bigg/\binom nh .
\]
Use the product of the two univariate coefficients for a bivariate monomial and add linearly. Nonnegativity and the partition of unity of the basis prove the signs. The program \texttt{anc/interval.py} uses rational arithmetic in the Python standard library. The counts below include both signs of \(t\) for \(\Delta_*\). Since \(C_*\) is independent of \(t\), it is counted once.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule Check & Coefficients & Zero & Negative\\\midrule
Barrier &264&0&0\\
Matrices on \([0,0.7]\)&\(11\,776\)&0&0\\
Matrices on \([0.7,0.989]\)&\(1\,264\)&0&0\\
Matrices on \([0.989,1]\)&156&8&0\\
Final reaction&15&0&0\\\midrule
Total &\(13\,475\)&8&0\\\bottomrule
\end{tabular}
\end{center}
All eight zeros occur in the last \(x\) row of \(\Delta_*\) for \(t=-x\) on the final piece. For \(x<1\) the lower rows have positive total weight. The scalar comparisons use integer powers of positive quantities and Taylor bounds for the exponentials.
\vfill\trail{\go{intsign}{Sign argument}\quad\go{certH}{Certificate}\quad\go{th:H}{Theorem H}}
\clearpage\CFwhere{D\enspace / \enspace Quantitative bounds}\normaltext
\section{Where the constants enter}\label{app:margins}
Each row starts with a bound used in the proof. A change to an input requires rechecking the comparison and its consequence. The first two rows concern the sixth power alone. The next three use \(5\le\sigma\le301/50\).

\begingroup\fontsize{10.75}{13.6}\selectfont\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{26mm}>{\raggedright\arraybackslash}p{62mm}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Step}&\textbf{Inputs and comparison}&\textbf{Consequence}\\\midrule
\eqref{eq:20} &
\(243(0.79)/(64(0.59)(1.39)^6)\) exceeds \(0.70487\). &
Contradicts the upper bound \(0.68\) if \(L\ge400\).\\[5pt]
\eqref{eq:33a} &
\(\sharpd>0.0001866427844\) at six. &
The choice \(10^{-4}\) in \eqref{eq:33} leaves more than \(0.00008664\).\\[5pt]
\midrule
\hyperref[intdiam]{§23.2}, \(5\) &
\(B(5)>0.6680>0.077(8.6)\). &
Excludes \(L\ge400\) up to \(23/4\).\\[5pt]
\hyperref[intdiam]{§23.2}, \(23/4\) &
\(B(23/4)>0.7065>0.081(8.6)\). &
Up to \(6.02\) this gives \(M^\sigma<2808\).\\[5pt]
\eqref{intreact} &
With \(2808,\ q=1.398\), the maximum is in \((0.99816,0.99817)\). &
The bound \(0.999\) leaves \(0.001\) for the decay estimate in \hyperref[intsign]{§23.5}.\\[5pt]
\midrule
\hyperref[bigdiam]{§24}, \(20\) &
\(1.920^{21}>882\,000\) and \((2\cdot0.2752\cdot1.920\cdot0.95)^{19}<1.1\). &
\(M(20)<1.920\) and every principal radius exceeds \(0.2752\).\\[5pt]
\eqref{eq:40} &
\(569/400-7107/5000=11/10\,000\). &
The lower bound exceeds the barrier at \(\rho_b\).\\
\bottomrule
\end{tabularx}
\endgroup

\subhead{Reproducing the strict comparisons}
Write \(B(s)=\frac{0.80}{3(0.58)}\bigl(\frac{3}{2(1.392)}\bigr)^s\) for the lower bound in §23.2. Its base exceeds one, so the left endpoints suffice. Taking fourth powers clears the denominator of \(23/4\). In §23.3 substitute
\(\varepsilon_*=(q-1)\alpha_G/(q\beta_G-c\alpha_G)\) from the derivative test. Taking power \(1500\) replaces the exponents \(7/6\) and \(q\) by \(1750\) and \(2097\). The script \texttt{anc/margins.py} checks the resulting rational comparisons.

\subhead{What is uniform in the exponent}
The matrix estimate in the second row is specific to six. For the full interval the proof uses the signs in \eqref{intsigns}. \hyperref[appinterval]{Appendix C} accounts for the eight zero coefficients at the boundary. A grid minimum cannot supply this step.
\vfill\trail{\go{certcode}{Verification programs}\qquad\go{routes}{Proof routes}}
\clearpage\CFwhere{E\enspace / \enspace Diameter and compactness}\normaltext
\section{Endpoint arguments in the rigidity proofs}\label{detail}
\noindent The parameters play different roles in these proofs. The diameter estimate starts on a single eternal orbit. The compactness argument for openness allows the initial surfaces to vary. The integrated estimate in Theorem~\ref{th:G} keeps the initial surface fixed.

\CFstep{1}{A fixed segment and two angular measures}
In the proofs of \CFuse{proof:B}{Theorem B} and \CFuse{proof:H}{Theorem H}, fix the comparison segment before differentiating transverse supports.
Write $I_\nu(\lambda)=\int\zeta(x)v(x,\theta,\lambda)\,\dd x\,\dd\nu(\theta)$ with $\nu=\mathfrak m$ or $\nu={\mathsf k}\,\dd\theta$ as in §\ref{sec6}. Both are fixed probability measures of zero first moment. For $1+\epsilon\le\lambda\le3$ the section is transverse at \emph{both} ends. With $L$ the diameter, integration twice gives
\[
 I_\nu' \le \frac{\pi^2D\lambda}{L^2}
 \left(I_\nu-\tfrac12\int[v(0,\theta,\lambda)+v(L,\theta,\lambda)]\,\dd\nu\right).
\]
The endpoint term has the favorable sign. Integrate first and let $\epsilon\downarrow0$ using $v\le3L$ and interior convergence. With $\nu=\mathfrak m$ the convolution identity gives $I_w$ even when the measure has atoms. Only $v$ needs a dominating function. At $\lambda=3$ all terms are smooth in the section variables and $F\le v_\lambda$ bounds the speed average using $I_v'$, with the \emph{same} weight used for Jensen's inequality.

\CFstep{2}{Time shifts with different starting times}
The compactness arguments for \CFuse{proof:D}{Theorem D} and \CFuse{proof:E}{Theorem E} allow a different entry time for each solution.
Fix $I\Subset(1,\infty)$. Use $U=1+\max_I L(\sigma)$ from \eqref{p:limsup}. For each orbit choose $T_j$ after all bounds in §\ref{sec17} have taken effect, including the lower bound for $hs^2$. Shift by $t_j\ge T_j+j$. Every strip $[-k-1,k+1]$ is then admissible for $j>k+1$ with the same constants. Extract successively on $[-k,k]$ and take a diagonal subsequence. The bound $s\le s_+$ survives for every time, hence $e^{-\tau}K_\tau$ shrinks to zero. Thus the original extinction center persists on every limiting slice.

A nonround counterexample has $\max b/a>R(\sigma)$ at \emph{every} time by §\ref{sec18}. The limit retains the weak inequality, which suffices since $R(\sigma)>1$. Equality at one time already triggers the forward pinching estimate. The same compactness argument on any subsequence proves the full convergence in \CFuse{proof:C}{Theorem C}.

\clearpage\CFwhere{E\enspace / \enspace Entropy and transition levels}\normaltext
\noindent{\sffamily\bfseries\color{Navy}Appendix E \enspace / \enspace The two entropy calculations}\par
\CFstep{3}{Variation before collecting coefficients}
The signed gap in §§\ref{sec10}--\ref{sec12} can change sign. We check the integrated identity before using the profile of §\ref{sec23}.
Use $t=2\xi-1$, $\xi=\lambda_i/H$, $l=l_i$, $Z=Z_i$ as in §\ref{varentropy}. Thus $t^2=d^2$ and $\nabla_i u=-tZ$. Before adding the divergence, the directional gradient contribution to $2^\sigma E'$ divided by $\sigma H^{m+\sigma-1}$ is
\[
\begin{aligned}
 R_i={}&m\sigma f l^2
 +f'\big[(2\sigma-(\sigma+1)/\xi)l^2-2lZ-Z^2\big]\\
 &-m^2 f l^2+2mf'tlZ-f''d^2Z^2
 -(\sigma-1)l(mfl-f'tZ).
\end{aligned}
\]
The last summand comes from integrating the variable diffusion coefficient. In the divergence calculation, set $w=l-(1-\xi)Z$ and $v=l+\xi Z$. Its directional expression on the right of the integral identity is
\[
 U_i=B(2wv-2(1-\xi)v^2/\xi)
 +[(m+\sigma-3)Bl-(B+B')tZ]\,tv/\xi .
\]
Thus the positive form to test is $(U_i-R_i)/W$. Substituting $B/W=S-1$, $B'/W=S'+(S-1)\ell$ and $f''/W=S'+S\ell$ gives \eqref{intcoeff}. In particular the $Z^2$ entry is $1+d^2\ell$ and the coefficient of $lZ$ is twice the off-diagonal entry. For $\sigma=6$, $m=20$ this gives \eqref{eq:28}.

\CFstep{4}{No missing interface integral}
The power bounds in §§\ref{sec14} and \ref{sec23} determine which derivatives extend through the umbilic set.
Work on a compact regular time strip. Near $u=0$, $D_Au=O(\sqrt u)$ and $D_A^2u=O(1)$. For $\kappa>1/2$ the differentiated weights $f',B,W$ composed with $u(A)$ have first derivatives $O(u^{\kappa-1/2})$. Their differences from zero are $O(|A^\circ|^{2\kappa})$. Thus their first derivatives extend by zero, and $D_A^2(f\circ u)=O(u^\kappa)$. This uses the smooth matrix invariant $u$, without differentiating an eigenframe at a double root.

At a positive junction the fluxes are locally Lipschitz, with the same trace on both sides. Weak integration by parts therefore applies directly. The regular part of that level has zero area. On the critical part $Z=0$, since $t\ne0$, and the entries containing one-sided derivatives make no contribution. Time differentiation uses only the continuous first derivative of $f$. Finally the time-independent energy bound in §\ref{sec15} uses only two-sided curvature bounds on the orbit in question. Exponential decay from arbitrarily early times forces zero energy.

\clearpage\CFwhere{E\enspace / \enspace Rotations and integrated bounds}\normaltext
\noindent{\sffamily\bfseries\color{Navy}Appendix E \enspace / \enspace Compactness in Theorems F and G}\par
\CFstep{5}{The zero count at a pole}
In the coordinates of \CFuse{proof:F}{§\ref*{sec19}}, each pole is a radial center for the zero count.
On either part of a meridian let $a_0=A(0,\tau)=B(0,\tau)>0$ in the notation of \eqref{p:meridian} and $c_0=m/\sqrt{a_0}$. Evenness gives $y=c_0 x+O(x^3)$, $y_\tau=O(x)$, $y_{xx}=O(x)$. The singular part of $B\cot x\,y_x/m^2$ is $1/(c_0x)$, exactly the singular part of $1/y$. Their difference is smooth and odd. Therefore $g_y=-d/2$ gives an even smooth multiplier and $d/y$ is bounded. The transformed solution and potential are bounded on a smaller time interval. The artificial outer endpoint stays nonzero by the choice of cut. These are the finite-radius hypotheses of \cite[Lemma~3.2]{Po} in dimension two.

For any finite ordered list of distinct pole-zero times in a nontrivial interval, choose disjoint small time windows containing those times. The count on the entire meridian loses at least one across each window and never increases between windows. Although each window may use a different cut, the sum is always the number on the same closed meridian. This rules out an accumulation of drops and proves stationarity on the limit as used in §\ref{sec19}.

\CFstep{6}{One constant before entry}
We use \CFuse{p:family}{the common initial surface} to keep the constant in \eqref{p:away} independent of the exponent.
If the lower bound failed, use $j\to\infty$ and a time before or at first entry with squared velocity norm tending to zero. For bounded times the support functions converge in $C^2$ after extracting a convergent sequence of times. For unbounded times pass to times tending to infinity and use smooth compactness. In both cases the positive radii stay in a compact interval. Thus $s_j-h_j^{\sigma_j}$ converges uniformly and the limiting squared integral is zero. Its continuous integrand vanishes everywhere. The slice itself satisfies the stationary equation, so \cite[Theorem~1.4]{GLM} applies, contradicting $\max b/a\ge q>1$. The resulting $c>0$ is fixed before $L$ is chosen. We may then choose an index with entry time at least $L$.

In the round case a forcing bound $C e^{-\gamma(\eta-\eta_0)}$ in the scalar terminal formula of §\ref{sec22} gives $C e^{-\gamma(\eta-\eta_0)}/(1+\gamma)$ for each bounded unstable mode. Thus $\|s-F\|_2\le C_1e^{-\gamma(\eta-\eta_0)}$, so the entire tail contributes at most $C_1^2/(2\gamma)$ uniformly in $j$. No interchange of a supremum and a limit is needed.

\clearpage\CFwhere{E\enspace / \enspace Equality and the singular endpoint}\normaltext
\noindent{\sffamily\bfseries\color{Navy}Appendix E \enspace / \enspace Two arguments by contradiction}\par
\CFstep{7}{The zero deficit and corner derivatives}
In the five rows of §\ref{mw:phi} for \CFuse{th:I}{Theorem I}, the zero deficit is decided before any division by \(k\).
The first four rows are excluded without dividing by the deficit. Only in row 5 do we use \eqref{mw:diss}. There $k=1-xy=0$ gives
\[
 0\le\mathcal D\le 2-x-y\le 2-2\sqrt{xy}=0 .
\]
The continuous integrand $(h-1)(h^\sigma-1)$ is nonnegative and vanishes only at $h=1$. Also \eqref{mw:af} gives $\delta=0$ since $0<\theta<1$. By \eqref{biggap} the support is constant in Steiner coordinates. The radius is one and $\mathcal J=-2\pi/3$ whatever the center.

At any corner with $\mathcal W'\ne0$ each one-sided derivative selects a slope from the two adjacent rows. If $\mathcal W'=0$, local Lipschitz continuity gives $\Phi_\sigma(\mathcal W(\tau+t))-\Phi_\sigma(\mathcal W(\tau))=o(|t|)$. At a maximum take the forward quotient, at a minimum take the backward quotient with negative denominator. Each is nonpositive. Both extreme slices have the same value of $\mathcal J$, hence the functional is constant.
 
\CFstep{8}{No boundary condition on a derivative ratio}
For \CFuse{proof:J}{Theorem J}, the comparison in \eqref{eq:37} starts at an interior ratio. It is essential to justify that choice without prescribing a derivative at zero.
Put $e={\mathsf Z}-{\mathsf U}$ and fix $\vartheta=1/(\sigma-1)>0$. If $e>0$ somewhere, the strict right-derivative test at a last zero, including the join, makes $e$ positive all the way to the left. On that interval the polynomial difference in §\ref{mpf:compare} has the form $\sum_{i=1}^3 c_i(\rho)e^i$. At zero its three coefficients are $-1-\vartheta,-1-2\vartheta,-\vartheta$. Continuity gives a common interval on which $c_1,c_2<0$ and $c_3<-\vartheta/2$. Choose any interior point $\rho_0$ there with $e(\rho_0)>0$. On $[\epsilon,\rho_0]$ integration gives
\[
 e(\rho_0)^{-2}>\vartheta\log(\rho_0/\epsilon).
\]
The left side is fixed and finite. The omitted term $e(\epsilon)^{-2}$ is nonnegative, regardless of its size. This proves comparison for every fixed finite $\sigma\ge11/2$. No uniform neighborhood as $\vartheta\downarrow0$ is required. \hfill$\square$
\space%
\flag{F}{Mean width and one-slice rigidity}
\compacttext
\section{Exact tests for the mean width correction}\label{mw:boxes}
\subsection{Bounds that hold on a whole rectangle}
We complete the proof of Lemma~\ref{mw:lemma}. The table in §\ref{mw:phi} separates the five possible ranges of $R$. In the last range we have already treated $k=0$ analytically.
In row 5 partition $0\le\delta\le4$ into closed intervals $[d,D_1]$ with endpoints
\[
 0,\ 0.01,\ 0.02,\ 0.03,\ 0.04,\ 0.05,\ 0.1,\ 0.2,\ 0.4,\ 0.8,\ 1.5,\ 4 .
\]
This covers all possibilities by $Rx-1\le4\cdot1.10-1<4$. Test each row or subinterval on the rectangle $[0,1.5]\times[r,1]$ for $(x,q)$, replacing $[0,1.5]$ by $[1/4,1.10]$ in row 5.

\zwi{Bounding the inner body.}
For a rectangle $[x_-,x_+]\times[q_-,q_+]$ put $t=rx_-$. An upper bound for $u=1/(Rx)$ is
\[
 u_+=\min\{1,1/(x_-Ca^{20})\}\quad\text{in rows 1--4},\qquad
 u_+=1/(1+d)\quad\text{in row 5}.
\]
Use one at $x_-=0$. Define
\[
 A_+=1-2t+t^2u_+,\qquad b_-=x_-(1-tu_+),\qquad H_+=q_+-r.
\]
Then $A_+\ge A_0$ and $b_-\le b_0$ by $rx<1/2$. Discard if $x_-q_->1$ or $b_-(q_--r)>A_+$. Otherwise put
\[
 \begin{aligned}
 Z_+&=Y-\lambda x_-(1-1/C),\\
 y_+&=\min\left\{ Z_+,\,r(3-3t+t^2u_+)
                    +3A_+ H_+-3b_-H_+^2+b_-^2H_+^3/A_+ \right\}.
 \end{aligned}
\]
Then $Z\le Z_+$ and $y\le y_+$. Indeed $d_0$ increases on replacing $\theta$ by $t$ and $u$ by $u_+$. In the integral proving \eqref{mw:erosion}, increasing $A_0$ and decreasing $b_0$ increases the integrand while $b_0v\le A_0$. Only then increase the integration endpoint to $H_+$, using nonnegativity of the square even beyond $A_+/b_-$.

\zwi{The speed test.}
Bound $U_{20}$ in \eqref{mw:test} from above using $q_+$ in row 1 and the tabulated values at 20 in rows 2--4. In row 5 use the tabulated expression with $q_-$ and $R_+=\min(4,(1+D_1)/x_-)$. Write $c_+$ for the resulting upper bound for $c_\alpha$. Start with $y_-=\max(0.5208,q_-)$. For each trial with $c_+<\alpha$, replace $y_-$ by the larger of its current value and
\[
       \frac{1-c_+ Z_++\min_{\xi\in\{q_-,q_+\}}(\alpha-x_+)\xi}
            {\alpha-c_+} .
\]
This is a lower bound by \eqref{mw:test}. Discard if $y_->y_+$. These tests suffice for rows 1--4.

\flag{F.2}{The last row}
\compacttext
\subsection{The variance test and the finite cover}
From \eqref{mw:af} we have $k\ge\theta(1-\theta)\delta/(1-\theta+\delta)$, increasing in both arguments for $\theta<1/2$. Therefore
\[
 k_-=\max\{1-x_+y_+,\,t(1-t)d/(1-t+d)\},\qquad k_+=1-x_-y_-
\]
bound $k$ from below and above. Discard if $k_+<k_-$. Otherwise $\delta/k\le B$ with
\[
 B=\min\left\{\frac{1-t+D_1}{t(1-t)},\ \frac{D_1}{k_-}\right\},
\]
omitting the last term if $k_-=0$. The first bound follows from $\delta/k\le 1/\theta+\delta/(\theta(1-\theta))$, decreasing in $\theta<1/2$. This uses $k>0$ from §\ref{variance}. Define $m_-=\max\{r,3q_--R_+(2.035+0.75D_1)\}\le m_*$ by \eqref{mw:minimum}. Discard if
\begin{equation}
 \big(2(1-t)+D_1\big) B+k_+<20x_-(1-k_+/2-y_++m_-).
\end{equation}
Indeed this strict comparison makes the right-hand factor in parentheses positive and contradicts \eqref{mw:terminal}.

\zwi{Finite verification.}
Bisect each remaining rectangle at the midpoint in $x$ if $x_+-x_->2(q_+-q_-)$ and in $q$ otherwise. Keep both closed children. Applying precisely the preceding tests gives the following counts. Depth starts at zero.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Row & 1 & 2 & 3 & 4 \\
\midrule
Visited rectangles &9377&7351&411&309\\
Maximum depth &22&22&13&13\\
\bottomrule
\end{tabular}

\medskip
{\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Row 5, $D_1$&.01&.02&.03&.04&.05&.1&.2&.4&.8&1.5&4\\
\midrule
Visited rectangles&277&385&555&959&827&1565&539&221&121&87&63\\
Maximum depth&16&16&17&18&16&16&13&10&10&8&8\\
\bottomrule
\end{tabular}}
\end{center}
The program \CFprog{9} verifies all 23,047 nodes with rational arithmetic and fails if any rectangle remains at depth 25. Every leaf gives a strict contradiction. A second run bisecting the longest side gives 23,729 nodes, maximum depth 23 and the same conclusion.
\hfill$\square$
\back{finish:I}{the extrema argument}
\flag{F.3}{Checking the comparison constants}
\subsection{Scale bounds and independent checks}\label{mw:scale}
\zwi{Reproducing the constants.}
For a nonnegative argument $t<41$ write $P_{40}(t)=\sum_{j=0}^{40}t^j/j!$. The ratios of successive terms give
\[
 P_{40}(t)\le\exp(t)\le P_{40}(t)+\frac{t^{40}}{40!}\frac{t}{41-t}.
\]
Use the alternating arctangent series in $\pi=16\arctan(1/5)-4\arctan(1/239)$ to place $\pi^2$ between $9.8$ and $9.87$. These estimates and the shorter cubic tail in §24.3 suffice for \CFprog{9}. No rounded bar height enters a test.

\zwi{A separate subdivision.}
A second implementation \CFprog{17} uses exact fractions and thirds of the longer side after normalizing the two initial lengths. It expresses a tangent as $d_*h-d_*\alpha$, so the comparison with the upper bound for $y$ can be made before division. With $E=A_+-b_-H_+$ the cubic integral in the volume bound is $H_+(A_++E+E^2/A_+)$. The program counts $20\,805$ nodes and $13\,875$ terminal rectangles, with maximum depth 14. It checks the total area in each starting rectangle. This calculation supplements the binary cover above.

\zwi{Why varying the scale alone is insufficient.}
Consider the single-slice test \eqref{mw:comparison} at $\sigma=8$ and $q=1/3$, so $z=3$. Even with $\varepsilon=0$ its left side stays below its right side at every scale. Indeed $M(8)<3.43$ and $w_*\ge3.63\cdot9/220$. The ratio of the two sides is at most
\[
 \frac{484\cdot3.43}{2^8\cdot2.31\pi^2\cdot72\cdot9}\,
 t^7\exp\left(-\frac{9\pi^2(t^2-9)}{440}-\frac{5\cdot3.63\cdot9}{220}\right).
\]
The maximum of this bound for $t>3$ occurs at $t^2=7\cdot220/(9\pi^2)$. The square of this maximum is less than $0.76$ by $9.8<\pi^2<9.87$ and the rational exponential bounds in \CFprog{9}. Thus \eqref{mw:comparison} alone cannot rule out these parameters. This is a limitation of the estimates. It gives no example of a nonround flow.

\trail{\go{bigdiam}{Diameter bounds}\qquad\go{fig:scale}{Scale margins}\qquad\go{th:I}{Theorem I}}
\flag{G}{From fifteen to twenty}
\section{An area and width test from exponent fifteen}\label{ext}
\begin{CFproposition}{Roundness on the closed interval from 15 to 20}\label{ext:prop}
\CFhyp{Fix a real \(15\le\sigma\le20\). Let a smooth closed connected strictly convex surface in \(\mathbb R^3\) contract at inward speed \(H^\sigma\), where \(H\) is the sum of the principal curvatures. Let \(z,T\) be its extinction point and time.}
\CFcon Dividing the surface centered at \(z\) by \([2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}\) gives smooth convergence to the unit sphere up to reparametrization as \(t\uparrow T\). No initial pinching bound is required.
\end{CFproposition}

\CFproofhead{ext:prop}{Proposition~\ref*{ext:prop}}
The proof of Theorem~\ref{th:I} uses twenty in two ways. It controls the diameter relative to the inradius, then pays for the Gauss curvature term using the mean width. Both estimates can be changed.

\subhead{Which parts of the earlier argument survive?}
Fix \(\sigma\) throughout. Theorem~\ref{th:D} gives a compact family of limiting flows. On this family we use the global bound \eqref{mw:global} and the curvature barrier \eqref{mw:curv}, both valid from six. We derive a new estimate on a single slice in place of \eqref{mw:length}, whose proof requires twenty.

On a slice let \(V,\mathcal A,\mathcal W\) denote volume, area and total mean curvature \(\int h\,\dd\mu\). Let \(K\) be Gauss curvature and \(\avg{\cdot}\) the area average. We shall use
\[
 R=\frac{\mathcal W}{4\pi},\quad x=\frac{\mathcal W}{\mathcal A},\quad
 y=\frac{3V}{\mathcal A},\quad k=1-xy,\quad \delta=Rx-1.
\]
Here \(h=H/2\) uses the rescaled curvatures. Let \(s\) be support, \(q\) the inradius, \(\ell\) the diameter and \(S\) the maximum support measured from an incenter. The origin of \(s\) will be specified whenever it matters.

\CFplan{Uniform estimates remove the real exponent before the finite tests.}{%
1 & §\ref{ext:diam} & Bound the diameter using \(x\) on the same slice.\\
2 & §\ref{ext:switch} & Choose the correction using both \(R\) and \(x\).\\
3 & §§\ref{ext:line}--\ref{ext:near} & Reduce a nonpositive variation to scalar inequalities.\\
4 & §§\ref{ext:boxes}--\ref{ext:finish} & Exclude closed rectangles and compare the two extrema.\\}

\scopebox{The sign test in one sentence}{A nonpositive one-sided derivative of the corrected volume will force a unit sphere. At the maximum and minimum we need different sides of the derivative, but the same scalar tests cover both.}
\vfill\trail{\go{th:A}{Theorem A}\qquad\go{th:D}{Compactness}\qquad\go{ext:finish}{Conclusion}}

\flag{G}{The family on which to test the variation}
\subhead{Fixing the family before taking extrema}\phantomsection\label{ext:family}
The flow contracts to a point by \cite{Sz1}. Write \(\rho\) for the length in Proposition~\ref{ext:prop} and \(\tau=-\log\rho\). Since \(\rho'=-2^\sigma\rho^{-\sigma}\) in physical time, centered rescaled support satisfies
\[
          s_\tau=s-h^\sigma .
\]
Let \(\Omega\) consist of all smooth local limits of \(s(n,\tau_j+t)\) for \(\tau_j\to\infty\), with \(n\) the unit normal and \(t\in\mathbb R\). Theorem~\ref{th:D} gives nonemptiness and common positive upper and lower bounds on support and both curvatures. The equation passes to the limit. Each orbit is centered since undoing the scaling multiplies its bounded support by \(e^{-t}\) as \(t\to\infty\).

Each orbit thus satisfies the hypotheses of Lemma~\ref{bigdiam}. The time shifts needed for its global comparison stay within this same family.

Every real time shift preserves \(\Omega\) by shifting the sequence of times. For compactness, given \(s_j\in\Omega\), approximate each \(s_j\) on \(\mathbb S^2\times[-j,j]\) in \(C^j\) within \(1/j\) by a translate of the original solution with shift greater than \(2j\). A subsequence of those translates converges by Theorem~\ref{th:D}. The corresponding \(s_j\) have the same limit in \(\Omega\). Thus the extrema below can be taken on smooth strictly convex slices.

\subhead{The geometric input from §\ref{oneslice}}
Write \([\,\cdot\,]\) for the spherical probability average. With \(f=s+\bar\Delta s/2\), the mean of the radii, \(h\,\dd\mu=f\,\dd\omega\) in Gauss coordinates. Since \(h\ge1/f\), we have \(R=[f]=[s]\) and
\[
 R'=R-[h^\sigma]\le R-R^{-\sigma}.
\]
A value below one would force \(R\) to reach zero in finite forward time. The mean support of a diameter segment gives \(\ell\le4R\). A ball of radius above one would grow without bound under the normalized flow, so comparison gives \(q\le1\).

For every origin \(\avg s=y\) and \(\avg{hs}=1\) by the Minkowski identities. At an incenter this gives \(qx\le1\). Equation~\eqref{biggap} gives \(\delta\ge0\), and concavity of the cube root of parallel volume gives \(k\ge0\). None of these facts uses an estimate specific to twenty.

\scopebox{The two origins used below}{An incenter makes \(s-q\) nonnegative. The Steiner point removes the first harmonics. Translation adds a linear function of the normal to \(s\), leaving \(R,x,y,\ell,q\) unchanged.}
\vfill\trail{\go{th:D}{Late time bounds}\qquad\go{oneslice}{Geometric identities}\qquad\go{ext:ends}{Extrema}}

\flag{G.1}{The diameter on one slice}
\subsection{A local diameter bound from transverse perimeter}\label{ext:diam}
Put \(P=15,\ p=\sigma-P\in[0,5]\), \(N_*=2.234,\ r=0.2413,\ L_0=10780\) and \(D_0=L_0^2/220\). The quantities \(N,D,M\) of Lemma~\ref{bigdiam} satisfy
\begin{equation}\label{ext:global}
 h\le N<N_*,\qquad \ell\le L_0(5/4)^p,\qquad D\le D_0(5/4)^{2p}.
\end{equation}
Indeed, let \(L=\sup_t\ell(t)\) on one orbit and use \(N=((\sigma+1)L)^{1/\sigma}\),
\(D=5\sigma N^{\sigma-1}/11\), \(M=(100\sigma(\sigma+1)^2)^{1/(\sigma+1)}\). Then \(N\le M\) by \eqref{mw:global}. Put \(J_0=M(1-1/\sigma)1.1^{-1/(\sigma-1)}\). Differentiate to get
\[
\begin{aligned}
 (\sigma+1)^2(\log J_0)'={}&1+1/\sigma+2-\log(100\sigma(\sigma+1)^2)\\
 &+\frac{(\sigma+1)^2}{\sigma(\sigma-1)}
 +\frac{(\sigma+1)^2\log(1.1)}{(\sigma-1)^2}<0 .
\end{aligned}
\]
Using \(\log(1.1)<0.1\), the positive terms sum to at most \(16/15+2+256/210+25.6/196<5\), while the logarithm exceeds five. Dropping the last two terms gives the derivative test for \(M\). Thus \(h\le M(P)<N_*\). Both principal radii exceed \(r\) by \eqref{mw:curv}, since the larger curvature is at most \(2J_0(P)\) and \((2rN_*\cdot14/15)^{14}<1.1\).

Substitute \(N\le M\) into \(\sqrt{220D}\) to bound it by \(L_*=100\sigma(\sigma+1)/M=M^\sigma/(\sigma+1)\). We have \(L_*(P)<N_*^{15}/16<L_0\) and
\[
 (\log L_*)'<1/15+2/16<\log(5/4)
\]
since \(\log M<1\). Now \(\ell\le L\le\sqrt{220D}\) proves \eqref{ext:global}.

\subhead{The angular weight on this slice}
Suppose \(\ell>\max(300,150/x)\). Apply the contact construction of §24.2 to the diameter \(P_0+[0,\ell]e\). Its only length requirement is \(J\ge1-2q/\ell>0\). Indeed, choose contact normals \(c_i e+\beta_i n_i\) of an inscribed ball of maximal radius, with nonnegative weights \(m_i\) of sum one and weighted mean normal zero. Their supporting distances from \(P_0\) dominate \(\ell(c_i)_+\) and have weighted mean \(q\). Thus
\[
 \sum m_i|c_i|\le2q/\ell,\qquad J=\sum m_i\beta_i\ge1-2q/\ell
\]
since \(\beta_i=\sqrt{1-c_i^2}\ge1-|c_i|\). The transverse contact probability \(\mathfrak m\) has masses \(m_i\beta_i/J\) at \(n_i\) and zero first moment. Its convolution with the periodic kernel \(\eta(t)=(\pi-t)\sin t/(2\pi)\), \(0\le t\le2\pi\), gives the probability density \(\mathsf k\). In distributions \(\eta''+\eta=\delta_0-\cos t/\pi\) by the unit jump of \(\eta'\). Hence \(\mathsf k''+\mathsf k=\mathfrak m\).

Subtracting \(\cos t/(2\pi)\) from the kernel leaves this convolution unchanged. On \([0,\pi]\) the new numerator has derivative \((\pi-t)\cos t\) and maximum \(\pi/2\). By symmetry \(0\le\mathsf k\le1/4\).
\vfill\trail{\go{bigdiam}{Global bound}\qquad\go{mw:curv}{Barrier}\qquad\go{sec6}{Contact measure}}

\flag{G.1}{Integration up to the ends of a diameter}
\subhead{The perimeter controls the transverse mean}
Use the section support \(v(u,\theta)\) in §24.2 at scale one, measured from \(P_0+ue\). It is nonnegative and concave in \(u\). Strict convexity gives zero limits at both ends. In the interior the sections are transverse and smooth, with \(w=v+v_{\theta\theta}>0\). At each such \(u\), integration in angle and the contact inequalities of §24.2 give
\[
 \int_0^{2\pi}w\,\mathsf k\,\dd\theta=\int v\,\dd\mathfrak m\le q/J .
\]
Indeed, if \(d_i\) is the supporting distance from \(P_0\), then
\[
 c_i u+\beta_i v(u,n_i)\le d_i,\qquad
 J\int v\,\dd\mathfrak m\le\sum_i m_i(d_i-c_i u)=q.
\]
Let \(I_v\) average \(v\) against \(\mathsf k\) and the longitudinal probability density \(\pi\sin(\pi u/\ell)/(2\ell)\). The angular integral of \(v\) with respect to \(\dd\theta\) is the sectional perimeter. Its integral in \(u\) is at most \(\mathcal A\) by coarea on the boundary. The first tent inequality in \eqref{mw:der} and \(\mathsf k\le1/4\) give
\[
 I_v\le\frac{\mathcal A}{\pi\ell}=\frac{4R}{x\ell}.
\]
A concave nonnegative profile has maximum at most twice its unweighted mean by comparison with a tent. For fixed direction the projection support is the maximum of \(v\) along the segment. The transverse projection therefore has perimeter at most \(2\mathcal A/\ell\). The body lies in the sum of this projection and the diameter segment. A planar body's spherical mean support equals its perimeter divided by eight, since \(\int_0^\pi\sin^2 t\,\dd t/(4\pi)=1/8\). Thus
\[
 R\le\ell/4+\pi R/(x\ell),\qquad
 I_v\le\frac1{x(1-\pi/(x\ell))}<1.022/x .
\]

\subhead{Only the support must converge at the ends}
Trim the segment to \([\varepsilon,\ell-\varepsilon]\) of length \(\ell_\varepsilon=\ell-2\varepsilon>0\). Write \(E\) for the same angular average with the translated sine density of length \(\ell_\varepsilon\), \(I=Ev\) and \(\Lambda=\sqrt{1+v_u^2}\). The curvature inequalities of §\ref{sec5} give \(-v_{uu}\ge a\Lambda^3\) and \(2h\ge1/(\Lambda w)\), with \(a\) the smaller curvature. By \(h^\sigma\le Da\), integration by parts and Jensen,
\[
 \frac{\pi^2D}{\ell_\varepsilon^2}I\ge D E(-v_{uu})
 \ge 2^{-\sigma}E(w^{-\sigma}\Lambda^{3-\sigma})
 \ge (2q/J)^{-\sigma} e^{-(\sigma-3)E\log\Lambda}.
\]
Indeed \(D(-v_{uu})\ge h^\sigma\Lambda^3\ge 2^{-\sigma}w^{-\sigma}\Lambda^{3-\sigma}\). All derivatives and both logarithms are bounded on the trimmed cylinder. The discarded endpoint term is \(-\pi^2D/(2\ell_\varepsilon^2)\) times the sum of the endpoint angular means of \(v\). In the last step use \(E\log w\le\log(Ew)\). By \eqref{mw:der}, \(E\log\Lambda\le E|v_u|/2\le\pi I/(2\ell_\varepsilon)\). After this substitution only \(I\) needs a limit. Rescaling to \([0,1]\) gives \(I\to I_v\) by bounded convergence.
\flag{G.1}{A ceiling that depends on the inradius}
\subhead{The length bound on the full segment}
Assume still \(\ell>\max(300,150/x)\). Letting \(\varepsilon\downarrow0\) and using \(J\ge1-2q/\ell\), we obtain
\[
 \frac{\pi^2D}{\ell^2}I_v\ge
 \left(\frac{1-2q/\ell}{2q}\right)^\sigma
 \exp\big(-(\sigma-3)\pi I_v/(2\ell)\big).
\]
Since \(x\ell>150\) and \(q\le1\), this gives
\[
 \ell^2\le\pi^2D\,I_v
 \left(\frac{2q}{1-2q/\ell}\right)^\sigma
 \exp\big((\sigma-3)\pi I_v/(2\ell)\big)
 <\frac{10.2D}{x}(2.04q)^\sigma .
\]
Indeed \(\pi^2\cdot1.022<10.2\), and the combined logarithmic loss per power is at most \(v_0=2/298+1.022\pi/300\), with \(e^{v_0}\le1/(1-v_0)<1.02\).

\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{The local ceiling.} For \(x>0\) and \(q\le0.60\) set
\[
 U_{\rm loc}(x,q)=\max\left(300,\frac{150}x,
       \sqrt{\frac{10.2D_0}x(2.04q)^{15}}\right).
\]
Then \(\ell\le U_{\rm loc}(x,q)\,1.4^p\). This includes the case \(\ell\le\max(300,150/x)\).
\end{tcolorbox}
To check the exponent, use \eqref{ext:global} and \(2.04\cdot0.60\cdot(5/4)^2<1.4^2\). The estimate is strongest at small inradius and moderate \(x\). For instance, \(x=1,\ q=0.4\) gives a ceiling below \(510\) at fifteen, compared with \(10780\) in \eqref{ext:global}.

\begin{center}
\CFfigurealt{At x equal to one and exponent fifteen the local ceiling rises from 300 at q equal to 0.30 to about 10570 at 0.60. The global ceiling is 10780.}%
\begin{tikzpicture}[x=1.94cm,y=.213cm,font=\sml,text=Navy]
\foreach \y/\s in {0/0,5/5000,10.78/10780}{
\draw[Navy!24] (0,\y)--(6,\y);
\node[left] at (0,\y) {\(\s\)};}
\draw[Blue,densely dashed,line width=1pt] (0,10.78)--(6,10.78);
\node[below right] at (0,10.65) {Global ceiling};
\draw[Navy,line width=.65pt] (0,11)--(0,0)--(6.14,0);
\foreach \i/\q in {0/0.30,1/0.35,2/0.40,3/0.45,4/0.50,5/0.55,6/0.60}{
 \draw[Navy] (\i,0)--++(0,-.3)node[below,inner sep=2pt]{\(\q\)};}
\draw[Navy,line width=1.3pt] plot coordinates {(0.0,0.30000) (0.1,0.30000) (0.2,0.30000) (0.3,0.30000) (0.4,0.30000) (0.5,0.30000) (0.6,0.30000) (0.7,0.30000) (0.8,0.30000) (0.9,0.30000) (1.0,0.30000) (1.1,0.30000) (1.2,0.30000) (1.3,0.30000) (1.4,0.30000) (1.5,0.31129) (1.6,0.34380) (1.7,0.37922) (1.8,0.41775) (1.9,0.45963) (2.0,0.50511) (2.1,0.55443) (2.2,0.60787) (2.3,0.66572) (2.4,0.72829) (2.5,0.79589) (2.6,0.86885) (2.7,0.94755) (2.8,1.03235) (2.9,1.12366) (3.0,1.22188) (3.1,1.32745) (3.2,1.44085) (3.3,1.56254) (3.4,1.69304) (3.5,1.83289) (3.6,1.98264) (3.7,2.14287) (3.8,2.31422) (3.9,2.49731) (4.0,2.69283) (4.1,2.90148) (4.2,3.12399) (4.3,3.36115) (4.4,3.61376) (4.5,3.88265) (4.6,4.16872) (4.7,4.47288) (4.8,4.79609) (4.9,5.13934) (5.0,5.50369) (5.1,5.89021) (5.2,6.30005) (5.3,6.73437) (5.4,7.19441) (5.5,7.68144) (5.6,8.19679) (5.7,8.74184) (5.8,9.31802) (5.9,9.92684) (6.0,10.56983)};
\node[anchor=east] at (5.18,7.3) {Local ceiling};
\draw[Navy,line width=.55pt] (2,.5)--(2,4.4)node[above]{\(505.1\)};
\filldraw[fill=Gold,draw=Navy] (2,.5051) circle (2.65pt);
\node[right] at (6.14,0) {\(q\)};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Two diameter bounds at \(\sigma=15,\ x=1\).} The lower curve plots the local formula. The marked value is rounded for display.}\label{fig:ext-bound}
\end{center}
\zwi{Where the decimal factors enter.}
The logarithmic losses per power from the contact and inclination factors satisfy
\[
 -\log(1-2q/\ell)\le\frac{2q}{\ell-2q}\le\frac2{298},
 \qquad
 \frac{\sigma-3}{\sigma}\frac{\pi I_v}{2\ell}
 \le\frac{1.022\pi}{2x\ell}<\frac{1.022\pi}{300}.
\]
Thus \(2.04=2\cdot1.02\) is used before splitting the exponent as \(15+p\). The marked point illustrates the formula and plays no role in the inequalities.

\zwi{Why keep both bounds?} The local ceiling deteriorates as \(x\) decreases. In that case the area is large relative to the total mean curvature. This determines which derivative to use on the next page.
\vfill\trail{\go{ext:diam}{Perimeter estimate}\qquad\go{ext:switch}{Correction}\qquad\go{ext:boxes}{Rectangle test}}

\flag{G.2}{Selecting the derivative}
\subsection{A correction with two branches}\label{ext:switch}
\begin{CFdefinition}{The area and width correction}\label{ext:correction}
\CFdata{On a normalized convex surface in \(\mathbb R^3\) let \(V,\mathcal A,\dd\mu,h\) denote volume, area, area measure and half the curvature sum. Set \(\mathcal W=\int h\,\dd\mu\). For flow exponent \(\sigma\) put \(p=\sigma-15\in[0,5]\). Rows \(i=1,\ldots,6\) below give threshold factors \(B_i,a_i\) and slopes \(w_i\). Put \(w_0=0\), \(t_+=\max(t,0)\).}
Put \(Z_*=\max(\mathcal W,\mathcal A/4)\), \(R_i=B_i a_i^p\), \(R_7=\infty\), and
\[
 \mathcal J_* = V-\tfrac12\mathcal A+
 \sum_{i=1}^{6}(w_i-w_{i-1})(Z_*-4\pi R_i)_+ .
\]
\end{CFdefinition}
\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.90\linewidth}{@{\extracolsep{\fill}}crrrr@{}}
\toprule
\(i\)& \(B_i\)& \(a_i\)& \(w_i\)& \(m_i\)\\\midrule
1&2&1&0&0\\
2&4&1.13&0.095&0.140\\
3&16&1.19&0.130&0.240\\
4&50&1.25&0.160&0.430\\
5&145&1.31&0.180&0.690\\
6&300&1.43&0.210&1.800\\\bottomrule
\end{tabular*}
\end{center}
The column \(m_i\) is used in §\ref{ext:line}. Assign row \(i\) when \(R_i\le Z_* /(4\pi)\le R_{i+1}\) and use the uncorrected case of §\ref{ext:near} below \(R_1\). At endpoints both tests are available. For a fixed row the applicable derivatives have coefficients
\[
\begin{array}{c|c|c|c}
\text{branch}&\text{condition}&(\mu,w)&\text{lower bound on }R\\\hline
\text{width}& x\ge1/4 &(1,w_i)& B_i a_i^p\\
\text{area}&x\le1/4 &(1-w_i/2,0)&4
\end{array}
\]
Indeed \(Rx\ge1\) gives the area bound, and \(w_i\mathcal A/4\) changes the factor of \(-\mathcal A/2\) to \(1-w_i/2\). By the first variations of §\ref{mw:phi}, a nonpositive derivative on an active branch requires
\begin{equation}\label{ext:bad}
 0\ge \frac{V'-\mu\mathcal A'/2+w\mathcal W'}{\mathcal A}
 =y-\mu+wx+\avg{(\mu h-1-wK)h^\sigma}.
\end{equation}
For clarity, the variations with \(F=h^\sigma\) are
\[
 \frac{V'}{\mathcal A}=y-\avg F,\quad
 \frac{\mathcal A'}{2\mathcal A}=1-\avg{hF},\quad
 \frac{\mathcal W'}{\mathcal A}=x-\avg{KF}.
\]
For the last identity differentiate \(\mathcal W=4\pi[s]\) and use the Gauss map \(K\,\dd\mu=\dd\omega\). The next page shows exactly which branch to use. It suffices to exclude a nonpositive derivative on every active branch of a nonspherical slice.
\vfill\trail{\go{ext:prop}{Proposition}\qquad\go{ext:corners}{One-sided derivatives}\qquad\go{ext:near}{Small width}}

\flag{G.2}{At a threshold or a tie}
\subhead{Why the one-sided test covers both extrema}\phantomsection\label{ext:corners}
Let \(z\) be a real variable and \(c_j=4\pi\sum_{i=1}^j(w_i-w_{i-1})R_i\) for \(0\le j\le6\), with \(c_0=0\). The correction in Definition~\ref{ext:correction} is the value at \(Z_*\) of
\[
 \Phi(z)=\sum_{i=1}^6(w_i-w_{i-1})(z-4\pi R_i)_+
         =\max_{0\le j\le6}(w_jz-c_j).
\]
Indeed the difference of consecutive affine terms is
\((w_j-w_{j-1})(z-4\pi R_j)\). The thresholds increase and the slopes are nondecreasing. Thus the affine terms increase up to the last crossed threshold and decrease afterwards. The terms for \(j=0,1\) coincide everywhere. Use the small-width test up to \(R_1\) and row one from \(R_1\) to \(R_2\) for this same zero slope.

Since all slopes are nonnegative, \(\mathcal J_*\) is the maximum of the finite list of smooth functions
\[
 V-\mathcal A/2+w_j Z-c_j,\qquad
 Z\in\{\mathcal W,\mathcal A/4\},\quad 0\le j\le6 .
\]
An active function attains the maximum at the time in question. When \(w_j>0\), its choice of \(Z\) must attain \(Z_*\). With zero slope the two functions agree identically and we can always choose a maximizing \(Z\).

\zwi{Which derivative has the required sign?}
Write \(b_i\) for the derivatives of the active functions at a time \(\tau\). All inactive functions remain strictly lower nearby, since the list is finite. Subtract the common value at \(\tau\), use the first-order expansions and divide by the signed time increment. Thus
\[
 D_+\mathcal J_*(\tau)=\max_i b_i,\qquad
 D_-\mathcal J_*(\tau)=\min_i b_i .
\]
At a maximum the right derivative is nonpositive. At a minimum the left derivative is nonpositive. In either case some active function satisfies \eqref{ext:bad}, even at a simultaneous row threshold and \(x=1/4\). All tests use closed ranges, so no direction of crossing has to be presumed.
\zwi{A simple check of the sign.} For \(\max(-t,2t)\) at zero the left derivative is \(-1\) and the right derivative is \(2\). The minimum supplies one nonpositive derivative. Picking an arbitrary tied branch could lose that sign.
\scopebox{Reading the switch}{For example, at \(\sigma=15,\ R=100\) the width branch selects row four if \(x=1\). At \(x=1/10\) the area branch instead gives \(Z_* /(4\pi)=R/(4x)=250\), in row five. The derivative then uses \(\mu=0.91\) and \(w=0\).}
\vfill\trail{\go{ext:prop}{Proposition}\qquad\go{ext:line}{Speed estimate}\qquad\go{ext:near}{Small width}}
\flag{G.3}{Paying for Gauss curvature}
\subsection{A lower bound for the speed term}\label{ext:line}
On the width branch use \(a_*=a_i,\ m=m_i\). On the area branch use \(a_*=1/\mu,\ m=0\). Define
\[
 c=\frac{(14/15)^{14}}{15\mu^{19}},\qquad
 g(h)=\mu h-1-wh^2,\qquad G(h)=h^{15}g(h).
\]
The following finite inequalities hold in each row.
\begin{equation}\label{ext:polys}
 \begin{aligned}
 &g(h)\ge0,\quad G''(h)>0 &&(a_*\le h\le N_*),\\
 &-g(h)h^{13}\le m &&(0\le h\le a_*,\ \ w>0).
 \end{aligned}
\end{equation}
For the first line evaluate the concave quadratics \(g(h)\) and \(G''(h)/h^{13}=240\mu h-210-272wh^2\) at both endpoints. For the second split \([0,a_*]\) into 2500 equal intervals \([u,v]\) and bound the left side by \(v^{13}\max(0,-g(u),-g(v))\) using convexity of \(-g\). These rational comparisons are included in \CFprog{18}.

\zwi{Existence of a positive slope.} We have \(g'(a_*)>0\), since either \(w=0\) or \(\mu=1\) and \(2wa_*\le2\cdot0.21\cdot1.43<1\). Hence \(G'(a_*)>0\), and \eqref{ext:polys} keeps the derivative positive throughout the tangent interval.

\subhead{Why the cost has power thirteen}
For a tangent point \(T\in(a_*,N_*)\) set \(d=G'(T)>0\) and \(\alpha=T-G(T)/d\). Use only \(\alpha\ge a_*\). We claim
\begin{equation}\label{ext:affine}
 (\mu h-1-wK)h^\sigma+ma_*^pK
 \ \ge\ -ch+d\alpha^p(h-\alpha)_+ .
\end{equation}
For \(h\ge a_*\), \(K\le h^2\) gives the lower bound \(h^pG(h)\). Use its nonnegativity up to \(\alpha\), and the tangent to \(G\) and \(h^p\ge\alpha^p\) beyond \(\alpha\).

For \(h\le a_*\) the positive part is zero. The left side is affine in \(K\), so use \(K=0,h^2\). At zero, for \(t=\mu h\le1\),
\[
 (1-\mu h)h^{\sigma-1}=\mu^{1-\sigma}(1-t)t^{\sigma-1}
 \le\mu^{-19}\max_{0\le t\le1}(1-t)t^{14}=c .
\]
For \(t\ge1\) the sign is immediate. This also handles \(w=0\). At \(K=h^2\) with \(w>0\), it suffices to cover the loss \((-g(h))_+h^{15+p}\) by \(ma_*^p h^2\). Cancel \(h^2\), use \(h^p\le a_*^p\) and apply \eqref{ext:polys}.
\scopebox{Cancellation on a wide slice}{Since \(K\,\dd\mu=\dd\omega\), the cost is \(ma_*^p\avg K=ma_*^p x/R\). On the width branch it is at most \(mx/B_i\). On the area branch it vanishes.}

\flag{G.3}{From speed to support}
\subhead{Two means, one tangent}\phantomsection\label{ext:means}
Suppose \eqref{ext:bad} holds in row \(i\). Write \(Z=\mu-(w-m/B_i-c)x\). Combining \eqref{ext:affine} with \(\avg h=x\) yields
\[
 0\le d\alpha^p\avg{(h-\alpha)_+}\le Z-y .
\]
At an incenter \(q\le s\le S\). Since \(\avg{hs}=1\) and \(\avg s=y\), the same positive part gives
\[
 \begin{aligned}
 1-qx-\alpha(y-q)
 &=\avg{(h-\alpha)(s-q)}\\
 &\le(S-q)\avg{(h-\alpha)_+}.
 \end{aligned}
\]
Thus any \(U\) satisfying \(S-q\le U\alpha^p\) implies
\begin{equation}\label{ext:test}
 y\le Z,\qquad 1+(\alpha-x)q-\alpha y\le (U/d)(Z-y).
\end{equation}

\zwi{Choosing the height.}
Always \(S-q\le \ell\le4R\) and \(R\le Z_* /(4\pi)\). In rows \(i<6\) keep only tangents with \(\alpha\ge a_{i+1}\) and put \(U=4B_{i+1}\). In row six keep \(\alpha\ge5/4\) and put \(U=L_0\) by \eqref{ext:global}. In any row with \(\alpha\ge1.4\) and \(q\le0.60\) take the smaller of this bound and \(U_{\rm loc}(x,q)\).

\begin{tcolorbox}[colback=Def,colframe=Navy,leftrule=1pt]
\textbf{A trial point in row six.} Test \(x=1,\ q=0.4\) on the width branch without assuming a surface realizes these data. Then \(a_*=1.43\), \(w=0.21\), \(m=1.8\). The Gauss cost after averaging is at most \(1.8/300=0.006\). With \(T=1.70\),
\[
 g(T)=1.70-1-0.21(1.70)^2=0.0931,\qquad
 d=T^{14}\big(15g(T)+T(1-2wT)\big).
\]
This gives \(d>3100\) and \(\alpha>1.61\). We may take \(U=510\), so \(U/d<0.165\). The global ceiling alone would give \(10780/d>3\), too large to obtain a lower bound for \(y\) from this tangent.
\end{tcolorbox}

To see the gain, try \(y=0.75\) at this point. It passes \(y\le Z\), since \(Z=0.796+c\) with \(0<c<0.026\). But the same rational substitution gives \(\alpha<1.62\). Thus
\[
 1+(\alpha-x)q-\alpha y=0.6-0.35\alpha>0.033,\qquad
 (510/d)(Z-y)<0.165\cdot0.072<0.012 .
\]
This violates the second inequality in \eqref{ext:test}. The full check uses bounds valid on rectangles, including all their edges.

\zwi{Trial points.} Use \(100T=110,112,\ldots,210\). Discard points outside \(a_*<T<N_*\), with nonpositive derivative, or failing the requirements on \(\alpha\). Every retained tangent yields a necessary condition. It suffices to find one contradiction on each rectangle.
\vfill\trail{\go{ext:diam}{Local bound}\qquad\go{ext:boxes}{Exact tests}}

\flag{G.4}{Small mean width}
\subsection{Two supporting lines near the sphere}\label{ext:near}
It remains to consider \(Z_* /(4\pi)\le2\). Here \(1\le R\le2\), \(x\ge1/2\), and the correction has slope zero. Thus \eqref{ext:bad} holds with \(\mu=1,w=0\). For all \(h\ge0\),
\[
 (h-1)h^\sigma\ge \varphi(h):=(h-1)h^{15}.
\]
For \(h<1\) the negative factor multiplies a decreasing power, and for \(h>1\) both factors are positive. Each tangent \(l_v(h)=\varphi(v)+\varphi'(v)(h-v)\) with \(v\ge14/15\) supports \(\varphi\) globally. Indeed \(\varphi''(h)=h^{13}(240h-210)\) is positive on \([14/15,\infty)\). The tangent at \(14/15\) passes through zero and supports \(\varphi\) to its left by minimizing \(\varphi(h)/h\). Every later tangent is below it there, since its slope is larger and it lies below \(\varphi\) at \(14/15\). The tangent at \(6/5\) forces \(x<6/5\), since \(\varphi(6/5)>1\) and \(\avg{\varphi(h)}\le1-y<1\). Consequently \(0\le\delta<1.4\).

\subhead{A lower bound and a second slope}
Choose \(v\) in \(\{14/15,0.96,0.98,1\}\) and \(100T=102,104,\ldots,134\). Write \(l_T-l_v=d(h-\alpha)\) with \(d=\varphi'(T)-\varphi'(v)>0\). Then
\[
 \varphi(h)\ge \max(l_v(h),l_T(h))=l_v(h)+d(h-\alpha)_+ .
\]
Equation~\eqref{ext:bad} gives \(d\avg{(h-\alpha)_+}\le Z-y\), with \(Z=1-l_v(x)\). Average once more using \(s-q\) as in §\ref{ext:means}. We obtain \eqref{ext:test} directly, with no power of \(\alpha\), since
\[
 S-q\le U=\min\{4R-q,\,4(R-q)+R/2\}.
\]
Here \(S\le\ell\le4R\), and \eqref{mw:sup} gives the second bound by \(2\sqrt{R(R-q)}\le2(R-q)+R/2\).

\subhead{Separate the equality case before dividing}
Set \(\theta=rx\). The principal radii exceed \(r\), so the support \(s-r\) has positive radius tensor \(\bar\nabla^2s+(s-r)\bar g\) on the round sphere with metric \(\bar g\). It defines a smooth inner body with interior. In particular \(q>r\). The inner parallel volume argument of §\ref{oneslice} uses only this radius condition. Hence \eqref{mw:af} holds for our \(r\).

With \(F=h^\sigma\) the dissipation is
\[
 0\le\mathcal D=\avg{(h-1)(F-1)}
 \le2-x-y\le k/\gamma,\qquad \gamma=(1+\sqrt{xy})/2 .
\]
The middle inequality follows by expanding \(\mathcal D\) in \eqref{ext:bad}. The last uses \(x+y\ge2\sqrt{xy}\). If \(k=0\), then \(\delta=0\) by \eqref{mw:af} since \(0<\theta<1\). The spectral gap in \eqref{biggap} leaves only constant support up to translation, and \(\mathcal D=0\) forces \(h=1\). This is a unit sphere.
\vfill\trail{\go{mw:af}{Inner deficit}\qquad\go{ext:varproof}{Positive deficit}\qquad\go{ext:boxes}{Rectangles}}

\flag{G.4}{A variance estimate valid from fifteen}
\subhead{Where the exponent enters}\phantomsection\label{ext:varproof}
Suppose \(k>0\). Move to Steiner coordinates, where the first harmonics of \(s\) vanish. Put \(v=s-y\), \(b_*=y-\min s\), \(I=\{(h-1)v>0\}\) and \(j=\avg{\mathbf1_I(h-1)v}\). Then \(j\ge\avg{(h-1)v}=k\). Cauchy--Schwarz and \eqref{mw:young}, valid for \(\sigma>1\), give
\[
 j^2\le\mathcal D\avg{\mathbf1_I v^2\frac{h-1}{h^\sigma-1}}
 \le\frac{k}{\gamma}\left(\frac{\avg{hv^2}}{\sigma}+b_*j\right).
\]
On \(I\cap\{h<1\}\) we have \(-b_*\le v<0\), so \((1-h)v^2\le b_*(h-1)v\).

The inner body with support \(s-r\) has the same Steiner point. This point lies in it by averaging the inverse Gauss map, so \(s\ge r\). The other lower bound in \eqref{mw:minimum} uses only \eqref{biggap} and the test function \((1+n\cdot e)^2\) with \(e\) pointing toward an incenter when this direction is defined. Thus
\[
 \min s\ge m_*=\max\{r,3q-R(2.035+0.75\delta)\}.
\]
Since \(\gamma\ge1-k/2\), if \(1-k/2-y+m_*>0\) then
\[
 \frac{\avg{hv^2}}{\sigma}
 \ge j(\gamma j/k-b_*)\ge k(1-k/2-y+m_*).
\]
Multiplying the last expression by fifteen gives a lower bound for \(\avg{hv^2}\), also valid when the parenthesis is nonpositive by nonnegativity.

\subhead{The upper bound is geometric}
In §\ref{variance} the spectral estimate for \(u=(s-r)/(R-r)\) uses \(0\le u\le4\), \([u]=1\) and zero first harmonics. The segment to a farthest point of the inner body gives \(u\le4\) by averaging. Since \(2(R-r)\ge2(1-r)>3r\), the same integration by parts gives \([fu^2]\le R\) with \(f=s+\bar\Delta s/2\). Using \(h\,\dd\mu=f\,\dd\omega\) and subtracting the weighted mean \(1/x\) as there yields
\[
 x\avg{hv^2}\le x^2(R-r)^2-(1-rx)^2+k^2 .
\]
Indeed \(x\avg{h(s-r)^2}\le x^2(R-r)^2\) by integrating against the linear density. The identity \(\avg{h(s-1/x)}=0\) gives
\[
 x\avg{h(s-y)^2}=x\avg{h(s-r)^2}-(1-\theta)^2+k^2 .
\]
Combine the bounds and divide by \(k>0\) to obtain
\begin{equation}\label{ext:variance}
 (2(1-\theta)+\delta)\,\delta/k+k
 \ \ge\ 15x(1-k/2-y+m_*).
\end{equation}
\flag{G.5}{Rational bounds on rectangles}
\subsection{A closed cover of all candidate slices}\label{ext:boxes}
Check \(x\in[1/4,N_*]\) for width, \(x\in[0,1/4]\) for area and \(x\in[1/2,6/5]\) in §\ref{ext:near}. In every case \(q\in[r,1]\). For small width use the bands \([d_0,d_1]\) for \(\delta\) on the next page. All endpoints are included.

\subhead{Why the erosion bound applies to each of the three tests}
In every case the inner body argument in §\ref{ext:near} applies, as it uses only the strict radius bound in §\ref{ext:diam}. Write \(\theta=rx,\ u=1/(Rx)\), so \(0<\theta\le rN_*<1\) and \(0<u\le1\). With the area and mean curvature ratios of §\ref{oneslice} we have
\[
 A_0=1-2\theta+\theta^2u,\quad b_0=x(1-\theta u),\quad
 d_{\rm vol}=r(3-3\theta+\theta^2u).
\]
Here \(d_{\rm vol}\) is \(3(V-V_{-r})/\mathcal A\), to distinguish it from a band endpoint. For \(H_0=q-r\), mixed area comparison and coarea in \eqref{mw:erosion} give
\[
 b_0H_0\le A_0,\qquad
 y\le d_{\rm vol}+3\int_0^{H_0}\frac{(A_0-b_0v)^2}{A_0}\,\dd v .
\]
This comparison allows nonsmooth inner bodies beyond distance \(r\).
For \([x_-,x_+]\times[q_-,q_+]\) put \(t=rx_-\). In a row let \(C=B_i\) for width and \(C=4\) for area. Set \(u_+=\min(1,1/(Cx_-))\), interpreted as one at zero. For small width instead take \(u_+=1/(1+d_0)\), \(R_+=\min(2,(1+d_1)/x_-)\). Then \(1/(Rx)\le u_+\). Form
\[
 A_+=1-2t+t^2u_+,\quad
 b_-=\min_{z\in\{x_-,x_+\}}z(1-rzu_+),\quad H_+=q_+-r .
\]
The formulas for \(A_0,d_{\rm vol}\) decrease in \(\theta\) and increase in \(u\). In \(b_0\), first increase \(u\) to \(u_+\), then minimize the concave quadratic at the endpoints. This works even if \(rx>1/2\). Discard if \(x_-q_->1\), \(A_+\le0\) or \(b_-(q_--r)>A_+\).

On the true integration interval \(0\le b_0v\le A_0\). There \((A-bv)^2/A\) increases with \(A\) and decreases with \(b\) for \(0\le bv\le A\). Increase \(A\) to \(A_+\), decrease \(b\) to \(b_-\) and only then extend to \(H_+\), using the nonnegative square. This gives
\[
\begin{aligned}
 y\le y_+&=r(3-3t+t^2u_+)+3A_+H_+-3b_-H_+^2+b_-^2H_+^3/A_+,\\
 y\ge y_-&=\max\{q_-,1/N_*,q_-+(1-q_-x_+)/N_*\}.
\end{aligned}
\]
The lower bound follows from \(1-qx=\avg{h(s-q)}\le N_*(y-q)\) and monotonicity of \(q+(1-qx)/N_*\) in \(q\) since \(x\le N_*\).

\flag{G.5}{Tangents and the last variance test}
\subhead{A closed interval of possible values for \(y\)}\phantomsection\label{ext:tangents}
Every affine constraint in \eqref{ext:test} holds for the same \(y\). Intersect the successive bounds. For each choice of \(Z\), let \(Z_+\) be its larger endpoint value and decrease \(y_+\) to \(\min(y_+,Z_+)\). Use \(U\) evaluated at \(R_+,q_-\) for small width. Elsewhere use the local improvement only at \(x_->0,\ q_+\le0.60,\ \alpha\ge1.4\), inserting \(x_-,q_+\) and rounding the square root up to one plus its integer part. This gives an upper bound since the local ceiling decreases with \(x\) and increases with \(q\).

With \(\lambda=U/d\) the resulting upper bound for the multiplier, \(Z-y\ge0\) ensures that
\[
 (\alpha-\lambda)y\ge1+(\alpha-x)q-\lambda Z(x).
\]
If \(\lambda<\alpha\), raise \(y_-\) to at least
\[
 \frac{1+\min_{v\in\{q_-,q_+\}}(\alpha-x_+)v-\lambda Z_+}{\alpha-\lambda}.
\]
Otherwise the main check skips this last update. A nonpositive denominator cannot be used to infer a lower bound. Discard as soon as \(y_->y_+\). Equality alone never suffices for this exclusion.

\scopebox{What has been eliminated}{On a row, \(a_*^p\) cancels against the width threshold whenever \(m>0\), and the height bound absorbs \(\alpha^p\). In the small-width test, the speed comparison and variance bound use only \(\sigma\ge15\). No discretization of the exponent is involved.}

\subhead{Dividing by a deficit that can approach zero}
Only the small-width test remains. Here \(0<t\le\theta\le6r/5<1/2\). Rewrite \eqref{mw:af} for \(k>0\) as
\[
 k\ge\frac{\theta(1-\theta)\delta}{1-\theta+\delta},\qquad
 \frac\delta k\le\frac1\theta+\frac{\delta}{\theta(1-\theta)} .
\]
The right sides are respectively increasing and decreasing in \(\theta\) on this interval. Both increase in \(\delta\). Consequently
\[
 k_-=\max\left(1-x_+y_+,\frac{t(1-t)d_0}{1-t+d_0}\right)
 \le k\le k_+=1-x_-y_- .
\]
Discard if \(k_->k_+\). Use \(B=(1-t+d_1)/(t(1-t))\) as an upper bound for \(\delta/k\), decreasing it to \(\min(B,d_1/k_-)\) only if \(k_->0\). This handles the band starting at zero. Put \(m_-=\max(r,3q_--R_+(2.035+0.75d_1))\). Discard if
\[
 (2(1-t)+d_1)B+k_+<15x_-(1-k_+/2-y_++m_-).
\]
Only a positive parenthesis can pass this strict test. Replacing \(x\) by \(x_-\) on the right is therefore valid, contradicting \eqref{ext:variance}.
\flag{G.6}{The final comparison}
\compacttext
\subsection{Finite verification and the two extrema}\label{ext:finish}
Use \CFprog{18} with exact rational arithmetic. Bisect every surviving rectangle at the midpoint in \(x\) when \(x_+-x_->2(q_+-q_-)\), and in \(q\) otherwise. Keep both closed children. The table gives all visited rectangles, including the roots. Depth starts at zero. No undecided rectangle remains.
\begin{center}\small\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
\(B_i\)&2&4&16&50&145&300\\\midrule
Width branch&271&189&181&343&791&1715\\
Maximum depth&13&11&11&13&17&17\\
Area branch&1&1&1&11&17&23\\
Maximum depth&0&0&0&5&7&8\\\bottomrule
\end{tabular*}
\par\medskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrlrr@{}}
\toprule
\(100\delta\)&Visited&Depth&\(100\delta\)&Visited&Depth\\\midrule
\([0,1]\)&2469&19&\([10,20]\)&1695&15\\
\([1,2]\)&6001&21&\([20,40]\)&675&13\\
\([2,3]\)&40167&25&\([40,80]\)&335&11\\
\([3,4]\)&12903&21&\([80,150]\)&155&9\\
\([4,5]\)&5435&19&\([150,200]\)&97&7\\
\([5,10]\)&4631&17&&&\\\bottomrule
\end{tabular*}
\end{center}
The \(78\,107\) visits above include internal nodes. The \(23\) initial rectangles give \((78\,107+23)/2=39\,065\) terminal rectangles, since each subdivision has two children. Every terminal rectangle is excluded by an inequality proved above.

\subhead{Two checks with different subdivisions}
For a separate check, \CFprog{19} uses trisection, expanded tangent coefficients and exact integration of the quadratic by Simpson's rule. The \(32\,079\) terminal rectangles have the required area in each starting domain.

A further check, \CFprog{20}, divides both axes at once. It checks the cost polynomial \(m+g(h)h^{13}\) for \(w>0\) on \([0,a_*]\) by nonnegative Bernstein coefficients after subdivision. To test a line set \(b=d\alpha\). Before dividing by any coefficient, use \eqref{ext:test} in the form
\[
 d+(b-dx)q-UZ(x)\le(b-U)y.
\]
At fixed \(U\) the minimum on the left occurs at a corner, by affinity in each variable separately. It supplies a lower bound if \(b>U\), an upper bound if \(b<U\), and a direct test if \(b=U\). Rounding the local square root strictly up to a multiple of \(1/16\) is sufficient. All \(15\,128\) terminal rectangles are excluded. Both additional checks start from the analytic inequalities and run separately.
\vfill\trail{\go{ext:boxes}{Starting domains}\qquad\go{ext:tangents}{Bounds}\qquad\go{ext:ends}{Conclusion}}

\flag{G.6}{From extrema to convergence}
\subhead{Returning to the compact family}\phantomsection\label{ext:ends}
Fix a time-zero slice of an orbit in \(\Omega\). If an active branch satisfies \eqref{ext:bad}, there are two possibilities.
\begin{itemize}
\item For \(Z_* /(4\pi)\ge2\) take the active row and branch from §\ref{ext:switch}. The two row tests of §\ref{ext:boxes} exclude every candidate, including the endpoints.
\item For \(Z_* /(4\pi)\le2\) the correction vanishes. If \(k>0\), the variance and supporting lines exclude every candidate. If \(k=0\), the equality argument in §\ref{ext:near} gives a unit sphere.
\end{itemize}
Thus a nonpositive active derivative forces a unit sphere, possibly translated. In this statement the sign is imposed on the derivative of a single active function. No differentiability of the maximum at a tie is required.

The map taking an orbit to \(\mathcal J_*\) at time zero is continuous on the compact family \(\Omega\) of page~\pageref{ext:family}. Its extrema are attained. By time translation invariance the maximizing orbit has \(D_+\mathcal J_*\le0\) at zero, and the minimizing orbit has \(D_-\mathcal J_*\le0\) there. Page~\pageref{ext:corners} gives an active branch of the required sign in each case.

On both extremal slices \(V=4\pi/3\), \(\mathcal A=\mathcal W=4\pi\) and \(Z_*=4\pi\). All thresholds exceed \(Z_* /(4\pi)\). Hence
\[
       \min_\Omega\mathcal J_*=-2\pi/3=\max_\Omega\mathcal J_* .
\]
The functional is constant on \(\Omega\). By shift invariance, every slice of every orbit now passes the same derivative test, so every slice is a unit sphere.

\subhead{The center and the full limit}
Write \(s(n,t)=1+c(t)\cdot n\). Since \(h=1\), the normalized equation gives \(c'=c\). Uniform boundedness for positive time gives \(c=0\). If the original normalized supports failed to converge to one in some \(C^j\), a sequence staying a fixed distance away would have a smoothly convergent subsequence by Theorem~\ref{th:D}. Its limit at zero would be one, a contradiction. The inverse Gauss map \(X=sn+\bar\nabla s\) gives the claimed smooth convergence. \hfill\(\square\)

The same rigidity proof works on the compact translation closure in Lemma~\ref{p:diam-compact} and its proof, yielding the criterion in Theorem~\ref{th:E}. Proposition~\ref{ext:prop} and Theorem~\ref{th:I} meet at twenty and supply the \([15,\infty)\) part of assertion~\textup{(ii)} of Theorem~\ref{th:A}.
\vfill\trail{\go{proof:A}{Proof of A}\qquad\go{ext:prop}{Proposition}\qquad\go{ext:finish}{Finite checks}}
\flag{H}{From twelve to fifteen}
\section{Using support and Gauss curvature together}\label{bridge}
\begin{CFproposition}{Roundness on the closed interval from 12 to 15}\label{br:prop}
\CFhyp{Fix a real \(12\le\sigma\le15\). A smooth closed connected strictly convex surface \(\widehat M_t\) in \(\mathbb R^3\) moves inward with speed \(H^\sigma\), where \(H\) is the sum of its principal curvatures. Let \(z,T\) denote its extinction point and time.}
\CFcon Without an initial pinching bound, up to reparametrization,
\[
 \frac{\widehat M_t-z}{[2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}}
       \longrightarrow\mathbb S^2\quad\text{in }C^\infty\quad(t\uparrow T).
\]
\end{CFproposition}
\CFproofhead{br:prop}{Proposition~\ref*{br:prop}}
A bound on mean width alone can leave a range of possible shapes. We obtain a second restriction by weighting the support by Gauss curvature. The two averages below refer to the same slice, so both constrain the same volume and area.

\subhead{Which facts carry over?}
Use the compact family \(\Omega\) of all late time limits on page~\pageref{ext:family}. Its construction uses Theorem~\ref{th:D} and applies for our fixed exponent. In the normalized equation \(s_\tau=s-h^\sigma\), \(s\) is support about the extinction point and \(h=H/2\) uses normalized curvatures. On one slice write \(K\) for Gauss curvature, \(V\) for volume, \(\mathcal A\) for area, \(\mathcal W=\int h\,\dd\mu\) and
\[
 R=\mathcal W/(4\pi),\quad x=\mathcal W/\mathcal A,\quad
 y=3V/\mathcal A,\quad \delta=Rx-1,\quad k=1-xy.
\]
Use \(\avg{\cdot}\) for the area average and brackets for the round probability average. For every choice of origin the Minkowski identities and \(K\,\dd\mu=\dd\omega\) give
\begin{equation}\label{br:mom}
 [s]=R,\quad \avg s=y,\quad \avg{hs}=1,\quad
 \avg K=x/R,\quad \avg{Ks}=x .
\end{equation}
As on page~\pageref{ext:family}, \(R\ge1\), \(\delta,k\ge0\), the inradius \(q\) satisfies \(q\le1,\ qx\le1\), and the diameter satisfies \(2R\le\ell\le4R\). For the first diameter bound average \(s(n)+s(-n)\le\ell\).

\CFplan{The proof separates long slices from small mean width.}{%
1 & §§\ref{br:scale}--\ref{br:rows} & Control the diameter and select an active derivative.\\
2 & §§\ref{br:point}--\ref{br:geom} & Use two moments of support on the same slice.\\
3 & §\ref{br:small} & At small width bound a weighted variance from both sides.\\
4 & §§\ref{br:tests}--\ref{br:finish} & Verify the inequalities and compare extrema.\\}
\scopebox{How to read the two averages}{The measure in \(\avg{hs}=1\) emphasizes large mean curvature. In \(\avg{Ks}=x\), Gauss curvature converts the integral to an average over directions. The two identities hold for the same support, even if a small part of the surface carries most of its Gauss curvature.}
\vfill\trail{\go{th:A}{Theorem A}\qquad\go{ext:family}{Limit family}\qquad\go{br:end}{Conclusion}}

\flag{H.1}{Uniform and local diameter bounds}
\subsection{Bounds that retain the dependence on the power}\label{br:scale}
In this appendix only, put
\[
 p=\sigma-12\in[0,3],\quad N_*=2.56,\quad r=0.2149,\quad
 L_0=6095,\quad D_0=L_0^2/220.
\]
Use \(N,D,M\) of Lemma~\ref{bigdiam}. In particular \(M=(100\sigma(\sigma+1)^2)^{1/(\sigma+1)}\) and \(D=5\sigma N^{\sigma-1}/11\). Only \eqref{mw:global} and \eqref{mw:curv} are needed. They hold from six. Both principal radii exceed \(r\), and
\begin{equation}\label{br:global}
 h<N_*,\qquad \ell\le\sqrt{220D}\le L_0\,1.27^p .
\end{equation}
Indeed, use the logarithmic derivatives in §\ref{ext:diam} starting at twelve. For \(J_0=M(1-1/\sigma)1.1^{-1/(\sigma-1)}\) the positive terms in \((\sigma+1)^2(\log J_0)'\) are bounded in sum by
\[
 1+1/12+2+169/132+169/1210<5<\log(202800).
\]
Thus \(M,J_0\) decrease. Use \(N_*^{13}>202800\) and \((2rN_*\cdot11/12)^{11}<1.1\) in the two curvature bounds. As in §\ref{ext:diam}, \(\sqrt{220D}\le L_*=M^\sigma/(\sigma+1)\), with \(L_*(12)<N_*^{12}/13<L_0\). Since \(\log M<1\), \((\log L_*)'<1/12+2/13<\log(1.27)\), using four terms of the alternating series for the last comparison.

\subhead{Three choices for a local bound}
Use any row in the table. The first two columns are thresholds for \(\ell,x\ell\).
\begin{center}\small
\begin{tabular*}{.68\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
\(l\)&\(j\)&\(c_0\)&\(f_0\)\\\midrule
100&48&10.6&2.13\\
220&100&10.3&2.06\\
600&380&10&2.02\\\bottomrule
\end{tabular*}
\end{center}
For \(\ell>l,\ x\ell>j\), the contact and trimmed segment argument of §\ref{ext:diam} uses \(1-2q/\ell>0\) and \(x\ell>\pi\). Before its numerical substitutions the transverse mean satisfies \(I_v\le v_0/x\), \(v_0=(1-\pi/j)^{-1}\), and
\[
 \ell^2\le\pi^2D I_v\left(\frac{2q}{1-2q/\ell}\right)^\sigma
 e^{(\sigma-3)\pi I_v/(2\ell)}
 \le \frac{c_0D}{x}(f_0q)^\sigma .
\]
Indeed \(\pi^2v_0<c_0\), and the logarithmic loss per power is at most \(d=2/(l-2)+\pi v_0/(2j)\) with \(2e^d\le2/(1-d)<f_0\). All three rows satisfy \(1.27^2 f_0\cdot0.64<1.5^2\). Including the cases below either threshold therefore gives
\begin{equation}\label{br:local}
 q\le0.64\quad\Longrightarrow\quad
 \ell\le1.5^p\max\left(l,\frac jx,\sqrt{\frac{c_0D_0}x(f_0q)^{12}}\right).
\end{equation}

\zwi{An example at twelve.} With \(x=0.94,\ q=0.52\), the three bounds in \eqref{br:local} round up to \(2548,\ 2056,\ 1801\) respectively. The last is less than a third of \(L_0\). We will use the same trial data on page~\pageref{br:tent}.
\vfill\trail{\go{bigdiam}{Global bound}\qquad\go{ext:diam}{Contact construction}\qquad\go{br:height}{Height}}
\flag{H.2}{Selecting the correction}
\subsection{A new choice of thresholds}\label{br:rows}
\begin{CFdefinition}{The correction for exponents from twelve to fifteen}\label{br:def}
\CFdata{On a normalized convex surface in \(\mathbb R^3\) let \(V,\mathcal A,\dd\mu,h\) denote volume, area, area measure and half the curvature sum. Set \(\mathcal W=\int h\,\dd\mu\). For flow exponent \(\sigma\) put \(p=\sigma-12\in[0,3]\). Rows \(i=1,\ldots,8\) below give threshold factors \(B_i,a_i\) and slopes \(w_i\). Put \(w_0=0\), \(u_+=\max(u,0)\).}
Set \(Z_{12}=\max(\mathcal W,\mathcal A/3)\), \(R_i=B_i a_i^p\), \(R_9=\infty\), and
\[
 \mathcal J_{12}=V-\mathcal A/2+
       \sum_{i=1}^{8}(w_i-w_{i-1})(Z_{12}-4\pi R_i)_+ .
\]
\end{CFdefinition}
\begin{center}\small\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}crrrr@{}}
\toprule
\(i\)&\(B_i\)&\(a_i\)&\(w_i\)&\(m_i\)\\\midrule
1&2&1&0&0\\
2&4&1.11&0.08&0.135\\
3&9&1.17&0.12&0.205\\
4&20&1.24&0.15&0.300\\
5&43&1.30&0.17&0.415\\
6&78&1.36&0.19&0.570\\
7&140&1.50&0.21&0.880\\
8&240&1.52&0.22&1.120\\\bottomrule
\end{tabular*}
\end{center}
The last column pays for the term in \(K\) below. For \(Z_{12}/(4\pi)\le2\) use §\ref{br:small}. Otherwise take the active row \(R_i\le Z_{12}/(4\pi)\le R_{i+1}\). The row tests also include the value two. Use the following local parameters, with \(a,b\) here and below denoting scale factors.
\[
\begin{array}{c|c|ccccc}
 &\text{condition}&\mu&w&C&a&m\\\hline
 \text{width}& x\ge1/3 &1&w_i&B_i&a_i&m_i\\
 \text{area}& x\le1/3 &1-2w_i/3&0&3&1&0
\end{array}
\]
In each case \(R\ge Ca^p\), using \(Rx\ge1\) on the area branch.

The thresholds increase and the slopes are nonnegative and nondecreasing. Thus the finite maximum argument on page~\pageref{ext:corners} applies with eight rows and \(\mathcal A/3\). A nonpositive active derivative gives
\begin{equation}\label{br:bad}
 0\ge y-\mu+wx+\avg{(\mu h-1-wK)h^\sigma}.
\end{equation}
Indeed the area term changes \(-\mathcal A/2\) to \(-(1-2w_i/3)\mathcal A/2\). Both branches are tested at \(x=1/3\), both adjacent rows at a threshold. The two identical zero slopes use the small-width test or row one according to \(Z_{12}\).
\zwi{What is differentiated?} On a smooth branch the derivative divided by \(\mathcal A\) is \((V'-\mu\mathcal A'/2+w\mathcal W')/\mathcal A\). Substitute \(y-\avg{h^\sigma}\), \(1-\avg{h^{\sigma+1}}\) and \(x-\avg{Kh^\sigma}\) for the corresponding normalized variations, as in §\ref{ext:switch}. The thresholds are constant along each orbit.
\vfill\trail{\go{ext:corners}{One-sided derivatives}\qquad\go{br:small}{Small width}\qquad\go{br:tests}{Tests}}

\flag{H.2}{The support weight}
\subhead{Matching the powers in a diameter bound}\phantomsection\label{br:height}
We need \(\ell\le U b^p\). First obtain \(\ell\le U_0 b_0^p\). For \(i<8\) take \(b_0=a_{i+1}\) and
\[
 U_0=4B_{i+1}\quad\text{for width},\qquad
 U_0=12xB_{i+1}\quad\text{for area}.
\]
This follows from \(\ell\le4R\), since \(4\pi R\) is \(Z_{12}\) on the width branch and \(3xZ_{12}\) on the area branch. For row eight take \(b_0=1.52,\ U_0=L_0\) by \eqref{br:global}. When \(b_0\ge1.5\) and \(q\le0.64\), decrease \(U_0\) to the minimum with each maximum in \eqref{br:local}.

Use \(b=b_0\) on the width branch and \(b=\min(1.35,b_0)\) on the area branch. Since \(0\le p\le3\), the choice
\[
 U=U_0(b_0/b)^3\qquad\text{gives}\qquad \ell\le U b^p .
\]
This also holds for any larger \(U\). Retaining the ratio of powers matters when a row gives different lower and upper scales.

\subhead{Two functions of the same height}
Measure support from an incenter. Put \(\eta=(s-q)/(U b^p)\) and \(\psi(\eta)=\min(\eta,1-\eta)\). Since \(q\le s\le\ell\), both are nonnegative.
\begin{center}
\CFfigurealt{On the interval from zero to one the support weight eta increases linearly. The second weight equals eta up to one half, then falls to zero. The two graphs are affine on each half.}%
\begin{tikzpicture}[x=4.3cm,y=2.35cm,font=\sml,text=Navy]
\foreach \x in {0,1.56}{
\begin{scope}[shift={(\x,0)}]
\draw[Navy!30,dotted] (0,.5)--(1,.5) (.5,0)--(.5,1);
\draw[Navy] (0,1.05)--(0,0)--(1.04,0);
\foreach \u/\s in {0/0,.5/{1/2},1/1}{\node[below] at (\u,0) {\(\s\)};}
\node[left] at (0,1){\(1\)};
\node[left] at (0,.5){\(1/2\)};
\end{scope}}
\fill[Result] (0,0)--(1,1)--(1,0)--cycle;
\draw[Blue,line width=1.4pt] (0,0)--(1,1);
\fill[Note] (1.56,0)--(2.06,.5)--(2.56,0)--cycle;
\draw[Navy,line width=1.4pt] (1.56,0)--(2.06,.5)--(2.56,0);
\node at (.29,.83){\(\eta\)};
\node at (2.06,.83){\(\psi(\eta)\)};
\foreach \x/\y in {0/0,.5/.5,1/1,1.56/0,2.06/.5,2.56/0}{
\filldraw[fill=Gold,draw=Navy] (\x,\y) circle (2.2pt);}
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Three heights suffice.} The first weight recovers integral identities for support. The second retains a contribution from intermediate heights.}\label{fig:br}
\end{center}
For a real parameter \(\alpha>b\), the two choices \(T_0=h-\alpha\) and \(T_1=K-\alpha h\) lead to different tests. Indeed, by \eqref{br:mom},
\[
 \avg{(s-q)T_0}=1-qx-\alpha(y-q),\qquad
 \avg{(s-q)T_1}=x(1-q/R)-\alpha(1-qx).
\]
The second expression is independent of \(y\). This will give a direct upper bound for \(y\) even if the first test supplies only a lower bound.
\vfill\trail{\go{br:rows}{Rows}\qquad\go{br:point}{Pointwise estimate}\qquad\go{br:tent}{Average of the tent}}

\flag{H.3}{Pointwise estimates}
\subsection{Two tests for the speed on a single slice}\label{br:point}
Write \(\varphi(h)=(h-1)h^{12}\). For \(t\ge11/12\) its tangent
\[
 l_t(h)=g_t h-j_t,\qquad
 g_t=t^{11}(13t-12),\qquad j_t=t^{12}(12t-11)
\]
supports \(\varphi\) on \([0,\infty)\). Indeed \(\varphi''=h^{10}(156h-132)\) is positive from \(11/12\), and \(\varphi(h)/h\) has its minimum there. The tangent at \(11/12\) thus supports globally. Every later tangent is below it to the left of \(11/12\).
Set
\[
 c=\frac{(11/12)^{11}}{12\mu^{14}},\qquad
 (g,j)=\begin{cases}(g_{0.965},j_{0.965})&\text{width rows 5--8},\\
 (-c,0)&\text{otherwise},\end{cases}
 \quad L(h)=\max(-ch,gh-j).
\]
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Support inequality.} Use the row parameters of §\ref{br:rows}. Set \(T_0=h-\alpha,\ T_1=K-\alpha h,\ \psi(\eta)=\min(\eta,1-\eta)\). For every \(\eta\in[0,1]\) and each certified \((d,\alpha,e,z)\) on the next page, \(d=0\) or \(1\), \(\alpha>b,\ e>0,\ z\ge0\), we have
\begin{equation}\label{br:pointwise}
 (\mu h-1-wK)h^\sigma+ma^p K
 \ge L(h)+b^p\big(e\eta T_d+z\psi(\eta)K\big).
\end{equation}
\end{tcolorbox}
At fixed \(h,\eta\) both sides are affine in \(0\le K\le h^2\). At fixed \(K,h\) each is affine on either half of the height interval. Thus it suffices to check \(K=0,h^2\) and \(\eta=0,1/2,1\).

\zwi{When \(h\le b\).} The bracket is nonpositive. At \(K=0\) both \(T_d\) are nonpositive. At \(K=h^2\) use \(T_d=h^d(h-\alpha)\), \(\psi\le\eta\) and \(zb^{2-d}\le e(\alpha-b)\).

At \(K=0\) the remaining bound follows for \(\mu h\le1\) from
\[
 (1-\mu h)h^{\sigma-1}\le\mu^{-14}\max_{0\le t\le1}(1-t)t^{11}=c .
\]
For \(\mu h\ge1\) the sign suffices for \(-ch\). Where the second line matters, \(\mu=1\) and \((h-1)h^\sigma\ge\varphi(h)\ge gh-j\). This also handles \(w=0\), when \(m=z=0\).

For \(K=h^2,\ w>0\) we have \(\mu=1\). On \(h\le1\) use \(ma^p\ge w h^\sigma\) to return to the preceding estimate. The two intervals above one are treated separately on the next page.
\vfill\trail{\go{br:height}{Weights}\qquad\go{br:poly}{Polynomial bounds}\qquad\go{br:geom}{Averaging}}

\flag{H.3}{Checking the polynomials}
\compacttext
\subhead{Between one and the upper scale}\phantomsection\label{br:poly}
Write \(P(h)=h-1-wh^2\), \(L_+(h)=\max(0,gh-j)\). For \(K=h^2,\ w>0\) and \(1\le h\le a\) the polynomial check below gives
\[
 h^{12}P(h)+mh^2\ge L_+(h).
\]
Multiply by \(h^p\ge1\) and use \(ma^p\ge mh^p\). On \(a\le h\le b\) the concave quadratic \(P\) is nonnegative by its values at \(a,N_*\). Now \(m\ge g,\ j\ge0\) give \(ma^p h^2\ge L_+(h)\).

\subhead{Above the upper scale}
Put \(m'=m(a/b)^3\). On \(b\le h\le N_*\), \(\mu h-1-wK\ge0\) since \(b\mu\ge1\) for \(w=0\), and \(P\ge0\) otherwise. We can replace \(h^p\) by \(b^p\) and \(ma^p\) by \(m'b^p\) in a lower bound. After division by \(b^p\), use \(L(h)/b^p\le L_+(h)\).

Divide \([1,a]\) into ten equal pieces when \(w>0\) and \([b,N_*]\) into eighteen. On each \([v,u]\) let \(H_n\) denote the Bernstein coefficient of \(h^n\) in degree fourteen at index \(k=0,\ldots,14\). Here \(k\) is a local index. Degree elevation gives
\[
 H_n=\sum_i\frac{\binom ni\binom{14-n}{k-i}}{\binom{14}k}v^{n-i}u^i ,
\]
summing over valid indices. Put \(M_k=\max(0,gH_1-j)\), with \(j\) here the line intercept parameter. Subtracting \(M_k\) checks both affine bounds because the basis is nonnegative and sums to one. For the lower interval check \(H_{13}-H_{12}-wH_{14}+mH_2\ge M_k\). For the upper interval set
\[
 A=\mu H_{13}-H_{12}-M_k,\qquad B=A-wH_{14}+m'H_2.
\]
Check \(A,B\ge0\). Try \(\alpha=i/50>b\), \(55\le i\le122\), and both \(d\), omitting \(d=1\) if \(w=0\). Set \(X=H_1-\alpha\) for \(d=0\), \(X=-\alpha H_1\) for \(d=1\), and \(Y=H_{d+1}-\alpha H_d\). For each pair require on every upper piece and index
\[
 A\ge eX,\qquad B\ge eY,\qquad 2B\ge eY+zH_2 .
\]
These cover the three heights at both endpoints of the curvature interval. This proves \eqref{br:pointwise}.

\zwi{Reproducing the choices.} Round the least of \(A/X,B/Y\) over positive denominators down to a hundredth for \(e\). Skip zero. For \(w=0\) take \(z=0\). Otherwise round the minimum of \(e(\alpha-b)/b^{2-d}\) and all \((2B-eY)/H_2\) down to a thousandth for \(z\). \CFprog{21} checks the resulting inequalities directly.

\zwi{Why the mixed term causes no further test.} For \(K=0\), the coefficient of \(z\) vanishes and \(A\ge0,\ A\ge eX\) also imply \(A\ge eX/2\). For \(K=h^2\), the Bernstein coefficient of \(K\) is \(H_2\). At the middle height the third comparison above is precisely the required one. Interpolating first in height and then in \(K\) proves the estimate throughout the rectangle.
\vfill\trail{\go{br:point}{Support inequality}\qquad\go{br:finish}{Exact checks}}
\flag{H.4}{A bound from transverse sections}
\subsection{Two gains on a long surface}\label{br:geom}
For width rows 5--8 we bound two nonnegative averages from below. In all other cases use zero for both lower bounds. First write
\[
 L(h)=-ch+(\beta h-j)_+,\qquad \beta=g+c .
\]
The average of the positive part is at least \(\max(0,\beta x-j)\). To improve it, use the projection perpendicular to a diameter. From §\ref{ext:diam},
\[
 R\le\ell/4+\pi R/(x\ell),\qquad
 \ell/R\ge \lambda:=4-\frac{2\pi}{Cx}>2.
\]
Indeed \(\ell\ge2R\), \(R\ge C\ge43\) and \(x\ge1/3\). All contact estimates used here hold since \(1-2q/\ell>0\).

\subhead{Integrating across the sections}
Use \(v(u,\theta)\), the support of the section at distance \(u\) along the diameter, and denote its radius of curvature by \(w_s=v+v_{\theta\theta}\). On the interior cylinder
\[
 \Lambda=\sqrt{1+v_u^2},\qquad
 \dd\mu=\Lambda w_s\,\dd u\,\dd\theta,\qquad 2h\ge1/(\Lambda w_s).
\]
The area factor follows by differentiating the transverse position \(v n+v_\theta n_\theta\), where \(n\) is the planar unit normal. The angular derivative is \(w_s n_\theta\) and the longitudinal derivative has components \(1,v_u\) perpendicular to it.

For the contact probability density \(\mathsf k\) in §\ref{ext:diam}, \(0\le4\mathsf k\le1\) and \(\int\mathsf k w_s\,\dd\theta\le q/(1-2q/\ell)\) on each section. Thus
\[
\begin{aligned}
 \int(\beta h-j)_+\,\dd\mu
 &\ge\int 4\mathsf k\,(\beta/2-j\Lambda w_s)\,\dd u\,\dd\theta\\
 &\ge 4\ell\left(\frac{\beta}{2}-\frac{jq}{1-2q/\ell}\right)
   -j\int(\Lambda-1)w_s\,\dd u\,\dd\theta .
\end{aligned}
\]
The last integral is at most \(\int|\nu\cdot e_0|\,\dd\mu\) since \(\Lambda-1\le|v_u|\), with \(e_0\) the axial unit vector and \(\nu\) the surface normal. Orthogonal projection counts the two sheets over the projection interior. Thus this integral of the absolute normal component equals twice the projected area. Its perimeter is at most \(2\mathcal A/\ell\) by §\ref{ext:diam}. Planar isoperimetry bounds the error integral by \(2\mathcal A^2/(\pi\ell^2)\). These estimates also justify integration to the ends, which have zero surface area.

Put \(E=\beta/2-jq/(1-2q/(C\lambda))\). Dividing by \(\mathcal A=4\pi R/x\) gives the lower bound
\begin{equation}\label{br:gain}
 \avg{(\beta h-j)_+}\ge
 G_1=\max\left(0,\beta x-j,\frac{\lambda x}{\pi}E_+-\frac{8j}{Cx\lambda^2}\right).
\end{equation}
Use the third entry only for \(E>0\). Otherwise it cannot improve zero.

\zwi{Where the factor eight comes from.} The error after division by area is at most \(2j\mathcal A/(\pi\ell^2)=8jR/(x\ell^2)\le8j/(Cx\lambda^2)\). The positive term is \(4\ell E/\mathcal A\ge\lambda xE/\pi\) when \(E>0\).
\vfill\trail{\go{ext:diam}{Projection bound}\qquad\go{br:tent}{Second gain}}
\flag{H.4}{The average of a tent function}
\subhead{A round average from a surface integral}\phantomsection\label{br:tent}
The second gain comes from the middle of the height interval in Figure~\ref{fig:br}. Still using an incenter as origin, let \(W=U b^p\ge\ell\). By \eqref{br:mom},
\[
 W\avg{K\psi(\eta)}
 =\frac xR\left(R-q-\left[(2(s-q)-W)_+\right]\right).
\]
To estimate the loss, let \(S_+,S_-\) be the axial extents from the incenter. The diameter endpoints are axial extrema, so \(S_++S_-=\ell\). The transverse projection contains the origin and has diameter at most half its perimeter, hence at most \(\mathcal A/\ell\le2\pi/x\). For \(t=n\cdot e_0\) of either sign,
\[
 s(n)\le S_\pm |t|+2\pi/x .
\]
Under the round probability measure \(t\) has density \(1/2\) on \([-1,1]\). Therefore
\[
 \left[(2(s-q)-W)_+\right]
 \le\frac{4\pi}{x}+
 \sum_{\pm}\frac{(2S_\pm-\ell)_+^2}{8S_\pm}
 \le\frac{4\pi}{x}+\frac{\ell}{8}
 \le\frac{4\pi}{x}+\frac R2 .
\]
Indeed each summand is \(\frac12\int_0^1(2S_\pm t-\ell)_+\,\dd t\). At most one is positive, and it is bounded by \(S_\pm/8\) since \(S_\pm\le\ell\). This proves
\begin{equation}\label{br:tentineq}
 W\avg{K\psi(\eta)}\ge G_2=\max\big(0,x(1/2-q/C)-4\pi/C\big).
\end{equation}

\subhead{The two tests after averaging}
Use \(G_1=G_2=0\) outside width rows 5--8. Since \(ma^p\avg K\le mx/C\), averaging \eqref{br:pointwise} in \eqref{br:bad} gives \(Z=\mu+(c-w+m/C)x-G_1\) and
\[
 U(Z-y)\ge e\avg{(s-q)T_d}+zG_2.
\]
Here \(U b^p\eta=s-q\), so the height term loses its power of \(b\). We also have \(y\le Z\) by using \eqref{br:pointwise} at the constant height zero. The same \(y\) must satisfy all these inequalities.
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Necessary conditions on a row.} Use the moment identities on page~\pageref{br:height} and \(R\ge C\). For each certified choice, the applicable line below must hold.
\begin{equation}\label{br:lines}
\begin{aligned}
 d=0:\quad & e\big(1+(\alpha-x)q-\alpha y\big)+zG_2\le U(Z-y),\\
 d=1:\quad & e\big(x(1-q/C)-\alpha(1-qx)\big)+zG_2\le U(Z-y).
\end{aligned}
\end{equation}
\end{tcolorbox}
\zwi{Example of incompatible bounds.} Try \(x=0.94,\ q=0.52\) in width row eight at \(\sigma=12\). No realization by a surface is assumed. Use \(U=1801\) from §\ref{br:scale}. Equations~\eqref{br:gain} and \eqref{br:tentineq} give \(Z<0.8247,\ G_2>0.415\) even with \(22/7\) in place of \(\pi\). For \(d=0\) use \((\alpha,e,z)=(1.72,1221.24,31.029)\), and for \(d=1\) use \((1.74,771.31,37.581)\). The first line forces \(y>0.815\) and the second \(y<0.796\). The division rules on page~\pageref{br:bands} give these numbers. The contradiction comes from testing the two moments together.
\vfill\trail{\go{br:rows}{Row table}\qquad\go{br:point}{Pointwise estimate}\qquad\go{br:tests}{Rectangle tests}}

\flag{H.5}{Small mean width}
\subsection{Two lower bounds for the same variance}\label{br:small}
If \(Z_{12}/(4\pi)\le2\), then \(1\le R\le2,\ x\ge1/2\) and \((\mu,w)=(1,0)\). Use \(\varphi,l_t\) of §\ref{br:point}. As \((h-1)h^\sigma\ge\varphi(h)\), the tangent at \(6/5\) forces \(x<6/5\) by \eqref{br:bad}, since \(\varphi(6/5)>1\). Hence \(\delta<1.4\).

For each \(v\in\{11/12,0.94,0.96,0.98,0.99,1\}\) and \(100T=102,104,\ldots,142\) put \(A=g_T-g_v>0,\ B=j_T-j_v\). Then
\[
 (h-1)h^\sigma\ge l_v(h)+(Ah-B)_+ .
\]
As in §\ref{ext:near}, use support at an incenter and \eqref{mw:sup} to obtain
\begin{equation}\label{br:smalltest}
\begin{aligned}
 y&\le Z=1-l_v(x),\qquad U=\min(4R-q,\,9R/2-4q),\\
 A+(B-Ax)q-By&\le U(Z-y).
\end{aligned}
\end{equation}
Indeed, \(\avg{(Ah-B)_+}\le Z-y\), and multiplying by \(s-q\in[0,U]\) gives the second line by \eqref{br:mom}.

\subhead{The equality case and the change of origin}
The principal radii exceed \(r\), so \(s-r\) defines an inner body with interior and \(q>r\). Equations~\eqref{mw:af} and \eqref{mw:erosion} apply with this \(r\). As in §\ref{ext:near}, write
\[
 \mathcal D=\avg{(h-1)(h^\sigma-1)}
 \le2-x-y\le k/\gamma,\qquad \gamma=(1+\sqrt{xy})/2.
\]
If \(k=0\), \eqref{mw:af} gives \(\delta=0\). The spectral gap \eqref{biggap} leaves a translated sphere, and \(\mathcal D=0\) gives \(h=1\).

Suppose \(k>0\). Move the origin to the Steiner point. Set \(v=s-y\) from now on and write \(\mathcal V=\avg{hv^2}\). The inner body has the same Steiner point. Hence \(s\ge r\) and by \eqref{mw:minimum}
\[
 \min s\ge m_*=\max(r,3q-R(2.035+0.75\delta)).
\]
The proof on page~\pageref{ext:varproof} up to the factor \(\sigma\) uses only \(\sigma>1\). Explicitly, \(J=\avg{((h-1)v)_+}\ge k\) and \eqref{mw:young} give
\[
 \mathcal V/\sigma\ge J(\gamma J/k-y+m_*) .
\]
Since \(\gamma\ge1-k/2\), use \(J\ge k\) when the resulting bracket is positive and \(\mathcal V\ge0\) otherwise. This gives
\begin{equation}\label{br:first}
 \mathcal V\ge12 k(1-k/2-y+m_*).
\end{equation}

\zwi{Detail of the lower estimate.} On \(I=\{(h-1)v>0\}\), use Cauchy--Schwarz with the dissipation and then \eqref{mw:young}. When \(h<1\) on \(I\), \(-v\le y-m_*\). Thus
\[
 J^2\le\mathcal D\avg{\mathbf1_I v^2(h-1)/(h^\sigma-1)}
 \le(k/\gamma)\big(\mathcal V/\sigma+(y-m_*)J\big).
\]
Here \(J\ge\avg{(h-1)v}=1-xy\). Rearranging gives the asserted bound. The second estimate will use the sign of \(v\) before averaging.
\vfill\trail{\go{ext:near}{Equality argument}\qquad\go{br:young}{Second lower bound}}
\flag{H.5}{Improving both sides of the variance test}
\compacttext
\subhead{A second lower bound}\phantomsection\label{br:young}
Take any \(\lambda\ge\max(1/2,y-m_*)\). We claim
\begin{equation}\label{br:youngineq}
 (h-1)v\le\lambda(h-1)(h^\sigma-1)+\frac{0.39}{12\lambda}\,h v^2.
\end{equation}
It suffices to treat a positive left side. For \(h>1\) use \(h^\sigma-1\ge12(h-1)\) and complete the square, giving coefficient \(1/(48\lambda)\) on \(v^2\). For \(h<1\) put \(u=-v/\lambda\in(0,1]\). It is enough to bound
\[
 \frac{1-h}{h}\frac{u-1+h^{12}}{u^2}\le\frac{0.39}{12},
\]
since \(h^\sigma\le h^{12}\). The derivative of the last fraction in \(u\) has sign \(2(1-h^{12})-u\). If \(h^{12}\le1/2\), evaluate at \(u=1\) to obtain \((1-h)h^{11}\le(11/12)^{11}/12\). Otherwise evaluate at \(u=2(1-h^{12})\) to get
\[
 \frac{1}{4(h+\cdots+h^{12})}
 \le\frac{2^{1/12}-1}{2}<0.39/12
\]
by \(1.065^{12}>2\). Average \eqref{br:youngineq} using \(\avg{(h-1)v}=k\), \(\mathcal D\le k/\gamma\) and \(1-k/2\le\gamma\le1\). When \(\lambda\le1-k/2\), \(1-\lambda/\gamma\ge1-k/2-\lambda\). For larger \(\lambda\) use nonnegativity. Thus
\begin{equation}\label{br:second}
 \mathcal V\ge 12k\lambda(1-k/2-\lambda)/0.39 .
\end{equation}

\subhead{A larger shift in the spectral estimate}
Let \(r'=\min(m_*,2/5)\), \(u=(s-r')/(R-r')\). We use \(r'\) only here. We need no inner body of radius \(r'\). Indeed \(u\ge0,\ [u]=1,\ P_1u=0\), and \(s\le\ell\le4R\) gives \(u\le4R/(R-r')\le20/3<9\).
With \(V_2,V_3\) as in §\ref{variance}, this gives
\[
 [|P_1u^{3/2}|^2]\le[(u^{3/2}-u)^2]\le(9/16)V_3,
 \qquad 8/3-(16/9)(9/16)=5/3>1 .
\]
Thus \([u|\bar\nabla u|^2]\ge(8/3)V_2+V_3\) still holds. Since \(2(R-r')\ge3r'\), the same integration by parts for \(f=s+\bar\Delta s/2\) gives \([fu^2]\le R\). Subtracting the weighted mean as on page~\pageref{ext:varproof} yields
\begin{equation}\label{br:upper}
 x\mathcal V\le x^2(R-r')^2-(1-xr')^2+k^2
             =(2-2xr'+\delta)\delta+k^2.
\end{equation}
\scopebox{Two distinct radii}{The number \(r\) is a uniform lower bound on both radii of curvature. In the spectral argument \(r'\) is only a lower bound on support in Steiner coordinates. The volume and deficit inequalities still use the original \(r\).}
\vfill\trail{\go{variance}{Spectral argument}\qquad\go{br:bands}{Applying both bounds}}

\flag{H.6}{Bounds on a closed rectangle}
\subsection{Excluding entire rectangles}\label{br:tests}
Use \(q\in[r,1]\) throughout. The width and area domains for each of the eight rows have \(x\in[1/3,N_*]\) and \(x\in[0,1/3]\), respectively. The domain in §\ref{br:small} has \(x\in[1/2,6/5]\), with a separate copy for each band \(d_0\le\delta\le d_1\) on page~\pageref{br:finish}. Include all endpoints.

\subhead{Bounds shared by all cases}
Write a closed rectangle as \([x_-,x_+]\times[q_-,q_+]\). Use the erosion calculation of §\ref{ext:boxes}, with the radius \(r=0.2149\) throughout. Set \(t=rx_-\), \(H_+=q_+-r\). For a row take \(u_+=1/\max(1,Cx_-)\), including at zero. In a band take \(u_+=1/(1+d_0)\). In both cases \(1/(Rx)\le u_+\). Form
\[
 A_+=1-2t+t^2u_+,\qquad
 b_-=\min_{v\in\{x_-,x_+\}}v(1-rvu_+).
\]
Discard if \(x_-q_->1\), \(A_+\le0\) or \(b_-(q_--r)>A_+\). Otherwise start with
\[
\begin{aligned}
 y_-&=q_-+(1-q_-x_+)/N_*,\\
 y_+&=r(3-3t+t^2u_+)+3A_+H_+-3b_-H_+^2+b_-^2H_+^3/A_+ .
\end{aligned}
\]
The lower bound uses \(h\le N_*\) on the support excess. The upper bound integrates the nonnegative square of §\ref{ext:boxes} after bounding its coefficients. These formulas require only \(rN_*<1\) and the inner body at distance \(r\). Always discard when \(y_->y_+\).

\subhead{For a row, choose one height for the rectangle}
On the area branch use \(x_+\) in the initial height \(U_0\) of page~\pageref{br:height}. For a local improvement use \(x_->0,\ q_+\le0.64,\ b_0\ge1.5\), inserting \(x_-,q_+\) into \eqref{br:local}. Increase the square root to one plus its integer part. If either of the other entries of the maximum already exceeds the current bound, this comparison can be skipped. Multiply the resulting bound by \((b_0/b)^3\) to obtain \(U\).

Use \(22/7\) as an upper bound on \(\pi\). For the two gains use \(x_-,q_+\) and this upper bound. Indeed \(\lambda\) increases with \(x\), and the loss \(q/(1-2q/(C\lambda))\) increases with \(q\) and decreases with \(\lambda\). When \(E>0\), increasing \(x\) increases the positive term and reduces the subtracted term in \eqref{br:gain}. Formula~\eqref{br:tentineq} is monotone in the same directions since \(C\ge43\).
\vfill\trail{\go{ext:boxes}{Erosion proof}\qquad\go{br:geom}{Gains}\qquad\go{br:bands}{Final tests}}

\flag{H.6}{Combining constraints}
\subhead{Intersecting bounds on the same variable}\phantomsection\label{br:bands}
For a row write \(G_{1,-},G_{2,-}\) for the lower bounds just obtained. Use
\[
 Z_+=\mu+\max_{v\in\{x_-,x_+\}}(c-w+m/C)v-G_{1,-}.
\]
Decrease \(y_+\) to at most \(Z_+\). Since \(Z-y\ge0\), the common upper bound \(U\) is admissible in \eqref{br:lines}. For each \(d=0\) with \(e\alpha>U\), raise \(y_-\) to at least
\[
 \frac{e(1+\min_{v\in\{q_-,q_+\}}(\alpha-x_+)v)+zG_{2,-}-U Z_+}{e\alpha-U}.
\]
Skip the lower bound for \(e\alpha\le U\). For \(d=1\) decrease \(y_+\) to at most
\[
 Z_+-\frac{e\big(x_-(1-q_-/C)-\alpha(1-q_-x_-)\big)+zG_{2,-}}{U}.
\]
Indeed \(x(1-q/C)-\alpha(1-qx)\) increases with both \(x,q\) here since \(\alpha>1/C\). Strict separation \(y_->y_+\) excludes the rectangle.

\subhead{For a band at small width}
Use \(R_+=\min(2,(1+d_1)/x_-)\). Discard for \(R_+<1\) or \(2x_+<1+d_0\). In \eqref{br:smalltest} use \(U\) at \(R_+,q_-\) and \(Z_+\) the maximum of \(1-l_v(x)\) at the endpoints. Impose \(y_+\le Z_+\). If \(B>U\), impose
\[
 y_-\ge\frac{A+\min_{u\in\{q_-,q_+\}}(B-Ax_+)u-U Z_+}{B-U}.
\]
Take the intersection over the indicated tangents. Use §\ref{ext:tangents} with \(t=rx_-\) since \(rx\le6r/5<1/2\), giving
\[
 k_-=\max\left(1-x_+y_+,\frac{t(1-t)d_0}{1-t+d_0}\right),\quad
 k_+=1-x_-y_-,\quad \delta/k\le B_*=\frac{1-t+d_1}{t(1-t)}.
\]
Discard if \(k_->k_+\) or \(k_+\le0\). Only for \(k_->0\), replace \(B_*\) by \(\min(B_*,d_1/k_-)\).

Put \(M_-=\max(r,3q_--R_+(2.035+0.75d_1))\), \(r'_-=\min(M_-,2/5)\), \(\lambda=\max(1/2,y_+-M_-)\) and \(J=1-k_+/2\). This \(\lambda\) is admissible in \eqref{br:second} on the whole rectangle. By \eqref{br:first}, \eqref{br:second} and \eqref{br:upper} a contradiction follows if
\[
 (2-2x_-r'_-+d_1)B_*+k_+
 <12x_-\max\big(J-y_++M_-,\lambda(J-\lambda)/0.39\big).
\]
The left side is nonnegative, so the use of \(x_-\) on the right is valid whenever the strict test succeeds.

\subhead{Checking the two divisions in the example on page~\pageref{br:tent}}
Use the rounded upper bound for \(Z\) and lower bound for \(G_2\). The first denominator is \(1221.24\cdot1.72-1801=299.5328>0\). Thus
\[
\begin{aligned}
 y&>\frac{1221.24(1+0.78\cdot0.52)+31.029\cdot0.415-1801\cdot0.8247}
 {299.5328}>0.815,\\
 y&<0.8247-\frac{771.31\big(0.94(1-0.52/240)-1.74(1-0.94\cdot0.52)\big)
 +37.581\cdot0.415}{1801}\\
 &<0.796 .
\end{aligned}
\]
\vfill\trail{\go{br:lines}{Two tests}\qquad\go{br:finish}{Counts}\qquad\go{br:end}{Conclusion}}
\flag{H.7}{Exact verification}
\subsection{The closed cover and the limiting flow}\label{br:finish}
Use \CFprog{21} with rational arithmetic. For surviving rectangles bisect in \(x\) if \(x_+-x_->2(q_+-q_-)\), in \(q\) otherwise. Keep both closed children. A depth limit is an error. Each entry below counts excluded \emph{terminal} rectangles, with root depth zero.
\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Row &1&2&3&4&5&6&7&8\\\midrule
Width&299&64&85&317&181&371&349&595\\
Maximum depth&15&12&13&16&13&21&18&19\\
Area&1&1&4&6&7&11&14&41\\
Maximum depth&0&0&3&5&6&7&8&12\\\bottomrule
\end{tabular*}
\par\medskip
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrlrr@{}}
\toprule
\(1000\delta\)&Leaves&Depth&\(1000\delta\)&Leaves&Depth\\\midrule
\([0,5]\)&225&15&\([55,60]\)&3852&21\\
\([5,10]\)&260&15&\([60,70]\)&3510&19\\
\([10,15]\)&313&15&\([70,80]\)&2098&19\\
\([15,20]\)&390&17&\([80,100]\)&1920&17\\
\([20,25]\)&615&17&\([100,150]\)&1557&17\\
\([25,30]\)&896&17&\([150,200]\)&769&15\\
\([30,35]\)&1137&17&\([200,400]\)&620&15\\
\([35,40]\)&1505&19&\([400,800]\)&294&13\\
\([40,45]\)&2867&21&\([800,1500]\)&120&11\\
\([45,50]\)&8587&25&\([1500,2000]\)&1&0\\
\([50,55]\)&5804&23&&&\\\bottomrule
\end{tabular*}
\end{center}
We obtain \(2261+85+37\,340=39\,686\) leaves from 37 roots. Every split covers its parent and each leaf is excluded by a necessary condition. The area sums are checked separately for each root. The final band is redundant since \(\delta<1.4\).

\subhead{A separate implementation}
\CFprog{22} uses trisection along the longer side, rounds each local square root strictly up to a multiple of \(1/16\) and uses the exact Simpson formula for the erosion integral. For \(d=0\) it also uses the upper bound when \(e\alpha<U\), and tests the undivided inequality at equality. It computes the Bernstein coefficient of \(h^n\) on \([v,u]\) by expanding \((v+(u-v)t)^n\), obtaining
\[
 H_n=\sum_{i=0}^{\min(n,k)}\binom ni v^{n-i}(u-v)^i
                         \frac{\binom ki}{\binom{14}i}.
\]
It excludes all \(36\,611\) leaves and checks the areas at every split. Both programs work with entire intervals. The parameter \(p\) entered only through uniform inequalities, so the certificate covers every real exponent in the stated range.
\vfill\trail{\go{br:poly}{Polynomial test}\qquad\go{br:tests}{Rectangle rules}\qquad\go{sources:prog}{Programs}}

\flag{H.7}{Returning to the flow}
\subhead{Why the finite verification implies roundness}\phantomsection\label{br:end}
Fix \(12\le\sigma\le15\) and the original contracting surface. We now know the following implication for any time-zero slice of an orbit in its compact family \(\Omega\).
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Rigidity of the sign condition.} If any active smooth function defining \(\mathcal J_{12}\) has nonpositive derivative along the orbit, the slice is a unit sphere up to translation.
\end{tcolorbox}
Indeed the derivative would give \eqref{br:bad}. At \(Z_{12}/(4\pi)\ge2\) it selects a width or area row, all of which are excluded. Below two the correction is zero. The bands of §\ref{br:finish} exclude \(k>0\) and §\ref{br:small} identifies the equality case \(k=0\). These arguments concern only a single derivative. They do not presume that a particular branch stays active.

\subhead{Why both extremes are needed}
The continuous functional \(\mathcal J_{12}\) on time-zero slices has a maximum and a minimum on \(\Omega\). Every real shift of either extremizing orbit stays in \(\Omega\). At the maximum, the right derivative is nonpositive. At the minimum, the left derivative is nonpositive. For the finite maximum of smooth functions these derivatives are the largest and smallest active derivatives, respectively, by page~\pageref{ext:corners}.

Thus both extremizing slices are unit spheres. On each, \(V=4\pi/3\), \(\mathcal A=\mathcal W=4\pi\), and every correction term vanishes. It follows that
\[
 \min_\Omega\mathcal J_{12}=-2\pi/3=\max_\Omega\mathcal J_{12}.
\]
The value is constant. Shift invariance now supplies the same sign condition at every time of every orbit, so all slices are unit spheres.

\subhead{Centering and convergence}
On such an orbit \(s(n,t)=1+c(t)\cdot n\). Its equation \(s_t=s-h^\sigma\) gives \(c'=c\), and bounded support on the full forward half-line forces \(c=0\). All subsequential limits at time zero are thus the same. A sequence remaining a positive \(C^j\) distance from one would contradict the smooth subsequential convergence of Theorem~\ref{th:D}. The inverse Gauss map \(X=sn+\bar\nabla s\) gives the asserted convergence of surfaces. \hfill\(\square\)

\scopebox{How the intervals join}{Propositions~\ref{br:prop} and \ref{ext:prop} meet at fifteen. The latter meets Theorem~\ref{th:I} at twenty. Together these give \([12,\infty)\). Appendix~\ref{nw} continues below twelve.}
\vfill\trail{\go{proof:A}{Proof of A}\qquad\go{br:prop}{Proposition}\qquad\go{br:finish}{Finite checks}}
\flag{I}{Entropy up to 63/10}
\section{Extending the entropy argument to 63/10}\label{en}
\begin{CFproposition}{Roundness on the closed interval from 109/20 to 63/10}\label{en:prop}
\CFhyp{Fix a real \(109/20\le\sigma\le63/10\). A smooth closed connected strictly convex surface \(\widehat M_t\) in \(\mathbb R^3\) moves inward with speed \(H^\sigma\), where \(H\) is the sum of its principal curvatures. Let \(z,T\) denote its extinction point and time.}
\CFcon Without an initial pinching bound, up to reparametrization,
\[
 \frac{\widehat M_t-z}{[2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}}
       \longrightarrow\mathbb S^2\quad\text{in }C^\infty\quad(t\uparrow T).
\]
\end{CFproposition}
\CFproofhead{en:prop}{Proposition~\ref*{en:prop}}
Theorem~\ref{th:H} uses one family of profiles on all of \([5,301/50]\). Here we choose the barrier, diameter bound and entropy profiles separately on 95 short closed intervals of exponents. The profiles use finer subdivisions near \(6.3\). Both arguments apply on the overlap.

\subhead{What is reused and what is new}
By Theorem~\ref{th:E} it suffices to show that every centered eternal solution of bounded diameter is the unit sphere. Fix such a solution of \(s_\tau=s-h^\sigma\). Lemma~\ref{p:diam-compact} gives two-sided curvature bounds and compactness of its time translates. The identity \eqref{intvar} with the coefficients \eqref{intcoeff} was derived for every degree \(m>2\) and all profiles \(S,P\). Only the barrier, the diameter estimate and the choice of profiles change. Write
\[
 k=\sigma-1,\qquad d=(b-a)/H,\qquad \varepsilon=1-d=2a/H,\qquad F=h^\sigma .
\]
\CFplan{A sharper bound on \(F/a\) feeds the diameter estimate and the reaction term.}{%
1 & §\ref{en:bar} & Compare \(a\) with a barrier and bound \(F/a\) by a concave function of \(F\).\\
2 & §\ref{en:diam} & Exclude a diameter \(L_0\) or larger, where \(L_0<600\).\\
3 & §\ref{en:cert} & Verify signs for piecewise linear profiles on every interval.\\
4 & §\ref{en:end} & Conclude by exponential decay of the entropy.\\}
\scopebox{Where the computer enters}{Steps 1, 2 and 4 are proved for arbitrary parameters satisfying the stated inequalities. \CFprog{23} verifies these inequalities for the 95 parameter sets. Polynomial signs use exact fractions. The scalar constants use interval arithmetic.}
\vfill\trail{\go{th:H}{Theorem H}\qquad\go{intvar}{Variation identity}\qquad\go{en:end}{Conclusion}}

\flag{I.1}{The barrier}\compacttext
\subsection{A bound on the speed with explicit constants}\label{en:bar}
\begin{CFlemma}{A barrier with a polynomial coefficient}\label{en:barlem}
\CFhyp{On a centered eternal orbit of bounded diameter let \(0<a\le b\), \(H=a+b\), \(h=H/2\), \(F=h^\sigma\) and \(k=\sigma-1>0\). Let \(0<X_0<1/2\) and let \(Q_b\) be a polynomial with \(Q_b'>0\) on \([0,X_0]\). Put \(Y=\sigma x-x^2Q_b(x)\) and \(\dot Y=(Y-x)Y'\). On \(0<x\le X_0\) assume \(Y>x\) and}
\begin{equation}\label{en:signs}
\begin{gathered}
 Q_b(x)(1-2x+2x^2)>k,\qquad \dot Y-kY+\frac{2Y^2}{1-2x}>0,\\
 \dot Y+k(1-Y)+\frac{2(1-Y)^2}{1-2x}>0 .
\end{gathered}
\end{equation}
Let \(x(v)\) solve \(v x'=Y(x)-x\) on \(0<v\le1\) with \(x(1)=X_0\), and let \(N\ge\sup h\) on the orbit. Put
\[
 J(x)=\int_x^{X_0}\frac{Q_b(u)}{k-uQ_b(u)}\dd u,\qquad e^{-J(0)}\le c_0<1,\qquad D=\frac{N^{k}}{2X_0}.
\]
\CFcon Then \(a\ge Hx(h/N)\) throughout, and
\begin{equation}\label{en:C}
 \frac F{Da}\le C(F):=c_0+(1-c_0)\Big(\frac F{N^\sigma}\Big)^{k/\sigma}\le1 .
\end{equation}
Where \(\varepsilon\le2X_0\) we also have
\begin{equation}\label{en:hlow}
 h^{-\sigma-1}\ge N^{-\sigma-1}\Big(\frac{2X_0\,e^{J(\varepsilon/2)}}{\varepsilon}\Big)^{(\sigma+1)/k} .
\end{equation}
\end{CFlemma}
\CFproofhead{en:barlem}{Lemma~\ref*{en:barlem}}
In \eqref{p:contact} with constant \(B=N\) the square bracket is \(x^2\big(Q_b(x)(1-2x+2x^2)-k\big)\). By \eqref{en:signs} it is positive, as are both gradient coefficients and \(Y-x\). Slide the initial value \(x(1)=\alpha\) from zero up to \(X_0\). For small \(\alpha\) the uniform curvature bounds give strict separation. At a first parameter of contact, compactness of translates gives equality at a smooth minimum with \(a<b\), contrary to the strict sign. This proves the first claim.

Since \(Y-x=x(k-xQ_b)\), we find
\[
 \frac{\mathrm d}{\mathrm dx}\log\frac{v^{k}}x=\frac{k}{x(k-xQ_b)}-\frac1x=\frac{Q_b}{k-xQ_b},
 \qquad\text{hence}\qquad X_0\frac{v^{k}}{x}=e^{-J(x)} .
\]
At \(x=x(h/N)\) the bound \(a\ge2hx\) gives \(F/(Da)\le X_0v^{k}/x=e^{-J(x)}=:C\) and \(v^k=xC/X_0\). With \(\kappa=1-c_0\), \eqref{en:C} follows from
\[
 \psi(x):=\log C+\log(1-\kappa x/X_0)\le\log c_0 .
\]
The derivative \(\psi'=Q_b/(k-xQ_b)-\kappa/(X_0-\kappa x)\) has the sign of \(Q_bX_0-\kappa k\). As \(Q_b\) increases, this sign changes at most once, from minus to plus. The maximum of \(\psi\) is thus at an endpoint, where \(\psi(X_0)=\log c_0\) and \(\psi(0)=-J(0)\le\log c_0\).

Finally \(x(\cdot)\) is increasing, so \(x(h/N)\le\varepsilon/2\) bounds \(h/N\) by the value \(v\) with \(x(v)=\varepsilon/2\). Insert \(v^k=\varepsilon e^{-J(\varepsilon/2)}/(2X_0)\) to obtain \eqref{en:hlow}. \hfill\(\square\)
\vfill\trail{\go{p:contact}{Contact formula}\qquad\go{en:diam}{Diameter}}

\flag{I.2}{The diameter}\compacttext
\subsection{A test that excludes long orbits}\label{en:diam}
The following lemma isolates the diameter argument of §§\ref{sec4}--\ref{sec8} and §\ref{sec23}. It uses only a bound of the form \(F\le DaC(F)\), so Appendix~\ref{nw} can apply it as well.
\begin{CFlemma}{A numerical criterion for the diameter}\label{en:diamlem}
\CFhyp{Fix a centered eternal orbit of bounded diameter. Write \(F=h^\sigma\) with \(h=(a+b)/2\) and \(0<a\le b\). Let \(k=\sigma-1\), \(\sigma\ge5\), \(0<X_0<1/2\), \(0<c_0\le1\), \(L_0>2\) and \(\lambda>1\). For \(L\ge L_0\) put \(N_L=((\sigma+1)L)^{1/\sigma}\) and \(D_L=N_L^{k}/(2X_0)\). Assume that whenever the orbit has diameter at most \(L\), it satisfies \(F\le D_L\,a\,C_L(F)\) with \(C_L(F)=c_0+(1-c_0)(F/N_L^\sigma)^{k/\sigma}\). Write \(\eta=\pi^2D_{L_0}/L_0^2\),}
\begin{gather*}
 I_v=\frac{e^{\eta(\lambda^2-1)/2}\,\eta L_0}{2\sqrt3}\Big(c_0+(1-c_0)(\sigma+1)^{-k/\sigma}\Big),\qquad
 I_w=\frac{e^{\eta(\lambda^2-1)/2}}{1-2/L_0},\\
 \bar C=c_0+(1-c_0)\Big(\frac{\eta\lambda I_v}{(\sigma+1)L_0}\Big)^{k/\sigma}.
\end{gather*}
\CFcon If
\begin{equation}\label{en:test}
 \eta I_v<\frac{\lambda^{\sigma-1}}{2^\sigma}\,
 \frac{\exp\big(-(\sigma-3)\pi I_v/L_0\big)}{\bar C\,I_w^{\sigma}},
\end{equation}
then the orbit satisfies \(\diam K_\tau<L_0\) and \(h^\sigma\le(\sigma+1)L_0\).
\end{CFlemma}
\CFproofhead{en:diamlem}{Lemma~\ref*{en:diamlem}}
Suppose \(L=\sup_\tau\diam K_\tau\ge L_0\). Replacing \(L_0\) by \(L\) decreases \(\eta\), \(\eta L_0\), \(I_v\), \(I_w\) and \(\bar C\). Thus \eqref{en:test} holds with \(L\) as well, and we write \(L\) in all formulas. Pass to a translated limit on which a segment of length \(L\) is attained at time zero. Harnack \eqref{p:harnack} gives \(F\le(\sigma+1)s\le(\sigma+1)L\), so \(h\le N_L\).

\zwi{Projections.}
As in §\ref{sec4}, the projected area satisfies \(\mathcal A_\Pi=\int_0^\infty e^{-2z}\int Fr_\Pi\dd\theta\dd z\) with \(r_\Pi\le1/a\). Here \(F/a\le D_LC_L(F)\) and \(C_L\) is concave. Write the future support as
\[
 s(n,\tau)=\int_0^\infty e^{-z}F(n,\tau+z)\,\dd z
\]
by integrating \(s_\tau=s-F\) and using boundedness. The circular average of \(s\) is at most \(L/2\), since opposite supports sum to at most \(L\). Thus the mean of \(F\) under \(2e^{-2z}\dd z\,\dd\theta/(2\pi)\) is at most \(L\), using \(e^{-2z}\le e^{-z}\). Jensen's inequality yields
\[
 \mathcal A_\Pi\le\pi D_L\big(c_0+(1-c_0)(\sigma+1)^{-k/\sigma}\big).
\]
\vfill\trail{\go{sec4}{Projection identity}\qquad\go{intsection}{Section inequalities}}
\flag{I.2}{From a section to a contradiction}
\subhead{Why the two means give opposite bounds}
\zwi{Sections.}
Let \(v\), \(w=v+v_{\theta\theta}\) and \(\Lambda=(1+v_x^2)^{1/2}\) be the sectional quantities of §\ref{sec23} at dilation \(\lambda\). The derivation of \eqref{intsection} gives
\[
 v_\lambda\le D_L\lambda(-v_{xx}),\qquad
 D_L(-v_{xx})\ge\frac{\lambda^{\sigma-1}}{2^\sigma\,C_L(F)\,\Lambda^{\sigma-3}w^\sigma}.
\]
Here \(v\) is measured from the fixed diameter line in \(\lambda K_{-\log\lambda}\). Take the probability average \(\av\) of §\ref{sec6} with density \(\zeta=\pi\sin(\pi x/L)/(2L)\) in \(x\) and contact density \(\mathsf k\) in \(\theta\). Put \(V(\lambda)=\av[v]\) and \(W(\lambda)=\av[w]\).

\zwi{Initial values.} The contact argument uses the inradius bound one to give \(W(1)\le(1-2/L)^{-1}\). Each width of the body with support \(\int\zeta v\dd x\) is at most \(\pi\sup_\Pi\mathcal A_\Pi/(2L)\). The enclosing disk argument in §\ref{sec7} therefore gives \(V(1)\le\pi\sup_\Pi\mathcal A_\Pi/(2\sqrt3L)\).

\zwi{Growth.} Twice integrating by parts gives \(\av[-v_{xx}]\le(\pi/L)^2 V\), since the boundary term is nonpositive. With the angular measure \(\mathfrak m=\mathsf k''+\mathsf k\) the same calculation applies to \(W\), which averages \(v\) against \(\mathfrak m\). Hence
\[
 V'\le\eta\lambda V,\qquad W'\le\eta\lambda W,\qquad
 \av[F]\le V'\le\eta\lambda I_v .
\]
Here the first two inequalities and continuity from the right at one give \(V\le I_v\) and \(W\le I_w\) after integration. The last uses \(v_\lambda=\Lambda F\). Concavity gives \(\av[C_L(F)]\le\bar C\). Also \(2\log\Lambda\le |v_x|\), so §\ref{sec8} gives \(\av[\log\Lambda]\le \pi I_v/L\).

\zwi{Contradiction.} Apply Jensen first to the exponential of the sum of logarithms, then to the logarithms of \(C_L(F)\) and \(w\). This yields
\[
\begin{aligned}
 \eta I_v&\ge D_L\av[-v_{xx}]\\
 &\ge\frac{\lambda^{\sigma-1}}{2^\sigma}
 \exp\big(-\av[\log C_L(F)]-(\sigma-3)\av[\log\Lambda]-\sigma\av[\log w]\big)\\
 &\ge\frac{\lambda^{\sigma-1}}{2^\sigma}
 \frac{\exp(- (\sigma-3)\pi I_v/L)}{\bar C\,I_w^\sigma}.
\end{aligned}
\]
This contradicts \eqref{en:test}. The bound on \(h\) follows from \(F\le(\sigma+1)s\). \hfill\(\square\)
\vfill\trail{\go{sec6}{Contact measure}\qquad\go{intsection}{Section inequalities}\qquad\go{en:cert}{Certificate}}

\flag{I.3}{The certificate}\compacttext
\subsection{Profiles on 95 intervals}\label{en:cert}
In \eqref{intvar} let \(S\) and \(\varpi>0\) be continuous piecewise linear functions of \(d\in[0,1]\) and put \(P=d^2\varpi\). As before primes denote derivatives in \(u=-\log(1-d^2)\), and \(\ell=(S-P')/P\).
\begin{CFlemma}{Verified inequalities}\label{en:certlem}
\CFhyp{Use \(d=(b-a)/(a+b)\), \(\varepsilon=1-d\), \(h=(a+b)/2\). The 95 closed intervals cover \([109/20,63/10]\). For each of them the file \texttt{anc/entropy61.json} lists rational \(X_0,c_0,\lambda,L_0,\alpha,\beta\), a degree \(m\in\{18,19\}\), a polynomial \(Q_b(x)=q_0(x)+(\sigma-\sigma_0)\) and profiles \(S,\varpi\) as above, linear between successive knots in that row.}
\CFcon For every real \(\sigma\) in the respective interval the following hold.
\begin{enumerate}
\item[(a)] The hypotheses of Lemma~\ref{en:barlem} and the test \eqref{en:test}, with \(L_0<600\).
\item[(b)] On every centered eternal solution of bounded diameter, \(0.999\,h^{-\sigma-1}\ge G(d):=\max\{0,\alpha/\varepsilon-\beta\}\).
\item[(c)] \((\tfrac m2P+S-\sigma)d^2+(\tfrac m2-1)P(1-G)<0\) for \(0<d<1\).
\item[(d)] \(\Aff_i>0\), \(\Cff>0\) and \(4\Aff_i\Cff-\Bff_i^2>0\) for \(0<d<1\) and both signs \(t=\pm d\). At knots both one-sided values are included.
\item[(e)] \(S(1)=1\) and \(S(0)/\varpi(0)>3/2\).
\end{enumerate}
\end{CFlemma}
\CFproofhead{en:certlem}{Lemma~\ref*{en:certlem}} \CFprog{23} performs a finite calculation. After multiplication by positive factors, \eqref{en:signs}, (c) and (d) are signs of polynomials on an interval. They follow from positive Bernstein coefficients after bisection, in exact fractions.

\zwi{The dependence on \(\sigma\).}
In (d) the coefficients \(\Aff_i,\Bff_i\) are affine in \(\sigma\), and \(\Cff\) does not depend on it. Hence \(4\Aff_i\Cff-\Bff_i^2\) is concave in \(\sigma\) and the two ends of each short interval suffice. The left side of (c) decreases in \(\sigma\), so its left end suffices. For \(t=-d\) the determinant in (d) has a simple zero at \(d=1\), which is divided out exactly.

\zwi{The scalar tests.}
The integral \(J\) is bounded below by a Riemann sum. Its integrand increases in \(x\) because \(Q_b'>0\), and decreases in \(\sigma\) because \(Q_b>k\) by \eqref{en:signs}. Thus left endpoints in \(x\) and the right end in \(\sigma\) give a lower bound. Interval arithmetic with 100 bits then verifies \(c_0\ge e^{-J(0)}\) and \eqref{en:test}.

For (b) put \(N=((\sigma+1)L_0)^{1/\sigma}\) and \(r=(\sigma+1)/k\). Only \(\varepsilon\le\alpha/\beta\) matters. There \eqref{en:hlow} gives \(h^{-\sigma-1}\ge K_0\varepsilon^{-r}\) with \(K_0=N^{-\sigma-1}(2X_0e^{J(\alpha/(2\beta))})^r\). With \(K_1=0.999K_0\), minimizing \(K_1X^r-\alpha X+\beta\) over \(X=1/\varepsilon>0\) shows that (b) follows from
\[
 \beta\ \ge\ (r-1)K_1\Big(\frac{\alpha}{rK_1}\Big)^{r/(r-1)} .
\]
\CFprog{23} checks this with 400 terms in each lower sum and eight exponent subdivisions per row. \hfill\(\square\)
\vfill\trail{\go{intcoeff}{Coefficients}\qquad\go{sources:prog}{Programs}\qquad\go{en:end}{Conclusion}}

\flag{I.3}{From the formulas to the files}
\subhead{Reading a certificate row}\phantomsection\label{en:row}
Each row of \texttt{entropy61.json} describes the closed interval \([\sigma_0-w,\sigma_0+w]\), with \(w\) stored as \texttt{half}. For example the first uses \(\sigma_0=5.455\), \(w=0.005\), \(X_0=0.286\) and \(L_0=315.70\). The fields \texttt{S} and \texttt{pi} contain the values of \(S\) and \(\varpi\), respectively. Decimal strings are read as fractions.

\zwi{The barrier.} The coefficient of \(\sigma\) in \(Q_b\) is one. Thus \(Q_b(x)(1-2x+2x^2)-k\) decreases with \(\sigma\), while \(k-xQ_b(x)\) increases. After clearing \(1-2x\), the remaining two tests in \eqref{en:signs} are quadratic in \(\sigma\). In the first of these divide out \(x^2\) exactly. For either polynomial \(g\), denote its values at the left endpoint, midpoint and right endpoint by \(g_-,g_m,g_+\). The Bernstein coefficients in the exponent are
\[
 g_-,\qquad 2g_m-\tfrac12(g_-+g_+),\qquad g_+ .
\]
The program tests all three as polynomials in \(x\).

\zwi{The gradient form.} On a knot interval write \(\xi=(1+t)/2\) with \(t=\pm d\). Use \(\partial_u=(1-d^2)\partial_d/(2d)\) and \(P=d^2\varpi\). The quantities checked in the code are
\[
\begin{aligned}
 A_*&=\xi\Aff_i, & C_*&=\varpi\Cff=\varpi+S-P',\\
 B_*&=\xi\varpi\Bff_i, &
 P R_f&=(1-S)(P+S-P')-P S'.
\end{aligned}
\]
Here \(R_f=(1-S)(1+\ell)-S'\) as in §\ref{varentropy}. In particular
\[
  B_* = \xi\varpi\big[2-(m+\sigma+1+(m-2)S)t\big]+P R_f.
\]
Consequently the polynomial \(4A_*C_*\xi\varpi-B_*^2\) equals
\((\xi\varpi)^2(4\Aff_i\Cff-\Bff_i^2)\). The multiplier is positive for \(0<d<1\). This also explains the exact division at the endpoint in the negative branch.

\zwi{The reaction.} Negate (c) and divide by \(d^2\). For \(G=0\) this gives \(R_0=\sigma-S-\varpi(md^2/2+m/2-1)\). For \(G>0\) multiply by \(1-d\) to get \((1-d)R_0+(m/2-1)\varpi(\alpha-\beta(1-d))\). Positivity of \(R_0\) alone also suffices on this second piece.
\scopebox{Independent polynomial check}{\CFprog{25} counts real roots by Sturm sequences. It checks both signs, both exponent endpoints and every knot interval on all 95 rows. The \(3\,634\) pieces give \(14\,536\) determinant tests.}
\vfill\trail{\go{en:certlem}{Inequalities}\qquad\go{intcoeff}{Variation coefficients}\qquad\go{en:end}{Decay}}

\flag{I.3}{The last closed interval}
\subhead{How the calculation reaches \(6.3\)}\phantomsection\label{en:last}
The last row of \texttt{entropy61.json} has \(\sigma_0=6.2975\) and \(w=0.0025\). Thus the two exponents for the determinant test are \(6.295\) and \(6.3\). In this row \(m=18\), \(X_0=0.2502\) and \(L_0=520.36\). The two functions below use exactly the same knots.
\begin{center}
\CFfigurealt{The last entropy row. The profile S first rises, then falls and returns to one near d equal to one. The second profile is positive throughout. A magnified panel shows the last two percent of the interval.}%
\begin{tikzpicture}[x=1cm,y=1.18cm,font=\sml,text=Navy]
\foreach \x/\lab in {0/0,3.55/0.5,7.1/1,8.35/0.98,10.75/0.99,13.15/1}
 \node[below] at (\x,0){\(\lab\)};
\foreach \y/\lab in {0/0,1.1/0.5,2.2/1,3.3/1.5}{
 \draw[Navy!20](0,\y)--(7.1,\y);
 \draw[Navy!20](8.35,\y)--(13.15,\y);
 \node[left] at (0,\y){\(\lab\)};}
\fill[Note] (6.958,0) rectangle (7.1,3.85);
\draw[Navy!60] (0,3.85)--(0,0)--(7.1,0) (8.35,3.85)--(8.35,0)--(13.15,0);
\draw[Gold,thick,dashed] (6.958,3.85)--(8.35,3.85);
\draw[Blue,line width=1.5pt] plot coordinates {(0.00000,1.45659) (0.07100,1.50404) (0.14200,1.55149) (0.21300,1.59894) (0.28400,1.67113) (0.35500,1.94133) (0.42600,2.02591) (0.49700,2.22185) (0.56800,2.39305) (0.63900,2.49000) (0.71000,2.58695) (0.78100,2.68978) (0.85200,2.94111) (0.92300,3.09344) (0.99400,3.29527) (1.06500,3.54661) (1.13600,3.58079) (1.20700,3.50628) (1.27800,3.43876) (1.34900,3.38455) (1.42000,3.34207) (1.49100,3.30909) (1.56200,3.28363) (1.63300,3.26377) (1.70400,3.24802) (1.77500,3.23532) (1.84600,3.22502) (1.91700,3.21643) (1.98800,3.20820) (2.05900,3.20083) (2.13000,3.19245) (2.20100,3.18475) (2.27200,3.17684) (2.34300,3.16857) (2.41400,3.15974) (2.48500,3.15007) (2.55600,3.13940) (2.62700,3.12765) (2.69800,3.11475) (2.76900,3.10064) (2.84000,3.08456) (2.91100,3.06640) (2.98200,3.04629) (3.05300,3.02435) (3.12400,3.00070) (3.19500,2.97545) (3.26600,2.94868) (3.33700,2.92050) (3.40800,2.89098) (3.47900,2.86020) (3.55000,2.82822) (3.62100,2.79511) (3.69200,2.76092) (3.76300,2.72569) (3.83400,2.68947) (3.90500,2.65229) (3.97600,2.61417) (4.04700,2.57512) (4.11800,2.53517) (4.18900,2.49435) (4.26000,2.45268) (4.33100,2.41016) (4.40200,2.36680) (4.47300,2.32263) (4.54400,2.27763) (4.61500,2.23181) (4.68600,2.18517) (4.75700,2.13770) (4.82800,2.08940) (4.89900,2.04025) (4.97000,1.99025) (5.04100,1.93938) (5.11200,1.88763) (5.18300,1.83554) (5.25400,1.78928) (5.32500,1.76842) (5.39600,1.76539) (5.46700,1.73818) (5.53800,1.71082) (5.60900,1.70187) (5.68000,1.66953) (5.72260,1.69875) (5.76520,1.73677) (5.80780,1.72295) (5.85040,1.69727) (5.89300,1.69099) (5.93560,1.69499) (5.97820,1.72597) (6.02080,1.71250) (6.06340,1.70770) (6.10600,1.69184) (6.13440,1.70301) (6.16280,1.69789) (6.19120,1.68828) (6.21960,1.69744) (6.24800,1.68702) (6.27640,1.67881) (6.30480,1.66006) (6.33320,1.67352) (6.36160,1.66449) (6.39000,1.66951) (6.41130,1.71034) (6.43260,1.72313) (6.45390,1.70457) (6.47520,1.69641) (6.49650,1.68676) (6.51780,1.67315) (6.53910,1.67805) (6.56040,1.68326) (6.58170,1.72631) (6.60300,1.73054) (6.61720,1.72752) (6.63140,1.71584) (6.64560,1.70598) (6.65980,1.68939) (6.67400,1.67700) (6.68820,1.65266) (6.70240,1.65336) (6.71660,1.62687) (6.73080,1.60915) (6.74500,1.58983) (6.75565,1.57141) (6.76630,1.56074) (6.77695,1.54400) (6.78760,1.52831) (6.79825,1.51534) (6.80890,1.50315) (6.81955,1.49086) (6.83020,1.47978) (6.84085,1.47005) (6.85150,1.46174) (6.85860,1.45670) (6.86570,1.45302) (6.87280,1.44945) (6.87990,1.44662) (6.88700,1.44472) (6.89410,1.44362) (6.90120,1.44321) (6.90830,1.44378) (6.91540,1.44715) (6.92250,1.44959) (6.92676,1.45147) (6.93102,1.45378) (6.93528,1.45652) (6.93954,1.45971) (6.94380,1.46335) (6.94806,1.46747) (6.95232,1.47208) (6.95658,1.47716) (6.96084,1.48276) (6.96510,1.48889) (6.96794,1.49324) (6.97078,1.49784) (6.97362,1.50270) (6.97646,1.50782) (6.97930,1.51321) (6.98214,1.51887) (6.98498,1.52482) (6.98782,1.53105) (6.99066,1.53757) (6.99350,1.54439) (6.99563,1.54968) (6.99776,1.55514) (6.99989,1.56078) (7.00202,1.56660) (7.00415,1.57260) (7.00628,1.57878) (7.00841,1.58515) (7.01054,1.59171) (7.01267,1.59845) (7.01480,1.60539) (7.01622,1.61011) (7.01764,1.61492) (7.01906,1.61982) (7.02048,1.62481) (7.02190,1.62989) (7.02332,1.63505) (7.02474,1.64032) (7.02616,1.64567) (7.02758,1.65112) (7.02900,1.65666) (7.03042,1.66229) (7.03184,1.66802) (7.03326,1.67385) (7.03468,1.67978) (7.03610,1.68580) (7.03752,1.69193) (7.03894,1.69815) (7.04036,1.70448) (7.04178,1.71090) (7.04320,1.71744) (7.04462,1.72407) (7.04604,1.73081) (7.04746,1.73766) (7.04888,1.74462) (7.05030,1.75169) (7.05172,1.75887) (7.05314,1.76616) (7.05456,1.77357) (7.05598,1.78110) (7.05740,1.78874) (7.05882,1.79652) (7.06024,1.80441) (7.06166,1.81244) (7.06308,1.82060) (7.06450,1.82889) (7.06592,1.83733) (7.06734,1.84592) (7.06876,1.85466) (7.07018,1.86357) (7.07160,1.87264) (7.07302,1.88190) (7.07444,1.89135) (7.07586,1.90100) (7.07728,1.91088) (7.07870,1.92101) (7.08012,1.93140) (7.08154,1.94208) (7.08296,1.95309) (7.08438,1.96448) (7.08580,1.97629) (7.08722,1.98860) (7.08864,2.00150) (7.09006,2.01509) (7.09148,2.02956) (7.09290,2.04515) (7.09432,2.06222) (7.09574,2.08140) (7.09716,2.10394) (7.09858,2.13303) (7.10000,2.20000)};
\draw[Navy,dashed,line width=1.3pt] plot coordinates {(0.00000,0.46480) (0.07100,0.46735) (0.14200,0.53916) (0.21300,0.75030) (0.28400,0.92163) (0.35500,1.17383) (0.42600,1.22925) (0.49700,1.33567) (0.56800,1.37052) (0.63900,1.36545) (0.71000,1.35803) (0.78100,1.35466) (0.85200,1.33051) (0.92300,1.31256) (0.99400,1.28693) (1.06500,1.25418) (1.13600,1.24653) (1.20700,1.25150) (1.27800,1.25524) (1.34900,1.25684) (1.42000,1.25673) (1.49100,1.25514) (1.56200,1.25226) (1.63300,1.24844) (1.70400,1.24392) (1.77500,1.23885) (1.84600,1.23346) (1.91700,1.22784) (1.98800,1.22173) (2.05900,1.21558) (2.13000,1.20879) (2.20100,1.20222) (2.27200,1.19555) (2.34300,1.18882) (2.41400,1.18204) (2.48500,1.17518) (2.55600,1.16825) (2.62700,1.16126) (2.69800,1.15425) (2.76900,1.14722) (2.84000,1.13991) (2.91100,1.13231) (2.98200,1.12447) (3.05300,1.11648) (3.12400,1.10837) (3.19500,1.10021) (3.26600,1.09202) (3.33700,1.08385) (3.40800,1.07572) (3.47900,1.06767) (3.55000,1.05971) (3.62100,1.05187) (3.69200,1.04417) (3.76300,1.03660) (3.83400,1.02919) (3.90500,1.02195) (3.97600,1.01487) (4.04700,1.00796) (4.11800,1.00123) (4.18900,0.99467) (4.26000,0.98828) (4.33100,0.98209) (4.40200,0.97607) (4.47300,0.97023) (4.54400,0.96457) (4.61500,0.95908) (4.68600,0.95377) (4.75700,0.94861) (4.82800,0.94361) (4.89900,0.93875) (4.97000,0.93403) (5.04100,0.92943) (5.11200,0.92494) (5.18300,0.92046) (5.25400,0.91540) (5.32500,0.90798) (5.39600,0.89900) (5.46700,0.89232) (5.53800,0.88572) (5.60900,0.87759) (5.68000,0.87156) (5.72260,0.86394) (5.76520,0.85568) (5.80780,0.85175) (5.85040,0.84880) (5.89300,0.84433) (5.93560,0.83911) (5.97820,0.83181) (6.02080,0.82806) (6.06340,0.82367) (6.10600,0.82016) (6.13440,0.81622) (6.16280,0.81353) (6.19120,0.81119) (6.21960,0.80749) (6.24800,0.80525) (6.27640,0.80287) (6.30480,0.80126) (6.33320,0.79738) (6.36160,0.79513) (6.39000,0.79192) (6.41130,0.78693) (6.43260,0.78392) (6.45390,0.78311) (6.47520,0.78161) (6.49650,0.78014) (6.51780,0.77895) (6.53910,0.77648) (6.56040,0.77399) (6.58170,0.76897) (6.60300,0.76658) (6.61720,0.76532) (6.63140,0.76468) (6.64560,0.76375) (6.65980,0.76343) (6.67400,0.76268) (6.68820,0.76265) (6.70240,0.76103) (6.71660,0.76127) (6.73080,0.76075) (6.74500,0.76050) (6.75565,0.76045) (6.76630,0.76008) (6.77695,0.76001) (6.78760,0.75990) (6.79825,0.75950) (6.80890,0.75915) (6.81955,0.75884) (6.83020,0.75846) (6.84085,0.75802) (6.85150,0.75748) (6.85860,0.75708) (6.86570,0.75660) (6.87280,0.75614) (6.87990,0.75564) (6.88700,0.75507) (6.89410,0.75447) (6.90120,0.75383) (6.90830,0.75313) (6.91540,0.75219) (6.92250,0.75140) (6.92676,0.75090) (6.93102,0.75038) (6.93528,0.74985) (6.93954,0.74929) (6.94380,0.74871) (6.94806,0.74811) (6.95232,0.74749) (6.95658,0.74685) (6.96084,0.74620) (6.96510,0.74552) (6.96794,0.74506) (6.97078,0.74459) (6.97362,0.74411) (6.97646,0.74363) (6.97930,0.74314) (6.98214,0.74264) (6.98498,0.74213) (6.98782,0.74162) (6.99066,0.74110) (6.99350,0.74057) (6.99563,0.74016) (6.99776,0.73976) (6.99989,0.73935) (7.00202,0.73893) (7.00415,0.73852) (7.00628,0.73810) (7.00841,0.73768) (7.01054,0.73725) (7.01267,0.73683) (7.01480,0.73640) (7.01622,0.73612) (7.01764,0.73583) (7.01906,0.73554) (7.02048,0.73525) (7.02190,0.73496) (7.02332,0.73467) (7.02474,0.73438) (7.02616,0.73409) (7.02758,0.73380) (7.02900,0.73352) (7.03042,0.73323) (7.03184,0.73295) (7.03326,0.73266) (7.03468,0.73238) (7.03610,0.73210) (7.03752,0.73182) (7.03894,0.73154) (7.04036,0.73126) (7.04178,0.73098) (7.04320,0.73071) (7.04462,0.73044) (7.04604,0.73017) (7.04746,0.72990) (7.04888,0.72964) (7.05030,0.72938) (7.05172,0.72912) (7.05314,0.72887) (7.05456,0.72862) (7.05598,0.72838) (7.05740,0.72814) (7.05882,0.72791) (7.06024,0.72768) (7.06166,0.72745) (7.06308,0.72724) (7.06450,0.72703) (7.06592,0.72682) (7.06734,0.72663) (7.06876,0.72644) (7.07018,0.72626) (7.07160,0.72610) (7.07302,0.72594) (7.07444,0.72579) (7.07586,0.72566) (7.07728,0.72554) (7.07870,0.72544) (7.08012,0.72535) (7.08154,0.72528) (7.08296,0.72523) (7.08438,0.72521) (7.08580,0.72521) (7.08722,0.72525) (7.08864,0.72531) (7.09006,0.72543) (7.09148,0.72560) (7.09290,0.72583) (7.09432,0.72617) (7.09574,0.72663) (7.09716,0.72731) (7.09858,0.72838) (7.10000,0.72913)};
\draw[Blue,line width=1.5pt] plot coordinates {(8.35000,1.47902) (8.44600,1.48276) (8.59000,1.48889) (8.68600,1.49324) (8.78200,1.49784) (8.87800,1.50270) (8.97400,1.50782) (9.07000,1.51321) (9.16600,1.51887) (9.26200,1.52482) (9.35800,1.53105) (9.45400,1.53757) (9.55000,1.54439) (9.62200,1.54968) (9.69400,1.55514) (9.76600,1.56078) (9.83800,1.56660) (9.91000,1.57260) (9.98200,1.57878) (10.05400,1.58515) (10.12600,1.59171) (10.19800,1.59845) (10.27000,1.60539) (10.31800,1.61011) (10.36600,1.61492) (10.41400,1.61982) (10.46200,1.62481) (10.51000,1.62989) (10.55800,1.63505) (10.60600,1.64032) (10.65400,1.64567) (10.70200,1.65112) (10.75000,1.65666) (10.79800,1.66229) (10.84600,1.66802) (10.89400,1.67385) (10.94200,1.67978) (10.99000,1.68580) (11.03800,1.69193) (11.08600,1.69815) (11.13400,1.70448) (11.18200,1.71090) (11.23000,1.71744) (11.27800,1.72407) (11.32600,1.73081) (11.37400,1.73766) (11.42200,1.74462) (11.47000,1.75169) (11.51800,1.75887) (11.56600,1.76616) (11.61400,1.77357) (11.66200,1.78110) (11.71000,1.78874) (11.75800,1.79652) (11.80600,1.80441) (11.85400,1.81244) (11.90200,1.82060) (11.95000,1.82889) (11.99800,1.83733) (12.04600,1.84592) (12.09400,1.85466) (12.14200,1.86357) (12.19000,1.87264) (12.23800,1.88190) (12.28600,1.89135) (12.33400,1.90100) (12.38200,1.91088) (12.43000,1.92101) (12.47800,1.93140) (12.52600,1.94208) (12.57400,1.95309) (12.62200,1.96448) (12.67000,1.97629) (12.71800,1.98860) (12.76600,2.00150) (12.81400,2.01509) (12.86200,2.02956) (12.91000,2.04515) (12.95800,2.06222) (13.00600,2.08140) (13.05400,2.10394) (13.10200,2.13303) (13.15000,2.20000)};
\draw[Navy,dashed,line width=1.3pt] plot coordinates {(8.35000,0.74663) (8.44600,0.74620) (8.59000,0.74552) (8.68600,0.74506) (8.78200,0.74459) (8.87800,0.74411) (8.97400,0.74363) (9.07000,0.74314) (9.16600,0.74264) (9.26200,0.74213) (9.35800,0.74162) (9.45400,0.74110) (9.55000,0.74057) (9.62200,0.74016) (9.69400,0.73976) (9.76600,0.73935) (9.83800,0.73893) (9.91000,0.73852) (9.98200,0.73810) (10.05400,0.73768) (10.12600,0.73725) (10.19800,0.73683) (10.27000,0.73640) (10.31800,0.73612) (10.36600,0.73583) (10.41400,0.73554) (10.46200,0.73525) (10.51000,0.73496) (10.55800,0.73467) (10.60600,0.73438) (10.65400,0.73409) (10.70200,0.73380) (10.75000,0.73352) (10.79800,0.73323) (10.84600,0.73295) (10.89400,0.73266) (10.94200,0.73238) (10.99000,0.73210) (11.03800,0.73182) (11.08600,0.73154) (11.13400,0.73126) (11.18200,0.73098) (11.23000,0.73071) (11.27800,0.73044) (11.32600,0.73017) (11.37400,0.72990) (11.42200,0.72964) (11.47000,0.72938) (11.51800,0.72912) (11.56600,0.72887) (11.61400,0.72862) (11.66200,0.72838) (11.71000,0.72814) (11.75800,0.72791) (11.80600,0.72768) (11.85400,0.72745) (11.90200,0.72724) (11.95000,0.72703) (11.99800,0.72682) (12.04600,0.72663) (12.09400,0.72644) (12.14200,0.72626) (12.19000,0.72610) (12.23800,0.72594) (12.28600,0.72579) (12.33400,0.72566) (12.38200,0.72554) (12.43000,0.72544) (12.47800,0.72535) (12.52600,0.72528) (12.57400,0.72523) (12.62200,0.72521) (12.67000,0.72521) (12.71800,0.72525) (12.76600,0.72531) (12.81400,0.72543) (12.86200,0.72560) (12.91000,0.72583) (12.95800,0.72617) (13.00600,0.72663) (13.05400,0.72731) (13.10200,0.72838) (13.15000,0.72913)};
\node[above] at (3.55,3.9){Full interval};
\node[above] at (10.75,3.9){Detail near \(d=1\)};
\draw[Blue,line width=1.5pt](2.4,-.92)--(3.2,-.92);
\node[right] at (3.2,-.92){\(S(d)\)};
\draw[Navy,dashed,line width=1.3pt](7.45,-.92)--(8.25,-.92);
\node[right] at (8.25,-.92){\(\varpi(d)\)};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Two profiles for \(6.295\le\sigma\le6.3\).} The horizontal coordinate is \(d=(b-a)/(a+b)\) in both panels. The last row uses 231 knots. The plot is drawn from the data used in the proof.}\label{fig:enlast}
\end{center}

\zwi{A check at the first knot.} Here \(S(0)=0.66208822\) and \(\varpi(0)=0.21127261327\). For (e) the difference \(S(0)-3\varpi(0)/2\) exceeds \(0.345\). At the smaller exponent the reaction test in the first piece starts with
\[
 R_0(0)=6.295-0.66208822-8\cdot0.21127261327
       =3.94273087384>0 .
\]
\zwi{Following a piece.} On the first interval \(0\le d\le0.01\), put \(t=100d\). For \(f=S\) and \(f=\varpi\) insert
\[
 f(d)=(1-t)f(0)+t f(0.01),\qquad \frac{\dd f}{\dd d}=100\big(f(0.01)-f(0)\big)
\]
in the formulas on page~\pageref{en:row}. At \(d=0.01\) the next piece starts with the same two function values. Its derivatives may change, so the two pieces must both pass at the common endpoint.

\zwi{What is checked between knots.} There are 230 pieces in this row. Each needs two signs and two exponents, giving \(230\cdot2\cdot2=920\) determinant tests. Positivity on a piece follows from Bernstein coefficients, with bisection where needed. The repeated test by Sturm sequences uses the same rational endpoints.

\scopebox{Reading the certificate}{The table of knots fixes the functions. The test on the full polynomial pieces is what covers every real \(d\) between knots. Concavity of the determinant in \(\sigma\) fills the exponent interval as well.}
\vfill\trail{\go{en:certlem}{Inequalities}\qquad\go{en:end}{Decay}\qquad\go{sources:prog}{Programs}}

\flag{I.4}{From the signs to roundness}
\subsection{Regularity and decay}\label{en:end}
Set \(W=\exp\int_1^u\ell\), \(f=PW\), \(B=(S-1)W\) and \(E=\int H^mf(u)\dd\mu\). Then \(f'=SW\) is continuous and \(f>0\) for \(u>0\).

\zwi{At umbilics and knots.}
As \(u\to0\) we have \(\ell=\gamma/u+O(u^{-1/2})\) with \(\gamma=S(0)/\varpi(0)-1>1/2\) by (e). Hence \(W=O(u^\gamma)\), \(f=O(u^{1+\gamma})\), \(f',B=O(u^\gamma)\) and \(f'',B',W'=O(u^{\gamma-1})\). As a function of the Weingarten map, \(u\) is comparable to \(|\mathring A|^2\) near multiples of the identity, with first derivative \(O(\sqrt u)\) and bounded second derivative. The first two derivatives of \(f\circ u\) are therefore \(O(u^{\gamma+1/2})\) and \(O(u^\gamma)\), and the first derivatives of \(B\circ u,W\circ u\) are \(O(u^{\gamma-1/2})\). All of them vanish at umbilics. At a knot \(f',B,W\) are locally Lipschitz. On a level set \(\{u=u_0\}\) we have \(\nabla u=0\) almost everywhere, hence \(Z_i=0\) there, and either one-sided value may be used. This justifies the integrations by parts behind \eqref{intvar}.

\zwi{Decay.}
By (d) the gradient integral in \eqref{intvar} is nonnegative. By (b) and (c) the reaction bracket is at most
\[
 -(\tfrac m2-1)P\,(h^{-\sigma-1}-G)\le-\tfrac1{1000}(\tfrac m2-1)P\,h^{-\sigma-1} .
\]
Since \(H^{\sigma+1}h^{-\sigma-1}=2^{\sigma+1}\), we obtain
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\begin{equation}\label{en:decay}
 E'\le-\frac{m-2}{1000}\,E .
\end{equation}
\end{tcolorbox}
Lemma~\ref{p:diam-compact} keeps \(d\) away from one and bounds the area, so \(E\) is bounded on the whole past. Letting \(\tau_0\to-\infty\) in \(E(\tau)\le e^{-(m-2)(\tau-\tau_0)/1000}\sup E\) gives \(E\equiv0\). Every slice is totally umbilic. The end of §\ref{intsign} identifies the solution as the stationary unit sphere, and Theorem~\ref{th:E} gives Proposition~\ref{en:prop}. \hfill\(\square\)

\scopebox{A second way to check the constants}{Multiply the required inequality by \(\varepsilon^r\). The maximum of \((\alpha-\beta\varepsilon)\varepsilon^{r-1}\) is attained at \((r-1)\alpha/(r\beta)\). Accordingly \CFprog{27} checks
\[
 K_1>\frac{\alpha}{r}\left(\frac{(r-1)\alpha}{r\beta}\right)^{r-1}.
\]
It also checks the logarithmic diameter inequality with Arb on 16 subintervals per row and uses 512 terms for each lower sum.}
\vfill\trail{\go{en:prop}{Proposition}\qquad\go{proof:A}{Proof of A}\qquad\go{nw:map}{Proof map}}
\flag{J}{From 35/4 to twelve}
\section{A curvature scale from the same slice}\label{nw}
\begin{CFproposition}{Roundness on the closed interval from 35/4 to 12}\label{nw:prop}
\CFhyp{Fix a real \(35/4\le\sigma\le12\). A smooth closed connected strictly convex surface \(\widehat M_t\) in \(\mathbb R^3\) moves inward with speed \(H^\sigma\), where \(H\) is the sum of its principal curvatures. Let \(z,T\) denote its extinction point and time.}
\CFcon Without an initial pinching bound, up to reparametrization,
\[
 \frac{\widehat M_t-z}{[2^\sigma(\sigma+1)(T-t)]^{1/(\sigma+1)}}
       \longrightarrow\mathbb S^2\quad\text{in }C^\infty\quad(t\uparrow T).
\]
\end{CFproposition}
\CFproofhead{nw:prop}{Proposition~\ref*{nw:prop}}
Appendices \ref{ext} and \ref{bridge} bound the curvature by a number that is uniform on the whole orbit. Below twelve this loses too much on short slices. Here the barrier uses the diameter of the slice on which it is applied. The bound can then be used on each slice separately.

\subhead{Setting}
Let \(\Omega\) be the compact, shift-invariant family of limits on page~\pageref{ext:family}. Its orbits satisfy \(s_\tau=s-h^\sigma\), where \(s\) is support and \(h=H/2\), and share positive two-sided bounds on support and curvatures. Write \(V,\mathcal A,\mathcal W=\int h\,\dd\mu,K\) for volume, area, total mean curvature and Gauss curvature. Put
\[
 R=\frac{\mathcal W}{4\pi},\quad x=\frac{\mathcal W}{\mathcal A},\quad y=\frac{3V}{\mathcal A},\quad k=1-xy,\quad \delta=Rx-1
\]
as in Appendix~\ref{bridge}, with diameter \(\ell\) and inradius \(q\). The moments \eqref{br:mom} hold for every origin. Moreover \(R\ge1\), \(q\le1\), \(qx\le1\), \(\delta,k\ge0\) and \(2R\le\ell\le4R\).
\CFplan{Each bound in the last two steps depends on the diameter of the slice under consideration.}{%
1 & §\ref{nw:bar} & Prove a barrier whose scale follows the diameter in time.\\
2 & §\ref{nw:diam} & Bound \(\ell\) on the orbit, then on a slice in terms of \(x,q\).\\
3 & §\ref{nw:large} & Exclude a nonpositive derivative at large width.\\
4 & §§\ref{nw:small}--\ref{nw:run} & Treat small width and run the finite test.\\}
\scopebox{Where the computer enters}{The inequalities are proved for real parameters. \CFprog{24} excludes a finite cover of the parameter domain on 108 closed exponent intervals by interval arithmetic. This run is part of the proof.}
\vfill\trail{\go{th:A}{Theorem A}\qquad\go{ext:family}{Limit family}\qquad\go{nw:map}{Proof map}}

\flag{J.1}{The correction}
\subsection{The functional and the sign condition}\label{nw:def}
\begin{CFdefinition}{The correction from 35/4 to 12}\label{nw:J}
\CFdata{For flow exponent \(35/4\le\sigma\le12\) take a normalized convex slice in \(\mathbb R^3\). Let \(V,\mathcal A\) be volume and area, \(h\) half the curvature sum, \(\dd\mu\) the area element and \(\mathcal W=\int h\,\dd\mu\). Put \(Z=\max(\mathcal W,\mathcal A/4)/(4\pi)\).}
Let \(\Phi(u)=0\) for \(u\le4\pi\cdot2.6\). Extend it continuously with slope \(w=\dd\Phi/\dd u\) between consecutive thresholds for \(u/(4\pi)\), using the final slope thereafter. Put \(\mathcal J=V-\mathcal A/2+\Phi(4\pi Z)\).
\begin{center}\small
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}l|cccccccc@{}}
\toprule
\(Z\) from&2.6&8&12&16&21&27&36&46\\\midrule
\(w_1\)&0.04&0.12&0.155&0.182&0.193&0.201&0.206&0.21\\
\(w_2\)&0.03&0.07&0.105&0.12&0.15&0.165&0.18&0.21\\\bottomrule
\end{tabular*}
\end{center}
Use row \(w_1\) for \(8.75\le\sigma\le9.6\) and \(w_2\) for \(9.6\le\sigma\le12\). Either applies at \(9.6\). Each slope is rounded to the nearest multiple of \(2^{-20}\).
\end{CFdefinition}
The slopes increase, so \(\mathcal J\) is a maximum of finitely many smooth functions. By page~\pageref{ext:corners}, at a maximum or minimum of \(\mathcal J\) over \(\Omega\) some active function has a nonpositive derivative along the orbit. As in \eqref{br:bad} this means
\begin{equation}\label{nw:bad}
 0\ \ge\ y-\mu+w'x+\avg{(\mu h-1-w'K)h^\sigma}
\end{equation}
where \(K\) is Gauss curvature and \(\avg{\cdot}\) is the area average. Here \(\mu\) denotes the area coefficient. Differentiating \(-\mathcal A/2+w\mathcal A/4\) gives \(\mu=1-w/2\) on the area branch.
\[
\begin{array}{c|cccc}
 &\mu&w'&Z&\text{range of }x\\\hline
 \text{width}&1&w&R&x\ge1/4\\
 \text{area}&1-w/2&0&R/(4x)&x\le1/4
\end{array}
\]
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Rigidity of the sign condition.} A time-zero slice of an orbit in \(\Omega\) that satisfies \eqref{nw:bad} is a unit sphere up to translation.
\end{tcolorbox}
\zwi{Why this suffices.} The argument is that of page~\pageref{br:end}. The maximum and minimum of \(\mathcal J\) over \(\Omega\) are attained at unit spheres, so they agree. Every slice of every orbit is then extremal and hence a unit sphere. Centering fixes the center at zero, and compactness gives Proposition~\ref{nw:prop}. The rest of this appendix proves the statement in the box.
\vfill\trail{\go{ext:corners}{One-sided derivatives}\qquad\go{br:end}{Comparison of extrema}\qquad\go{nw:bar}{Barrier}}

\flag{J.2}{A moving barrier}\compacttext
\subsection{The scale follows the diameter}\label{nw:bar}
\begin{CFlemma}{A barrier with the diameter of the slice}\label{nw:barlem}
\CFhyp{Fix \(35/4\le\sigma\le12\). On a normalized orbit in \(\Omega\) let \(a\le b\) be the principal curvatures, \(h=(a+b)/2\) and \(F=h^\sigma\). Let \(l_0>0\), \(l_1\ge0\), \(0<X_0<1/2\). For \(0\le\xi\le X_0\) take \(Q=\sigma(l_0+l_1\xi)\) or \(Q=\sigma+l_0+\sigma\xi(l_1+\xi)\). Set \(P=\sigma-\xi Q\) and \(E=Q+\xi Q'(\xi)\). On this interval assume \(P>1\) and}
\begin{align}
 &Q(1-2\xi+2\xi^2)>\sigma-1,\label{nw:A}\\
 &\frac{P(2\sigma-Q)}{1-2\xi}-E(P-1)>0,\label{nw:B}\\
 &\sigma-1+\frac{2(1-\xi P)^2}{1-2\xi}-\xi^2\big(PQ+E(P-1)\big)>0.\label{nw:Cc}
\end{align}
For an orbit in \(\Omega\) with diameter \(\ell(\tau)\) put
\[
 N(\tau)=\big((\sigma+1)\ell(\tau)\big)^{1/\sigma},\qquad D(\tau)=\frac{N(\tau)^{\sigma-1}}{2X_0}.
\]
\CFcon Then on every slice \(h\le N\), \(F\le Da\) and
\begin{equation}\label{nw:barr}
 \frac a{2h}\ge X_0\Big(\frac hN\Big)^{\sigma-1},\qquad
 b\le2h\Big(1-X_0\Big(\frac hN\Big)^{\sigma-1}\Big).
\end{equation}
\end{CFlemma}
\CFproofhead{nw:barlem}{Lemma~\ref*{nw:barlem}}
By \eqref{p:harnack} with \(\beta=1\), \(0<F\le(\sigma+1)s\). The origin thus lies in the body, \(s\le\ell\) and \(h\le N\).

\zwi{One smooth scale for the entire past.}
Fix an arbitrary target time, translated to zero. At fixed normal the ancient Harnack estimate gives \(e^\tau h(n,\tau)\le h(n,0)\) for \(\tau\le0\). Thus any terminal \(B_*\ge\max_n h(n,0)\) gives the smooth comparison
\[
      B(\tau)=B_* e^{-\tau}\ge\max_n h(n,\tau),\qquad \tau\le0.
\]
We may take \(B_*=N(0)\). No choice or differentiation of a maximizing diameter is required.

\zwi{The comparison function.} Solve \(v\xi'=\xi(P(\xi)-1)\), \(\xi(1)=X_0\). Since \(0<P-1\le \sigma-1\) on the compact profile interval, the solution is increasing, tends to zero as \(v\downarrow0\), and satisfies \(\xi(v)\ge X_0v^{\sigma-1}\). It extends smoothly past \(v=1\).

\zwi{First contact.} Theorem~\ref{th:D} gives \(a/(2h)\) bounded away from zero and \(h\) bounded above throughout this limiting orbit. Thus \(a-H\xi(h/B)>0\) on a sufficiently early slice. At a hypothetical first zero up to the target time, \(a<b\), the left time derivative is nonpositive and the spatial Laplacian is nonnegative. Hence \(\LL(a-H\xi(h/B))\le0\).

\flag{J.2}{The reaction without its first term}
Use the general identity \eqref{p:contact} with \(x=\xi(h/B)\) and \(y=\xi P\). The time derivative in this calculation is taken at a fixed surface parameter. Harnack was used only to bound the maximum of \(h\) at each earlier time.
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{The cancellation.} Here \(B'/B=-1\). The term \((y-x)(1+B'/B)\) in \eqref{p:contact} vanishes. The remaining reaction is positive and both gradient coefficients are positive by \eqref{nw:A}--\eqref{nw:Cc}.
\end{tcolorbox}
Indeed \(\sigma\xi-y=\xi^2Q\), so the square bracket in \eqref{p:contact} equals \(\xi^2\big(Q(1-2\xi+2\xi^2)-(\sigma-1)\big)>0\) by \eqref{nw:A}. For the gradient terms use
\[
 \frac{\dd y}{\dd\xi}=P-\xi E,\qquad \dot y=\xi(P-1)(P-\xi E),\qquad P-\sigma=-\xi Q .
\]
Expanding, \(G_0/\xi^2\) is the left side of \eqref{nw:B} and \(G_1\) the left side of \eqref{nw:Cc}. Consequently \(\LL(a-H\xi(h/B))>0\), a contradiction. At the target time we get \(a/H>\xi(h/B_*)\), even with \(B_*=\max h(\cdot,0)\). Taking \(B_*=N(0)\) proves the stated estimates at every time. \hfill\(\square\)

\subhead{The parameters used}
For each exponent interval \CFprog{24} fixes \(l_0,l_1,X_0\) and verifies \(P>1\) and \eqref{nw:A}--\eqref{nw:Cc} by interval arithmetic on 1024 subintervals of \([0,X_0]\) crossed with 32 equal exponent subintervals. Use the quadratic \(Q\) on rows below \(9.6\), the linear one on rows above. On \([8.75,8.76]\) it takes \(X_0=1203/8192\) and \(l_0,l_1\) equal to the nearest binary64 numbers to \(0.52,0.705\). On \([9.6,9.62]\) it uses \(l_0\simeq1.0457\), \(l_1\simeq0.844\) and \(X_0\simeq0.1261\).

\zwi{An exact cross-check below \(9.6\).} The program \CFprog{28} takes the 33 rows ending at \(9.6\) or earlier. The logged \(X_0\) with eight decimals determines a unique multiple of \(2^{-13}\). For \(l_0,l_1\) use the binary64 roundings of \(0.52,0.705\) through \(9\) and \(0.51,0.70\) from \(9\). For each row the program starts with \(Y=\xi P\) and checks \((Y-\xi)/\xi\), the reaction bracket divided by \(\xi^2\), and the two gradient coefficients after clearing \(1-2\xi\) and cancelling \(\xi^2\) in the first. Each polynomial has degree at most two in \(\sigma\). Test its three Bernstein coefficients in \(\sigma\) by exact root counts on \([0,X_0]\), as in §\ref{en:cert}. This gives \(33\cdot4\cdot3=396\) signs.

\zwi{What the bound means on one slice.} From the strict form of \eqref{nw:barr} we obtain \(b<1/r(\ell)\), with \(r\) computed on page~\pageref{nw:radius}. Both principal radii exceed \(r\). On a slice of diameter at most eight and at \(\sigma=9.6\) the ceiling \(N=((\sigma+1)\ell)^{1/\sigma}\) is below \(1.59\). A ceiling taken from an orbit bound of \(2800\) would be about \(2.92\). This difference carries the argument below twelve.

\scopebox{Why the decreasing scale is admissible}{The diameter sets the terminal value \(N(0)\). Monotonicity of the unnormalized speed at each fixed normal controls all earlier slices. This separates the choice of the endpoint from the evolution used at first contact.}
\vfill\trail{\go{p:contact}{Contact formula}\qquad\go{p:harnack}{Harnack}\qquad\go{nw:diam}{Diameter}}

\flag{J.3}{Diameter bounds}\compacttext
\subsection{A global and a local bound}\label{nw:diam}
Write \(N(\ell),D(\ell)\) for the quantities of Lemma~\ref{nw:barlem} as functions of \(\ell\).

\zwi{On the orbit.} If the diameter of an orbit is at most \(L\), then \(F\le D(L)a\). Lemma~\ref{en:diamlem} therefore applies with \(c_0=1\) and \(\lambda=4\). Interval arithmetic finds \(L_0\) satisfying \eqref{en:test}, for instance \(L_0=2800\) on \([9.6,9.62]\). Hence \(\ell<L_0\) throughout \(\Omega\).

\zwi{On a slice.} The next two pages prove \eqref{nw:loc}. For the weighted sectional mean \(I_v\) there, take the smaller of the two bounds
\[
 \frac{\pi/3-3/(4\pi)}{x-\pi/\ell}\quad(\text{if }x\ell>2\pi)
 \qquad\text{and}\qquad \frac{\pi^2D(L_0)}{2\sqrt3\,\ell}.
\]
The first follows from Lemma~\ref{nw:circle}. For the second, Lemma~\ref{en:diamlem} bounds each projected area by \(\pi D(L_0)\). The maximum of the sine density is \(\pi/(2\ell)\). Hence the widths of the averaged section are at most \(\pi^2D(L_0)/(2\ell)\). Apply the enclosing disk bound of §\ref{sec7}.

For either bound where applicable, the right side of \eqref{nw:loc} divided by \(\ell^2\) decreases with \(\ell\). Indeed \(D(\ell)/\ell^2\) is proportional to \(\ell^{-1-1/\sigma}\), and both the mean bound and the factor \(C_*\) are nonincreasing. A strict violation at \(\ell_*>4q\) therefore implies \(\ell<\ell_*\).

\subhead{Further inequalities on a slice}
For a diameter bound \(U\ge\ell\) put \(r=r(U)\) as on page~\pageref{nw:radius}, \(\theta=rx\), \(A_0=1-2\theta+r\theta/R\), \(b_0=x(1-r/R)\) and \(H_0=q-r>0\).
\begin{enumerate}
\item[(a)] By \eqref{mw:af} and \eqref{mw:erosion}, \((\theta(1-\theta)-k)\delta\le(1-\theta)k\), \(b_0H_0\le A_0\) and
\[
 y\le3r-3r^2x+\frac{r^3x}R+3\int_0^{H_0}\frac{(A_0-b_0v)^2}{A_0}\dd v .
\]
\item[(b)] By §\ref{ext:diam}, \(R\le\ell/4+\pi R/(x\ell)\). As \(\ell\ge2R\), solving the quadratic inequality gives \(\ell\ge\lambda R\) with \(\lambda=2+\sqrt{4-4\pi/(xR)}\) if the root is real, and \(\lambda=2\) otherwise.
\item[(c)] For the maximum \(S\) of support from an incenter, \(S\le\ell\) and \(S-q\) satisfies \eqref{mw:sup}. Since \(\avg{hs}=1\) and \(h\le N\), also \(y\ge\max\{q,\,1/N,\,q+(1-qx)/N\}\).
\item[(d)] For \(\beta>0,j\ge0\), put \(\mathsf E=\beta/2-jq/(1-2q/(\lambda R))\) when \(\lambda R>2q\), and zero otherwise. The proof of \eqref{br:gain} gives
\[
 \avg{(\beta h-j)_+}\ge G_1:=\max\Big\{0,\ \beta x-j,\ \frac{\lambda x}\pi\mathsf E-\frac{8j}{Rx\lambda^2}\Big\},
\]
using the last entry only for \(\lambda R>2q\) and \(\mathsf E>0\).
\end{enumerate}
\vfill\trail{\go{ext:diam}{Local estimate}\qquad\go{br:geom}{Sections}\qquad\go{nw:tent}{Tent weight}}

\flag{J.3}{The angular mean}
\subhead{Why the transverse perimeter gives a smaller constant}
\begin{CFlemma}{A second use of the circular kernel}\label{nw:circle}
\CFhyp{Let \(v\) be the support of a smooth strictly convex plane section with \(w=v+v_{\theta\theta}>0\) and perimeter \(P_s=\int_0^{2\pi}w\,\dd\theta\). Let \(\mathfrak m\) be a probability on the circle with zero first moment. Set \(\eta(t)=(\pi-t)\sin t/(2\pi)\) on \([0,2\pi]\), extended periodically, and \(\mathsf k=\eta*\mathfrak m\).}
\CFcon With angular integrals taken against ordinary arc length,
\[
 \int_0^{2\pi}\mathsf k v\,\dd\theta\le c_*P_s,\qquad
 c_*=\frac{\pi}{12}-\frac{3}{16\pi}<\frac14 .
\]
\end{CFlemma}
\CFproofhead{nw:circle}{Lemma~\ref*{nw:circle}}
Put \(g(t)=\eta(t)-\cos t/(4\pi)\). Both \(\mathfrak m\) and \(w\,\dd\theta\) annihilate the first harmonics, the latter by two integrations by parts. Hence \(g*\mathfrak m=\mathsf k\). Since \(g''+g=\delta_0-\cos t/\pi\) in distributions, \(v-g*w\) solves \(f''+f=0\). Its integral against \(\mathsf k\) vanishes by the first moment condition. Therefore
\[
 \int\mathsf k v=\iint\!\left(\int g(\theta-a)g(\theta-b)\,\dd\theta\right)
                    \dd\mathfrak m(a)\,w(b)\,\dd b\le\|g\|_2^2 P_s
\]
by Cauchy--Schwarz. To evaluate the norm, integrate \(t\mapsto(\pi-t)\sin(2t)\) once by parts and use \(\sin^2 t=(1-\cos(2t))/2\) in the second integral. This gives
\[
 \int\eta\cos t\,\dd t=\frac14,\quad
 \int\eta^2\,\dd t=\frac{\pi^3/3-\pi/2}{4\pi^2},\quad
 \|g\|_2^2=\int\eta^2\,\dd t-\frac1{16\pi}=c_* .
\]
This proves the claim. \hfill\(\square\)

\zwi{Back to a diameter segment.} The sectional perimeter is concave in the axial variable as an integral of concave supports. Its unweighted integral is at most \(\mathcal A\) by coarea. Thus \eqref{mw:der} and \(R\le\ell/4+\pi R/(x\ell)\) give, for \(x\ell>2\pi\),
\begin{equation}\label{nw:iv}
 I_v\le\frac{4c_*\mathcal A}{\pi\ell}
      =\frac{16c_*R}{x\ell}
      \le\frac{4c_*}{x-\pi/\ell}.
\end{equation}
\scopebox{Size of the gain}{The perimeter bound in Appendix~\ref{ext} used \(\mathsf k\le1/4\). Using the kernel twice reduces that bound by the factor \(4c_*=\pi/3-3/(4\pi)\simeq0.8085\).}
\vfill\trail{\go{ext:diam}{Contact measure}\qquad\go{mw:der}{Tent comparison}\qquad\go{nw:local}{Diameter test}}

\flag{J.3}{Averages on one slice}
\subhead{Keeping the curvature factor in the diameter test}\phantomsection\label{nw:local}
Put \(p=\sigma\), \(F=h^p\), \(h=(a+b)/2\), \(0<a\le b\), \(N^p=(p+1)\ell\), \(D=N^{p-1}/(2X_0)\). For \(\ell>4q\) the contact mass in §\ref{ext:diam} satisfies \(J\ge1-2q/\ell>1/2\). This suffices for its angular average. The length cutoff there was used only to simplify numerical bounds. For \(I\ge I_v\) put
\[
 W_*=\frac{\pi^2D I}{(p+1)\ell^3},\qquad
 C_*=1-X_0+X_0\min(1,W_*^{1-1/p}).
\]
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Local test.} For \(\ell>4q\) we have
\begin{equation}\label{nw:loc}
 \ell^2\le\pi^2D I\,C_*\Big(\frac{2q}{1-2q/\ell}\Big)^p
     \exp\Big(\frac{(p-3)\pi I}{2\ell}\Big).
\end{equation}
\end{tcolorbox}
\zwi{First gain.} For the comparison function \(\xi\) of Lemma~\ref{nw:barlem} put \(k_0=p-1\). By \eqref{nw:A}, \(Q\ge k_0\). With \(v_0=h/N\), separation gives
\[
 \frac F{Da}\le\frac{X_0 v_0^{k_0}}{\xi(v_0)}
 =\exp\!\left(-\int_{\xi(v_0)}^{X_0}\!\frac{Q(u)}{k_0-uQ(u)}\,\dd u\right)
 \le\frac{1-X_0}{1-\xi(v_0)} .
\]
Indeed the integrand is at least \(1/(1-u)\), and \(k_0-uQ(u)>0\) by \(P>1\). Multiply the last inequality for the middle ratio by \(1-\xi(v_0)\) to obtain
\[
 F/(Da)\le C(F):=1-X_0+X_0(F/N^p)^{1-1/p}\le1 .
\]

\zwi{Second gain.} On the trimmed cylinder of §\ref{ext:diam} use its probability average \(E\), length \(l=\ell-2\varepsilon\), section support \(v\), radius \(w\) and \(\Lambda=\sqrt{1+v_u^2}\). Put \(I_\varepsilon=Ev\). Since \(-v_{uu}\ge a\Lambda^3\) and \(2h\ge1/(\Lambda w)\),
\[
 \frac{\pi^2D I_\varepsilon}{l^2}\ge D E(-v_{uu})
 \ge E\!\left(\frac{F\Lambda^3}{C(F)}\right)
 \ge \frac{\exp(-(p-3)E\log\Lambda)}{(2Ew)^p E C(F)} .
\]
Apply Jensen as in §\ref{en:diam}. Since \(\Lambda\ge1\) and \(C(F)\le1\), also \(EF\le\pi^2D I_\varepsilon/l^2\). Concavity gives \(E C(F)\le C(\min\{N^p,\pi^2D I_\varepsilon/l^2\})\). Use \(Ew\le q/(1-2q/\ell)\) and \(E\log\Lambda\le\pi I_\varepsilon/(2l)\). Now \(I_\varepsilon\to I_v\le I\), which yields \eqref{nw:loc} by monotonicity in the mean.

\subhead{Why both improvements matter}
Try \(\ell=160,\ x=0.92,\ q=0.51,\ p=8.75,\ X_0=1203/8192\). These are test inputs, with no assumption that a surface realizes them. Divide the right side of \eqref{nw:loc} by \(\ell^2\). A value below one rules out these data. Rounded to three decimals, the successive values are
\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Estimate & \(I\) & factor & ratio\\\midrule
Perimeter as in Appendix~\ref{ext} &1.111&1&1.314\\
Kernel bound \eqref{nw:iv} &0.898&1&1.050\\
\textcolor{Navy}{Kernel and curvature factor} &0.898&0.853&\textbf{0.896}\\\bottomrule
\end{tabular*}
\end{center}
Only the final row gives a contradiction in this comparison. The proof uses interval bounds throughout.
\vfill\trail{\go{nw:circle}{Perimeter}\qquad\go{nw:boxes}{Box test}}

\flag{J.3}{A sharper tent average}
\subhead{The middle heights once more}\phantomsection\label{nw:tent}
\begin{CFlemma}{The Gauss curvature average of a tent}\label{nw:tentlem}
\CFhyp{Measure the support \(s\) of a slice from an incenter. Let \(B\ge\ell\) and \(T=\min(s-q,\,B-(s-q))\), where \(q\) is the inradius, \(\ell\) the diameter and \(\lambda\) the lower bound on \(\ell/R\) from (b). Let \(K\) be Gauss curvature, \(R=[s]\) and \(x=\avg{h}\).}
\CFcon Then \(T\ge0\) and
\[
 \avg{KT}\ \ge\ G_2:=\frac x2-\frac{xq}{2R}-\frac{7\pi}{2\lambda R}.
\]
\end{CFlemma}
\CFproofhead{nw:tentlem}{Lemma~\ref*{nw:tentlem}}
Let \(S_\pm\) be the extents from the incenter along a diameter direction \(e\), so \(S_++S_-=\ell\). Let \(p_\perp\) be the transverse coordinate of the diameter line. With \(t=n\cdot e\) and the sign of \(t\),
\[
 s=S_\pm|t|+p_\perp\!\cdot n+\epsilon,\qquad \epsilon\ge0 .
\]
Averaging over directions and using (b) gives \([\epsilon]=R-\ell/4\le\pi R/(x\ell)\). The transverse projection contains the disk of radius \(q\) about zero. Project onto the plane spanned by \(e\) and a transverse diameter direction. Join the two transverse extremes of this projection to both ends of the diameter segment. The triangles lie on opposite sides and have total area \(\ell/2\) times the transverse diameter. The projection has area at most \(\mathcal A/2\) since the two sheets each cover it. Thus the transverse diameter is at most \(\mathcal A/\ell=4\pi R/(x\ell)\). Hence \(|p_\perp|\le4\pi R/(x\ell)-q\).

As a function of \(s\) the tent \(T\) has Lipschitz constant one, so dropping \(\epsilon\) costs at most \([\epsilon]\). Without it, \(T=u-(2u-B)_+\) with \(u=S_\pm|t|+p_\perp\!\cdot n-q\). Here \([u]=\ell/4-q\) and
\[
 [(2u-B)_+]\le[(2S_\pm|t|-\ell)_+]+2[(p_\perp\!\cdot n-q)_+]\le\frac\ell8+\frac{|p_\perp|}2 .
\]
The first term was estimated before \eqref{br:tentineq}. For the second use \([(p_\perp\!\cdot n)_+]=|p_\perp|/4\). With \(\ell/8=R/2-[\epsilon]/2\) we obtain
\[
 [T]\ \ge\ \frac\ell8-\frac q2-\frac{2\pi R}{x\ell}-[\epsilon]
 \ \ge\ \frac R2-\frac q2-\frac{7\pi R}{2x\ell}.
\]
Finally \(K\dd\mu=\dd\omega\) gives \(\avg{KT}=(x/R)[T]\), and \(\ell\ge\lambda R\) completes the proof. \hfill\(\square\)

\zwi{Comparison with Appendix \ref{bridge}.} For large \(R\) both bounds approach a multiple of \(x\). The earlier estimate \eqref{br:tentineq} loses \(xq/C+4\pi/C\) for \(R\ge C\). Here the loss is \(xq/(2R)+7\pi/(2\lambda R)\), where \(\lambda\) is close to four on long slices. The coefficient of \(1/R\) without \(x\) drops from \(4\pi\) to about \(7\pi/8\).
\vfill\trail{\go{br:tent}{Earlier estimate}\qquad\go{nw:large}{Large width}}

\flag{J.3}{One terminal cap}
\subhead{A stronger estimate on elongated slices}
\begin{CFlemma}{Only one end contributes to the excess}\label{nw:cap}
\CFhyp{Let a smooth strictly convex slice have support \(s\) from an incenter, inradius \(q\), diameter \(\ell\), Gauss curvature \(K\), mean support \(R\) and area mean \(x\) of half the curvature sum. Write \(\avg{\cdot}\) for the area average. Let \(B\ge\ell\) and \(0<\lambda\le\ell/R\). Suppose
\[
 \lambda R>10q,\qquad \left(\frac{4\pi}{\lambda x}\right)^2<\lambda R q .
\]}
\CFcon For \(T=\min(s-q,B-s+q)\) we have
\begin{equation}\label{nw:capineq}
 \avg{KT}\ge\frac x2-\frac{xq}{4R}-\frac{3\pi}{2\lambda R}.
\end{equation}
\end{CFlemma}
\CFproofhead{nw:cap}{Lemma~\ref*{nw:cap}}
Let \(v_\pm=p_\perp\pm S_\pm e\) be the vectors from the incenter to the two endpoints. The inball lies in the body, so \(|v_\pm|+q\le\ell\) by measuring to the far side of the ball. Also \(|p_\perp|^2<\ell q\) by the transverse projection bound \(|p_\perp|\le4\pi R/(x\ell)-q\) on the preceding page. The endpoint with smaller axial extent has
\[
 |v_\pm|^2\le \ell^2/4+|p_\perp|^2<(\ell/2+q)^2 .
\]
Consequently \(2v_\pm\cdot n-B-2q\) is always negative at this end. For the other end the average over the full sphere bounds the contribution from its hemisphere. If \(d=|v_\pm|>0\), then
\[
 [(2v_\pm\cdot n-B-2q)_+]
 =\tfrac12\int_{-1}^1(2dt-B-2q)_+\,\dd t
 =\frac{(2d-B-2q)_+^2}{8d}.
\]
It increases with \(d\) wherever positive. Since \(d\le\ell-q\) and \(B\ge\ell\), this is at most
\[
 \frac{(\ell-4q)^2}{8(\ell-q)}
   =\frac\ell8-\frac{7q}8+\frac{9q^2}{8(\ell-q)}
   \le\frac\ell8-\frac{3q}4
\]
by \(\ell>10q\). Restoring the error \(\epsilon\) in the support from the proof of Lemma~\ref{nw:tentlem} costs at most \(2[\epsilon]\) for the positive part. Since \(T=s-q-(2s-2q-B)_+\), this yields
\[
 [T]\ge R-q-\left(\frac\ell8-\frac{3q}4\right)-2[\epsilon]
      =\frac R2-\frac q4-\frac32[\epsilon].
\]
Multiply by \(x/R\) and use \([\epsilon]\le\pi R/(x\ell)\) and \(\ell\ge\lambda R\). \hfill\(\square\)

\scopebox{Which estimate enters the test}{Use the larger lower bound for \(G_2\) when the two hypotheses hold on the entire box. Otherwise retain Lemma~\ref{nw:tentlem}. In either case \(T\ge0\).}
\vfill\trail{\go{nw:tentlem}{First bound}\qquad\go{nw:line}{Averaged inequality}}

\flag{J.4}{Large width}
\subsection{Affine tests on a slice}\label{nw:large}
Assume \(Z\ge2\) and \eqref{nw:bad}. For an exponent interval, a slope \(w'\), a number \(\nu\ge0\) and a slope \(g\), the program determines \(c,j\ge0\) such that
\begin{equation}\label{nw:L}
 \mathcal B:=(\mu h-1-w'K)h^\sigma+\nu K\ \ge\ L(h):=\max(-ch,\,gh-j)
\end{equation}
for \(0\le h\le N\) and \(0\le K\le h^2\). The case \(L=-ch\) is also used. It then finds quadruples \((\alpha,t,e,z)\) with \(\alpha>0\), \(0\le t\le1\), \(e\ge0\), \(z\ge0\) such that for all \(0\le u\le B\) and \(T=\min(u,B-u)\)
\begin{equation}\label{nw:point}
 B(\mathcal B-L)\ \ge\ e\,u\Big((1-t)(h-\alpha)+t\Big(\frac K\alpha-h\Big)\Big)+z\,T\,K .
\end{equation}
Both sides are affine in \(K\) and affine in \(u\) on each half of \([0,B]\). It suffices to test \(K\in\{0,h^2\}\) and \(u\in\{0,B/2,B\}\). At each corner §\ref{nw:verify} checks the entire interval \(0\le h\le N\). The case \(e=z=0\) uses only \eqref{nw:L}.

\subhead{Averaging}
Use \(\avg K=x/R\). On the width branch write \(L=-ch+(\beta h-j)_+\) with \(\beta=g+c\) and apply (d) if \(\beta>0\), taking zero gain otherwise. On the area branch and for \(L=-ch\) put \(G_1=0\). Then \eqref{nw:bad} yields
\[
 y\le\mathcal Z:=\mu+\Big(c-w'+\frac\nu R\Big)x-G_1,\qquad \avg{\mathcal B-L}\le\mathcal Z-y .
\]
Insert \(u=s-q\) from an incenter in \eqref{nw:point} and use \eqref{br:mom} to obtain
\begin{tcolorbox}[colback=Result,colframe=Navy,leftrule=2pt]
\textbf{Necessary condition at large width.} For every admissible quadruple
\begin{equation}\label{nw:line}
\begin{aligned}
 e\Big((1-t)\big(1+(\alpha-x)q-\alpha y\big)
 +t\Big(\frac{x(1-q/R)}\alpha-1+qx\Big)\Big)&\\
 {}+z\,\max(G_2,0)&\ \le\ B(\mathcal Z-y).
\end{aligned}
\end{equation}
\end{tcolorbox}
For \(z=0\) any upper bound \(B\) of \(S-q\) is admissible, for \(z>0\) any upper bound of \(\ell\). The values \(t=0\) and \(t=1\) correspond to the two tests of Appendix~\ref{bridge}. Intermediate values combine them. On the area branch take \(z\,G_2\) as zero.

\zwi{No contribution is counted twice.} The bound for the average of \(L\) is \(-cx+G_1\). Equation~\eqref{nw:point} bounds only the difference \(\mathcal B-L\). The two estimates are added once each.

\subhead{The cover}
The rows divide \(Z\) from \(2\) to \(L_0^2/16\). This is enough since \(\mathcal A\le\pi\ell^2\). On the width branch \(Z=R\le\ell/2\), and rows up to \(L_0/2\) suffice. Every threshold of Definition~\ref{nw:J} is a row end, and closed rows on both sides are tested there. Each row is covered by rectangles in \((x,q)\). On a rectangle the program computes \(U,N(U),r(U)\) and then, from (a)--(d) and \eqref{nw:line}, an interval that must contain \(y\). A rectangle is excluded when this interval is empty. Otherwise it is bisected.
\vfill\trail{\go{br:lines}{Earlier conditions}\qquad\go{nw:diam}{Slice bounds}\qquad\go{nw:small}{Small width}}

\flag{J.5}{Small width}\compacttext
\subsection{Variance at small width}\label{nw:small}
Now let \(Z\le2\). Then \(1\le R\le2\), \(x\ge1/R\ge1/2\), \(\mu=1\), \(w'=0\) and \(\ell\le8\). Lemma~\ref{nw:barlem} supplies \(h\le N(8)\) and the radius \(r=r(8)\). Let \(\sigma_1\) be the left end of the exponent interval and
\[
 \varphi(h)=(h-1)h^{\sigma_1}\le(h-1)h^\sigma .
\]
Every tangent of \(\varphi\) at a point \(v\ge(\sigma_1-1)/\sigma_1\) lies below \(\varphi\) on \([0,\infty)\), as in §\ref{br:point}. Since \(\varphi(5/4)>1\), the tangent there and \eqref{nw:bad} force \(x<5/4\), so \(\delta<1.5\). Pairs of tangents give bounds on \(y\) exactly as in \eqref{br:smalltest}, with any upper bound of \(S-q\) for \(U\).

If \(k=0\), then \(\delta=0\) by \eqref{mw:af}. The spectral gap \eqref{biggap} leaves a translated sphere, which is a unit sphere as in §\ref{br:small}. Suppose \(k>0\) and put the origin at the Steiner point. Let \(\mathcal V=\avg{h(s-y)^2}\) and let \(m_*\le\min s\) be the number in \eqref{mw:minimum}, with the present \(r\). For \(r'=\min(m_*,2/5)\) and every \(\lambda_1>0\) with \(\lambda_1\ge y-m_*\),
\begin{equation}\label{nw:var}
\begin{gathered}
 x\mathcal V\le(2-2xr'+\delta)\delta+k^2,\\
 \mathcal V\ge\sigma k\Big(1-\frac k2-y+m_*\Big),\qquad
 \mathcal V\ge\frac{k\lambda_1(1-k/2-\lambda_1)}{c_2},
\end{gathered}
\end{equation}
\[
 c_2=\max\Big\{\frac{2^{1/\sigma}-1}2,\ \frac1\sigma\Big(1-\frac1\sigma\Big)^{\sigma-1}\Big\}.
\]
The lower bounds are used only when their last factor is positive.

\zwi{Proof of the changes.} The upper bound is \eqref{br:upper}. The first lower bound is the estimate before \eqref{br:first}, with \(\sigma\) in place of twelve. For the second lower bound follow the proof of \eqref{br:youngineq}. For \(h>1\) the coefficient \(1/(4\sigma)\) is sufficient and at most \(c_2\). For \(h<1\) maximize
\[
 \frac{1-h}h\cdot\frac{u-1+h^\sigma}{u^2}\qquad(0<u\le1).
\]
The maximum over \(u\) is \((1-h)h^{\sigma-1}\) if \(h^\sigma\le1/2\), and \((1-h)/(4h(1-h^\sigma))\) otherwise. The first is at most the second entry of \(c_2\). The second decreases since \((1-h^\sigma)/(1-h)\) is a secant slope of a convex function. It equals \((2^{1/\sigma}-1)/2\) at \(h^\sigma=1/2\).

Appendix~\ref{bridge} took \(\lambda_1\ge1/2\). This is not needed. With \(\mathcal D\le k/\gamma\) and \(\gamma\ge1-k/2\) as there, \(1-\lambda_1/\gamma\ge1-k/2-\lambda_1\) follows from \(\lambda_1(1/\gamma-1)\le1-\gamma\le k/2\) for \(0<\lambda_1\le1-k/2\).

\zwi{Division by \(k\).} By (a), \(\delta/k\le(1-\theta+\delta)/(\theta(1-\theta))\). After division by \(k\) the inequalities \eqref{nw:var} can therefore be evaluated on closed boxes that contain \(\delta=k=0\). The program excludes every \((x,q,\delta)\) in \([1/2,5/4]\times[r,1]\times[0,3/2]\) with \(k>0\).
\vfill\trail{\go{br:small}{Small width from 12}\qquad\go{br:young}{Second lower bound}\qquad\go{nw:run}{Finite test}}

\flag{J.6}{Verifying a pointwise test}
\subsection{How to certify a proposed inequality}\label{nw:verify}
The sign in \eqref{nw:point} has to hold between the sampled heights as well as at them. We give a verification that is independent of the numerical search. Let \([p_-,p_+]\) denote one closed exponent interval.

\subhead{Only two powers are needed}
Put \(K=d h^2\), \(d\in\{0,1\}\), \(a_0=u/B\in\{0,1/2,1\}\) and \(a_1=\min(a_0,1-a_0)\). Here \(d\) indexes a corner. Take each of the lines \(mh-b\in\{-ch,gh-j\}\) in turn. Divide \eqref{nw:point} by \(B>0\) and subtract its right side. For this line the difference becomes
\begin{equation}\label{nw:res}
 f(h)=h^p(-1+\mu h-dw'h^2)+c_0+c_1h+c_2h^2,
\end{equation}
where the local coefficients are
\[
 c_0=b+a_0 e(1-t)\alpha,\quad c_1=-m-a_0 e(1-2t),\quad
 c_2=d(\nu-a_0 et/\alpha-a_1 z).
\]
For fixed \(h\) this is affine in \(h^p\), whose range lies between its values at \(p_-,p_+\). Thus both endpoint checks imply the inequality for all \(p\) in the interval. At \(a_0=0\) this includes \eqref{nw:L}. When \(dz=0\) the middle height follows by linear interpolation. The bound also holds when \(B=0\), as then \(u=T=0\).

\begin{CFlemma}{A certificate from two values and a curvature bound}\label{nw:secant}
\CFhyp{Let \(f\in C^2([a,b])\), \(a<b\), and let \(M\) be an upper bound on \(f''\) there. Write \(M_+=\max(M,0)\).}
\CFcon If both endpoint values are at least \(M_+(b-a)^2/8\), then \(f\ge0\) throughout \([a,b]\).
\end{CFlemma}
\CFproofhead{nw:secant}{Lemma~\ref*{nw:secant}}
Subtract \(Mh^2/2\) from \(f\). Concavity puts the resulting function above its chord. Adding the quadratic back gives
\[
 f(h)\ge\frac{b-h}{b-a}f(a)+\frac{h-a}{b-a}f(b)
              -\tfrac12 M(h-a)(b-h).
\]
The product in the last term is at most \((b-a)^2/4\). \hfill\(\square\)
\begin{center}
\CFfigurealt{A chord through two endpoint values has a parabolic lower envelope. At the midpoint the distance between the chord and this lower envelope reaches the certified error M times the squared length divided by eight.}%
\begin{tikzpicture}[x=1.5cm,y=1cm,font=\sml,text=Navy]
\fill[Result] (0,1.7)--(6,2.4) .. controls (4,.5) and (2,.267) .. (0,1.7);
\draw[Navy,thick] (0,1.7)--(6,2.4) node[above left]{chord};
\draw[Blue,very thick] (0,1.7) .. controls (2,.267) and (4,.5) .. (6,2.4);
\draw[Gold,line width=1.4pt] (3,.8)--(3,2.05) node[midway,right,text=Navy]{\(M(b-a)^2/8\)};
\draw[Navy!50] (0,1.7)--(0,0)node[below,text=Navy]{\(a\)}--(6,0)node[below,text=Navy]{\(b\)}--(6,2.4);
\draw[Navy!50,dashed] (3,.8)--(3,0)node[below,text=Navy]{\((a+b)/2\)};
\foreach \x/\y in {0/1.7,6/2.4}{\fill[Navy](\x,\y)circle(2.5pt);}
\node[Blue] at (1.48,.48){lower bound};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The largest possible loss for \(M>0\).} The blue parabola lies below \(f\). Halving the interval divides the error allowance by four for the same \(M\).}\label{fig:secant}
\end{center}
\vfill\trail{\go{nw:point}{Pointwise test}\qquad\go{nw:radius}{Curvature limits}\qquad\go{sources:prog}{Code}}

\flag{J.6}{Scalar bounds for each box}
\subhead{Implementation of the secant bound}
For \(0\le a<b\le N\), put
\[
 J=-p(p-1)+p(p+1)\mu b-(p+1)(p+2)dw'a^2 .
\]
Differentiating \eqref{nw:res} twice gives \(f''(h)\le 2c_2+h^{p-2}J\). Use \(a^{p-2}\) if \(J\le0\) and \(b^{p-2}\) otherwise. At \(a=0\), a useful alternative for \(f(0)\ge0\) is the derivative test
\[
 f'(h)\ge c_1+\min(0,2c_2b)-b^{p-1}\big(p+(p+2)dw'b^2\big)\ge0.
\]
If neither test proves the sign, bisect the interval. A negative or undecided endpoint, or an unresolved piece at the depth limit, discards the proposal. This never discards a geometric box.

\subhead{A common curvature ceiling and rolling radius}\phantomsection\label{nw:radius}
For a diameter ceiling \(U\ge2\) define
\[
 N_+(U)=((p_-+1)U)^{1/p_-},\qquad
 D_+(U)=\frac{((p_++1)U)^{1-1/p_+}}{2X_0}.
\]
In \(p\), the logarithmic derivative of \(((p+1)U)^{1/p}\) has the sign of \(p/(p+1)-\log((p+1)U)<0\). Both the base and the positive exponent in \(D\) increase. Thus \(h\le N_+(U)\) and \(F\le D_+(U)a\). For \(v=h/N_+(U)\in[0,1]\), \eqref{nw:barr} yields
\[
 b\le 2N_+(U)\,v(1-X_0 v^{p_+-1}).
\]
The program checks \(p_+X_0>1\). Differentiation gives the maximum of the last factor at \(v_*=(p_+X_0)^{-1/(p_+-1)}\), with value \((1-1/p_+)v_*\). We round down
\[
 r(U)=\frac{1-2^{-30}}{2N_+(U)(1-1/p_+)v_*}.
\]
The strict margin gives \(q>r(U)\). The program verifies \(r(L_0)>0.05\) on every exponent interval, even with \(0.05\) rounded up to its binary64 representation.
\scopebox{Two roles of the diameter}{The global bound \(L_0\) confines the search. Replacing it by a smaller certified \(U\) increases the rolling radius and strengthens the volume bound on that particular box.}
\vfill\trail{\go{nw:barlem}{Barrier}\qquad\go{nw:loc}{Local test}\qquad\go{nw:boxes}{Box rules}}

\flag{J.6}{Excluding a whole box}
\subhead{Which endpoint is used?}\phantomsection\label{nw:boxes}
Write \([x_-,x_+]\), \([q_-,q_+]\) for a rectangle. Start with \(0.05\le q\le1\). On a width row \([Z_-,Z_+]\) take \(1/4\le x\le N_+(\min(L_0,4Z_+))\) and \(R\in[Z_-,Z_+]\). On an area row take \(0\le x\le1/4\) and \(4x_- Z_-\le R\le4x_+ Z_+\). Enforce \(R\ge1\) and denote the resulting limits by \(R_-,R_+\). Discard inconsistent ranges, \(x_-q_->1\) or \(x_+ R_+<1\).

\zwi{Length.} Begin with \(U=\min(L_0,4R_+,4Z_+)\). In \eqref{nw:loc} use \(x_-,q_+\), \(D_+\) and the larger exponential loss at \(p_+\). Enclose the factor raised to \(\sigma\) over the whole exponent interval. In \(C_*\) use \(D_+,p_-+1\) in place of \(D,p+1\) in \(W_*\), then exponent \(1-1/p_-\) if \(W_*<1\). Otherwise use \(C_*=1\). The first bound on \(I\) requires \(x_-\ell>2\pi\). A strict violation at a trial length above \(4q_+\) allows that length as a new ceiling. Discard if \(U<2R_-\). For \(x_-U>2\pi\) also require
\[
 R_-\le\frac{U}{4(1-\pi/(x_-U))}.
\]
Indeed the right side increases above \(2\pi/x_-\) and is at least \(\pi/x_-\). For shorter diameters use \(R\le\ell/2\).

\zwi{Volume.} Apply the erosion rules of §\ref{br:tests} with \(r=r(U)\), \(d_-=\max(0,R_-x_--1)\) and \(u_+=1/(1+d_-)\). A negative lower estimate of \(b_0\) can be replaced by zero. Use (c) for the lower bound on \(y\), with \(q_-,x_+\) and \(N_+(U)\). This is valid since the actual \(x\le N_+(U)\). For \(z=0\) take the smaller of \(U-q_-\) and the bound in \eqref{mw:sup} at \(R_+,q_-\). Otherwise take \(B=U\).

\zwi{Affine inequalities.} Compute \(\lambda\) from \(R_-x_-\). Apply \eqref{nw:capineq} only if \(\lambda R_->10q_+\), \(x_->0\) and \((4\pi/(\lambda x_-))^2<\lambda R_-q_-\). For both gains use \(x_-,R_-,q_+\) and this lower \(\lambda\), keeping the positive term in (d) only for a positive denominator and bracket. Use \(R_-\) in the cost \(\nu/R\) and maximize the resulting affine function over both ends of the \(x\) interval. In the left side of \eqref{nw:line} use \(R_-\) and minimize the bilinear part over all four corners. This gives a necessary inequality \(Ay\ge B_0\). Divide only if the sign of \(A\) is certified, reversing the inequality for \(A<0\). Intersect all resulting bounds.
\vfill\trail{\go{nw:line}{Averaged inequality}\qquad\go{nw:run}{Results}}

\flag{J.7}{The finite test}
\subsection{108 closed exponent intervals}\label{nw:run}
\zwi{Small width.} For \(Z\le2\) take \(U=8\). For each band \(d_-\le\delta\le d_+\) intersect \([1,2]\) with \([(1+d_-)/x_+,(1+d_+)/x_-]\). Apply §\ref{br:bands} with the resulting bounds on \(R\), the tangents at exponent \(p_-\) and \eqref{nw:var}. The coefficient \(c_2\) can be evaluated at \(p_-\), since both terms decrease. For the second, the log derivative is \(\log(1-1/\sigma)<0\). Given an upper bound \(k_+\) for \(k\), an upper bound \(y_+\) for \(y\) and a lower bound \(M_-\) for \(m_*\), choose
\[
 \lambda_1=\max\{y_+-M_-,(1-k_+/2)/2\}.
\]
The first term ensures admissibility. The second maximizes the quadratic lower bound when the constraint permits it.

\zwi{Why the box containing the sphere can close.}
Use \(t=rx_-\) and the upper bound \(k_+\). After dividing by \(k>0\), the necessary upper bound from \eqref{nw:var} becomes
\[
 \frac{x\mathcal V}{k}\le
 \big(2-2x_-\min(M_-,2/5)+d_+\big)
 \frac{1-t+d_+}{t(1-t)}+k_+ .
\]
Here \(rx_+<1/2\) is checked. When \(k\ge k_->0\), the fraction can be reduced to the smaller of this value and \(d_+/k_-\). Thus the first bound needs no positive lower cutoff on \(k\). Compare with the larger of the two lower bounds in \eqref{nw:var}, after multiplication by \(x_-/k\) whenever positive.

\zwi{Cover and termination.} In integer hundredths the grid steps are \(1,2,4,5,2,5\), starting at \(875,890,900,920,960,1050\) respectively and ending at \(1200\). The eight changes of slope are enclosed on both sides. Each unresolved geometric box is split into two closed children with a common endpoint. An unresolved box at the depth limit stops the proof with an error. The counts below include internal nodes.
\begin{center}\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Range&Intervals&Small boxes&Large boxes&Unresolved\\\midrule
\([8.75,9.6]\)&33&76\,191&1\,080\,378&0\\
\([9.6,9.8]\)&10&13\,048&84\,836&0\\
\([9.8,10.5]\)&35&37\,191&191\,309&0\\
\([10.5,12]\)&30&18\,386&90\,847&0\\\midrule
Total &108&144\,816&1\,447\,370&0\\\bottomrule
\end{tabular*}
\end{center}
\zwi{Arithmetic.} In \CFprog{24}, NumPy proposes and ranks affine tests. Each selected tuple is interpreted as exact dyadic data and checked by \eqref{nw:res} using Arb at 112 bits. Only certified comparisons can exclude boxes. The recorded run verified \(179\,761\) tuples and discarded \(840\) suggestions. The separate numerical comparison \CFprog{26} plays no role in this proof.

\zwi{Conclusion.} The large-width test and \eqref{nw:var} leave only \(k=0\) at small width. Thus the active derivative condition forces the unit sphere, proving Proposition~\ref{nw:prop} by §\ref{nw:def}. \hfill\(\square\)
\vfill\trail{\go{nw:prop}{Proposition}\qquad\go{proof:A}{Proof of A}\qquad\go{sources:prog}{Programs}}

\flag{J.8}{Where the estimates meet}
\subsection{How the proofs cover the exponent axis}\label{nw:map}
\noindent All ranges in the diagram refer to smooth closed connected strictly convex surfaces contracting by \(H^\sigma\) in \(\mathbb R^3\), without an initial bound on the curvature ratio.
\begin{center}
\CFfigurealt{All powers above one are covered. The hatched middle band shows Appendix K on the entire closed interval from 6.3 to 8.75.}%
\begin{tikzpicture}[x=.700cm,y=1cm,font=\sml,text=Navy]
\fill[Blue] (1,0) rectangle (5,.36);
\fill[Navy] (5,0) rectangle (6.02,.36);
\fill[Gold] (6.02,0) rectangle (6.3,.36);
\fill[Note] (6.3,0) rectangle (8.75,.36);
\fill[pattern=north east lines,pattern color=Navy!60] (6.3,0) rectangle (8.75,.36);
\fill[Gold] (8.75,0) rectangle (12,.36);
\fill[Navy] (12,0) rectangle (15,.36);
\fill[Blue] (15,0) rectangle (20,.36);
\fill[Pale] (20,0) rectangle (21.1,.36);
\draw[Navy] (1,0) rectangle (21.1,.36);
\foreach \x/\s in {1/1,5/5,12/12,15/15,20/20}{\draw[Navy] (\x,0)--++(0,-.12) node[below]{\(\s\)};}
\draw[Navy] (6.3,0)--++(0,-.12) node[below,xshift=3pt]{\(6.3\)};
\draw[Navy] (8.75,0)--++(0,-.12) node[below]{\(8.75\)};
\node[above] at (3,.36){\cite{Sz2}};
\node[above] at (5.48,.36){H};
\draw[fill=white,draw=Navy] (1,.18) circle(2.4pt);
\foreach \x in {6.3,8.75}\fill[Navy] (\x,.18) circle(2pt);
\node[above] at (7.525,.36){App.~K};
\node[above] at (10.375,.36){App.~J};
\node[above] at (13.5,.36){App.~H};
\node[above] at (17.5,.36){App.~G};
\node[above] at (20.7,.36){I};\draw[Navy,thick,-stealth] (21.1,.18)--(21.65,.18);
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Where each argument applies.} The scale is linear. Hatching marks Appendix~\ref{inter}. Gold marks the extensions supplied by Appendices~\ref{en} and \ref{nw}. Theorem~\ref{th:H} reaches \(6.02\). Theorem~\ref{th:I} continues indefinitely to the right.}\label{fig:open}
\end{center}

\subhead{A closer look at the entropy ranges}
\begin{center}
\CFfigurealt{On the interval from five to 6.3, the proof in Section 23 applies through 6.02 and Appendix I begins at 5.45. Both estimates hold on the entire shaded overlap.}%
\begin{tikzpicture}[x=8.5cm,y=1cm,font=\sml,text=Navy]
\fill[Result] (.45,-.04) rectangle (1.02,1.53);
\foreach \x in {0,.45,1.02,1.30}{\draw[Navy!50,dashed] (\x,.01)--(\x,1.5);}
\node[anchor=east] at (-.02,1.15){Section 23};
\node[anchor=east] at (-.02,.37){Appendix I};
\draw[Blue,line width=5pt](0,1.15)--(1.02,1.15);
\draw[Gold,line width=5pt](.45,.37)--(1.30,.37);
\foreach \x/\y in {0/1.15,1.02/1.15,.45/.37,1.3/.37}{\fill[Navy] (\x,\y) circle(2.4pt);}
\node[above] at (0,1.49){\(5\)};
\node[above] at (1.02,1.49){\(6.02\)};
\node[below] at (.45,0){\(5.45\)};
\node[below] at (1.30,0){\(6.3\)};
\node at (.735,.76){both estimates};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The overlap in the lower range.} At six, either entropy estimate applies. Theorem~\ref{th:C} gives a separate proof at six.}\label{fig:entropy-join}
\end{center}
\subhead{Two checks at the junctions}
\zwi{At \(6.02\).} The fixed profiles in §\ref{sec23} cover the endpoint. The row-dependent construction in Appendix~\ref{en} already applies from \(5.45\), giving an overlap of length \(0.57\). Both prove exponential decay of a nonnegative curvature integral on an eternal limit.

\zwi{At \(12\).} The calculation in §\ref{nw:run} includes the right endpoint. Appendix~\ref{bridge} starts at the same value and uses different parameters. Appendix~\ref{nw} reuses geometric estimates from Appendices~\ref{ext} and \ref{bridge} without assuming convergence at twelve.

\scopebox{At \(6.3\) and \(8.75\)}{The first power row of Appendix~\ref{inter} begins at \(630/100\) and the last ends at \(875/100\). Their union with the intervening closed rows meets the proofs in Appendices~\ref{en} and \ref{nw} at both endpoints.}
\vfill\trail{\go{th:A}{Theorem A}\qquad\go{th:F}{Rotational symmetry}\qquad\go{th:E}{Rigidity criterion}}

%% file: appendix-k.tex
\flag{K}{The intermediate powers}
\section{Roundness from 6.3 to 8.75}\label{inter}
\begin{CFproposition}{\hyperref[inter:proof]{The intermediate powers without initial pinching}}\label{inter:prop}
\CFhyp{Let \(63/10\le\sigma\le35/4\). Let \(\widehat M_t\) be a smooth closed connected strictly convex surface in \(\mathbb R^3\) moving inward at speed \(\widehat H^\sigma\), where \(\widehat H\) is the sum of its principal curvatures. Let \(z,T\) be the extinction point and time.}
\CFcon Without any initial pinching bound, up to reparametrization,
\[
 \frac{\widehat M_t-z}{[(\sigma+1)2^\sigma(T-t)]^{1/(\sigma+1)}}\longrightarrow
 \mathbb S^2 \quad\text{in } C^\infty \quad (t\uparrow T).
\]
\end{CFproposition}
\phantomsection\label{inter:proof}
\CFproofhead{inter:prop}{Proposition~\ref*{inter:prop}}
Consider \(\sigma=7\). The entropy bound of Appendix~\ref{en} ends at \(6.3\), while Appendix~\ref{nw} starts at \(8.75\). At seven, a volume correction must work simultaneously for all shapes of the same size. We retain more information about the position of an inscribed ball. For a long body we constrain its center to the middle plane of a diameter. Only transverse contact forces balance, so we use an even weight in the axial coordinate.

\CFplan{The proof uses Theorem~\ref{th:D} and the geometric estimates of §§24--25 and Appendices G--J. No roundness assertion for the present exponents is an input.}{%
1 & \go{ki:reduction}{K.1--3} & Reduce to one slice at an extremum and bound its curvature.\\
2 & \go{ki:contact}{K.4--7} & Obtain the sectional, height and moment inequalities for both choices of center.\\
3 & \go{ki:width}{K.8--12} & Derive three necessary tests according to the shape.\\
4 & \go{ki:geometry}{K.13--17} & Verify the cover and follow one width box through the calculation.\\
5 & \go{ki:angles}{K.18--21} & Supply the angular, diameter, variance and arithmetic details.\\
6 & \go{ki:cert}{K.22} & Exclude every nonspherical extremum and identify all limits.\\
}
\subhead{Reading the finite proof}
In \texttt{anc/k/}, the programs use the same polynomial profiles, slopes and width witnesses. The principal calculation uses Arb and exact polynomial signs. Six rejection tests in \CFprog{36} are diagnostics. The second implementation checks the same geometric reductions using rational enclosures. The \go{ki:replay}{replay guide} distinguishes the checks from the derivations.
\vfill\trail{\go{th:A}{Theorem A}\qquad\go{proof:A}{Assembly}\qquad\go{ki:worked}{A worked box}}

\begingroup
\newcommand{\pg}[1]{\clearpage\CFwhere{K\enspace / \enspace #1}\CFnormal\setlength{\parskip}{4pt}}
\newcommand{\leg}[1]{\par\addvspace{5pt}{\sffamily\bfseries\color{Navy}#1\quad}}
\renewcommand{\dd}{\mathrm d}
\renewcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\bb}{\mathbb B}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\A}{\mathcal A}
\newcommand{\W}{\mathcal W}
\newcommand{\V}{\mathcal V}
\newcommand{\JJ}{\mathcal J}
\newcommand{\pt}[1]{\hyperref[#1]{\textbf{p.\,\pageref*{#1}}}}
\newcommand{\cbox}[2]{\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1.6pt]\textbf{#1.} #2\end{tcolorbox}}
\pg{Reduction to a slice}
\subsection{A sign condition at an extremum}\label{ki:reduction}
Put \(p=\sigma\), normalize by \eqref{eqround} and use minus the logarithm of the scaling radius as time \(\tau\). With \(0<a\le b\) the normalized curvatures, \(h=(a+b)/2\), \(K=ab\) and \(F=h^p\), support about the extinction point evolves by \(s_\tau=s-F\). As in Appendix~\ref{ext}, take the compact family \(\Omega\) of smooth limits of late time translates of this one flow. Theorem~\ref{th:D} gives common positive lower and finite upper bounds on support and both curvatures. A diagonal sequence shows that \(\Omega\) is closed. Every time shift preserves it and each orbit is centered and eternal.

\begin{CFdefinition}{Two averages and three length measurements}\label{ki:def1}
On a normalized smooth strictly convex surface in \(\mathbb R^3\) let \(V,\A,\ell\) be the enclosed volume, area and diameter. Let \(\dd\mu\) be surface area measure, \(h\) half the curvature sum and \(K\) the product of the principal curvatures. Write \(\av{\cdot}\) for the area probability average and \([\,\cdot\,]\) for the uniform probability average of the normal on \(\sph\). Put
\[
 \W=\int h\,\dd\mu,\quad R=\frac{\W}{4\pi},\quad
 x=\frac{\W}{\A},\quad y=\frac{3V}{\A},\quad Z=\frac{\max(\W,\A/4)}{4\pi}.
\]
Here \(R\) is half the mean width, \(x\) the area mean of \(h\), \(y\) the area mean of the support \(s\), and \(Z\) the size used in the correction. With \(s\) measured about any origin the Minkowski identities give
\[
 [s]=R,\quad \av s=y,\quad \av{hs}=1,\quad
 \av K=x/R,\quad \av{Ks}=x .
\]
\end{CFdefinition}
For each power interval fix the continuous piecewise linear function \(\Phi\) with \(\Phi(0)=0\) whose slope \(w\ge0\) at \(4\pi Z\) is specified on page~\pageref{ki:cert}. The correction vanishes for \(Z\le2\). Use
\[
             \JJ=V-\A/2+\Phi(4\pi Z).
\]
At a maximum over \(\Omega\) take the right derivative along the orbit, at a minimum take the left derivative. In either case it is nonpositive. At a tie, the one-sided derivative of the maximum selects an active derivative. At a knot of \(\Phi\) it selects an adjacent slope, with either slope valid for zero inner derivative. Thus no ordering of successive slopes is required.

Since \(V'=3V-\int F\), \(\A'=2\A-2\int hF\) and \(\W'=\W-\int KF\), division by area gives
\begin{equation}\label{ki:bad}
 0\ge y-\mu+w'x+\av{(\mu h-1-w'K)h^p},
\qquad
(\mu,w')=\begin{cases}(1,w)&x\ge1/4,\\
(1-w/2,0)&x\le1/4.
\end{cases}
\end{equation}
At \(x=1/4\) test both formulas. Here \(w^{\prime}\) denotes the coefficient of \(\mathcal W^\prime\). At \(Z=2\) both slopes are zero, as the first stored row has slope zero. It suffices to show that only unit spheres can satisfy this necessary condition.
\cbox{Which test applies?}{If \(Z\le2\), use the variance test on page~\pageref{ki:small}. Otherwise, \(x=\W/\A\) determines which derivative is active. For \(x\le1/4\) use the area test on page~\pageref{ki:area2}. For \(x\ge1/4\) use the width witness on page~\pageref{ki:width}. No derivative of the choice of center is taken.}

\pg{A curvature scale for each slice}
\subsection{A polynomial barrier and a rolling ball}\label{ki:bar}
In extinction coordinates the ancient Harnack bound \eqref{p:harnack} gives \(F\le(p+1)s\). Define
\[
 N(L)=((p+1)L)^{1/p},\quad \rho=1-1/p,\qquad
 D(L)=\frac{((p+1)L)^\rho}{2X_0}.
\]
Write \(N=N(\ell)\), \(D=D(\ell)\). In particular \(h\le N\).

\begin{CFlemma}{\hyperref[ki:proof1]{The moving scale with the full curvature factor}}\label{ki:lemma1}
On a normalized eternal limit from Theorem~\ref{th:D} take \(6.3\le p\le8.75\), principal curvatures \(a\le b\), \(h=(a+b)/2\) and \(F=h^p\). For diameter \(\ell\) use the scales \(N,D\) above. In \texttt{barriers.json} take the row containing \(p\), with midpoint \(p_{\rm mid}\), stored polynomial \(Q_{\rm mid}\), terminal value \(X_0\) and factor \(c\). Put \(Q=Q_{\rm mid}+p-p_{\rm mid}\). Then, for \(v=h/N\),
\[
 C(F)=c+(1-c)v^{p-1},\qquad
 \frac Fa\le D C(F),\qquad
 b\le2Nv\left(1-\frac{X_0v^{p-1}}{C(F)}\right).
\]
Consequently any \(U\ge\ell\) gives a strict rolling radius
\[
 r(U)=\frac{1-2^{-30}}{2N(U)\,M},\qquad
 M\ge\max_{0\le v\le1} v\left(1-\frac{X_0v^{p-1}}{c+(1-c)v^{p-1}}\right).
\]
\end{CFlemma}
\phantomsection\label{ki:proof1}\leg{\hyperref[ki:lemma1]{Proof of Lemma~\ref*{ki:lemma1}}}
Set \(Y=p\xi-\xi^2Q(\xi)\), \(k_0=p-1\), \(\dot Y=(Y-\xi)Y'\).
The exact tests on \(0<\xi\le X_0<1/2\) give \(Q'>0\), \(Y>\xi\),
\[
 Q(1-2\xi+2\xi^2)>k_0,\qquad
 \dot Y+k_0(i-Y)+\frac{2(i-Y)^2}{1-2\xi}>0,\quad i=0,1 .
\]
Solve \(v\xi'=Y-\xi\), \(\xi(1)=X_0\). The solution increases from zero by separation and extends smoothly past one. Fix the target slice at time zero. By the fixed-normal ancient Harnack inequality in §\ref{sec16}, the unnormalized speed \(e^{p\tau}h(n,\tau)^p\) is nondecreasing. Hence \(e^\tau h(n,\tau)\le h(n,0)\) for \(\tau\le0\). Take any \(B_*\ge\max_n h(n,0)\), in particular \(B_*=N(\ell(0))\). Then \(B(\tau)=B_*e^{-\tau}\) dominates every earlier \(h\). Theorem~\ref{th:D} gives a positive lower bound for \(a/H\) and an upper bound for \(h\) on this entire limiting orbit. Thus \(a/H>\xi(h/B)\) uniformly on a sufficiently early slice. A first equality up to time zero would give a spatial minimum of \(a-H\xi(h/B)\) with nonpositive left time derivative.

\leg{The sign at contact}
Write \(H=2h,\ \varphi=H\xi(h/B)\) and let \(G_i\) denote the two tested gradient expressions. Here \(a<b\) since \(\xi<1/2\), so the smaller eigenvalue is smooth. With \(H_i\) the derivatives in a principal frame and \(F_H=pF/H\), the general formula \eqref{p:contact} reads
\[
\begin{aligned}
 \frac{(\partial_\tau-F_H\Delta)(a-\varphi)}H
  &= (Y-\xi)(1+B'/B)\\
  &\quad +FH\xi^2\big(Q(1-2\xi+2\xi^2)-(p-1)\big)\\
  &\quad +\frac{F_H}{H^2}(G_1H_1^2+G_0H_2^2).
\end{aligned}
\]
At fixed surface parameter the first term vanishes because \(B'/B=-1\). The other terms have strictly positive sum, contradicting first contact. At the target take \(B_*=N\). The target time was arbitrary, so \(a/H>\xi(v)\) at every slice. No derivative of the diameter is used.

\pg{Global bounds and parallel bodies}
\subsection{From the barrier to geometric bounds}\label{ki:parallel}
Separation gives \(X_0v^{p-1}/\xi=e^{-J(\xi)}\), where
\[
 J(t)=\int_t^{X_0}\frac{Q(u)}{p-1-uQ(u)}\,\dd u .
\]
The integrand increases in \(u\) and decreases in \(p\), since \(\partial_p Q=1\) and \(Q>p-1\). A left sum of 400 pieces at the right power verifies \(e^{-J(0)}\le c<1\). Put \(d_0=1-c\). The derivative of \(-J(t)+\log(1-d_0t/X_0)\) has the sign of \(X_0Q(t)-d_0(p-1)\). Its maximum is at an endpoint, hence is at most \(\log c\). Indeed, writing \(C_0=e^{-J(\xi)}\), this says
\[
 C_0(1-d_0\xi/X_0)\le c,\qquad
 C_0\le c+d_0 v^{p-1}=C(F)
\]
because \(C_0\xi/X_0=v^{p-1}\). The strict estimate \(a>2h\xi\) gives \(F/a<D C_0\) and \(b<2h(1-\xi)\), proving both bounds. For the maximum defining \(M\), on each of 2048 equal intervals use the right endpoint for \(v\) outside the parentheses and the left endpoint at the upper power for \(v^{p-1}\) inside. \hfill\(\square\)

\leg{A common ceiling}
If an orbit has diameter at most \(L\), the lemma gives \(F/a\le D(L)\). Use the argument of Appendix~\ref{en}, as detailed on page~\pageref{ki:diamproof}, with \(c_0=1\), dilation 4 and \(L_0=3000\). For \(\eta=\pi^2D(L_0)/L_0^2\), \(g=e^{15\eta/2}\), \(I=g\eta L_0/2\), the verified inequality is
\[
 \eta I<4^{p-1}e^{-(p-3)\pi I/L_0}
               \left(\frac{1-2/L_0}{2g}\right)^p .
\]
Thus \(\ell<L_0\), and \(r(L_0)>0.05\). Also \(R\ge1\), \(2R\le\ell\le4R\) and the inradius is at most one by Appendix~\ref{ext}. Indeed \(R'\le R-R^{-p}\) precludes \(R<1\), comparison excludes a larger ball, and one averages opposite supports and a diameter segment.

\begin{CFdefinition}{Inner parallel body}\label{ki:def2}
Let a smooth strictly convex body in \(\mathbb R^3\) have support \(s\), mean support \(R\) on the unit sphere, diameter \(\ell\) and surface area \(\A\). Put \(x=4\pi R/\A\). Let \(\bb^3\) be the closed unit ball. Fix \(r>0\) smaller than every principal radius of curvature. Then \(s-r\) has positive radius tensor and is the support of a smooth convex body \(C\) with \(C+r\bb^3\) the original body. Write
\[
 L=\ell-2r,\quad R_c=R-r,\qquad
 A_c=\A-8\pi rR+4\pi r^2=4\pi\bigl(R(1/x-2r)+r^2\bigr).
\]
These are its diameter, mean support and area. Indeed the widths decrease by \(2r\). The new area follows by integrating the parallel area factor \(1-2rh+r^2K\), where \(h\) is half the curvature sum, \(K\) the Gauss curvature and their integrals are \(4\pi R\) and \(4\pi\), respectively. Its diameter endpoints move outward by \(r\) at each end under addition of the ball. A ball of radius \(q\ge r\) about a chosen center corresponds exactly to a ball of radius \(q-r\) in \(C\).
\end{CFdefinition}

\pg{Admissible origins}
\subsection{A ball in the middle plane}\label{ki:contact}
\begin{CFdefinition}{The constrained radius}\label{ki:def3}
On a normalized smooth strictly convex limit surface in \(\mathbb R^3\) let \(h\) be half the curvature sum and \(x=\av h\) its area average. Let \(C\) be the body eroded by a ball of radius \(r>0\) smaller than all principal radii. Take the plane perpendicular to a diameter direction \(e\) through the midpoint of that diameter, with \(|e|=1\). Maximize the inscribed ball radius over centers in this plane. Call the resulting radius \(q\) and measure support \(s\) about a maximizing center. Then \(r<q\le1\), \(qx\le1\). Indeed the inner diameter midpoint is interior to \(C\), the inradius is at most one by sphere comparison, and \(s\ge q\) gives \(qx\le\av{hs}=1\).
\end{CFdefinition}
\begin{center}
\CFfigurealt{Axial diagram of the middle plane, the ball about the constrained center, the diameter and its inner parallel segment.}%
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\sffamily\small]
\draw[fill=Result,draw=Navy,very thick] (12,0) arc[start angle=0,end angle=180,x radius=6,y radius=1.8] arc[start angle=180,end angle=360,x radius=6,y radius=1.2]--cycle;
\draw[Blue,densely dashed,thick] (11.65,0) arc[start angle=0,end angle=180,x radius=5.65,y radius=1.45] arc[start angle=180,end angle=360,x radius=5.65,y radius=.85]--cycle;
\draw[Navy,->] (0,0)--(12.7,0) node[above]{\(e\)};
\draw[Blue] (6,-1.58)--(6,2.03) node[above]{middle plane};
\draw[Gold,line width=1.6pt] (6,.30) circle (1.50);
\fill[Navy] (6,.30) circle (.052) node[left]{\(O\)};
\draw[Navy,->] (6,.30)--(7.299,1.05) node[midway,above]{\(q\)};
\node[Blue] at (3.1,.53) {inner body \(C\)};
\draw[<->,Navy] (.35,-1.66)--(11.65,-1.66) node[midway,fill=white]{\(L=\ell-2r\)};
\end{tikzpicture}\CFfigureend
\end{center}
\captionof{figure}{\textbf{Schematic section.} The center \(O\) can be displaced from the diameter line. Its axial coordinate is fixed. The dashed curve represents the inner parallel surface.}\label{ki:figmid}

\leg{The centers need not agree}
For the unrestricted problem use a free incenter instead. Denote the center in use by \(O\), and take it as origin. Let \(P+d e\) be the midpoint of the diameter, with \(P\perp e\). The restriction to the middle plane says \(d=0\). For a free incenter it is essential to retain \(d\) until summation. The same center works for the inner ball of radius \(q-r\) in \(C\), since subtracting \(r\) subtracts the same constant from every support constraint. Both bodies have the same midpoint. The axial coordinate \(u\) of a section is measured from that midpoint.

\begin{CFlemma}{\hyperref[ki:proof2]{The contact estimate needed in both problems}}\label{ki:lemma2}
Write \((l,b_*)=(\ell,q)\) for the original body or \((L,q-r)\) for \(C\). In the plane through \(P+(d+u)e\) let \(v(u,\theta)\) be the sectional support relative to this point in the transverse unit direction \(\theta\). There is a common number \(J_*\ge1-2b_*/l\) for both bodies. If \(J_*>0\) there is a probability \(\mathfrak m\) on the transverse unit circle, with zero first moment, such that
\[
  \int\!\!\int v(u,\theta)\,\dd\mathfrak m(\theta)\,\dd\zeta(u)
          \le b_*/J_* .
\]
Here \(\zeta\) is any axial probability on \([-l/2,l/2]\) for a free incenter. In the constrained case require \(\int u\,\dd\zeta=0\).
\end{CFlemma}

\pg{Contact balance in the two frames}
\phantomsection\label{ki:proof2}\leg{\hyperref[ki:lemma2]{Proof of Lemma~\ref*{ki:lemma2}}}
A maximizing center exists by compactness. Its active outer normals satisfy \(s(n_i)=q\). In the allowed translation space the convex hull of their projections contains zero. Otherwise a separating direction strictly increases the slack at all active normals. By continuity the improvement persists in a neighborhood of the active set, while its compact complement has uniform slack. A sufficiently short displacement contradicts maximality. By finite-dimensional convexity at most three normals in the constrained case or four in the free case suffice.

Write \(n_i=c_i e+\beta_i\theta_i\), \(\beta_i=\sqrt{1-c_i^2}\), and take nonnegative weights \(m_i\) summing to one. Then
\[
 \sum_i m_i\beta_i\theta_i=0,\qquad
 \gamma=\sum_i m_i c_i,\qquad d\gamma=0.
\]
Indeed \(\gamma=0\) for a free center, while \(d=0\) in the middle plane. The endpoint and sectional inequalities in either body are
\[
 \begin{aligned}
 \beta_i P\cdot\theta_i+c_i d+\tfrac l2 |c_i|&\le b_* ,\\
 \beta_i(P\cdot\theta_i+v(u,\theta_i))+c_i(d+u)&\le b_* .
 \end{aligned}
\]
If \(\beta_i=0\), choose any \(\theta_i\). No division by \(\beta_i\) occurs. Summing the first inequalities gives \(\sum m_i|c_i|\le2b_*/l\), hence \(J_*=\sum m_i\beta_i\ge1-2b_*/l\). Put masses \(m_i\beta_i/J_*\) at \(\theta_i\). Summing the second inequalities gives
\[
 J_*\int v\,\dd\mathfrak m\le b_*-(d+u)\gamma .
\]
Integration against \(\zeta\) now proves the claim. \hfill\(\square\)

\leg{A test case for the offset}
Take a smooth nonnegative probability density \(\psi\) supported in \((1/16,1/8)\) and let \(s(n)=f(t)=1+3\int(t-z)_+\psi(z)\,\dd z\), \(t=n\cdot e\). Put \(\alpha=3\int z\psi(z)\,\dd z<3/8\). The principal radii are \(f-tf'\ge1-\alpha\) and \(f-tf'+(1-t^2)f''\ge1-\alpha\), so this is a smooth strictly convex body. The unit ball at zero is maximal by the equatorial widths. The width \(f(t)+f(-t)\) increases in \(|t|\) above the support of \(\psi\) and never decreases. The diameter has endpoints \(-e,(4-\alpha)e\), giving \(\ell=5-\alpha>4q\) and \(d=(3-\alpha)/2\).

At the active normal \(-e\), \(c_i=-1,\ \beta_i=0\). At \(u=-\ell/2\) the true right side \(1+d+u\) is zero, while \(1+u<0\). This normal can even carry weight \(1/17\), balanced by two contacts at \(t=1/16\) with opposite transverse components and weights \(8/17\) each. The offset cancels only after summation.

\begin{center}
\CFfigurealt{A convex body with free incenter at zero and the midpoint of the diameter displaced along the axis.}%
\begin{tikzpicture}[x=1.55cm,y=1.55cm,>=Stealth,font=\sffamily\small]
 \draw[fill=Result,draw=Navy,thick] plot coordinates {(-1.000000,0.000000) (-0.999807,0.019634) (-0.999229,0.039260) (-0.998266,0.058871) (-0.996917,0.078459) (-0.995185,0.098017) (-0.993068,0.117537) (-0.990569,0.137012) (-0.987688,0.156434) (-0.984427,0.175796) (-0.980785,0.195090) (-0.976766,0.214309) (-0.972370,0.233445) (-0.967599,0.252492) (-0.962455,0.271440) (-0.956940,0.290285) (-0.951057,0.309017) (-0.944806,0.327630) (-0.938191,0.346117) (-0.931215,0.364470) (-0.923880,0.382683) (-0.916188,0.400749) (-0.908143,0.418660) (-0.899748,0.436409) (-0.891007,0.453990) (-0.881921,0.471397) (-0.872496,0.488621) (-0.862734,0.505657) (-0.852640,0.522499) (-0.842217,0.539138) (-0.831470,0.555570) (-0.820401,0.571788) (-0.809017,0.587785) (-0.797321,0.603556) (-0.785317,0.619094) (-0.773010,0.634393) (-0.760406,0.649448) (-0.747508,0.664252) (-0.734323,0.678801) (-0.720854,0.693087) (-0.707107,0.707107) (-0.693087,0.720854) (-0.678801,0.734323) (-0.664252,0.747508) (-0.649448,0.760406) (-0.634393,0.773010) (-0.619094,0.785317) (-0.603556,0.797321) (-0.587785,0.809017) (-0.571788,0.820401) (-0.555570,0.831470) (-0.539138,0.842217) (-0.522499,0.852640) (-0.505657,0.862734) (-0.488621,0.872496) (-0.471397,0.881921) (-0.453990,0.891007) (-0.436409,0.899748) (-0.418660,0.908143) (-0.400749,0.916188) (-0.382683,0.923880) (-0.364470,0.931215) (-0.346117,0.938191) (-0.327630,0.944806) (-0.309017,0.951057) (-0.290285,0.956940) (-0.271440,0.962455) (-0.252492,0.967599) (-0.233445,0.972370) (-0.214309,0.976766) (-0.195090,0.980785) (-0.175796,0.984427) (-0.156434,0.987688) (-0.137012,0.990569) (-0.117537,0.993068) (-0.098017,0.995185) (-0.078459,0.996917) (-0.058871,0.998266) (-0.039260,0.999229) (-0.019634,0.999807) (0.000000,1.000000) (0.019634,0.999807) (0.039260,0.999229) (0.058871,0.998266) (0.062500,0.998045) (0.063477,0.997983) (0.064464,0.997920) (0.065760,0.997836) (0.068471,0.997656) (0.074087,0.997280) (0.083810,0.996618) (0.098371,0.995612) (0.118096,0.994231) (0.143035,0.992461) (0.173064,0.990299) (0.207954,0.987754) (0.247422,0.984836) (0.291162,0.981558) (0.338858,0.977938) (0.390202,0.973990) (0.444894,0.969731) (0.464414,0.968198) (0.502648,0.965176) (0.563192,0.960342) (0.626270,0.955243) (0.691641,0.949895) (0.759076,0.944311) (0.828359,0.938505) (0.899287,0.932492) (0.971664,0.926285) (1.045306,0.919896) (1.120036,0.913340) (1.195682,0.906628) (1.272080,0.899774) (1.349070,0.892791) (1.426494,0.885691) (1.504200,0.878489) (1.582036,0.871199) (1.659851,0.863833) (1.737493,0.856406) (1.814811,0.848934) (1.891653,0.841432) (1.920310,0.838615) (1.967862,0.833917) (2.043279,0.826404) (2.117740,0.818913) (2.191077,0.811463) (2.263112,0.804073) (2.333663,0.796766) (2.402538,0.789563) (2.469535,0.782491) (2.534440,0.775575) (2.597030,0.768844) (2.657064,0.762328) (2.714291,0.756059) (2.768444,0.750074) (2.819242,0.744409) (2.866390,0.739104) (2.909583,0.734201) (2.948515,0.729744) (2.982883,0.725774) (3.012412,0.722334) (3.036881,0.719459) (3.044108,0.718606) (3.056170,0.717174) (3.070332,0.715482) (3.079698,0.714354) (3.084993,0.713711) (3.087411,0.713415) (3.088429,0.713289) (3.089142,0.713201) (3.089844,0.713113) (3.098478,0.711972) (3.112437,0.709901) (3.126354,0.707557) (3.140221,0.704939) (3.154035,0.702050) (3.167789,0.698891) (3.181478,0.695462) (3.195098,0.691765) (3.208642,0.687801) (3.222106,0.683572) (3.235484,0.679079) (3.248772,0.674325) (3.261963,0.669311) (3.275054,0.664038) (3.288038,0.658510) (3.300912,0.652728) (3.313669,0.646694) (3.326306,0.640411) (3.338816,0.633881) (3.351197,0.627107) (3.363441,0.620090) (3.375546,0.612835) (3.387506,0.605344) (3.399316,0.597619) (3.410973,0.589664) (3.422471,0.581481) (3.433806,0.573074) (3.444974,0.564447) (3.455970,0.555601) (3.466791,0.546542) (3.477431,0.537272) (3.487888,0.527794) (3.498157,0.518114) (3.508233,0.508233) (3.518114,0.498157) (3.527794,0.487888) (3.537272,0.477431) (3.546542,0.466791) (3.555601,0.455970) (3.564447,0.444974) (3.573074,0.433806) (3.581481,0.422471) (3.589664,0.410973) (3.597619,0.399316) (3.605344,0.387506) (3.612835,0.375546) (3.620090,0.363441) (3.627107,0.351197) (3.633881,0.338816) (3.640411,0.326306) (3.646694,0.313669) (3.652728,0.300912) (3.658510,0.288038) (3.664038,0.275054) (3.669311,0.261963) (3.674325,0.248772) (3.679079,0.235484) (3.683572,0.222106) (3.687801,0.208642) (3.691765,0.195098) (3.695462,0.181478) (3.698891,0.167789) (3.702050,0.154035) (3.704939,0.140221) (3.707557,0.126354) (3.709901,0.112437) (3.711972,0.098478) (3.713768,0.084480) (3.715289,0.070450) (3.716534,0.056392) (3.717503,0.042313) (3.718196,0.028218) (3.718611,0.014112) (3.718750,0.000000) (3.718611,-0.014112) (3.718196,-0.028218) (3.717503,-0.042313) (3.716534,-0.056392) (3.715289,-0.070450) (3.713768,-0.084480) (3.711972,-0.098478) (3.709901,-0.112437) (3.707557,-0.126354) (3.704939,-0.140221) (3.702050,-0.154035) (3.698891,-0.167789) (3.695462,-0.181478) (3.691765,-0.195098) (3.687801,-0.208642) (3.683572,-0.222106) (3.679079,-0.235484) (3.674325,-0.248772) (3.669311,-0.261963) (3.664038,-0.275054) (3.658510,-0.288038) (3.652728,-0.300912) (3.646694,-0.313669) (3.640411,-0.326306) (3.633881,-0.338816) (3.627107,-0.351197) (3.620090,-0.363441) (3.612835,-0.375546) (3.605344,-0.387506) (3.597619,-0.399316) (3.589664,-0.410973) (3.581481,-0.422471) (3.573074,-0.433806) (3.564447,-0.444974) (3.555601,-0.455970) (3.546542,-0.466791) (3.537272,-0.477431) (3.527794,-0.487888) (3.518114,-0.498157) (3.508233,-0.508233) (3.498157,-0.518114) (3.487888,-0.527794) (3.477431,-0.537272) (3.466791,-0.546542) (3.455970,-0.555601) (3.444974,-0.564447) (3.433806,-0.573074) (3.422471,-0.581481) (3.410973,-0.589664) (3.399316,-0.597619) (3.387506,-0.605344) (3.375546,-0.612835) (3.363441,-0.620090) (3.351197,-0.627107) (3.338816,-0.633881) (3.326306,-0.640411) (3.313669,-0.646694) (3.300912,-0.652728) (3.288038,-0.658510) (3.275054,-0.664038) (3.261963,-0.669311) (3.248772,-0.674325) (3.235484,-0.679079) (3.222106,-0.683572) (3.208642,-0.687801) (3.195098,-0.691765) (3.181478,-0.695462) (3.167789,-0.698891) (3.154035,-0.702050) (3.140221,-0.704939) (3.126354,-0.707557) (3.112437,-0.709901) (3.098478,-0.711972) (3.089844,-0.713113) (3.089142,-0.713201) (3.088429,-0.713289) (3.087411,-0.713415) (3.084993,-0.713711) (3.079698,-0.714354) (3.070332,-0.715482) (3.056170,-0.717174) (3.044108,-0.718606) (3.036881,-0.719459) (3.012412,-0.722334) (2.982883,-0.725774) (2.948515,-0.729744) (2.909583,-0.734201) (2.866390,-0.739104) (2.819242,-0.744409) (2.768444,-0.750074) (2.714291,-0.756059) (2.657064,-0.762328) (2.597030,-0.768844) (2.534440,-0.775575) (2.469535,-0.782491) (2.402538,-0.789563) (2.333663,-0.796766) (2.263112,-0.804073) (2.191077,-0.811463) (2.117740,-0.818913) (2.043279,-0.826404) (1.967862,-0.833917) (1.920310,-0.838615) (1.891653,-0.841432) (1.814811,-0.848934) (1.737493,-0.856406) (1.659851,-0.863833) (1.582036,-0.871199) (1.504200,-0.878489) (1.426494,-0.885691) (1.349070,-0.892791) (1.272080,-0.899774) (1.195682,-0.906628) (1.120036,-0.913340) (1.045306,-0.919896) (0.971664,-0.926285) (0.899287,-0.932492) (0.828359,-0.938505) (0.759076,-0.944311) (0.691641,-0.949895) (0.626270,-0.955243) (0.563192,-0.960342) (0.502648,-0.965176) (0.464414,-0.968198) (0.444894,-0.969731) (0.390202,-0.973990) (0.338858,-0.977938) (0.291162,-0.981558) (0.247422,-0.984836) (0.207954,-0.987754) (0.173064,-0.990299) (0.143035,-0.992461) (0.118096,-0.994231) (0.098371,-0.995612) (0.083810,-0.996618) (0.074087,-0.997280) (0.068471,-0.997656) (0.065760,-0.997836) (0.064464,-0.997920) (0.063477,-0.997983) (0.062500,-0.998045) (0.058871,-0.998266) (0.039260,-0.999229) (0.019634,-0.999807) (0.000000,-1.000000) (-0.019634,-0.999807) (-0.039260,-0.999229) (-0.058871,-0.998266) (-0.078459,-0.996917) (-0.098017,-0.995185) (-0.117537,-0.993068) (-0.137012,-0.990569) (-0.156434,-0.987688) (-0.175796,-0.984427) (-0.195090,-0.980785) (-0.214309,-0.976766) (-0.233445,-0.972370) (-0.252492,-0.967599) (-0.271440,-0.962455) (-0.290285,-0.956940) (-0.309017,-0.951057) (-0.327630,-0.944806) (-0.346117,-0.938191) (-0.364470,-0.931215) (-0.382683,-0.923880) (-0.400749,-0.916188) (-0.418660,-0.908143) (-0.436409,-0.899748) (-0.453990,-0.891007) (-0.471397,-0.881921) (-0.488621,-0.872496) (-0.505657,-0.862734) (-0.522499,-0.852640) (-0.539138,-0.842217) (-0.555570,-0.831470) (-0.571788,-0.820401) (-0.587785,-0.809017) (-0.603556,-0.797321) (-0.619094,-0.785317) (-0.634393,-0.773010) (-0.649448,-0.760406) (-0.664252,-0.747508) (-0.678801,-0.734323) (-0.693087,-0.720854) (-0.707107,-0.707107) (-0.720854,-0.693087) (-0.734323,-0.678801) (-0.747508,-0.664252) (-0.760406,-0.649448) (-0.773010,-0.634393) (-0.785317,-0.619094) (-0.797321,-0.603556) (-0.809017,-0.587785) (-0.820401,-0.571788) (-0.831470,-0.555570) (-0.842217,-0.539138) (-0.852640,-0.522499) (-0.862734,-0.505657) (-0.872496,-0.488621) (-0.881921,-0.471397) (-0.891007,-0.453990) (-0.899748,-0.436409) (-0.908143,-0.418660) (-0.916188,-0.400749) (-0.923880,-0.382683) (-0.931215,-0.364470) (-0.938191,-0.346117) (-0.944806,-0.327630) (-0.951057,-0.309017) (-0.956940,-0.290285) (-0.962455,-0.271440) (-0.967599,-0.252492) (-0.972370,-0.233445) (-0.976766,-0.214309) (-0.980785,-0.195090) (-0.984427,-0.175796) (-0.987688,-0.156434) (-0.990569,-0.137012) (-0.993068,-0.117537) (-0.995185,-0.098017) (-0.996917,-0.078459) (-0.998266,-0.058871) (-0.999229,-0.039260) (-0.999807,-0.019634) (-1.000000,-0.000000)};
 \draw[draw=Blue,line width=1pt] (0,0) circle (1);
 \draw[Navy,->] (-1.25,0)--(4.10,0) node[right]{\(e\)};
 \draw[Gold,line width=1.1pt] (1.359375,-1.05)--(1.359375,1.05);
 \draw[Navy,<->] (0,.39)--(1.359375,.39) node[midway,above]{\(d\)};
 \fill[Navy] (0,0) circle (.034) node[below]{\(O\)};
 \fill[Navy] (1.359375,0) circle (.034) node[below]{\(M\)};
 \fill[Navy] (-1,0) circle (.034) node[below left]{\(-e\)};
 \fill[Navy] (3.71875,0) circle (.034);
\end{tikzpicture}\CFfigureend\par
\captionof{figure}{\textbf{An axial offset.} Approximate axial section for a symmetric density about \(3/32\). The free center \(O\) and the midpoint \(M\) are separated by \(d=87/64\). See \CFprog{35}.}\label{ki:figoffset}
\end{center}

\pg{The sectional test}
\subsection{A necessary lower bound on the ball radius}\label{ki:local}
Fix either center and assume \(\ell>4q\). Use outer sections and the probability of page~\pageref{ki:contact}. Write \(w_s=v+v_{\theta\theta}\), \(\Lambda=\sqrt{1+v_u^2}\). The angular variable is in radians. With ordinary angular length set
\[
 \eta(t)=\frac{(\pi-t)\sin t}{2\pi}\quad(0\le t\le2\pi),
 \qquad \mathsf k=\eta*\mathfrak m
\]
using periodic extension. Then \(0\le\mathsf k\le1/4,\ \int\mathsf k=1\) and \(\mathsf k''+\mathsf k=\mathfrak m\), as proved on page~\pageref{ki:kernel}.

Use a centered segment of length \(l<\ell\). Write \(E_l\) for the product average with angular density \(\mathsf k\) and axial density \(\pi\cos(\pi u/l)/(2l)\). Integration by parts in angle gives \(\int\mathsf k w_s=\int v\,\dd\mathfrak m\) on each interior section. The contact estimate with this even axial density gives \(E_l w_s\le q/(1-2q/\ell)\), including when \(\gamma\ne0\).

\begin{CFlemma}{\hyperref[ki:proof3]{Local diameter test}}\label{ki:lemma3}
Let \(I\) bound the full-length mean of \(v\) from above. Either of the following bounds is available under the indicated conditions by page~\pageref{ki:diamproof},
\[
 I=\frac{\pi^2D(L_0)}{2\ell},\qquad
 I=\frac{\pi}{4(x-\pi/\ell)}\quad (x\ell>2\pi).
\]
Put \(D=D(\ell)\), \(W_*=\pi^2DI/((p+1)\ell^3)\) and \(C_*=c+(1-c)\min(1,W_*^\rho)\). Then
\[
 \ell^2\le\pi^2 D I C_*
       \left(\frac{2q}{1-2q/\ell}\right)^p
       \exp\left(\frac{(p-3)\pi I}{2\ell}\right).
\]
\end{CFlemma}
\phantomsection\label{ki:proof3}\leg{\hyperref[ki:lemma3]{Proof of Lemma~\ref*{ki:lemma3}}}
Write \(I_l=E_l v\). The sectional curvature bounds on page~\pageref{ki:angles} and \(F\le DaC(F)\) give
\[
 \frac{\pi^2D I_l}{l^2}\ge D E_l(-v_{uu})
 \ge E_l\frac{F\Lambda^3}{C(F)}
 \ge 2^{-p}E_l\frac{\Lambda^{3-p}}{w_s^p C(F)} .
\]
The first step integrates twice, with boundary term \(-\pi^2(v(-l/2)+v(l/2))/(2l^2)\) before angular averaging. In particular \(E_lF\le\pi^2D I_l/l^2\). Concavity bounds \(E_l C(F)\) by \(C_l\), the displayed \(C_*\) with \(I_l,l^2\ell\) in place of \(I,\ell^3\). Jensen applied to the exponential of the sum of logarithms, then to \(\log w_s,\log C(F)\), bounds the last term below by
\[
 \frac{\exp(-(p-3)\pi I_l/(2l))}{2^p(E_l w_s)^p C_l},
\]
since \(E_l\log\Lambda\le E_l|v_u|/2\le\pi I_l/(2l)\). Insert the contact bound first. After rescaling \(u/l\), only \(I_l\) requires a limit as \(l\uparrow\ell\), by bounded convergence. Increasing that limit to \(I\) weakens the assertion. \hfill\(\square\)

\pg{Curvature near the two ends}
\subsection{The gain from an inner parallel surface}\label{ki:gain}
Use the middle plane and put \(P_0=A_c/L\). The transverse projection of \(C\) has diameter at most \(P_0\). Project onto a plane containing the axis and a direction of maximal transverse width. Join the two transverse extremes to both ends of the segment. The triangles have disjoint interiors and total area \(L/2\) times that width, while the projection has area at most \(A_c/2\) by the two-sheet projection formula. The transverse perimeter is at most \(2A_c/L\) by page~\pageref{ki:diamproof}. Enclosing \(C\) by the sum of its segment and its transverse projection relative to the axis gives
\[
 R_c\le L/4+A_c/(4L),\qquad
 L/R_c\ge 2+\sqrt{\max(0,4-A_c/R_c^2)}.
\]
The last step uses \(L\ge2R_c\), fixing the side of the quadratic inequality.

\begin{CFlemma}{\hyperref[ki:proof4]{A lower bound for a positive part}}\label{ki:lemma4}
For \(j\ge0\), \(\beta\ge 2rj\) and \(0<J\le1-2(q-r)/L\),
\begin{align*}
 \av{(\beta h-j)_+}\ \ge\
 &\frac{4L}{\A}\left(\frac{\beta}2-rj-\frac{j(q-r)}J\right)\\
 &+\frac{8(\beta r-jr^2)}{\A}
      -\frac{2j A_c^2}{\pi L^2\A}.
\end{align*}
\end{CFlemma}
\phantomsection\label{ki:proof4}\leg{\hyperref[ki:lemma4]{Proof of Lemma~\ref*{ki:lemma4}}}
Pull back by the common normal. Subscript \(c\) denotes the inner surface. Its principal radii increase by \(r\), so \(\dd\mu=(1+2rh_c+r^2K_c)\dd\mu_c\) and \(h\,\dd\mu=(h_c+rK_c)\dd\mu_c\). Hence
\[
 (\beta h-j)\,\dd\mu=
 \left((\beta-2rj)h_c-j+(\beta r-jr^2)K_c\right)\dd\mu_c .
\]
Multiply by \(4\mathsf k(\theta)\in[0,1]\). This gives a pointwise lower bound for the positive part. The sectional angle \(\theta\) is the longitude of the common normal by page~\pageref{ki:angles}. Thus the Gauss term has weight integral \(4\int\mathsf k\,\dd\theta\int_{-1}^1\dd t=8\). The two poles have measure zero.

On inner sections \(\dd\mu_c=\Lambda w_s\,\dd u\,\dd\theta\) and \(h_c\Lambda w_s\ge1/2\). Since \(\beta-2rj\ge0\), the curvature contribution is at least \(2L(\beta-2rj)\). For the area loss use
\[
 \int 4\mathsf k\,\dd\mu_c
 \le 4L(q-r)/J+\int|\nu\cdot e|\,\dd\mu_c
 \le 4L(q-r)/J+2A_c^2/(\pi L^2).
\]
Indeed split \(\Lambda=1+(\Lambda-1)\). The first term uses the uniform axial mean of the contact lemma. For the other use \(4\mathsf k\le1\) and \(\Lambda-1\le|v_u|=\Lambda|\nu\cdot e|\). The projection formula counts the transverse area twice. Planar isoperimetry gives the last bound. All integrals extend to the ends by nonnegativity term by term. Divide by the outer area. \hfill\(\square\)

\pg{Support moments}
\subsection{Height and the Gauss curvature moment}\label{ki:tent}
Measure support from the center of the chosen ball and put \(u=s-q\ge0\). For either center, \(u\le B_0\) with
\[
 B_0=2\left(R-q+\sqrt{(R-q)(R-r)}\right).
\]
Indeed, if \(S_c\) is the farthest distance in \(C\), its support dominates \(\max(q-r,S_c\,n\cdot e_1)\) for a farthest direction \(e_1\). Averaging the positive excess above \(q-r\) gives \(4S_c(R-q)\ge(S_c-q+r)^2\). The upper root in \(S_c-q+r\) is \(B_0\).

\leg{An additional bound in the middle plane}
The transverse projection contains the disk of radius \(q-r\) about zero. Thus every transverse coordinate has norm at most \(P_0-q+r\). Every axial coordinate has absolute value at most \(L/2\). Also \(S_c+q-r\le L\) by measuring to the far side of the inner ball. Hence
\[
 S_c\le M_0=\min\left(\sqrt{4R_c^2+(P_0-q+r)^2},\,4R_c-q+r\right).
\]
Since \(\max u=S_c-(q-r)\), either bound is valid and one may use any \(B\ge\min(B_0,M_0-q+r)\) in this case. On a free-incenter row we simply use \(B\ge B_0\).

\begin{CFlemma}{\hyperref[ki:proof5]{A tent on the interval of possible heights}}\label{ki:lemma5}
For the middle-plane choice and \(T_B(u)=\min(u,B-u)\), take any upper bound \(M_1\ge S_c\). Then
\[
 \av{K T_B(u)}\ \ge\
 \frac{x}{R}\left(R-q-\frac{P_0}2-
       \frac{(2M_1-B-2(q-r))_+^2}{4M_1}\right)_+ .
\]
\end{CFlemma}
\phantomsection\label{ki:proof5}\leg{\hyperref[ki:lemma5]{Proof of Lemma~\ref*{ki:lemma5}}}
Let \(v_\pm=P\pm Le/2\) be the inner endpoints. Write \(s-r=\max(v_+\cdot n,v_-\cdot n)+\epsilon\) with \(\epsilon\ge0\). The linear term \(P\cdot n\) has mean zero and \([|e\cdot n|]=1/2\). Thus \([\epsilon]=R_c-L/4\le P_0/4\). Since \(T_B(u)=u-(2u-B)_+\), discarding \(\epsilon\) in the positive part costs at most \(2[\epsilon]\). Bound the remaining maximum by the sum of the two positive parts. For a vector \(v\) of length \(d>0\), integrate with the uniform density \(1/2\) of \(t=(v/d)\cdot n\) on \([-1,1]\) to obtain
\[
 [(2v\cdot n-b_0)_+]=(2d-b_0)_+^2/(8d)
 \qquad(b_0=B+2(q-r)>0).
\]
For \(2d>b_0\) the derivative in \(d\) is \(1/2-b_0^2/(8d^2)\ge0\). Otherwise the expression is zero, including the continuous value at \(d=0\). Bounding both endpoint lengths by \(M_1\) thus gives
\[
 [(2u-B)_+]\le P_0/2+(2M_1-b_0)_+^2/(4M_1).
\]
Subtract from \([u]=R-q\), then use \(T_B\ge0\). Finally \(\av{K T_B(u)}=(x/R)[T_B(u)]\) by the Gauss map. \hfill\(\square\)

\pg{The width branch}
\subsection{A single inequality for both moments}\label{ki:width}
Assume \(Z=R\ge2\), \(x\ge1/4\). Write \(t=u/B\), \(f=(h-1-wK)h^p\). The height \(t\in[0,1]\) is dimensionless. The following test keeps the dependence on \(K\) and on the height simultaneously.
\begin{CFdefinition}{A width witness}\label{ki:def4}
Fix a power interval in \([6.3,8.75]\) and its correction slope \(w\ge0\) on a size row. Let \(r>0\) be a strict rolling radius and \(N>0\) an upper bound for \(h\), half the curvature sum. Write \(K\) for Gauss curvature. For support \(s\) about the chosen ball center and ball radius \(q\), let \(B>0\) bound \(s-q\) from above. Set \(t=(s-q)/B\) and \(f=(h-1-wK)h^p\) at power \(p\) in this interval.
A witness consists of real coefficients \((a_0,b_0,c_0,m,E_1,E_2,\beta,j,z_0)\) for the constant, curvature, height, positive-part and tent terms below. It has \(m,j,z_0\ge0\), \(\beta\ge2rj\) and satisfies, for \(0\le h\le N\), \(0\le K\le h^2\), \(0\le t\le1\) and each such \(p\), with \(v_+=\max(v,0)\),
\begin{align*}
 f\ \ge\ & a_0+b_0 h+c_0K+(\beta h-j)_+\\
 &+t\big(-B-m+E_1h+E_2K\big)+z_0 K\min(t,1-t).
\end{align*}
On free-incenter rows \(j=\beta=z_0=0\). On middle-plane rows \(m=0\).
\end{CFdefinition}
Let \(G_1,G_2\) be the lower bounds from pages~\pageref{ki:gain} and~\pageref{ki:tent}, or zero when their coefficients vanish. If \(m>0\) take any \(Y\ge y\). Averaging the witness, use
\[
 \av u=y-q,\quad \av{uh}=1-qx,\qquad \av{uK}=x(1-q/R).
\]
The term \(-Bt\) cancels \(y\) in \eqref{ki:bad}. Thus \eqref{ki:bad} is impossible if
\begin{equation}\label{ki:cutw}
\begin{aligned}
 1 <\ &a_0+(b_0+w)x+c_0x/R+q+G_1\\
 &+\frac{m(q-Y)+E_1(1-qx)+E_2x(1-q/R)+z_0 G_2}{B}.
\end{aligned}
\end{equation}
The test also permits a negative value of the lower bound \(G_1\).
\leg{Checking a witness}
Replace the positive part in turn by zero and by its argument. Check \(K=0,h^2\) and \(t=0,1/2,1\), omitting the midpoint when \(Kz_0=0\). On each half of the height interval the inequality is separately affine in \(K,t\). For fixed \(h\) the two endpoint powers suffice because \(h^p\) is monotone in \(p\) and its multiplier is fixed. The remaining one-variable tests are certified on page~\pageref{ki:scalar}.
\cbox{Why use two centers?}{At moderate width a free incenter gives a useful upper bound on volume. At larger width the shorter height interval and the extra curvature integral are more effective. No estimate for a largest inscribed ball is applied to a constrained ball unless proved for it.}

\pg{Volume and the area branch}
\subsection{Erosion and the evolution of area}\label{ki:area}
At a free incenter put \(\delta=Rx-1\), \(k=1-xy\), \(\theta=rx\) and
\[
 A_0=1-2rx+r^2x/R,\quad b_1=x(1-r/R),\quad
 d_1=3r-3r^2x+r^3x/R,\quad H_0=q-r .
\]
The inner volume and erosion inequalities of §\ref{sec25}, give
\begin{equation}\label{ki:ero}
\begin{aligned}
 &(1-\theta+\delta)k\ge\theta(1-\theta)\delta,\qquad
 b_1 H_0\le A_0,\\
 &y\le Y(H_0)=d_1+3A_0H_0-3b_1H_0^2+b_1^2H_0^3/A_0 .
\end{aligned}
\end{equation}
Indeed \(A_0=A_c/\A\), \(b_1=4\pi R_c/\A\) and \(d_1=3(V-V_c)/\A\). The first inequality is \(\A_c^2\ge 3V_c\W_c\) after expansion. In fact
\[
 A_0^2-b_1(y-d_1)=\frac{(1-\theta+\delta)k-\theta(1-\theta)\delta}{1+\delta}.
\]
For \(0\le v<H_0\), the body at further depth \(v\) has support at most \(s-r-v\). Its mixed area with \(C\) is at most \(A_c-4\pi R_c v\), since the mixed form pairs support with the nonnegative radius density \(s-r+\Delta s/2\). Its square is at least the product of the two areas by the reverse Cauchy inequality of §\ref{sec25}. This gives \(b_1H_0\le A_0\) by passage to the limit. The eroded area is at most \(\A(A_0-b_1v)^2/A_0\). Integrate in \(v\) by coarea up to extinction of the inner volume to obtain the last inequality. Thus \(\delta,k\ge0\), using the spherical spectral gap for \(\delta\). For any inscribed ball of radius \(q\), \(y\ge q+(1-qx)/N(U)\) when \(U\ge\ell\), since \(h(s-q)\le N(U)(s-q)\).

\begin{CFlemma}{\hyperref[ki:proof6]{A slice area bound using the future orbit}}\label{ki:lemma6}
For each slice with diameter at most \(U\) and mean support \(R\),
\[
 \frac{\A}{4\pi}\le
 \frac{(1-X_0)D(U)}{2-\rho}+\frac34(2R)^\rho .
\]
\end{CFlemma}
\phantomsection\label{ki:proof6}\leg{\hyperref[ki:lemma6]{Proof of Lemma~\ref*{ki:lemma6}}}
At time \(z\ge0\) measured forward from this slice, the diameter is at most \(e^z U\), since \(s_\tau\le s\) in extinction coordinates. The comparison on page~\pageref{ki:bar} also gives \(F/a\le(1-X_0)D(\ell)+F^\rho/2\). Indeed \(Q\ge p-1\) gives \(e^{-J(\xi)}\le(1-X_0)/(1-\xi)\), and \(\xi e^{-J(\xi)}=X_0 v^{p-1}\). Also \(F/b\le F^\rho\). Integrating the area evolution with \(K\,\dd\mu=\dd\omega\) gives
\[
 \A/(4\pi)=\int_0^\infty e^{-2z}[F/a+F/b]\,\dd z .
\]
The first term involving \(D\) integrates as stated. Since \(\int_0^\infty e^{-z}[F]\dd z=R\) by the support equation and boundedness, Jensen under the probability density \(2e^{-2z}\) gives the second term. \hfill\(\square\)

\pg{Testing the area branch}
\subsection{Two lines suffice on the area branch}\label{ki:area2}
Here \(Z=\A/(16\pi)\ge2,\ 0<x\le1/4,\ R=4xZ,\ \mu=1-w/2,\ w'=0\). Use a free incenter. Put \(u=s-q\), with \(0\le u\le S\). By page~\pageref{ki:tent} one can take \(S=\min(U-q,B_0)\), or any larger bound.
\begin{CFlemma}{\hyperref[ki:proof7]{Global affine minorants, with no area witness file}}\label{ki:lemma7}
For \(p\in[p_-,p_+]\), \(1/2\le\mu\le1\), put
\[
 c_1=\max_{\tau=p_-,p_+}\frac1{\tau}
       \left(\frac{1-1/\tau}{\mu}\right)^{\tau-1}.
\]
Given \(H\ge1/\mu\), set \(g=H^{p_--1}((p_-+1)\mu H-p_-)\) and
\(j=H^{p_-}(p_-\mu H-p_-+1)\). Whenever \(\mu j\ge g+c_1\), one has
\[
    (\mu h-1)h^p\ge\max\{-c_1 h,\, gh-j\}\quad(h\ge0).
\]
\end{CFlemma}
\phantomsection\label{ki:proof7}\leg{\hyperref[ki:lemma7]{Proof of Lemma~\ref*{ki:lemma7}}}
For \(0<h\le1/\mu\) the maximum over powers of \((1-\mu h)h^{p-1}\) occurs at an endpoint. Its maximum in \(h\) at power \(\tau\) is attained at \(h=(1-1/\tau)/\mu\). Moreover \(gh-j\le-c_1h\) throughout this range. For \(h\ge1/\mu\ge1\) the smallest power gives the lower bound. The function \((\mu h-1)h^{p_-}\) is convex there, and \(gh-j\) is its tangent at \(H\). At zero the result is immediate. \hfill\(\square\)

\leg{How to use the two lines}
Interpolate the lines pointwise with weights \(1-u/S,u/S\). Averaging in \eqref{ki:bad} and using \(\av{uh}=1-qx\) gives
\[
 y\le\mu+c_1x,\qquad
 (g+c_1)(1-qx)-j(y-q)\le S(\mu+c_1x-y).
\]
A larger \(S>0\) is harmless. Try \(H=1.10,1.12,\ldots,3.78\), retaining only valid pairs. After collecting \(y\) the coefficient on the left is \(j-S\) in a lower-bound inequality. If its sign is uncertain, omit this cut.

\leg{Why there are finitely many size rows}
Planar isodiametry and the projection formula give \(\A\le\pi\ell^2\). Thus \(Z\le L_0^2/16\) here and \(R\le L_0/2\) on the width branch. Both choices of \(q\) lie between \(0.05\) and one.

\pg{The small-size geometry}
\subsection{A single rolling radius at small width}\label{ki:steiner}
In the branch \(Z\le2\) one has \(1\le R\le2\). We will use the free incenter only for the affine tests. For the variance choose the Steiner point as origin. This choice simultaneously removes the first spherical harmonics of support and puts the origin inside the inner body. No estimate of the distance between the two centers is needed.

\begin{CFlemma}{\hyperref[ki:proof8]{The Steiner point survives subtraction of the ball}}\label{ki:lemma8}
Let \(s\) denote support in the Steiner frame. For every strict rolling radius \(r\), the function \(s-r\) has zero first harmonics and
\[
 0<s-r\le4(R-r),\qquad \ell\le4R-2r .
\]
\end{CFlemma}
\phantomsection\label{ki:proof8}\leg{\hyperref[ki:lemma8]{Proof of Lemma~\ref*{ki:lemma8}}}
For support \(f\) the inverse Gauss map is \(X(n)=f(n)n+\nabla f(n)\). Its spherical average is \(3[fn]\), by integration by parts against each coordinate function on \(\sph\). Translating by this vector removes the first harmonics, since \([n_i n_j]=\delta_{ij}/3\). Subtracting \(r\) leaves this vector unchanged. In these coordinates the inner inverse Gauss map has average zero. The average lies strictly inside the body, since no supporting plane contains the entire image. Thus \(s-r>0\).

For any point \(z\) in the inner body, \(s-r\ge(z\cdot n)_+\). Averaging gives \(|z|\le4(R-r)\). Averaging instead the support of an inner diameter segment gives \(R-r\ge(\ell-2r)/4\), which proves the other claim. \hfill\(\square\)

\leg{One improvement of the initial bound}
For \(R\le T\le2\) the following choice works uniformly in a box,
\[
 r_0=r(4T),\qquad U=4T-2r_0,\qquad
 r=\min\{r(U),399/1000\}.
\]
The first radius is justified by \(\ell\le4T\). The lemma gives \(\ell\le U\), justifying the second radius without any circular dependence. In particular \(r<2R/5\). Both the upper and lower variance estimates now use this same \(r\).

\leg{The equality case of the spectral gap}
Write \(f=s-R\). From \(h\,\dd\mu=(s+\Delta s/2)\dd\omega\) and \(\av{hs}=1\),
\[
 R^2-\A/(4\pi)=\tfrac12[|\nabla f|^2]-[f^2]\ge2[f^2],
\]
since \(f\) is orthogonal to degrees zero and one. Consequently \(\delta=Rx-1\ge0\), with equality only on a sphere.

\pg{Variance at small width}
\subsection{The final test at small width}\label{ki:small}
Now \(\mu=1,\ w'=0\). The tangent to \(\varphi(h)=(h-1)h^{p_-}\) at \(5/4\) gives \(x<5/4\) since \(\varphi(5/4)>1\), where \(p_-\) is the left power. Indeed \((h-1)h^p\ge\varphi(h)\) and the tangents at \(v\ge1-1/p_-\) lie below \(\varphi\) on \([0,\infty)\) by convexity after the inflection point and nonpositive intercept. Each pair of tangents \(l_v,l_u\) with \(u>v\) supplies
\[
 y\le 1-l_v(x),\qquad
 g+(j-gx)q-jy\le S(1-l_v(x)-y),
\]
where \(l_u-l_v=gh-j\). Multiply \((gh-j)_+\) by \((s-q)/S\) as on page~\pageref{ki:area2} using a free incenter.

\leg{A positive deficit}
If \(k=0\), \eqref{ki:ero} gives \(\delta=0\), since \(0<rx<1\). The spectral gap gives a sphere up to translation. Equation~\eqref{ki:bad} then forces \(h=1\), since \((h-1)(h^p-1/h)\ge0\) with equality only at one.

\begin{CFlemma}{\hyperref[ki:proof9]{The two estimates used for \(k>0\)}}\label{ki:lemma9}
Work at the Steiner point, with the strict radius \(r\) from page~\pageref{ki:steiner}. Set
\[
 J_0=(1+\sqrt{1-k})/2,\qquad \V=\av{h(s-y)^2},
\]
\[
 c_2=\max\left\{\frac{2^{1/p_-}-1}{2},\frac{(1-1/p_-)^{p_--1}}{p_-}\right\}.
\]
For every \(\lambda>0\) with \(\lambda\ge y-r\),
\[
 x\V\le(2-2xr+\delta)\delta+k^2,\qquad
 \frac{\V}{k}\ge\frac{\lambda}{c_2}\left(1-\frac{\lambda}{J_0}\right).
\]
\end{CFlemma}
The proof on page~\pageref{ki:variance} uses only the spectral gap and a pointwise inequality. The verifier takes \(\lambda=\max(Y-r,J/2)\) with \(Y\ge y\), \(0<J\le J_0\) and uses \(J\) in the lower bound. Replacing \(J_0\) by this smaller number weakens the bound. A negative lower bound may be replaced by zero.

\leg{From the affine test to the variance test}
The interval for \(y\) was obtained at a free incenter. Both \(y=3V/\A\) and \(k=1-xy\) are independent of translation. The variance itself is evaluated entirely in the Steiner frame. The tangent tests use \(v\) from \(0.90,0.92,0.95,0.98,1\) and \(u=1,1.05,\ldots,1.60\), retaining admissible pairs. Rounding the abscissae to binary values is harmless after testing admissibility.

\pg{Checking the width boxes}
\subsection{How the geometric boxes are verified}\label{ki:geometry}
On a width row write \(R\in[R_-,R_+]\), \(x\in[x_-,x_+]\), \(q\in[q_-,q_+]\). Take \(U=\min(3000,4R_+)\) and round \(r(U)\) down to the grid \(2^{-20}\mathbb Z\), checking strict positivity and the rounding direction. Discard boxes with \(x_-q_->1\) or \(x_+R_+<1\). Bounds valid before any further narrowing remain valid afterwards.

\leg{The middle plane}
For \(R_-=3.35\) or larger use the constrained radius, with the switch at the stored binary value of \(3.35\). Define
\[
 D_*=\frac{4\pi(R_-(1/x_--2r)+r^2)}{(R_--r)^2},\qquad
 \lambda_*=2+\sqrt{\max(0,4-D_*)},\qquad
 P_*=\frac{D_*(R_--r)}{\lambda_*}.
\]
Then \(L/R_c\in[\lambda_*,4]\), \(A_c/L\le P_*\). To see the endpoint choice, first decrease \(x\) to \(x_-\), increasing area. Both \(A_c/R_c^2\) and \(A_c/R_c\) are nonincreasing in \(R\) on the relevant range. For the latter the derivative has sign \(-r(1/x_--r)\). We may discard \(P_*<2(q_--r)\). Take
\[
 J=1-\frac{2(q_+-r)}{\lambda_*(R_--r)},\quad
 M_1=\min\!\left(\sqrt{4(R_+-r)^2+(P_*-q_-+r)^2},4(R_+-r)-q_-+r\right).
\]
Use page~\pageref{ki:tent} with \(B\) rounded up from \(\min(B_0(R_+,q_-),M_1-q_-+r)\). In the tent bound replace the first \(R-q\) by \(R_--q_+\), \(P_0\) by \(P_*\), \(q\) inside the excess by \(q_-\), and the outside \(1/R\) by \(1/R_+\). Bound the error multiplying \(j\) in \(G_1\) by
\[
 \frac{8R_- x_- (1/x_--2r+r^2/R_-)^2}{\lambda_*^2(R_--r)^2}.
\]
Indeed \(R/(R-r)^2\) decreases and \(x(1/x-2r+r^2/R)^2\) decreases while \(1/x-2r+r^2/R\ge0\). The other terms use the actual variable \(L/R_c\), including when the coefficient of \(L\) is negative.

\leg{Free incenter}
Use \(B_0(R_+,q_-)\) rounded up. Discard \(x_-(q_-+r-rq_-/R_-)>1\) by \eqref{ki:ero}. The remaining corner test is on the next page.
\leg{Power endpoints in geometric tests}
On a power row, evaluate \(N(U)\) at \(p_-\) and \(D(U)\) at \(p_+\) for upper bounds. For \(U\ge1\) the derivative of \(\log N(U)\) has the sign of \(p/(p+1)-\log((p+1)U)<0\), while both the base and exponent in \(D(U)\) increase. For \(C_*\), first bound \(W_*\) above with \(p_-+1\) in the denominator. Cap at one and use exponent \(1-1/p_-\). These rules also apply when bounding the diameter in area boxes.

\pg{Interval endpoints}
\subsection{Corner tests and strict exclusion}\label{ki:corners}
\leg{A lower endpoint for the constrained radius}
Set \(\ell_*=\lambda_*(R_--r)+2r\). When \(\ell_*>4q_+\), \(x_-\ell_*>2\pi\), apply page~\pageref{ki:local} at \(\ell_*\) with the second bound for \(I\) at \(x_-\). This is necessary because \(D(\ell)/\ell^2\), \(I\), \(C_*\) and the remaining factors on the right after division by \(\ell^2\) are nonincreasing in \(\ell\). For any certified lower bound \(f_*\) on
\[
 \frac{\ell_*^2}{\pi^2D(\ell_*)I C_*\exp((p-3)\pi I/(2\ell_*))}
\]
we may raise \(q_-\) to \(\max(q_-,d/(2+2d/\ell_*))\) with \(d=\min(f_*^{1/p_-},f_*^{1/p_+})\). Discard if the new interval is empty or \(x_-q_->1\).

\leg{Testing the width witness}
For the middle plane, after the replacements on page~\pageref{ki:geometry}, the right side of \eqref{ki:cutw} is separately affine in \(x,1/R,q,L/R_c\). Test its strict lower bound at all corners. For a free incenter only \(x,1/R,q\) remain. If \(m>0\), require \(A_0>0\) at all corners. For fixed \(q\) the function \(Y\) in \eqref{ki:ero} is separately convex in \(x,1/R\) because \(b_1^2/A_0\) is a quadratic divided by its positive perspective variable. Thus a lower bound for \eqref{ki:cutw} is obtained at endpoints of these two variables. At each corner replace \(Y\) as a function of \(H_0=q-r\) by the tangent at
\[
 H_*=\min\{(q_-+q_+)/2-r,\, A_0/b_1\}.
\]
For clarity, the valid concave extension is constant after \(A_0/b_1\). To take corners even when \(H_0>A_0/b_1\) there, use the identity
\[
 Y_{\rm ext}=d_1+\frac{A_0^2}{b_1}
                -\frac{(A_0-b_1 H_0)_+^3}{A_0 b_1}.
\]
On each side of the junction the expression is convex in the two affine inputs separately, along any affine line in \((A_0,b_1)\). On the first side this follows from \(b_1^2/A_0\), on the second from \(A_0^2/b_1\). First derivatives agree at the junction, so the extension remains convex along the line. It is concave in \(H_0\) since the derivative is \(3(A_0-b_1H_0)_+^2/A_0\). The tangents therefore give valid upper bounds, leaving just the two \(q\) endpoints. If \(m=0\) this issue disappears.

\leg{Direction of the sign test}
An upper bound on the height can be enlarged before selecting a witness. Use precisely that selected \(B\) for the pointwise test, the tent estimate and the final division in \eqref{ki:cutw}. No monotonicity of the entire expression in \(B\) is required.

\pg{The remaining two covers}
\subsection{Area and small-width boxes}\label{ki:cover}
For the area branch start with \(0\le x\le1/4,\ 0.05\le q\le1\). On a size row \([Z_-,Z_+]\) use \(R_-=\max(1,4x_- Z_-)\), \(R_+=4x_+Z_+\). Start \(U=\min(3000,4Z_+,4R_+)\). A strict violation of the local test on page~\pageref{ki:local} at any trial length \(L>4q_+\), \(L\ge2\), lowers \(U\) to \(L\). Both bounds for \(I\) are available when \(x_-L>2\pi\). Discard \(U<2R_-\), or
\[
 x_-U>2\pi\quad\text{and}\quad
 R_->\frac{U}{4(1-\pi/(x_-U))}.
\]
This follows from \(R\le\ell/4+\pi R/(x\ell)\) and monotonicity when \(x_-\ell>2\pi\). For \(x_-\ell\le2\pi\), use \(R\le\ell/2\le\pi/x_-\), at most the displayed right side. Also discard if the upper area bound on page~\pageref{ki:area} at \(R_+,U\) falls below \(4 Z_-\).

\leg{Small width}
Start with \(1/2\le x\le5/4,\ r(8)\le q\le1,\ 0\le\delta\le3/2\). Use \(R=(1+\delta)/x\) intersected with \([1,2]\). Use page~\pageref{ki:steiner} with \(T=R_+\), giving \(rx_+\le0.399(5/4)<1/2\). For \(\delta\in[d,D_1]\), \(t=rx_-\), \(k>0\), \eqref{ki:ero} gives
\[
 k\ge\frac{t(1-t)d}{1-t+d},\qquad
 \frac{\delta}{k}\le\frac{1-t+D_1}{t(1-t)} .
\]
Use also \(k=1-xy\). Contradiction follows when the lower bound on \(x\V/k\) exceeds the upper bound \((2-2xr+\delta)\delta/k+k\).

\leg{Shared interval rules}
Discard incompatible ranges including \(q_+\le r\), \(x_-q_->1\), \(x_+R_+<1\). In the erosion formula use \(d=\max(0,x_-R_--1)\) on area rows and the given lower endpoint on small rows. With \(t=rx_-\), \(z=1/(1+d)\) take
\[
 A_0\le1-2t+t^2 z,\qquad
 b_1\ge\max(0,\min_{u=x_-,x_+}u(1-ruz)),\qquad
 d_1\le r(3-3t+t^2 z).
\]
Substitute the larger \(A_0\) and smaller \(b_1\) first in the integral of page~\pageref{ki:area}, then extend the integral to \(q_+-r\). Intersect with the affine tests on pages~\pageref{ki:area2} and~\pageref{ki:small}. Every unresolved box is split into two closed boxes. Only strict exclusions or a proved empty interval terminate a branch.

\pg{Scalar certificates}
\subsection{Two ways to check the curvature inequality}\label{ki:scalar}
\begin{CFdefinition}{The common scalar problem}\label{ki:def5}
Let \(h\) denote half the curvature sum, \(N>0\) its upper bound and \(K\) the Gauss curvature. For an exponent interval in \([6.3,8.75]\) use one endpoint \(p\) at a time. Given the nonnegative correction slope \(w\), take \(w_0=0\) for \(K=0\) and \(w_0=w\) for \(K=h^2\). Each pointwise width test on page~\pageref{ki:width} asks for
\[
 P(h)=h^p(-1+\mu h-w_0 h^2)+d_0+d_1 h+d_2 h^2\ge0
       \qquad(0\le h\le N),
\]
where \(\mu=1\) is the area coefficient. For \(i=0,1,2\), the real number \(d_i\) is the coefficient of \(h^i\) after subtracting the proposed lower bound with height and positive-part branch fixed.
\end{CFdefinition}
\leg{Secants in \CFprog{29}}
On \([a,b]\), write
\[
 B=-p(p-1)+p(p+1)\mu b-(p+2)(p+1)w_0a^2 .
\]
Then \(P''\le M=2d_2+B b^{p-2}\) if \(B>0\), and \(P''\le M=2d_2+B a^{p-2}\) otherwise. The deviation below the endpoint chord is at most \(\max(0,M)(b-a)^2/8\), by comparison with a quadratic of second derivative \(M\). A nonnegative chord with both endpoint values above this allowance proves the test. On the first interval one can also use \(P(0)\ge0\) and
\[
 P'\ge d_1+\min(0,2d_2b)-b^{p-1}(p+(p+2)w_0b^2)\ge0 .
\]
Otherwise bisect and prove the test on both children. An unresolved interval stops verification.

\leg{An alternative using only convexity and cubics}
The program \CFprog{31} instead bounds \(h^p\) from above by its chord and from below by either endpoint tangent. Substitute both linear bounds in \(P\). If the two resulting cubics are nonnegative then the true value is nonnegative, regardless of the sign of the quadratic multiplier. A nonpositive multiplier throughout requires only the upper bound. Nonnegative Bernstein coefficients on a subinterval prove each polynomial sign there. For linear coefficients \(l,r\) and quadratic coefficients \(q_0,q_1,q_2\), the product coefficients are
\[
 lq_0,\quad (2lq_1+rq_0)/3,\quad(lq_2+2rq_1)/3,\quad rq_2.
\]
Elevate the remaining quadratic to degree three by the same rule with \(l=r=1\). If necessary bisect. Both algorithms include \(h=0\) and require no tolerance.

\cbox{Independence of the checks}{The two Arb programs share geometry and interval arithmetic. The standalone verifier on page~\pageref{ki:arith} implements the full reduction separately, including the geometric tests.}

\pg{A worked certificate}
\subsection{One width box in detail}\label{ki:worked}
Consider the first power interval, \(6.30\le p\le6.40\). The barrier constants are \(X_0=0.2362\), \(c=0.66222\). Take row 26 of \texttt{certs/630.json}, counting the first row as one. Its slope is the binary number stored for \(0.19\), and the width interval is approximately
\[
 16.48115\le R\le16.94811592 .
\]
This is a middle-plane row. The verifier obtains \(r\simeq0.24395180\), \(N\simeq2.67731266\). Starting at \([1/4,N]\times[r,1]\), take the left child in \(x\), the left child in \(q\), then the right child in \(x\). The two intervals before the diameter test are
\[
 x\in[0.85682816,1.46365634],\qquad q\in[0.24395179,0.62197590]
\]
with endpoints rounded out here. The test on page~\pageref{ki:corners} raises the lower radius to \(0.52505056\ldots\). The selected height bound is \(B=33.48438994\ldots\).

\begin{CFdefinition}{The witness in the order used on page~\pageref{ki:width}}\label{ki:def6}
In the box from row 26 of \texttt{certs/630.json} at powers \(6.30\) through \(6.40\), these nine real coefficients give a lower bound as in Definition~\ref{ki:def4}. The first triple multiplies one, half the curvature sum and Gauss curvature. The second adjusts their coefficients with height. The last triple gives the slope and subtracted constant in the positive part and the tent weight.
\[
\begin{array}{rrr}
 a_0=-0.04018049 & b_0=-0.01624238 & c_0=-0.18056391\\
 m=0 & E_1=17.24422703 & E_2=3.07368988\\
 \beta=0.16823561 & j=0.14810933 & z_0=1.25503470
\end{array}
\]
The printed decimals are for reading. The program uses the full numbers from the file.
\end{CFdefinition}
\leg{The least favorable corner}
The following sum shows the contributions in order, splitting \(G_1\) into its \(\beta\) and \(j\) terms and placing \(q\) last. Here \(m=0\).
\[
\begin{aligned}
 &-0.04018049+0.25432144-0.01603550\\
 &\quad +0.04616451+0.12928550\\
 &\quad +0.15676069-0.17287104+0.02058758+0.62197590\\
 &\hspace{35mm}\simeq 1.00000857 .
\end{aligned}
\]
\begin{mainresult}{Reproducing the strict inequality}
Using the unrounded witness, \CFprog{34} verifies the scalar conditions and proves a lower bound greater than \(1+8.5\cdot10^{-6}\) at all sixteen corners. Thus \eqref{ki:cutw} rules out this entire box. This is a local margin, with no assertion that it is the smallest in the cover.
\end{mainresult}

\pg{Details of the sectional argument}
\subsection{Sectional estimates after translation}\label{ki:angles}
\leg{The two fundamental forms}
Let \(M\) be the actual midpoint of the chosen segment. Measure sectional support from \(M+u e\). Write \(n(\theta)\) for a transverse unit vector and \(n'= \partial_\theta n\). Interior sections have smooth positively curved boundary, since a normal parallel to \(e\) occurs only at an axial extremum. Their support is nonnegative because they contain the axis. It is concave in \(u\) by taking convex combinations of supporting points in two sections. Use
\[
 X=M+u e+v n+v_\theta n',\qquad
 \nu=(n-v_u e)/\Lambda,\qquad \Lambda=\sqrt{1+v_u^2}.
\]
Since \(X_u=e+v_u n+v_{u\theta}n'\), \(X_\theta=w_s n'\), where \(w_s=v+v_{\theta\theta}\), the metric and outward-positive second form are
\[
 \begin{pmatrix}\Lambda^2+v_{u\theta}^2&w_s v_{u\theta}\\w_s v_{u\theta}&w_s^2\end{pmatrix},
 \qquad
 \frac1\Lambda\begin{pmatrix}-v_{uu}&0\\0&w_s\end{pmatrix}.
\]
The determinant gives \(\dd\mu=\Lambda w_s\,\dd u\,\dd\theta\). Comparing the two diagonal quotients with the smallest and largest principal curvatures yields
\[
 -v_{uu}\ge a\Lambda(\Lambda^2+v_{u\theta}^2)\ge a\Lambda^3,\qquad
 2h\ge b\ge1/(\Lambda w_s).
\]
The mixed derivative remains in the metric. No principal-direction assumption is needed.

\leg{Two longitudinal averages}
Let \(E_l\) use the density \(\pi\sin(\pi x/l)/(2l)\) on \([0,l]\). For each continuous nonnegative concave \(f\),
\[
 E_l f\le\frac4{\pi l}\int f,\qquad E_l|f'|\le\frac{\pi}{l}E_l f .
\]
For a unit tent peaking at fraction \(t\), integrate its two linear pieces. Its ordinary integral is \(l/2\), and its mean is \(\sin(\pi t)/(2\pi t(1-t))\). Use \(\sin(\pi t)\le4t(1-t)\), by the chord bound for sine on \([0,\pi/4]\) applied to \(1-\sin(\pi t)=2\sin^2(\pi|t-1/2|/2)\).

For the second estimate take \(t\le1/2\) by symmetry. The ratio \(lE_l|f'|/(\pi E_l f)\) equals
\[
 \frac{1+(2t-1)\cos(\pi t)}{\sin(\pi t)}\le1 ,
\]
since \(\tan(\pi/4-\pi t/2)\le1-2t\) by convexity. Include endpoint tents by limits. A concave polygon is the sum of its endpoint interpolation and nonnegative multiples of tents, one for each downward slope jump. Apply the triangle inequality before taking interpolants converging uniformly. Their slopes converge almost everywhere, so Fatou's lemma suffices.

\pg{The angular estimate}
\phantomsection\label{ki:kernel}
\begin{CFlemma}{\hyperref[ki:proof10]{A sharper bound from the first moment}}\label{ki:lemma10}
Let \(\mathfrak m\) be a probability on the circle with \(\int n\,\dd\mathfrak m=0\). For \(\mathsf k=\eta*\mathfrak m\) of page~\pageref{ki:local} and any smooth planar support \(v\) with \(w_s=v+v_{\theta\theta}\ge0\) and perimeter \(P_s=\int w_s\,\dd\theta\),
\[
 0\le\mathsf k\le\tfrac14,\quad
 \int\mathsf k\,\dd\theta=1,\quad
 \mathsf k''+\mathsf k=\mathfrak m,\quad
 \int\mathsf k v\,\dd\theta\le \frac{\pi}{16}P_s .
\]
\end{CFlemma}
\phantomsection\label{ki:proof10}\leg{\hyperref[ki:lemma10]{Proof of Lemma~\ref*{ki:lemma10}}}
All angular integrals use ordinary length. The periodic \(\eta\) is nonnegative and integrates to one. Its derivative has jump one at zero, so \(\eta''+\eta=\delta_0-\cos(t)/\pi\) in distributions. The cosine term vanishes after convolution. The same cancellation lets us replace \(\eta\) by \(\eta-\cos(t)/(2\pi)\) inside the convolution. Its derivative is \((\pi-t)\cos t/(2\pi)\), giving maximum \(1/4\).

\leg{The second integration}
Define the even periodic function
\[
 H(t)=\frac{(\pi-t)^2\cos t+2(\pi-t)\sin t}{8\pi},
 \qquad 0\le t\le2\pi .
\]
Values and first derivatives agree at the ends. Direct differentiation gives
\[
 H'(t)=-\frac{((\pi-t)^2+2)\sin t}{8\pi},\quad
 H''+H=\eta-\frac{\cos t}{4\pi}.
\]
For \(0<t<\pi\) put \(z=\cos t\). The derivative of \(H\) with respect to \(z\) is \(((\pi-t)^2+2)/(8\pi)\), increasing in \(z\). The graph therefore lies below its chord from \(H(\pi)=0\) to \(H(0)=\pi/8\). By reflection this yields
\[
 H(t)\le\frac{\pi}{16}(1+\cos t)\qquad\text{for all }t.
\]
Let \(U=H*\mathfrak m\). The zero first moment gives both \(U\le\pi/16\) and \(U''+U=\mathsf k\). Periodic integration by parts proves
\[
 \int\mathsf k v\,\dd\theta=\int U w_s\,\dd\theta
 \le \frac{\pi}{16}P_s .
\]
This derivation allows atomic contact measures. \hfill\(\square\)
\leg{Sharpness of the angular constant}
For \(\mathfrak m=(\delta_0+\delta_\pi)/2\) one has \(\mathsf k=|\sin t|/4\). Take the supports \(v_\varepsilon=\sqrt{\sin^2 t+\varepsilon^2\cos^2t}\) of thin ellipses. Then \(\int\mathsf k v_\varepsilon\to\pi/4\) and \(P_s=\int v_\varepsilon\to4\). Thus the ratio approaches \(\pi/16\) even within smooth strictly convex sections.

\cbox{Effect on the local test}{The constant \(\pi/16\) is smaller than \(\pi/12-3/(16\pi)\) in Appendix~\ref{nw}, by \((\pi^2-9)/(48\pi)>0\). No symmetry of the section or antipodal pairing of its contact normals was assumed.}

\pg{Details of the diameter argument}
\subsection{The projection and diameter constants}\label{ki:diamproof}
\leg{Two bounds for a single slice}
The projection perpendicular to the diameter has perimeter \(P_\perp=\int\max_u v\,\dd\theta\) by the planar perimeter formula. A nonnegative concave function lies above the tent through its maximum. Thus \(\ell\max v\le2\int v\,\dd u\) for each angle, and \(P_\perp\le2\A/\ell\) by \(\int P_s\,\dd u\le\A\). The segment has mean support \(\ell/4\). The planar projection as a body in space has mean support \(P_\perp/8\), since the mean of the transverse component of a unit normal is \(\pi/4\). The sum of the segment and the projection relative to the axis contains the original body. Consequently
\[
 R\le \ell/4+\A/(4\ell)=\ell/4+\pi R/(x\ell).
\]
The two estimates on pages~\pageref{ki:angles}--\pageref{ki:kernel}, applied first in angle and then to the concave sectional perimeter, give
\[
 E v\le\frac{\pi}{16}\frac{4\A}{\pi\ell}
       =\frac{\pi R}{x\ell}\le\frac{\pi}{4(x-\pi/\ell)}
       \quad(x\ell>2\pi).
\]
Here \(E\) uses the full segment. The last inequality follows by solving for \(R\).

Suppose the entire orbit has diameter at most \(L\). The support of a fixed planar projection is the restriction to a great circle. Its radius \(\rho_\Pi\) is the corresponding directional radius, hence at most \(1/a\). Differentiating the planar area formula gives
\[
 A_\Pi'=2A_\Pi-\int F\rho_\Pi\,\dd\theta,\qquad
 A_\Pi(\tau)=\int_0^\infty e^{-2z}\!\int (F\rho_\Pi)(\theta,\tau+z)\,\dd\theta\,\dd z
             \le\pi D(L),
\]
where the terminal term vanishes by boundedness. For each transverse direction the axial integral of the sectional width is the area of the projection onto that axial plane. Each section contains the axis, so \(v\) is at most that width. The density is at most \(\pi/(2\ell)\). This proves \(Ev\le\pi^2D(L)/(2\ell)\).

\leg{Order of the estimates}
The projection estimate just derived applies with any bound on the orbit. On the next page, compactness first supplies a possibly much larger \(L\). Only after proving the common ceiling do we use \(L=L_0\) in the single-slice estimate on page~\pageref{ki:local}.

\pg{A common diameter ceiling}
\leg{Comparison with earlier slices}
Suppose the maximum diameter in \(\Omega\) is \(L\ge L_0=3000\). Put a maximizing slice at time zero. Fix its diameter line, its free incenter contact measure and both averaging densities on that fixed segment of length \(L\). All dilations are about the extinction point. In these coordinates the body \(K_\tau\) has support \(s_\tau^{\rm body}\). To avoid differentiating the sectional support at a tip, work first with \(1<\lambda\le4\) and bodies \(\lambda K_{-\log\lambda}\). For every fixed normal,
\[
 \frac{\dd}{\dd\lambda}\big(\lambda s^{\rm body}_{-\log\lambda}\big)
       =s-(s-F)=F>0.
\]
Thus the original body lies in their interiors. All fixed sections are smooth, including the two end planes. The support equation gives the normal speed \(F\), while the sectional parametrization gives \(v_\lambda/\Lambda\). With \(a,h,F\) evaluated before dilation and \(D=D(L)\),
\[
 \begin{aligned}
 -v_{uu}&\ge (a/\lambda)\Lambda^3,\quad
 2h\ge\lambda/(\Lambda w_s),\\
 v_\lambda&=\Lambda F\le\lambda D(-v_{uu}),\qquad
 D(-v_{uu})\ge\lambda^{p-1}2^{-p}w_s^{-p}\Lambda^{3-p}.
 \end{aligned}
\]
Each fixed axial point remains inside its section, so \(v\ge0\). The integration-by-parts boundary terms remain nonpositive.

\leg{Why the weights must stay fixed}
Write \(V_\lambda=Ev\), \(W_\lambda=Ew_s\). In the second mean integrate by parts in angle first, replacing \(w_s\) against \(\mathsf k\) by \(v\) against the fixed \(\mathfrak m\). For either angular probability, the preceding differential inequality and two integrations by parts in \(u\) give
\[
 \frac{\dd}{\dd\lambda}B_\lambda\le\lambda\eta_L B_\lambda,\qquad
 B_\lambda\in\{V_\lambda,W_\lambda\},\quad \eta_L=\pi^2D(L)/L^2 .
\]
The nested compact sections decrease to the original sections as \(\lambda\downarrow1\). Their supports converge and are uniformly bounded. This proves right continuity of both means using \(v\) alone. At one the projection and contact estimates give \(V_1\le\eta_L L/2,\ W_1\le(1-2/L)^{-1}\). At four multiply each bound by \(e^{15\eta_L/2}\). Both \(\eta_L\) and \(\eta_L L\) decrease, giving \(V_4\le I\), \(W_4\le g/(1-2/L_0)\) of page~\pageref{ki:parallel}.

Finally \(E\log\Lambda\le\pi V_4/(2L)\le\pi I/L_0\). Jensen at four gives
\[
 \eta I\ge D E(-v_{uu})\ge
 4^{p-1}e^{-(p-3)\pi I/L_0}\left(\frac{1-2/L_0}{2g}\right)^p .
\]
This contradicts the strict test on page~\pageref{ki:parallel}.

\pg{The variance from above}
\subsection{The variance estimates in detail}\label{ki:variance}
\phantomsection\label{ki:proof9}\leg{\hyperref[ki:lemma9]{Proof of Lemma~\ref*{ki:lemma9}}}
Use \(Z\le2\), the Steiner point and \(r\) on page~\pageref{ki:steiner}. Set \(m=R-r>0,\ u=(s-r)/m,\ z=u^{3/2}\), and let \(P_1\) be the orthogonal projection onto the first spherical harmonics. Then \(0<u\le4,\ [u]=1,\ P_1u=0\). Put
\[
 A_2=[(u-1)^2],\qquad A_3=[u(u-1)^2].
\]
Both are nonnegative. Expanding \(u^3\) and applying Cauchy to \(u^{1/2}u\) gives
\[
 [z^2]=1+2A_2+A_3,\qquad [z]^2\le [u][u^2]=1+A_2.
\]
\leg{The first harmonics of the fractional power}
The normalization of \(u\) gives no reason for \(P_1z\) to vanish. Instead,
\[
 [|P_1z|^2]=[|P_1(z-u)|^2]\le[(z-u)^2]
 =\left[\frac{u}{(\sqrt u+1)^2}u(u-1)^2\right]\le\tfrac49 A_3 .
\]
The eigenvalues at degrees one and two are \(2\) and \(6\). Separating degree one before using the spectral gap gives
\[
 \begin{aligned}
 [u|\nabla u|^2]&=\tfrac49[|\nabla z|^2]\\
 &\ge\tfrac83([z^2]-[z]^2)-\tfrac{16}9[|P_1z|^2]\\
 &\ge\tfrac83 A_2+\tfrac{152}{81} A_3\ge\tfrac83 A_2+A_3 .
 \end{aligned}
\]
\leg{Conversion from round measure to surface area}
Let \(f=s+\Delta s/2=r+m(u+\Delta u/2)\). The mean of the principal radii is \(h/K=f\), so \(h\,\dd\mu=f\,\dd\omega\). Integration by parts yields
\[
 \begin{aligned}
 [fu^2]&=r(1+A_2)+m\big([u^3]-[u|\nabla u|^2]\big)\\
       &\le R+(r-2m/3)A_2\le R ,
 \end{aligned}
\]
since \(5r\le2R\). Thus \(\av{h(s-r)^2}=(x/R)m^2[fu^2]\le xm^2\). The weighted center is \(1/x\) by \(\av{hs}=1\). Expanding the two squares around this center gives
\[
 \begin{aligned}
 x\V&=x\av{h(s-r)^2}-(1-xr)^2+(1-xy)^2\\
    &\le(1+\delta-xr)^2-(1-xr)^2+k^2\\
    &=(2-2xr+\delta)\delta+k^2 .
 \end{aligned}
\]

\pg{The variance from below}
\leg{A single pointwise estimate}
Write \(v=s-y\), \(D_h=(h-1)(h^p-1)\) and \(a_*=p_-\). The small-size sign test \eqref{ki:bad} and the arithmetic-geometric mean inequality give
\[
 0\le\av{D_h}\le2-x-y\le2(1-\sqrt{1-k})=k/J_0,\qquad
 \av{(h-1)v}=1-xy=k .
\]
Take any \(\lambda>0\) with \(\lambda\ge y-r\). We prove
\[
 (h-1)v\le\lambda D_h+c_2 h v^2/\lambda .
\]
Only \((h-1)v>0\) needs consideration, which separates the two ranges below.

\leg{Above one}
For \(h>1\), maximizing a linear function minus the quadratic in \(v\) shows it suffices to have
\[
 c_2\ge\frac{h-1}{4h(h^p-1)} .
\]
Convexity bounds the right side by \(1/(4a_*)\). This is at most \((2^{1/a_*}-1)/2\) by \(e^t\ge1+t\) and \(\log 2\ge1/2\).

\leg{Below one}
Now \(0<h<1,\ v<0\). Since \(s\ge r\), we have \(0<b_*=-v/\lambda\le1\). Also \(D_h\ge(1-h)(1-h^{a_*})\). It therefore suffices that
\[
 c_2\ge \frac{1-h}{h}\frac{b_*-(1-h^{a_*})}{b_*^2}.
\]
The last fraction has derivative \((2(1-h^{a_*})-b_*)/b_*^3\) in \(b_*\).
If \(h^{a_*}\le1/2\), its maximum occurs at one. The resulting \((1-h)h^{a_*-1}\) is bounded by the second entry defining \(c_2\). Otherwise the maximum occurs at \(2(1-h^{a_*})\) and the required coefficient is
\[
 \frac{1-h}{4h(1-h^{a_*})}\le\frac{2^{1/a_*}-1}{2}.
\]
Indeed \(h\) and the secant slope \((1-h^{a_*})/(1-h)\) are increasing, so evaluate at \(2^{-1/a_*}\).

\begin{mainresult}{The bound used by both programs}
Averaging proves \(k\le\lambda k/J_0+c_2\V/\lambda\). For \(k>0\) this gives exactly the second estimate on page~\pageref{ki:small}. The equality case \(k=0\) was resolved before division. No positive lower cutoff on \(k\) is used.
\end{mainresult}

\pg{Arithmetic and scope}
\subsection{Reconstructing the tests with integers}\label{ki:arith}
\leg{A second implementation}
The pair \CFprog{32}, \CFprog{33} reads the same input data as \texttt{verify.py}. It imports neither the Arb implementation nor an external numerical library. All enclosures have integer endpoints divided by \(S=2^{112}\). Floors and ceilings are taken outwards. A proposed enclosure \([l/S,u/S]\) for \((x/S)^{a/b}\), with positive integers \(a,b\), is checked by
\[
          l^b S^a\le x^a S^b\le u^b S^a .
\]
Thus a floating approximation can cause a failed run, but cannot certify a false power bound. The exponential is reduced to \(t\in[0,1/8]\) by halving. The tail after order 24 is at most \(2t^{25}\le2^{-74}\), followed by squaring. Consecutive alternating sums enclose both arctangents in \(\pi=16\arctan(1/5)-4\arctan(1/239)\).

\leg{The barrier}
Write \(P=p-\xi Q\), \(E=Q+\xi Q'\). After multiplying the gradient expressions on page~\pageref{ki:bar} by \(1-2\xi\) and dividing the first one by \(\xi^2\), they become
\[
 g=P(2p-Q)-(1-2\xi)(P-1)E,\quad
 g_1=\xi^2 g+(1-2\xi)(p-1)+2-4\xi P.
\]
Let \(d=(p_+-p_-)/2\), \(A=2\xi(1-\xi)\). The coefficient of \(p^2\) is \(A\) in \(g\) and \(\xi^2 A\) in \(g_1\). Test both endpoint values of \(g\) and the sum of those values minus \(4Ad^2\), twice its middle Bernstein coefficient. For \(g_1\) subtract \(\xi^2Ad^2\) from both endpoint values to bound the chord error. Subdivide \(\xi\) as needed. This implementation uses 512 left rectangles for the integral on page~\pageref{ki:parallel}.

\leg{What was verified}
The second implementation builds the geometric bounds afresh and uses the cubic argument on page~\pageref{ki:scalar}. The small and area covers have 173\,693 and 18\,507 nodes, respectively. Their subdivisions need not match the Arb run. Both implementations check 7\,348 width leaves. The integer calculation proves a strict excess over one greater than \(6\cdot10^{-6}\) at every tested corner of \eqref{ki:cutw}. This is a margin for the 6\,397 width witnesses only, with no uniform margin asserted for the other inequalities.
\cbox{Limits of replication}{The codes share the mathematical argument and input data. They check inequalities after the analytic reductions. Neither a formal derivation of those reductions nor independent human review is supplied.}

\pg{Verified coverage}
\subsection{Certificate and conclusion}\label{ki:cert}
For a power interval whose left endpoint in hundredths is \(i\), file \texttt{anc/k/certs/}\(i\)\texttt{.json} lists \((Z_-,Z_+,w,\text{tree})\) in order. Define \(\Phi\) by using slope \(w\) on \([4\pi Z_-,4\pi Z_+]\), zero before the first row and the last slope thereafter. The first stored slope is zero. At the final width endpoint \(1500\), the global bound already gives \(R<1500\). The area rows extend through \(3000^2/16\). The area branch has no witness files. In \texttt{barriers.json} each entry is \((100p_-,100p_+,X_0,\text{coefficients},c)\) with coefficients in ascending degree. The exact barrier tests use the Bernstein procedure of \CFprog{23}. Multiply the gradient tests by \(1-2\xi\). Both polynomials are quadratic in the power. Use their Bernstein coefficients in that variable and subdivision in \(\xi\), removing the known \(\xi^2\) factor for \(i=0\).

\begin{center}\small\sffamily
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\textbf{Powers}&\textbf{Rows}&\textbf{Small nodes}&\textbf{Area nodes}&\textbf{Width leaves}&\textbf{Witnesses}\\\midrule
6.30--6.40 & 79 & 44031 & 1027 & 753 & 650\\
6.40--6.50 & 77 & 29251 & 1009 & 636 & 554\\
6.50--6.60 & 77 & 21537 & 1035 & 570 & 489\\
6.60--6.70 & 75 & 15827 & 1021 & 504 & 433\\
6.70--6.80 & 75 & 12893 & 1035 & 448 & 382\\
6.80--6.90 & 75 & 10391 & 989 & 425 & 362\\
6.90--7.00 & 75 & 8577 & 983 & 400 & 344\\
7.00--7.15 & 75 & 7371 & 963 & 379 & 325\\
7.15--7.30 & 75 & 5483 & 963 & 357 & 309\\
7.30--7.45 & 75 & 4307 & 967 & 341 & 297\\
7.45--7.60 & 75 & 3569 & 959 & 321 & 279\\
7.60--7.75 & 75 & 2917 & 987 & 300 & 262\\
7.75--7.90 & 75 & 2479 & 1003 & 296 & 263\\
7.90--8.05 & 75 & 2075 & 989 & 287 & 255\\
8.05--8.20 & 75 & 1883 & 961 & 282 & 252\\
8.20--8.35 & 75 & 1601 & 943 & 276 & 246\\
8.35--8.50 & 75 & 1451 & 917 & 266 & 238\\
8.50--8.65 & 75 & 1321 & 907 & 259 & 233\\
8.65--8.75 & 75 & 1209 & 885 & 248 & 224\\
\midrule\bfseries Totals & 1433 & 178173 & 18543 & 7348 & 6397\\
\bottomrule
\end{tabular}
\end{center}
{\sml Counts are from the Arb run. Nodes include internal subdivisions. The last column counts width leaves with a pointwise witness. The other width leaves are discarded geometrically.\par}
\leg{Conclusion of Proposition~\ref{inter:prop}}
The cover checked by \CFprog{29}--\CFprog{30} rules out \eqref{ki:bad} except at a unit sphere. Both extrema of \(\JJ\) are therefore its sphere value \(-2\pi/3\), since \(Z=1\) there. Every slice is extremal, hence a unit sphere. A unit sphere translated by \(b(\tau)\) solves \(b'=b\), hence boundedness forces \(b=0\). Compactness now implies smooth convergence of the normalized forward flow, since every convergent subsequence of translates has this same limit. \hfill\(\square\)

\par\smallskip\trail{\go{inter:prop}{Proposition}\qquad\go{proof:A}{Theorem A}\qquad\go{ki:replay}{Replay guide}}
\clearpage\endgroup